\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,stmaryrd,longtable}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks,pdftitle={The crossing number of complete tripartite graphs},pdfauthor={Thomas Schulze},pdfcreator={LaTeX}]{hyperref}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\DeclareMathOperator{\crnum}{cr}
\DeclareMathOperator{\rcrnum}{\overline{cr}}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\mix}{mix}
\DeclareMathOperator{\tot}{tot}
\DeclareMathOperator{\dfc}{def}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\ev}{ev}
\newcommand{\F}{\mathbb F}
\newcommand{\K}{\mathbb K}
\newcommand{\LL}{\mathbb L}
\newcommand{\M}{\mathcal M}
\newcommand{\Xf}{\mathcal O}
\newcommand{\T}{\mathcal T}
\newcommand{\ah}{\hat a}
\newcommand{\bh}{\hat b}
\newcommand{\ep}{\epsilon}
\newcommand{\ro}{\varrho}
\newcommand{\ms}{\mathsf m_s}
\newcommand{\mt}{\mathsf m_t}
\newcommand{\fl}{^\sharp}
\newcommand{\fr}{^\flat}
\newcommand{\sj}[1]{_{\langle #1\rangle}}
\newcommand{\col}[1]{[\![#1]\!]}
\newcommand{\ang}[2]{\langle #1,\,#2\rangle}
\newcommand{\Lz}{\mathsf L}
\newcommand{\mm}{\mathfrak x}
\newcommand{\cen}{\mathcal C}
\newcommand{\SA}{\Sigma^A}
\newcommand{\SB}{\Sigma^B}
\newcommand{\TA}{\widetilde\Sigma^A}
\newcommand{\TB}{\widetilde\Sigma^B}
\newcommand{\Rh}{\check R}
\newcommand{\eh}{\check e}
\newcommand{\nm}[1]{f^{\circ}_{#1}}
\newcommand{\be}{\mathbf e}
\newcommand{\bR}{\mathbf R}
\newcommand{\BOne}{\textup{(B1)}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\step}[1]{\medskip\noindent\textbf{#1}}
\title{The crossing number of complete tripartite graphs}
\author{Thomas Schulze}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For all $l,m,n\ge1$ we prove $\crnum(K_{l,m,n})=H(l,m,n)$, where $H$ is the number of crossings in Harborth's drawings of 1971. The lower bound holds for each good drawing, and more generally for each table of bits on pairs of
edges with four simple properties. So also the number of pairs of disjoint edges that cross an odd number of times is at least $H(l,m,n)$ in every drawing. The proof is algebraic. We replace a drawing by such a table over the field with two elements. A rank argument reduces the bound for three parts to an exact inequality for a complete bipartite
graph with one more vertex. We prove this inequality with a space of polynomials in two pairs of variables. The values of its members at the pairs of crossing edges form an isotropic space, and a member is zero if all these values are
zero. The proof is complete in the text. It uses no computer calculation and no known crossing number. As a by-product it contains a proof of Zarankiewicz's formula for complete bipartite graphs, which is already known.
\end{abstract}



{\small\setcounter{tocdepth}{1}\tableofcontents}

\section{Introduction}\label{sec:intro}

\subsection{The result}

The graph $K_{l,m,n}$ has three independent sets of $l,m,n\ge1$ vertices, its \emph{parts}, and all edges between different parts. Its crossing number $\crnum(K_{l,m,n})$ is the least number of crossings of a drawing in the plane. For an
integer $h\ge1$ put $z(h)=\floor{h/2}\floor{(h-1)/2}$. Harborth \cite{Har71} constructed drawings of complete multipartite graphs in 1971 and conjectured that they have the least number of crossings. For three parts the number of
crossings is
\[
H(l,m,n)=z(l)z(m)+z(l)z(n)+z(m)z(n)
+z(l)\Big\lfloor\frac{mn}2\Big\rfloor+z(m)\Big\lfloor\frac{ln}2\Big\rfloor+z(n)\Big\lfloor\frac{lm}2\Big\rfloor .
\]
The first three terms count crossings whose four ends lie in two parts. A term like $z(l)\floor{mn/2}$ counts crossings with two ends in one part and one end in each of the other parts.

\begin{mainthm}\label{thm:main}% uses def:H def:table def:draw prop:redfirst prop:redpairs lem:compare thm:first thm:second lem:table prop:upper
Let $l,m,n\ge1$. Every good drawing of $K_{l,m,n}$ has at least $H(l,m,n)$ crossings, and
\[
\crnum(K_{l,m,n})=H(l,m,n).
\]
The lower bound holds for the number of crossings of every table on $K_{l,m,n}$ that satisfies \BOne{} of Definition~\ref{def:table}.
\end{mainthm}

A \emph{good} drawing is one in which edges with a common end do not cross and other edges cross at most once. The same formula holds for the rectilinear crossing number (Corollary~\ref{cor:rect}) and for the independent odd crossing
number, that is, the least number of pairs of disjoint edges that cross an odd number of times (Corollary~\ref{cor:iocr}).

The proof depends on the parities of the sizes. Of three integers two have the same parity. We call these parts $A$ and $B$ and the third one $C$. The complete bipartite graph between $A$ and $B$ is the \emph{grid}. It is \emph{even} or
\emph{odd}, as $|A|$ and $|B|$ are. The proof reduces the theorem to inequalities for the grid with only \emph{one} vertex of $C$. They have no error term. We state them as
Theorems~\ref{thm:first} and~\ref{thm:second}.
Table~\ref{tab:classes} shows which results prove which class.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lllll@{}}
\toprule
Class & grid & reduction to one grid & inequality on one grid & injectivity (Prop. \ref{prop:inj})\\
\midrule
three even parts & even & Prop. \ref{prop:redfirst}, $n$ even & Theorem \ref{thm:first}, $\ep=0$ & Sec. \ref{sec:even}\\
two even, one odd & even & Prop. \ref{prop:redfirst}, $n$ odd & Theorem \ref{thm:first}, $\ep=0$ & Sec. \ref{sec:even}\\
one even, two odd & odd & Prop. \ref{prop:redpairs}, Lemma \ref{lem:compare} & Theorem \ref{thm:second} & Sec. \ref{sec:odd}\\
three odd parts & odd & Prop. \ref{prop:redfirst}, $n$ odd & Theorem \ref{thm:first}, $\ep=1$ & Sec. \ref{sec:odd}\\
\bottomrule
\end{tabular}
\caption{The four parity classes. Here $n$ is the size of the third part $C$ and $\ep=0$ or $1$ for an even or odd grid. The isotropic space is $W$ (Section \ref{sec:W1}) in the
first, second and fourth class and $\widetilde W$ (Section \ref{sec:W2}) in the third class. All other parts of the proof are common. If
all parts are odd, $C$ is a part of the least size. The table is for $|A|,|B|\ge2$. If $|A|=1$ or $|B|=1$, then either $H=0$, or Proposition~\ref{prop:redpairs} alone is enough. The case distinction is in Section~\ref{sec:grid1}.}
\label{tab:classes}
\end{table}

\subsection{The idea of the proof}\label{sec:idea}

\emph{From a drawing to bits.} We keep one bit $\ro(e,e')$ for each ordered pair of edges. For two disjoint edges it is the number of
their crossings modulo two. For two edges with a common end the bits $\ro(e,e')$ and $\ro(e',e)$ have the sum one. Two closed curves in
the plane cross an even number of times. So $\ro(\zeta,\zeta')=0$ for all cycles $\zeta,\zeta'$, when $\ro$ is extended bilinearly.
These equations are all that we use of the plane (Definition~\ref{def:table}, Lemma~\ref{lem:table}).

\emph{The mechanism in the simplest case.} Let $|A|=2a+1$, $|B|=2b+1$, and let $N$ be the number of crossings of a good drawing of $K_{A,B}$.
Give the vertices independent elements $x_p$ $(p\in A)$ and $y_q$ $(q\in B)$ over the field $\F_2$, with the weights
$\alpha_p=\prod_{p'\ne p}(x_p+x_{p'})^{-1}$ and $\beta_q$ of Lagrange interpolation. A polynomial $D(x,y;s,t)$ has a value
$D(x_p,y_q;x_{p'},y_{q'})$ at each ordered pair $(pq,p'q')$ of crossing edges. These are $2N$ values. Take the space of all $D$ with
degrees at most $a-1$ in $x$ and $s$ and at most $b-1$ in $y$ and $t$. Its dimension is $a^2b^2=z(|A|)z(|B|)$.

(i) The equations for the cycles of length four write the bit $\ro(pq,p'q')$ as a sum of bits that do not depend on one of the four
labels. A sum $\sum_p\alpha_px_p^h$ with $h\le|A|-2$ is zero. So for $D,D'$ in the space
\begin{equation}\label{eq:introiso}
\sum_{p,q,p',q'}\alpha_p\beta_q\alpha_{p'}\beta_{q'}\,\ro(pq,p'q')\,(x_p+x_{p'})(y_q+y_{q'})\,
D(x_p,y_q;x_{p'},y_{q'})\,D'(x_{p'},y_{q'};x_p,y_q)=0 .
\end{equation}
The left side is a nondegenerate symmetric form in the two vectors of values. So the vectors of values span an \emph{isotropic}
space, and its dimension is at most $N$, the half of $2N$.

(ii) Let all values of $D$ be zero. Sums like \eqref{eq:introiso} with other factors are also zero. They give equations between squares
with weights, first $\sum_{p,q}\alpha_p^2\beta_q^2\,x_py_q\,D(x_p,y_q;x_p,y_q)^2=0$. Squares add in characteristic two, and the nodes are
independent. So each $D(x_p,y_q;x_p,y_q)$ is zero. The next equations contain bits. Here derivations of the field of the nodes
take a square root: for suitable operators $\partial'_{2g'+1}\partial_{2g}$ and all $w$
\begin{equation}\label{eq:introder}
\partial'_{2g'+1}\partial_{2g}\big(\alpha_p\alpha_{p'}\,x_p\,w^2\big)=\big(\alpha_p\alpha_{p'}\,x_p^gx_{p'}^{g'}\,w\big)^2 .
\end{equation}
With these two tools the restriction of $D$ to $t=y$ is divisible by $x+s$, then by $(x+s)^2$, and so on. So it is zero, $(x+s)(y+t)$
divides $D$, the quotient has the same properties, and $D=0$. (The argument is applied to $D(x,y;s,t)+D(s,t;x,y)$ first, and then to
$D$.) The independent nodes take the place of positivity.

Hence $a^2b^2\le N$. This is the bound of Zarankiewicz for two odd parts (Section~\ref{sec:model}, one page). The argument (i) and the tools of (ii) are due to Schaefer and \v Stefankovi\v c
\cite[Sections 3, 8 and 9]{SS26}. The framework is that of OpenAI's proof for complete graphs \cite{OAIK26}: polynomials in four variables are evaluated at the crossings, the values span an isotropic space, and division by differences shows that no polynomial is lost. That proof uses real numbers and signed crossings. Section~\ref{sec:previous} says exactly what we take from these texts.

\emph{Three parts: two inequalities.} Let $A,B$ be two parts with sizes of the same parity, $T=A\sqcup B$, $|T|=2k$, and let $C$ be the
third part, $n=|C|$. Then $H=z(|A|)z(|B|)+z(2k)z(n)+\Theta$, where the three terms count the crossings of two grid edges, of two
edges at $C$, and of one edge of each kind in the drawings of Harborth. A table has $z(|A|)z(|B|)+X$, $z(2k)z(n)+X_C$ and $\mix$ crossings of
these three kinds. The number $\mix$ of the \emph{mixed} crossings can be smaller than $\Theta$. We prove
\begin{equation}\label{eq:introtwo}
\Theta-\mix\ \le\ L+X_C\qquad\text{and}\qquad L\ \le\ X .
\end{equation}
Here $L$ is a sum of dimensions of spaces of polynomials $f(x,y,\lambda)$, with a correction at the lowest level. These polynomials
solve linear equations on the grid with \emph{one} vertex $0$ of $C$. The equations are
\begin{equation}\label{eq:introb}
\sum_{p\in A,\,q\in B,\,r\in T}\alpha_p\beta_q\gamma_r\,\ro(pq,r0)\,(f\varphi)(x_p,y_q,\lambda_r)=0
\end{equation}
for all test polynomials $\varphi$ of the complementary degrees, with one more list of nodes $\lambda_r$ and weights $\gamma_r$ for
$T$. The two inequalities give $X+X_C+\mix-\Theta\ge0$. This is Theorem~\ref{thm:main}.

\emph{The first inequality} (Section~\ref{sec:count}). The mixed crossings are the coordinates of a space. Two spaces of polynomials
$f(x,y,\lambda,u)$ are evaluated at the mixed crossings, where $u$ belongs to $C$. The equations for the cycles make the two images
orthogonal. So the sum of their ranks is at most $\mix$. The dimensions of the two spaces have a sum at least $\Theta$. So
$\Theta-\mix$ is at most the sum of the dimensions of the two kernels. We make the kernels zero in steps. In a step of the first
type we put a general value for $u$. The polynomials that arise satisfy \eqref{eq:introb}, and the dimension of their space is the
cost of the step. In a step of the second type we put $x=y$. This costs a dimension that belongs only to the edges at $C$. These
dimensions are given by a list of $2k(k-1)$ degrees, and their sum is the variance of the list. It is at most $X_C$
(Lemma~\ref{lem:lists}). For a graph without the grid this is the bound of Zarankiewicz for an even part.

\emph{The second inequality} (Sections~\ref{sec:grid} to~\ref{sec:odd}) is the exact statement of Theorems~\ref{thm:first}
and~\ref{thm:second}. We enlarge the space of (i) by one dimension for each dimension in $L$. The new members come from the solutions
$f$: we put $\lambda=\tau s$ for the nodes of $A$ and $\lambda=1/t$ for the nodes of $B$, with a small parameter $\tau$. Then
$f$ gives a polynomial in $(x,y;s,t)$ on the curve $\tau st=1$, and an expansion in powers of $\tau$ gives polynomials $D(x,y;s,t)$ of
higher degree, the \emph{lifts}. For them the degrees are too large for the argument of (i). The cycles through the vertex
$0$ express the sum \eqref{eq:introiso} by the bits $\ro(pq,p'0)$ and $\ro(pq,q'0)$ (the mask rule, Lemma~\ref{lem:mask}), and the equations
\eqref{eq:introb} say that these sums are zero. So the larger space is still isotropic. For the injectivity we follow (ii). Now
the equations between squares have right sides that are not zero. In each step of the division the square of the quotient is
computed in two ways. All terms cancel except weighted squares of polynomials that are made from the lifts, one square for an even
grid and two for an odd grid. The rule \eqref{eq:introder} turns this equation into the input of the next step.

Section~\ref{sec:example} shows the objects of Sections~\ref{sec:grid} to~\ref{sec:W1} in a drawing with a $3\times3$ grid. It can
be read in parallel with these sections.

\subsection{Previous work}\label{sec:previous}

\emph{Exact values.} The crossing number of $K_{l,m,n}$ was known when two parts are small: $K_{1,2,n}$ (Ho \cite{Ho08}),
$K_{1,3,n}$ and $K_{2,3,n}$ (Asano \cite{Asa86}), $K_{1,4,n}$ (Huang and Zhao \cite{HZ08}), $K_{1,5,n}$ (Mei and Huang \cite{MH07}),
$K_{2,2,n}$ (Kle\v s\v c and Schr\"otter \cite{KS11}) and $K_{2,4,n}$ (Ho \cite{Ho13}). The survey \cite[Section 2.1.2]{CHN20} has the list.
It marks \cite{MH07} as a paper from a journal without adequate peer review. For $K_{3,3,n}$ there are bounds \cite{GM14}.

\emph{A part of size one.} Ho \cite{Ho08} proved lower bounds for $\crnum(K_{1,m,n})$ in terms of crossing numbers of complete
bipartite graphs. If $m$ or $n$ is even and Zarankiewicz's formula holds, they give
$\crnum(K_{1,m,n})=z(m+1)z(n+1)-\floor{m/2}\floor{n/2}$. This number is $H(1,m,n)$. Yang and Wang \cite{YW21} proved the same for odd $m$
and $n$. Zarankiewicz's formula is a theorem now \cite{OAI26}. So the case $l=1$ of the equation
$\crnum(K_{l,m,n})=H(l,m,n)$ follows from \cite{Ho08}, \cite{YW21} and \cite{OAI26}. We do not use these results. (We quote the
inequalities of \cite{Ho08} and \cite{YW21} from \cite[Section 1]{YLCY22} and \cite[Theorem 2.7]{CHN20}.)

\emph{All sizes.} Gethner, Hogben, Lidick\'y, Pfender, Ruiz and Young
\cite[Theorems 1.1 and 1.2]{GHLPRY17} constructed straight-line drawings with at most $H(l,m,n)$ crossings for all sizes, and proved that $\crnum(K_{n,n,n})\ge0.666\,H(n,n,n)$ for large $n$. Three preprints of the author \cite{small2,small34,small57} give proofs for parts of size
two, three and four, and five to seven. We are not aware of an earlier proof for all sizes.

\emph{Complete bipartite graphs.} Zarankiewicz's formula $\crnum(K_{m,n})=z(m)z(n)$ \cite{Zar55} was known when one side has at most six points \cite{Kle70} and in some further cases \cite{Woo93}. It was open in general for a long time and was proved in 2026 \cite[Theorem 1.1]{OAI26}. Schaefer and \v Stefankovi\v c \cite[Theorem 2]{SS26} proved that also the
independent odd crossing number of $K_{m,n}$ is $z(m)z(n)$. They ask if such methods can prove Harborth's conjecture, first for three parts \cite[Section 10]{SS26}. We do not use the results of \cite{OAI26} and \cite{SS26}, but we use their methods. Our text contains a proof of both bipartite
formulas (Corollary~\ref{cor:bip}). It is separate from the proof of Theorem~\ref{thm:main}, except that both use Lemma~\ref{lem:lists}.

\emph{What we take from the bipartite proofs.} The following parts of this paper are versions of arguments in \cite{OAI26} and \cite{SS26}. The general framework of the second text, a space of polynomials in four variables whose values at the crossings are isotropic, comes from OpenAI's proof of the Harary--Hill conjecture for complete graphs \cite{OAIK26}. We give all proofs, so that the text is complete.
\begin{itemize}
\item \emph{The bits.} The bilinear form of a drawing over the field with two elements, with its values on edges with a common end and its vanishing on pairs of cycles, is that of
\cite[Section 3, Corollary 3.1]{SS26}. Our tables with \BOne{} (Definition~\ref{def:table}) are bilinear forms with these properties, and Lemma~\ref{lem:table} is a version of the construction there.
\item \emph{Independent nodes.} The independent elements for the vertices, the weights of Lagrange interpolation, and the derivations that turn a weight into a square are in
\cite[Sections 4 and 8]{SS26}: formula \eqref{eq:deralpha} for $h<N$ is \cite[Lemma 8.1]{SS26}. The tournament lemma (Lemma~\ref{lem:tour}) with $h=N-1$ is the case of an even number of nodes of
\cite[Theorem 3, Corollary 4.1]{SS26}.
\item \emph{Two odd parts.} The model case (Section~\ref{sec:model}) is the proof of \cite[Section 9]{SS26}: Lemma~\ref{lem:gridfree} is \cite[Lemma 9.1]{SS26}, and Step 1 of the proof of
Proposition~\ref{prop:model} is \cite[(54)]{SS26}. The injectivity is \cite[Lemma 9.2]{SS26}. There it is proved with the theorem on tournaments, row by row. Our Steps 2 to 5 are another
proof, in the form that we need for larger spaces.
\item \emph{An even part.} The proof of Lemma~\ref{lem:lists} follows the proof of Zarankiewicz's formula in \cite{OAI26}, which is written over the real numbers: Step 1 is
\cite[Lemma 3.2]{OAI26}, Step 2 is \cite[Section 5.2]{OAI26}, and Steps 3 and 4 are the proof of \cite[Lemma 2.1]{OAI26}. New in Lemma~\ref{lem:lists} are two points. The proof of \cite[Lemma 2.1]{OAI26} ends with an estimate of the sum $\sum_\nu n_\nu(n-n_\nu)$ by its largest possible value. We keep
the sum. This gives the variance of the list. The second point is the duality between the two lists.
\end{itemize}
New in this paper are the reduction from three parts to one grid with one more vertex (Section~\ref{sec:count}), the two inequalities on one grid, the spaces of lifts that prove
them (Sections~\ref{sec:lifts} to~\ref{sec:W2}), and the proof that the evaluation of these larger spaces is injective (Sections~\ref{sec:common} to~\ref{sec:odd}).

\emph{Four parts.} Yang, Lu, Chen and Yang \cite{YLCY22} reduced Harborth's conjecture for $K_{1,1,m,n}$ to Zarankiewicz's formula
and to the conjecture for $K_{2,m,n}$. Section~\ref{sec:four} states what follows.

\subsection{How to read the paper}

Section~\ref{sec:draw} contains the drawings and the tables, Section~\ref{sec:tools} the algebraic tools. Section~\ref{sec:bip}
proves the two bipartite bounds. Its first half is a model for Sections~\ref{sec:grid} to~\ref{sec:odd}, and its second half is used
in Section~\ref{sec:count}, the reduction to one grid. Section~\ref{sec:grid} states the two inequalities on one grid, derives Theorem~\ref{thm:main}
from them, and introduces the functional $\M$. Sections~\ref{sec:lifts} to~\ref{sec:W2} construct the two isotropic spaces. Up to this point one notation with rounded halves of the sizes treats even and odd grids at the same
time. Sections~\ref{sec:common} to~\ref{sec:odd} prove the injectivity. Section~\ref{sec:common} contains the parts of this proof that
do not depend on the parity of the grid. The first division is done separately for an even grid (Section~\ref{sec:even}) and for an odd grid
(Section~\ref{sec:odd}), with the same sequence of steps, because the terms at the ends of the ranges are different. The two sections can
be read independently. Section~\ref{sec:end} contains the consequences. Appendix~\ref{sec:notation} is a table of notation, and Appendix~\ref{sec:ranges} contains tables of all degree ranges.

\section{Drawings, tables and the upper bound}\label{sec:draw}

The proof of the lower bound does not use the geometry of a drawing. It uses
only a table of bits, one bit for each ordered pair of edges. This section
defines drawings, shows how a drawing gives such a table, and constructs
drawings with $H$ crossings.

\subsection{Good drawings}

\begin{definition}[Drawings]\label{def:draw}% uses -
A \emph{drawing} of a finite simple graph places its vertices at distinct
points of the plane and represents each edge by a simple arc between its two
ends that contains no other vertex. Two edges have only finitely many common
points besides common ends. At each such point, called a \emph{crossing}, the
two edges cross transversally, and no third edge contains it. A drawing is
\emph{good} if two edges with a common end do not cross and two disjoint edges
cross at most once. The crossing number $\crnum(G)$ is the least number of
crossings of a drawing of $G$.
\end{definition}

\emph{Polygonal arcs.} We may and do assume that all edges are polygonal arcs.
Indeed, replace each crossing by a vertex of degree four. The result is a
plane graph, possibly with parallel edges, and a plane graph has a drawing with polygonal edges and with the
same cyclic order of the edges at each vertex. Now read the crossings back.
At a vertex that was a crossing the two parts of one edge are still opposite,
so the edges still cross. The pairs of edges that cross, and how often they
cross, do not change.

\begin{lemma}[Parity]\label{lem:parity}% uses -
Let two closed polygonal curves, possibly with self-crossings, have finitely
many common points. Let no common point be a corner of a curve or a multiple
point of one of them, and let the curves cross at each common point. Then the
number of common points is even.
\end{lemma}
\begin{proof}
Join a point $O$ in general position to the corners of the first curve. Each
segment of the first curve and $O$ form a triangle. Each segment from $O$ occurs
in two triangles, so modulo two the first curve is the sum of the boundaries of
the triangles. The second curve is closed, so it enters and leaves each triangle
equally often and meets its boundary in an even number of points.
\end{proof}

\subsection{Tables}

\begin{definition}[Tables]\label{def:table}% uses -
Let $G$ be a finite simple graph. A \emph{table} on $G$ is a bilinear form
$\ro$ over $\F_2$ on the space of chains of edges. We extend it bilinearly to
chains with coefficients in any field of characteristic two. The boundary of a
chain is the function on the vertices whose value at a vertex is the sum of the
coefficients of the edges at this vertex. A \emph{cycle} is a chain with zero
boundary. The table satisfies \BOne{} if
\begin{equation}\label{eq:B1}
\begin{aligned}
\ro(e,e)&=1&&\text{for each edge }e,\\
\ro(e,e')+\ro(e',e)&=1&&\text{if }e\ne e'\text{ have a common end},\\
\ro(e,e')&=\ro(e',e)&&\text{if }e,e'\text{ are disjoint},\\
\ro(\zeta,\zeta')&=0&&\text{for all cycles }\zeta,\zeta'.
\end{aligned}
\end{equation}
A \emph{crossing of the table} is an unordered pair $\{e,e'\}$ of disjoint
edges with $\ro(e,e')=1$.
\end{definition}

The cycles over an extension field are the linear combinations of the cycles
over $\F_2$. So the last condition holds for cycles over every field of
characteristic two. The restriction of a table with \BOne{} to a subgraph
satisfies \BOne.

\begin{lemma}[From drawings to tables]\label{lem:table}% uses def:draw def:table lem:parity
Every drawing of a finite simple graph $G$ gives a table with \BOne{} in which
$\ro(e,e')$, for disjoint edges $e,e'$, is the number of crossings of $e$ and
$e'$ modulo two. If the drawing is good, then the crossings of the table are
the crossings of the drawing.
\end{lemma}
\begin{proof}
\emph{Normalization.} The edges are polygonal. So each vertex $w$ has a round
disc that meets no edge except those at $w$, in which these edges are radii.
Choose a ray from $w$ that contains no edge and measure angles counterclockwise
from it. The edges at $w$ have different angles between $0$ and $2\pi$. Give
every edge a direction.

\emph{Second copies.} Draw a second copy $e'$ of each edge $e$ as follows.
Outside the discs $e'$ runs close to $e$ on the left side of $e$. Let $e$ have
the angle $\vartheta$ at its first end $w$. Seen from $w$, the left side of $e$
is the counterclockwise side, so $e'$ enters the disc at the angle
$\vartheta+\vartheta_0$ with a small $\vartheta_0>0$. At its last end the left
side of $e$ is the clockwise side as seen from that vertex, so $e'$ enters that
disc at the angle $\vartheta-\vartheta_0$. In each disc choose one point
$w'\ne w$ on the ray of angle zero. In the disc $e'$ starts at $w'$, turns
counterclockwise around $w$ close to $w$ up to its angle
$\vartheta\pm\vartheta_0$, and then goes outward. All curves are taken in
general position.

For edges $e,f$ let $\ro(e,f)$ be the number of common points of $e$ and the
second copy $f'$ of $f$, modulo two. A cycle over $\F_2$ is a set of edges with
even degrees, so its edges form closed curves. The same holds for the second
copies, because all copies that end at $w$ end at the same point $w'$. By
Lemma~\ref{lem:parity}, applied to each pair of closed curves, $\ro$ is zero on
pairs of cycles.

\emph{Bits.} Outside the discs $e$ and $f'$ meet once near each crossing of $e$
and $f$, and nowhere else. This contributes equally to $\ro(e,f)$ and
$\ro(f,e)$, for disjoint edges and for edges with a common end. If $e,f$ are disjoint, there is no other contribution. Let
$e\ne f$ have a common end $w$. There is only one, since $G$ is simple. In the
disc of $w$ the copy $f'$ meets the radius $e$ exactly if the angle of $e$ is
smaller than the angle of $f$. So the disc contributes one to exactly one of
$\ro(e,f)$, $\ro(f,e)$. The crossings of $e$ and $f$, if there are any, contribute the same number to both.
So the sum of $\ro(e,f)$ and $\ro(f,e)$ is one. Finally $f'$ meets $f$ once in the disc
of the first end, because the angle $\vartheta$ is passed before
$\vartheta+\vartheta_0$ is reached, not at all in the disc of the last end, and
not outside the discs. So $\ro(f,f)=1$. In a good drawing two disjoint edges
cross at most once, which gives the last assertion.
\end{proof}

\subsection{Harborth's number and the upper bound}

\begin{definition}[Harborth's number]\label{def:H}% uses -
For integers $h\ge0$ put $z(h)=\floor{h/2}\floor{(h-1)/2}$, so
$z(h)=\floor{h/2}(\ceil{h/2}-1)$ for $h\ge1$ and $z(0)=0$. For $l,m,n\ge1$ let
\begin{equation}\label{eq:H}
H(l,m,n)=z(l)z(m)+z(l)z(n)+z(m)z(n)
+z(l)\Big\lfloor\frac{mn}2\Big\rfloor
+z(m)\Big\lfloor\frac{ln}2\Big\rfloor
+z(n)\Big\lfloor\frac{lm}2\Big\rfloor .
\end{equation}
\end{definition}

Harborth's drawings \cite{Har71} show $\crnum(K_{l,m,n})\le H(l,m,n)$, and drawings with straight edges and at most
$H(l,m,n)$ crossings are in \cite[Theorem 1.1]{GHLPRY17}. We give a short construction with straight edges. It starts
with the plane drawing of the octahedron.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.92,every node/.style={font=\small}]
 \coordinate (A1) at (90:2.7); \coordinate (B1) at (210:2.7); \coordinate (C1) at (330:2.7);
 \coordinate (A2) at (270:.75); \coordinate (B2) at (30:.75); \coordinate (C2) at (150:.75);
 \draw (A1)--(B1)--(C1)--cycle; \draw (A2)--(B2)--(C2)--cycle;
 \draw (A1)--(B2)--(C1)--(A2)--(B1)--(C2)--cycle;
 \foreach \v in {A1,B1,C1,A2,B2,C2} {\fill (\v) circle (2pt);}
 \node[above] at (A1) {$A_1$}; \node[left] at (B1) {$B_1$}; \node[right] at (C1) {$C_1$};
 \node[below] at (A2) {$A_2$}; \node[right=3pt] at (B2) {$B_2$}; \node[left=3pt] at (C2) {$C_2$};
\end{tikzpicture}
\caption{The octahedron $K_{2,2,2}$. The sides at $A_i$ are
$\{B_1,C_2\},\{B_2,C_1\}$, at $B_i$ they are $\{A_1,C_2\},\{A_2,C_1\}$, and at
$C_i$ they are $\{A_1,B_2\},\{A_2,B_1\}$.}
\label{fig:octahedron}
\end{figure}

\begin{proposition}[Upper bound]\label{prop:upper}% uses def:H def:draw
For all $l,m,n\ge1$ there is a good drawing of $K_{l,m,n}$ with straight edges and exactly
$H(l,m,n)$ crossings.
\end{proposition}
\begin{proof}
\step{1. The octahedron.} Let $f_1,f_2,f_3$ be unit vectors in the plane with angles of $120^\circ$ between them. So
$f_1+f_2+f_3=0$, and the scalar product of two of them is $-\frac12$. Put
\[
A_1=4f_1,\ B_1=4f_2,\ C_1=4f_3,\qquad A_2=-f_1,\ B_2=-f_2,\ C_2=-f_3 .
\]
With straight edges between points with different letters this is the drawing of $K_{2,2,2}$ in
Figure~\ref{fig:octahedron}. \emph{It has no crossing.} The twelve edges are the sides of the outer triangle $A_1B_1C_1$,
the sides of the inner triangle $A_2B_2C_2$, and six segments from a corner $-f_i$ of the inner triangle to a corner
$4f_j$, $j\ne i$, of the outer one. The six rays from the origin $O$ through the six points divide the plane into six
sectors, and each of the six segments joins the two rays of another sector. So two of these segments have no common
point except a common end. On the segment from $-f_i$ to $4f_j$ the scalar product with $-f_i$ rises from $1$ to $2$.
On the inner triangle it is at most $1$, and it is $1$ only at $-f_i$. So the segment meets the inner triangle only in
its end $-f_i$. This end is an inner point of the outer triangle and the other end is a corner of it. So the segment
meets the sides of the outer triangle only in its end $4f_j$.

The two vertices of one part are on a line through $O$. For a vertex $U$ the line $OU$ contains no neighbour of $U$.
The two neighbours of $U$ on one side of $OU$ form a \emph{side} of $U$. The sides are those of
Figure~\ref{fig:octahedron}. Indeed, for $A_1,A_2$ write all points modulo $f_1$, so $f_3=-f_2$: $B_1$ and $C_2$ become
$4f_2$ and $f_2$, and $B_2$ and $C_1$ become $-f_2$ and $-4f_2$. The other two lines are treated in the same way.

\step{2. The clusters.} Replace each vertex $U$ by a \emph{cluster} of points on the line $OU$ at a distance less than
$\delta$ from $U$: clusters of $\ceil{l/2},\floor{l/2}$ points for $A_1,A_2$, of $\ceil{m/2},\floor{m/2}$ points for
$B_1,B_2$, and of $\ceil{n/2},\floor{n/2}$ points for $C_1,C_2$. A cluster can be empty. Join points of different
parts by segments. If $\delta$ is small, then the following holds. Each condition follows by continuity from a
condition on the octahedron. In 3 the points $u,u',v$ are not on a line because $v$ is not on $OU$, and the triangle
$uu'v'$ is close to the segment $UV'$, which does not contain $V$.
\begin{enumerate}
\item The points of a cluster that replaces a neighbour of $U$ are strictly on the same side of $OU$ as this neighbour.
\item Segments that replace disjoint edges of the octahedron are disjoint. A segment that replaces the edge $UV$ contains no point of a cluster other than those of $U$ and $V$.
\item Let $V,V'$ be the two neighbours on one side of $U$. Then $U,V,V'$ are the corners of a triangle, a face of the drawing. For different points $u,u'$ of the cluster of $U$, $v$ of the cluster of $V$ and $v'$ of that of $V'$, no three of the four points
are on a line, $v$ is not in the triangle $uu'v'$, and $v'$ is not in the triangle $uu'v$.
\item Two segments with a common end $u$ in the cluster of $U$ and the other ends in clusters of different neighbours have different directions.
\end{enumerate}
Two segments $uv,uv'$ with $v\ne v'$ in one cluster of a vertex $V$ also have different directions, since $v,v'$ are on the line $OV$ and $u$ is not. By 2 and since $OU$ contains only one end of each segment at the cluster of $U$, no
segment contains a point of a cluster except its ends. So two segments with a common end meet only there.

\step{3. The crossings.} Consider two segments without a common end. They replace two edges of the octahedron. If these edges are disjoint, there is no crossing.

Let the two edges be $UV$ and $UV'$ with $V\ne V'$, so the segments are $uv$ and $u'v'$ with $u\ne u'$ in the cluster of $U$. If $V,V'$ are on different sides of $U$, the segments without the points $u,u'$ are in different open half planes of the line
$OU$, so they are disjoint. Let $V,V'$ be on the same side. The line through $u,u'$ is $OU$, and $v,v'$ are strictly on one side of it. So $uu'$ is an edge of the convex hull of the four points. By 3 each of $v,v'$ is a corner of the convex hull too. So the
four points are the corners of a convex quadrilateral with the side $uu'$. Exactly one of the pairs $\{uv,u'v'\}$ and $\{uv',u'v\}$ consists of its diagonals, which cross. The other pair consists of two opposite sides, which are disjoint.

Let both edges be $UV$, so the segments are $uv$ and $u'v'$ with $u\ne u'$ and $v\ne v'$. The points $u,u'$ are on $OU$ and $v,v'$ are strictly on one side of $OU$. The points $v,v'$ are on $OV$ and $u,u'$ are strictly on one side of $OV$. So $uu'$ and
$vv'$ are edges of the convex hull, the four points are the corners of a convex quadrilateral with the opposite sides $uu'$ and $vv'$, and again exactly one of the pairs $\{uv,u'v'\}$ and $\{uv',u'v\}$ crosses.

\step{4. Three segments through one point.} If three segments cross pairwise in one point, they have six different ends. When five of the ends are fixed, at most one position of the last end $u$ on its line $OU$ is bad: the other end of its segment is
not on $OU$, and it is not the common point of the two other segments. So choose the points of the clusters one after the other and avoid finitely many positions each time. The result is a drawing in the sense of Definition~\ref{def:draw}. By 2 and 3 it is good.

\step{5. The number.} By 3 there is one crossing for two adjacent clusters and two points in each of them, one crossing
for two points of one cluster and one point in each of the two clusters on one side of it, and no other crossing.
Since $\binom{\ceil{l/2}}2+\binom{\floor{l/2}}2=z(l)$, the first kind gives
$z(l)z(m)+z(l)z(n)+z(m)z(n)$ crossings. The second kind with the two points in the first part
gives
\[
z(l)\big(\ceil{\tfrac m2}\floor{\tfrac n2}+\floor{\tfrac m2}\ceil{\tfrac n2}\big)
=z(l)\floor{\tfrac{mn}2}.
\]
This is clear if $m$ or $n$ is even. For $m=2i+1$, $n=2i'+1$ the bracket is
$(i+1)i'+i(i'+1)=2ii'+i+i'$. The other two parts are similar. The sum is $H$.
\end{proof}
\section{Algebraic tools}\label{sec:tools}

All fields in this paper have characteristic two. So signs do not matter, squares
add, and the square map is injective. \emph{Independent} elements are
algebraically independent over $\F_2$ and over the other data that are named.

\begin{definition}[Conventions on degrees]\label{def:width}% uses -
Exponents of polynomials are nonnegative integers. \emph{Width} $h$ in a variable
means the powers $0,\dots,h-1$. For $h\le0$ the space is zero. A statement
``$x\le h$'' about a polynomial means that each of its monomials has an exponent of
$x$ at most $h$. For $h<0$ the polynomial is zero. ``$x+t\le h$'' means that in each
monomial the sum of the two exponents is at most $h$. An equality in a bound, ``$s=h$'', means that the exponent of $s$ is $h$ in each monomial. An alternative in a bound,
``$x\le h$ or $y\le h'$'', is meant for each monomial separately. $[y^h]f$ is a
coefficient. $[P]$ with a statement $P$ is one if $P$ holds and zero otherwise.
$(h)_+=\max(h,0)$.
\end{definition}

A degree \emph{in an evaluation variable} is the degree of a polynomial before a
node is put in for the variable. Its coefficients may depend on all nodes, but they
stay fixed when the node varies through its list.

\begin{definition}[Weights]\label{def:weights}% uses -
For distinct elements $x_1,\dots,x_N$ of a field, a \emph{list of nodes}, the
\emph{weights} are $\alpha_p=\prod_{p'\ne p}(x_p+x_{p'})^{-1}$.
\end{definition}

\subsection{Free sums, interpolation and specialization}

\begin{lemma}[Free moments]\label{lem:moments}% uses def:weights
For a list of $N$ nodes, $\sum_p\alpha_px_p^h=0$ for $0\le h\le N-2$ and
$\sum_p\alpha_px_p^{N-1}=1$.
\end{lemma}
\begin{proof}
By Lagrange's formula the interpolation polynomial of width $N$ with the values
$f(x_p)$ has the coefficient $\sum_p\alpha_pf(x_p)$ at $x^{N-1}$. Take $f=x^h$.
\end{proof}

We say that \emph{the sum over $p$ is free} in a term if the exponent of $x_p$ in it
is at most $N-2$ and nothing else in it depends on $p$. Then the term is zero. Let the
sums over two indices $p,p'$ of the same list have no other dependence on $p,p'$. Then
\begin{equation}\label{eq:twofree}
\sum_{p,p'}\alpha_p\alpha_{p'}x_p^hx_{p'}^{h'}=0\qquad\text{if }h+h'\le2N-3,
\end{equation}
because one of $h,h'$ is at most $N-2$.

\begin{lemma}[Interpolation]\label{lem:interp}% uses lem:moments
Let $w_1,\dots,w_N$ be vectors and $0\le h\le N$. There is a polynomial $w$ of width
$h$ with $w(x_p)=w_p$ for all $p$ if and only if $\sum_p\alpha_px_p^{h'}w_p=0$ for
$0\le h'<N-h$. It is unique.
\end{lemma}
\begin{proof}
There is a unique interpolation polynomial $w$ of width $N$. ``Only if'' is
Lemma~\ref{lem:moments}. If $w$ has a degree $h''\ge h$, then the moment with
$h'=N-1-h''<N-h$ is its leading coefficient.
\end{proof}

\begin{lemma}[Partial fractions]\label{lem:partial}% uses def:weights
Let $\alpha_p$ be the weights of the nodes $x_1,\dots,x_N$, let $f$ be a polynomial of
degree at most $N-1$, and let $\zeta$ be an element with $\zeta\ne0$ and
$1+\zeta x_p\ne0$ for all $p$. Then
\begin{equation}\label{eq:partial}
\sum_p\alpha_p\frac{f(x_p)}{1+\zeta x_p}
=\frac{\zeta^{N-1}f(1/\zeta)}{\prod_p(1+\zeta x_p)} .
\end{equation}
\end{lemma}
\begin{proof}
Put $x=1/\zeta$ in $f(x)/\prod_p(x+x_p)=\sum_p\alpha_pf(x_p)/(x+x_p)$.
\end{proof}

\begin{lemma}[Specialization]\label{lem:special}% uses -
Let $\LL_0$ be a field, let $\lambda_1,\dots,\lambda_N$ be independent over $\LL_0$,
and let a system of homogeneous linear equations have coefficients in
$\LL_0(\lambda_1,\dots,\lambda_N)$. Let the $\lambda$'s be replaced by elements of a
field that contains $\LL_0$, so that all coefficients stay defined. Then the dimension
of the solution space does not fall. In particular, if the special system has only the
zero solution, so has the original system. Moreover, the dimension of the solution
space of a linear system does not change under an extension of the field.
\end{lemma}
\begin{proof}
A minor that is not zero after the replacement is not zero before it. The rank of a
matrix does not depend on the field.
\end{proof}

\begin{lemma}[Regular bases]\label{lem:regular}% uses -
Let $\tau$ be independent over a field $\K$, and let $S$ be a subspace of dimension $h$
of a coordinate space over $\K(\tau)$. Call a vector \emph{regular} if its coordinates
have no pole at $\tau=0$. Then $S$ has a basis of $h$ regular vectors whose values at
$\tau=0$ are independent over $\K$.
\end{lemma}
\begin{proof}
If $h=0$, there is nothing to prove. Let $h\ge1$, and let the rows of a matrix with $h$ rows be a basis. Take a nonzero minor of size $h$ with
the least order at $\tau=0$. Multiply on the left so that this block becomes the
identity. By Cramer's rule each other entry is a quotient of two minors of size $h$, so
it is regular.
\end{proof}

\subsection{Derivations and squares}

The next lemma is the reason why the nodes are independent. It turns an identity between
sums of squares with weights into an identity between the sums themselves. For $h<N$ the formula \eqref{eq:deralpha} is \cite[Lemma 8.1]{SS26}. It takes the place of positivity in this paper,
together with Lemma~\ref{lem:squares}.

\begin{lemma}[Derivations]\label{lem:deriv}% uses def:weights
Let $x_1,\dots,x_N$ be independent over a field $\K_0$ and $\K=\K_0(x_1,\dots,x_N)$. For
$0\le h\le N$ let $\partial_h$ be the derivation of $\K$ over $\K_0$ with
$\partial_hx_p=\alpha_px_p^h$. Then
\begin{equation}\label{eq:deralpha}
\partial_h\alpha_p=[h\text{ odd}]\,\alpha_p^2x_p^{h-1}+[h=N]\,\alpha_p .
\end{equation}
Put $\partial'_h=\partial_h$ for $h<N$ and $\partial'_N=\partial_N+1$. Let $0\le2g\le N$ and
$1\le2g'+1\le N$. Then for all $p,p'$, also for $p=p'$, and for each $w\in\K$
\begin{equation}\label{eq:der}
\partial'_{2g'+1}\partial_{2g}\big(\alpha_p\alpha_{p'}x_p\,w^2\big)
=\big(\alpha_p\alpha_{p'}x_p^gx_{p'}^{g'}\,w\big)^2 .
\end{equation}
\end{lemma}
\begin{proof}
Let $\Pi(x)=\prod_p(x+x_p)$ be the node polynomial. Then $\alpha_p^{-1}=\Pi'(x_p)$. Apply $\partial_h$ to the
coefficients of $\Pi$:
\[
\partial_h\Pi(x)=\sum_p\partial_h(x_p)\prod_{p'\ne p}(x+x_{p'})=\sum_p\alpha_px_p^h\prod_{p'\ne p}(x+x_{p'}) .
\]
By Lagrange's formula this is the polynomial of width $N$ that agrees with $x^h$ at all nodes. So
\begin{equation}\label{eq:derPi}
\partial_h\Pi=x^h\quad(h<N),\qquad\partial_N\Pi=x^N+\Pi .
\end{equation}
In characteristic two the second derivative of a polynomial is zero. So the chain rule gives
\[
\partial_h\big(\Pi'(x_p)\big)=(\partial_h\Pi)'(x_p)+\Pi''(x_p)\,\partial_hx_p=h\,x_p^{h-1}+[h=N]\,\Pi'(x_p).
\]
Since $\partial(1/w)=\partial w/w^2$, we get
$\partial_h\alpha_p=\alpha_p^2\,\partial_h(\alpha_p^{-1})=[h\text{ odd}]\,\alpha_p^2x_p^{h-1}+[h=N]\,\alpha_p$. This is
\eqref{eq:deralpha}.

Every derivation is zero on squares, so $\partial(yw^2)=w^2\partial y$, and we may take
$w=1$. The derivation $\partial_{2g}$ gives $\alpha_p^2\alpha_{p'}x_p^{2g}$, because the terms
$[2g=N]$ of the two weights cancel. If $p\ne p'$, then $\partial_{2g'+1}$ acts on
$\alpha_{p'}$ only and gives
$\alpha_p^2x_p^{2g}\big(\alpha_{p'}^2x_{p'}^{2g'}+[2g'+1=N]\,\alpha_{p'}\big)$. If $p=p'$, it acts on
$\alpha_p^3=\alpha_p^2\alpha_p$ in the same way. The operator $\partial'$ removes the additional
term.
\end{proof}

By \eqref{eq:derPi} the derivation $\partial_h$, $h<N$, maps the coefficient of $x^h$ in the node polynomial to one and the other
coefficients to zero. So it is the partial derivative with respect to this coefficient. A derivation with an even index does not move the weights, except for the term with $[h=N]$. A derivation with
an odd index turns a weight $\alpha_p$ into the square $\alpha_p^2x_p^{h-1}$. This is all that \eqref{eq:der} uses.
We use \eqref{eq:der} only for elements $w$ of the field $\K$ on which the derivations act, and
we will always say which field this is. For a list of $a+\ah$ nodes with $\ah\in\{a,a+1\}$ the
ranges in Lemma~\ref{lem:deriv} are $0\le g\le a$ and $0\le g'\le\ah-1$.

\begin{lemma}[Squares]\label{lem:squares}% uses -
Let $x_1,\dots,x_N$ be independent over $\K_0$, $\K=\K_0(x_1,\dots,x_N)$ and $w_p\in\K$. If
$\sum_px_pw_p^2=0$, then all $w_p=0$.
\end{lemma}
\begin{proof}
Apply $\partial/\partial x_p$.
\end{proof}

\subsection{Tournaments}

\begin{definition}[Tournament bits and exchange]\label{def:tour}% uses def:weights
\emph{Tournament bits} on a list of $N$ nodes are bits $\kappa(p,p')\in\F_2$ for $p\ne p'$ with
$\kappa(p,p')+\kappa(p',p)=1$. For a polynomial $f(x,s)$ put
\[
\T(f)=\sum_{p\ne p'}\alpha_p\alpha_{p'}\kappa(p,p')f(x_p,x_{p'}),\qquad f\fl(x,s)=f(s,x).
\]
\end{definition}

\begin{lemma}[Complementation]\label{lem:compl}% uses def:tour lem:moments
If $x+s\le2N-3$ in $f$, then
\begin{equation}\label{eq:compl}
\T(f+f\fl)=\sum_p\alpha_p^2f(x_p,x_p).
\end{equation}
\end{lemma}
\begin{proof}
The left side is
$\sum_{\{p,p'\}}\alpha_p\alpha_{p'}(f+f\fl)(x_p,x_{p'})
=\sum_{p\ne p'}\alpha_p\alpha_{p'}f(x_p,x_{p'})$. The sum over all $p,p'$ is zero by
\eqref{eq:twofree}.
\end{proof}

\begin{lemma}[Tournament lemma]\label{lem:tour}% uses def:tour lem:compl lem:squares lem:deriv
Let $x_1,\dots,x_{2N}$ be independent over $\K_0$ and $\K=\K_0(x_1,\dots,x_{2N})$. Let
tournament bits on these $2N$ nodes be given, and let $1\le h\le N-1$. Let $f\in\K[x,s]$ with
$x\le h$, $s\le h-1$, and let
\[
\T\big((x+s)f\,x^{g'}s^{g}\big)=0\qquad(0\le g'\le h-1,\ 0\le g\le h).
\]
Then $f=0$.
\end{lemma}
\begin{proof}
Induction on $h$. The polynomial $f\fl$ is a combination of the monomials $x^{g'}s^g$. So
$\T((x+s)ff\fl)=0$. Here $(x+s)ff\fl=f_0+f_0\fl$ with $f_0=xff\fl$, and
$x+s\le1+2(2h-1)\le4N-5$ in $f_0$. By \eqref{eq:compl}
$\sum_p\alpha_p^2x_pf(x_p,x_p)^2=0$. By Lemma~\ref{lem:squares} $f(x_p,x_p)=0$ for $2N$
nodes. The degree of $f(x,x)$ is at most $2h-1<2N$. So $f=(x+s)f_1$ with $x\le h-1$,
$s\le h-2$ in $f_1$. If $h=1$, then $f_1=0$.

Let $h\ge2$. The multiplier $sf_1$ is allowed, so
$0=\T((x+s)f\,sf_1)=\T(sf^2)=\sum_{p\ne p'}\alpha_p\alpha_{p'}\kappa(p,p')x_{p'}f(x_p,x_{p'})^2$.
Apply $\partial'_{2g'+1}\partial_{2g}$ with $0\le g\le N$, $0\le g'<N$. By \eqref{eq:der}, with
$p,p'$ exchanged, the result is a sum of squares, and since the square map is additive and
injective, $\T(f\,x^{g'}s^{g})=0$. That is $\T((x+s)f_1x^{g'}s^g)=0$. By induction $f_1=0$.
\end{proof}
\section{Complete bipartite graphs}\label{sec:bip}

\noindent\textbf{Idea.} This section proves the lower bound in Zarankiewicz's formula $\crnum(K_{m,n})=z(m)z(n)$. The formula is known
(Section~\ref{sec:previous}). We prove it here because the two proofs are short and show the two mechanisms of the paper. For two odd
parts (Section~\ref{sec:model}) we evaluate a space of polynomials of small degree at the pairs of crossing edges. The vectors of values
form an isotropic space, and the evaluation is injective. This is the method of Sections~\ref{sec:grid} to~\ref{sec:odd} in its
simplest form. For an even part (Section~\ref{sec:listsec}) the crossings beyond the minimum are bounded below by the variance of a
list of degrees. Section~\ref{sec:count} uses this bound for the edges at the third part. The proof of Theorem~\ref{thm:main} uses
the definitions of Section~\ref{sec:slots} and Lemmas~\ref{lem:valform}, \ref{lem:root} and~\ref{lem:lists}. It does not use
Proposition~\ref{prop:model} and the corollaries of this section.

\subsection{Polynomials on pairs of grid edges}\label{sec:slots}

\begin{definition}[The grid]\label{def:gridnot}% uses def:table def:weights
Let $A,B$ be disjoint nonempty finite sets. The complete bipartite graph $K_{A,B}$ is the \emph{grid}. Put
\begin{equation}\label{eq:halves}
a=\floor{|A|/2},\quad\ah=\ceil{|A|/2},\quad b=\floor{|B|/2},\quad\bh=\ceil{|B|/2}.
\end{equation}
So $|A|=a+\ah$, $|B|=b+\bh$, $z(|A|)=a(\ah-1)$ and $z(|B|)=b(\bh-1)$. If $|A|\equiv|B|\pmod2$, put
\begin{equation}\label{eq:epk}
\ep=\ah-a=\bh-b\in\{0,1\},\qquad k=a+\bh=\ah+b .
\end{equation}
The grid is \emph{even} if $\ep=0$ and \emph{odd} if $\ep=1$. Labels are $p,p'\in A$ and $q,q'\in B$. We write edges as products: $pq$.
$\ro$ is a table with \BOne{} on a graph that contains the grid. The \emph{grid nodes} are independent elements $x_p$ $(p\in A)$ and
$y_q$ $(q\in B)$ over $\F_2$, with the weights $\alpha_p$ and $\beta_q$ of the two lists. $\K=\F_2(x_p,y_q)$ is the \emph{grid field}.
\end{definition}

\begin{definition}[Slots]\label{def:slots}% uses def:width
We use polynomials in $(x,y;s,t)$ with coefficients in the grid field $\K$ or in an extension of it. $(x,y)$ is the
\emph{first slot}, $(s,t)$ the \emph{second slot}. Put
\begin{equation}\label{eq:theta}
\xi=x+s,\qquad\eta=y+t,\qquad v=st,\qquad\theta=xy+st=\xi t+\eta x=\xi y+\eta s .
\end{equation}
Three exchanges act on polynomials: $P\fl$ is $P$ with $x,s$ exchanged, $P\fr$ is $P$ with $y,t$ exchanged, and
$P^*(x,y;s,t)=P(s,t;x,y)$ is $P$ with the slots exchanged. A bar is the restriction to $t=y$, so
$\overline{P^*}=\overline P\fl$. The \emph{four sums} of $P$ are the bounds for $x+s$, $y+t$, $x+t$, $y+s$, in this
order. $P$ is \emph{symmetric} if $P=P^*$, and \emph{alternating} if also $P(x,y;x,y)=0$.
A polynomial in $(x,s,y)$ is regarded as the restriction to $t=y$ of polynomials in $(x,y;s,t)$. So it can be the restriction of several polynomials.
\end{definition}

The exchange $*$ exchanges the last two of the four sums.

\begin{lemma}[Halves]\label{lem:half}% uses def:slots
An alternating polynomial $P$ is $P^++(P^+)^*$, where a \emph{half} $P^+$ contains one monomial of each pair of
monomials of $P$ that are exchanged by $*$, with its coefficient. No monomial of $P$ is fixed by $*$. The same holds for a polynomial $P(x,s,y)$
with $P\fl=P$ and $P(x,x,y)=0$, and the exchange $\sharp$.
\end{lemma}
\begin{proof}
In a symmetric polynomial each monomial is fixed by $*$ or occurs together with its exchange, with the same coefficient.
The fixed monomials $(xs)^g(yt)^h$ have different restrictions to $x=s,y=t$, and the others cancel there in pairs. So an
alternating polynomial has no fixed monomial. The second case is similar with the fixed monomials $(xs)^gy^h$.
\end{proof}

\emph{Exchange of the axes.} This means: exchange $A$ and $B$, $a$ and $b$, $\ah$ and $\bh$, $x$ and $y$, $s$ and $t$. So
$\xi$ and $\eta$ are exchanged, $v$ and $\theta$ do not change. An assertion for all grids and tables also holds after this
exchange. We call it the \emph{exchanged} assertion.

\begin{definition}[The functional $\Xf$]\label{def:O}% uses def:gridnot def:slots
In sums over $p,p'\in A$, $q,q'\in B$ we put $(x,y;s,t)=(x_p,y_q;x_{p'},y_{q'})$. For a polynomial $P(x,y;s,t)$ let
\[
\Xf(P)=\sum_{p,q,p',q'}\alpha_p\beta_q\alpha_{p'}\beta_{q'}\,\ro(pq,p'q')\,P ,
\]
over all labels, also with $p=p'$ or $q=q'$.
\end{definition}

The exchange of the axes maps $\Xf$ to $\Xf$, for the table with exchanged names.

\begin{definition}[Ordered crossings, column forms]\label{def:crossings}% uses def:gridnot def:tour def:O
An \emph{ordered crossing} is a pair $(pq,p'q')$ with $p\ne p'$, $q\ne q'$ and $\ro(pq,p'q')=1$. ``$P$ is zero at all ordered
crossings'' means $P(x_p,y_q;x_{p'},y_{q'})=0$ for all of them. The number of the crossings of two grid edges is $N_{AB}$, so there are $2N_{AB}$ ordered crossings, and $\val(P)$ is the vector of the
$2N_{AB}$ values of $P$ at the ordered crossings. For $q\in B$ and a polynomial $f(x,s)$ let
\[
\T_q(f)=\sum_{p\ne p'}\alpha_p\alpha_{p'}\,\ro(pq,p'q)\,f(x_p,x_{p'}).
\]
For polynomials $K,E$ in $(x,s,y)$ put
$\ang KE=\sum_q\beta_q^2\,\T_q\big((KE)|_{y=y_q}\big)$.
\end{definition}

The set of the ordered crossings is invariant under the exchange of the slots. The bits $\ro(pq,p'q)$, $p\ne p'$, are tournament
bits, so \eqref{eq:compl} holds for $\T_q$ with $N=|A|$ and $x+s\le2|A|-3$. If $\xi\mid P$ and $P$ is zero at all ordered
crossings, then only the terms with $q=q'$, $p\ne p'$ remain in $\Xf(P)$:
\begin{equation}\label{eq:column}
\Xf(P)=\sum_q\beta_q^2\,\T_q\big(P|_{y=t=y_q}\big).
\end{equation}
If also $\eta\mid P$, then $\Xf(P)=0$.

\begin{lemma}[The form on the values]\label{lem:valform}% uses def:crossings def:O
On the coordinate space of the $2N_{AB}$ ordered crossings let $[\cdot,\cdot]$ be the bilinear form that pairs each ordered crossing
$(pq,p'q')$ with the reversed one, with the coefficient $\alpha_p\beta_q\alpha_{p'}\beta_{q'}\xi\eta\ne0$. It is symmetric and
nondegenerate, and for all polynomials $D,D'$ in $(x,y;s,t)$
\begin{equation}\label{eq:valform}
[\val(D),\val(D')]=\Xf(\xi\eta\,DD'^*).
\end{equation}
Let $W$ be a linear space of polynomials with $\Xf(\xi\eta DD'^*)=0$ for all $D,D'\in W$. Then $\dim\val(W)\le N_{AB}$.
\end{lemma}
\begin{proof}
The coefficient does not change when the slots are exchanged, and it is not zero because $p\ne p'$ and $q\ne q'$. The left side of
\eqref{eq:valform} is the sum of $\alpha_p\beta_q\alpha_{p'}\beta_{q'}\,\xi\eta\,D(x_p,y_q;x_{p'},y_{q'})D'(x_{p'},y_{q'};x_p,y_q)$ over
the ordered crossings. In $\Xf(\xi\eta DD'^*)$ the factor $\xi\eta$ is zero for the terms with $p=p'$ or $q=q'$, and the bit is zero for
the other terms that are not ordered crossings. If the right side is zero on $W$, then $\val(W)$ is orthogonal to itself. A space
with this property has at most half the dimension of the whole space.
\end{proof}

\begin{lemma}[Square roots for two lists]\label{lem:root}% uses lem:deriv def:gridnot
Let $0\le g\le a$, $0\le g'\le\ah-1$, $0\le h\le b$, $0\le h'\le\bh-1$. Let $\mathfrak D$ be the operator
$\partial'_{2g'+1}\partial_{2g}$ of Lemma~\ref{lem:deriv} for the list $x_p$ over the field $\F_2(y_q)$, followed by the operator
$\partial'_{2h'+1}\partial_{2h}$ for the list $y_q$ over the field $\F_2(x_p)$. Then $\mathfrak D$ is an additive map of $\K$ to itself,
and for all labels $p,p'\in A$, $q,q'\in B$, equal or not, and each $w\in\K$
\begin{equation}\label{eq:root}
\mathfrak D\big(\alpha_p\alpha_{p'}\beta_q\beta_{q'}\,x_py_q\,w^2\big)
=\big(\alpha_p\alpha_{p'}\beta_q\beta_{q'}\,x_p^gx_{p'}^{g'}y_q^hy_{q'}^{h'}\,w\big)^2 .
\end{equation}
The same holds with $x_{p'}$ in place of $x_p$ on the left and $x_{p'}^gx_p^{g'}$ in place of $x_p^gx_{p'}^{g'}$ on the right, and
with $y_{q'}$ in place of $y_q$ on the left and $y_{q'}^hy_q^{h'}$ in place of $y_q^hy_{q'}^{h'}$ on the right.
\end{lemma}
\begin{proof}
The lists have $a+\ah$ and $b+\bh$ nodes, so these are the ranges of Lemma~\ref{lem:deriv}. For the first operator
$\beta_q\beta_{q'}y_q$ is a constant. By \eqref{eq:der} the result is $\beta_q\beta_{q'}y_q\,w_1^2$ with
$w_1=\alpha_p\alpha_{p'}x_p^gx_{p'}^{g'}w\in\K$. Now use \eqref{eq:der} for the second operator. The other cases are \eqref{eq:der}
with exchanged labels.
\end{proof}

By \eqref{eq:root} and its other cases, $\mathfrak D$ maps a sum of terms $\alpha_p\alpha_{p'}\beta_q\beta_{q'}\,\xi y\,w^2$ with
coefficients in $\F_2$ to the square of the sum of the terms $\alpha_p\alpha_{p'}\beta_q\beta_{q'}\,\Delta_{g,g'}\,y^ht^{h'}\,w$, where
\begin{equation}\label{eq:Delta}
\Delta_{g,g'}=x^gs^{g'}+x^{g'}s^g\qquad(g,g'\ge0).
\end{equation}
The factor $\xi t$ in place of $\xi y$ gives $\Delta_{g,g'}\,y^{h'}t^h$. The square map is injective. So an equation between such
sums gives an equation between the sums without squares.

\subsection{Two odd parts: the model case}\label{sec:model}

In this subsection $|A|=2a+1$ and $|B|=2b+1$ with $a,b\ge1$, and $\ro$ is a table with \BOne{} on $K_{A,B}$. The space, the free rule and the first step of the proof are those of
\cite[Section 9]{SS26}. Let $\cen$ be the space of
the polynomials over $\K$ with $x,s\le a-1$ and $y,t\le b-1$. Its dimension is $a^2b^2=z(|A|)z(|B|)$.

\begin{lemma}[Free rule on the grid]\label{lem:gridfree}% uses def:O lem:moments def:table
Let $x,s\le|A|-2$ and $y,t\le|B|-2$ in $P(x,y;s,t)$. Then $\Xf(P)=0$. This holds for all sizes of $A$ and $B$.
\end{lemma}
\begin{proof}
Fix $p_0\in A$ and $q_0\in B$. For $p\in A$, $q\in B$ the chain $pq+pq_0+p_0q+p_0q_0$ is a cycle. (It is zero if $p=p_0$ or $q=q_0$.)
So by \BOne{}
\[
\ro(pq,p'q')=\sum\ro(e,e'),
\]
where $e$ runs through $pq,\ pq_0,\ p_0q,\ p_0q_0$ and $e'$ through $p'q',\ p'q_0,\ p_0q',\ p_0q_0$, without the pair
$(pq,p'q')$. Each of the fifteen bits on the right does not depend on at least one of the labels $p,q,p',q'$. By the
hypothesis the sum over this label is free (Lemma~\ref{lem:moments}).
\end{proof}

\begin{proposition}[Model case]\label{prop:model}% uses lem:gridfree lem:valform lem:root lem:compl lem:squares lem:deriv lem:half def:crossings
Let $|A|=2a+1$ and $|B|=2b+1$ with $a,b\ge1$. Every table with \BOne{} on $K_{A,B}$ has at least $a^2b^2$ crossings.
\end{proposition}
\begin{proof}
\step{1. Orthogonality.} For $D,D'\in\cen$ we have $x,s\le1+2(a-1)=|A|-2$ and $y,t\le|B|-2$ in $\xi\eta DD'^*$. So
$\Xf(\xi\eta DD'^*)=0$ by Lemma~\ref{lem:gridfree}, and $\dim\val(\cen)\le N_{AB}$ by Lemma~\ref{lem:valform}. It remains to show
that $\val$ is injective on $\cen$.

\step{2. The diagonal.} Let $J\in\cen$ be symmetric and zero at all ordered crossings, and
$\phi_{pq}=J(x_p,y_q;x_p,y_q)$. In $\xi yJ^2$ we have $x,s\le|A|-2$, $y,t\le|B|-2$, so $\Xf(\xi yJ^2)=0$. On $t=y$ the polynomial
$J^2$ is invariant under $\sharp$. So $\xi\overline J^2=f+f\fl$ with $f=x\overline J^2$ and $x+s\le4a-3$. By \eqref{eq:column} and
\eqref{eq:compl}
\[
0=\Xf(\xi yJ^2)=\sum_q\beta_q^2y_q\sum_p\alpha_p^2x_p\,\phi_{pq}^2 .
\]
Apply $\partial/\partial y_q$ and then $\partial/\partial x_p$. So all $\phi_{pq}$ are zero, and $J(x,y;x,y)=0$ by its
degrees. So $J$ is alternating, and $J=G+G^*$ with a half $G\in\cen$ (Lemma~\ref{lem:half}).

\step{3. All moments on a common column.} On $t=y$ we have $J=G+G\fl$, so $J(sJ+\xi G)=f+f\fl$ with $f=xJG$. Here
$f$ is zero at $x=s$ and $x+s\le4a-3$. By \eqref{eq:compl} $\T_q(s\overline J^2)=\T_q(\xi\overline{JG})$ at $y=y_q$.
In $\xi yJG$ we have $x,s\le|A|-2$ and $y,t\le|B|-2$. So by \eqref{eq:column} and Lemma~\ref{lem:gridfree}
\[
\sum_q\beta_q^2y_q\,\T_q\big(s\,\overline J(x,s,y_q)^2\big)=\Xf(\xi yJG)=0 .
\]
The left side is a sum of terms $\alpha_p\alpha_{p'}\beta_q^2\,x_{p'}y_q\,\overline J(x_p,x_{p'},y_q)^2$. Apply the operator $\mathfrak D$
of Lemma~\ref{lem:root}. The result is the square of $\ang{\overline J}{x^{g'}s^gy^{h+h'}}$. So
$\ang{\overline J}{x^{g'}s^gy^h}=0$ for $0\le g,g'\le a$ and $0\le h\le2b$.
For fixed $g,g'$ these are $2b+1$ moments on the $2b+1$ nodes $y_q$ with the nonzero weights $\beta_q^2$. So
\begin{equation}\label{eq:modelcol}
\T_q\big(\overline J(x,s,y_q)\,f\big)=0\quad\text{for every }q\text{ and every }f(x,s)\text{ with }x,s\le a .
\end{equation}

\step{4. Repeated division, column by column.} We show by induction on $j\ge0$: $K_j=\overline J/\xi^j$ is a polynomial
with $K_j\fl=K_j$ and $K_j(x,x,y)=0$, and \eqref{eq:modelcol} holds with $K_j$ in place of $\overline J$. For $j=0$ this
is 2 and 3. Let $j\ge1$. By induction $K_j$ is a polynomial with $K_j\fl=K_j$ and $x,s\le a-1$. Fix $q$ and take
$f=K_j(x,s,y_q)$ for the index $j-1$:
\[
0=\T_q(K_{j-1}K_j)=\T_q(\xi K_j^2)=\sum_p\alpha_p^2x_pK_j(x_p,x_p,y_q)^2
\]
by \eqref{eq:compl} with $xK_j^2$. By Lemma~\ref{lem:squares} $K_j(x_p,x_p,y_q)=0$ for all $p,q$, so $K_j(x,x,y)=0$ by
its degrees. Now $K_j/\xi$ is a polynomial. Take $f=sK_j/\xi$ for the index $j-1$:
\[
0=\T_q\big(K_{j-1}\,sK_j/\xi\big)=\T_q(sK_j^2)=\sum_{p\ne p'}\alpha_p\alpha_{p'}\,\ro(pq,p'q)\,x_{p'}\,K_j(x_p,x_{p'},y_q)^2 .
\]
Apply the operator $\partial'_{2g'+1}\partial_{2g}$ of Lemma~\ref{lem:deriv} for the list $x_p$ over the field
$\F_2(y_{q'}:q'\in B)$, with $0\le g,g'\le a$. By \eqref{eq:der}, with $p,p'$ exchanged, the result is the square of
$\T_q(K_j\,x^{g'}s^g)$. So $\T_q(K_j\,x^{g'}s^g)=0$. This is the assertion for $j$. Hence $\overline J$ is divisible by
every power of $\xi$, and $\overline J=0$. That is, $\eta\mid J$.

\step{5. End.} By the exchange of the axes $\xi\mid J$. The quotient $J/(\xi\eta)$ is again in $\cen$, symmetric and zero
at all ordered crossings, because $\xi\eta\ne0$ there. Repeat 2 to 5. So $J$ is divisible by every power of $\xi\eta$, and $J=0$.
Now let $D\in\cen$ and $\val(D)=0$. The set of the ordered crossings is invariant under the exchange of the slots. So the argument
applies to $J=D+D^*$, and $D=D^*$. Then it applies to $J=D$. So $D=0$. Hence $a^2b^2=\dim\cen=\dim\val(\cen)\le N_{AB}$.
\end{proof}

The proof has two halves. Step 1 uses the plane only through the free rule: a sum over the crossings is zero if the degrees
are small. Steps 2 to 5 use it in the same way, and they use that the nodes are independent: a weighted sum of squares is zero only
if each square is zero, and the operators $\mathfrak D$ take the square root of an equation. Step 4 is the argument of
Lemma~\ref{lem:tour} with the parameter $y_q$.

In the proof of Theorem~\ref{thm:main} the grid has one more vertex $0$, the space is larger, and its members have higher degrees.
Then the free rule does not apply to $\Xf(\xi\eta DD'^*)$. The cycles through $0$ express this value by the bits of a grid edge against
an edge at $0$ (Lemma~\ref{lem:mask}). The result is zero because the members come from solutions of linear equations with these
bits. In Steps 3 and 4 the right sides are then not zero. They are computed, and all terms cancel except weighted squares. Sections~\ref{sec:lifts}
to~\ref{sec:W2} construct the spaces, and Sections~\ref{sec:common} to~\ref{sec:odd} carry out this cancellation.

\subsection{An even part: the degree list}\label{sec:listsec}

\begin{definition}[A complete bipartite graph with an even part]\label{def:TC}% uses def:table def:weights
$T$ and $C$ are disjoint finite sets with $|T|=2k\ge4$ and $|C|=n\ge1$, and $\ro$ is a table with \BOne{} on $K_{T,C}$. We fix a
vertex $0\in C$. Labels are $r,r'\in T$ and $c,c'\in C$, and edges are written as products $rc$. The surplus of the crossings is
\begin{equation}\label{eq:XC}
X_C=\#\{\text{crossings of the table on }K_{T,C}\}-k(k-1)z(n).
\end{equation}
Take independent elements over $\F_2$: nodes $\lambda_r$ $(r\in T)$ with the weights $\gamma_r$, nodes $u_c$ $(c\in C)$ with the
weights $\delta_c$, and possibly further elements. Let $\LL$ be the field generated by all of them.
\end{definition}

Note that $k(k-1)z(n)=z(2k)z(n)$. In Section~\ref{sec:count} the further elements are the grid nodes.

\begin{definition}[The two lists]\label{def:lists}% uses def:TC
Let $\mathcal Q$ and $\mathcal Q'$ be the spaces of the polynomials in $(x,\lambda)$ over $\LL$ of
widths $(k,k-1)$ and $(k-1,k)$, both of dimension $k(k-1)$. For an array of bits $\kappa(r,r')$,
$r\ne r'$ in $T$, let $\Upsilon_\kappa$ be the bilinear form on $\mathcal Q'\times\mathcal Q$
\[
\Upsilon_\kappa(f,\varphi)=\sum_{r\ne r'}\gamma_r\gamma_{r'}(\lambda_r+\lambda_{r'})\kappa(r,r')
f(\lambda_r,\lambda_{r'})\varphi(\lambda_r,\lambda_{r'}).
\]
For $c,c'\in C$ let $\kappa_{cc'}(r,r')=\ro(rc,r'c')$ and
$\Upsilon_c=\Upsilon_{\kappa_{0c}}$, $\Upsilon'_c=\Upsilon_{\kappa_{c0}}+\Upsilon_{\kappa_{00}}$. Put
\begin{align*}
\Gamma_c&=\{(\varphi,\Upsilon_c(\cdot,\varphi)):\varphi\in\mathcal Q\}\subset
\mathcal E:=\mathcal Q\oplus\mathcal Q'^*,\\
\Gamma^\circ_c&=\{(f,\Upsilon_c(f,\cdot)):f\in\mathcal Q'\}\subset\mathcal Q'\oplus\mathcal Q^* .
\end{align*}
For $\omega\ge0$ let $\mathcal G(\omega)$ be the space of the polynomials $\mathbf w(u)$ of width $\omega$
with coefficients in $\mathcal E$ and with $\mathbf w(u_c)\in\Gamma_c$ for all $c\in C$. Let
$\mathcal G^\circ(\omega)$ be the same with $\mathcal Q'\oplus\mathcal Q^*$ and $\Gamma_c^\circ$.
Let $\mathsf g(\omega)$, $\mathsf g^\circ(\omega)$ be their dimensions.
\end{definition}

The next lemma says that the dimensions $\mathsf g(\omega)$ are given by a list of $2k(k-1)$ degrees, that the dual dimensions belong
to the reflected list, and that the surplus $X_C$ is at least the variance of the list. Steps 1 to 4 of its proof follow \cite[Lemmas 2.1 and 3.2, Section 5.2]{OAI26}, see Section~\ref{sec:previous}.

\begin{lemma}[The lists]\label{lem:lists}% uses def:lists lem:tour lem:interp lem:moments
There are integers $0\le n_1\le\dots\le n_{2k(k-1)}\le n$ such that for $0\le\omega\le n$
\begin{equation}\label{eq:lists}
\mathsf g(\omega)=\sum_\nu(\omega-n_\nu)_+,\qquad
\mathsf g^\circ(\omega)=\sum_\nu(\omega-n+n_\nu)_+,\qquad\sum_\nu n_\nu=n\,k(k-1).
\end{equation}
Put $o_\nu=n_\nu-\frac n2$. Then
\begin{equation}\label{eq:variance}
\mathcal V:=\frac12\sum_{\nu}\Big(o_\nu^2-\frac{[n\text{ odd}]}4\Big)\le X_C .
\end{equation}
Every term of this sum is nonnegative.
\end{lemma}
\begin{proof}
\step{Step 1: masks.} If $\kappa(r,r')=\kappa_1(r)+\kappa_2(r')$ for $r\ne r'$, then
$\Upsilon_\kappa=0$. Indeed the terms $r=r'$ may be added since $\lambda_r+\lambda_{r'}=0$ there, and
the free sum over $r'$ or $r$ has a degree at most $1+(k-1)+(k-2)=2k-2$. For $r_1,r_1'\in T$ and
$c,c'\in C$ the chains $rc+r_1c+r_10+r0$ and $r'c'+r_1'c'+r_1'0+r'0$ are cycles. So
$\ro(rc,r'c')+\ro(rc,r'0)+\ro(r0,r'c')+\ro(r0,r'0)$ is a function of $r$ plus a function of $r'$, for
fixed $r_1,r_1'$. Hence
\begin{equation}\label{eq:masksum}
\Upsilon_{\kappa_{cc'}}=\Upsilon'_c+\Upsilon_{c'}\qquad(c,c'\in C).
\end{equation}
Let $\Gamma'_c=\{(\varphi,\Upsilon'_c(\cdot,\varphi)):\varphi\in\mathcal Q\}\subset\mathcal E$. By
\eqref{eq:masksum} $\Gamma_{c'}\cap\Gamma'_c$ is isomorphic to
$\{\varphi\in\mathcal Q:\Upsilon_{\kappa_{cc'}}(\cdot,\varphi)=0\}$.

\step{Step 2: ranks.} The bits $\kappa_{cc}(r,r')=\ro(rc,r'c)$ are tournament bits. By
Lemma~\ref{lem:tour} (nodes $\lambda_r$, $N=k$, $h=k-1$) no nonzero $\varphi\in\mathcal Q$ is orthogonal
to $\mathcal Q'$ under $\Upsilon_{\kappa_{cc}}$. So $\Gamma_c\cap\Gamma'_c=0$. For $c\ne c'$ the form
$\Upsilon_{\kappa_{cc'}}$ is a sum of forms of rank one, one for each $(r,r')$ with $r\ne r'$ and
$\ro(rc,r'c')=1$. These are the crossings between the edges at $c$ and the edges at $c'$. Sum over the
ordered pairs $c\ne c'$. Each crossing of two $TC$ edges is counted twice:
\begin{equation}\label{eq:ranksum}
2\big(X_C+k(k-1)z(n)\big)\ \ge\ n(n-1)k(k-1)-\sum_{c\ne c'}\dim(\Gamma_{c'}\cap\Gamma'_c).
\end{equation}

\step{Step 3: the degree list.} For a subspace $\mathcal E'\subseteq\mathcal E$ let
$\mathcal G(\omega;\mathcal E')$ be the space of the members of $\mathcal G(\omega)$ with values in
$\mathcal E'$, and for $h\ge0$ let
$\mathsf k_h(\mathcal E')=\dim\mathcal G(h+1;\mathcal E')-\dim\mathcal G(h;\mathcal E')$. Let $\zeta$ be a
new independent element. The evaluation at $u=\zeta$ on $\mathcal G(h+1;\mathcal E')$, after extension of
the scalars by $\zeta$, has the kernel $(u+\zeta)\mathcal G(h;\mathcal E')$, because $u_c+\zeta\ne0$. So
its image $\mathcal I_h(\mathcal E')$ has the dimension $\mathsf k_h(\mathcal E')$. These images increase
with $h$, and they are spanned by the values of members with coefficients in $\LL$. Write
$\mathsf k_h=\mathsf k_h(\mathcal E)$. Since $\prod_c(u+u_c)\mathcal E\subseteq\mathcal G(n+1)$, we have
$\mathsf k_n=2k(k-1)$. So there are numbers $0\le n_1\le\dots\le n_{2k(k-1)}\le n$ with
$\#\{\nu:n_\nu\le h\}=\mathsf k_h$ for $0\le h\le n$, and
$\mathsf g(\omega)=\sum_{h<\omega}\mathsf k_h=\sum_\nu(\omega-n_\nu)_+$ for $0\le\omega\le n$.

\emph{Duality.} The pairing $\langle(\varphi,\mu),(f,\mu')\rangle=\mu(f)+\mu'(\varphi)$ between
$\mathcal E$ and $\mathcal Q'\oplus\mathcal Q^*$ is perfect, and $\Gamma_c^\circ$ is the orthogonal space
of $\Gamma_c$: they are orthogonal, and both have the dimension $k(k-1)$. The space $\mathcal G(\omega)$
is the kernel of $\mathbf w\mapsto(\mathbf w(u_c)\bmod\Gamma_c)_c$ from a space of dimension $2k(k-1)\omega$ to a space of
dimension $n\,k(k-1)$. The dual of the cokernel consists of the families $(\mu_c)$, $\mu_c\in\Gamma^\circ_c$,
with $\sum_c\langle \mathbf w(u_c),\mu_c\rangle=0$ for all $\mathbf w$ of width $\omega$, that is
$\sum_cu_c^h\mu_c=0$ for $h<\omega$. Put $\mu_c=\delta_c\mathbf w'_c$, so $\mathbf w'_c\in\Gamma^\circ_c$. By
Lemma~\ref{lem:interp} the families $(\mathbf w'_c)$ are the values of the members of
$\mathcal G^\circ(n-\omega)$. So
\[
\mathsf g(\omega)=2k(k-1)\omega-n\,k(k-1)+\mathsf g^\circ(n-\omega)\qquad(0\le\omega\le n).
\]
For $\omega=n$ this gives $\sum_\nu(n-n_\nu)=n\,k(k-1)$, so $\sum_\nu n_\nu=n\,k(k-1)$. Then
$2k(k-1)\omega-n\,k(k-1)=\sum_\nu(\omega-n_\nu)$, so
$\mathsf g^\circ(n-\omega)=\sum_\nu\big[(\omega-n_\nu)_+-(\omega-n_\nu)\big]
=\sum_\nu(n_\nu-\omega)_+$. This proves \eqref{eq:lists}.

\step{Step 4: a minor.} \emph{Claim:}
$\sum_{c,c'}\dim(\Gamma_{c'}\cap\Gamma'_c)\le\sum_\nu n_\nu(n-n_\nu)$.

Fix $0\le h\le n-1$. If $\mathsf k_h=0$, then $\mathsf k_h(\Gamma'_c)=0$ for all $c$, and the inequality below is $0\le0$. Let $\mathsf k_h\ge1$. Choose members $\mathbf w_1,\dots,\mathbf w_{\mathsf k_h}$ of $\mathcal G(h+1)$ over $\LL$, with
$\mathbf w_\nu\in\mathcal G(n_\nu+1)$, whose values at $u=\zeta$ are a basis of $\mathcal I_h(\mathcal E)$. (Choose
them step by step along $\mathcal I_0(\mathcal E)\subseteq\mathcal I_1(\mathcal E)\subseteq\cdots$.) The matrix with
the columns $\mathbf w_\nu(u)$ over $\LL[u]$ has a minor $\mathfrak d_h(u)$ of size $\mathsf k_h$ that is not zero,
and $\deg\mathfrak d_h\le\sum_{n_\nu\le h}n_\nu$.

Let $c\in C$. At $u=\zeta$ the image of $\mathcal I_h(\mathcal E)$ in $\mathcal E/\Gamma'_c$ has a dimension at
most $\mathsf k_h-\mathsf k_h(\Gamma'_c)$, because
$\mathcal I_h(\Gamma'_c)\subseteq\mathcal I_h(\mathcal E)\cap\Gamma'_c$. So the matrix of the $\mathbf w_\nu(u)$
modulo $\Gamma'_c$ has at most this rank at the generic point, hence also at $u=u_c$. The vectors
$\mathbf w_\nu(u_c)$ are in $\Gamma_c$, and $\Gamma_c\cap\Gamma'_c=0$. So the matrix of the $\mathbf w_\nu(u_c)$ itself
has a rank at most $\mathsf k_h-\mathsf k_h(\Gamma'_c)$. After an invertible constant column operation,
$\mathsf k_h(\Gamma'_c)$ columns vanish at $u_c$. The operation multiplies $\mathfrak d_h$ by a nonzero
constant. So $\mathfrak d_h$ has a zero of order at least $\mathsf k_h(\Gamma'_c)$ at $u_c$. Therefore
\[
\sum_{c\in C}\mathsf k_h(\Gamma'_c)\le\sum_{n_\nu\le h}n_\nu\qquad(0\le h\le n-1).
\]
Sum over $h$. On the left
$\sum_{h<n}\mathsf k_h(\Gamma'_c)=\dim\mathcal G(n;\Gamma'_c)=\sum_{c'}\dim(\Gamma_{c'}\cap\Gamma'_c)$ by
interpolation on $n$ nodes. On the right $n_\nu$ occurs for $h=n_\nu,\dots,n-1$. This proves the claim.

\step{Step 5: the sum.} The terms $c=c'$ in the claim are zero. Since $\sum_\nu o_\nu=0$ and there are
$2k(k-1)$ entries, $\sum_\nu n_\nu(n-n_\nu)=\frac{n^2}2k(k-1)-\sum_\nu o_\nu^2$. So \eqref{eq:ranksum} gives
\[
2X_C\ \ge\ \Big(n(n-1)-\frac{n^2}2-2z(n)\Big)k(k-1)+\sum_\nu o_\nu^2 .
\]
For even $n$ we have $2z(n)=\frac{n(n-2)}2$ and the bracket is zero. For odd $n$ we have
$2z(n)=\frac{(n-1)^2}2$ and the bracket is $-\frac12$. So
$2X_C\ge\sum_\nu o_\nu^2-\frac{[n\text{ odd}]}2k(k-1)=2\mathcal V$. If $n$ is odd, then $|o_\nu|\ge\frac12$, so each
term of $\mathcal V$ is nonnegative.
\end{proof}

\begin{corollary}[Bipartite graphs with an even part]\label{cor:bipeven}% uses lem:lists
For $k\ge1$ and $n\ge1$ every table with \BOne{} on $K_{2k,n}$ has at least $z(2k)z(n)$ crossings.
\end{corollary}
\begin{proof}
For $k=1$ the number is zero. Let $k\ge2$. By Lemma~\ref{lem:lists} the number of crossings minus $k(k-1)z(n)$
is $X_C\ge\mathcal V\ge0$.
\end{proof}

\emph{The degree list in other words.} The numbers $n_\nu$ are the minimal indices of the module $\bigcup_\omega\mathcal G(\omega)$
over $\LL[u]$. This is the splitting type of a vector bundle of rank $2k(k-1)$ on the projective line, and the formulas for
$\mathsf g$ and $\mathsf g^\circ$ are the Riemann--Roch formula for it. We do not use this language.

\subsection{Zarankiewicz's formula}\label{sec:zar}

\begin{corollary}[Zarankiewicz's formula]\label{cor:bip}% uses cor:bipeven prop:model lem:table def:draw
Let $m,n\ge1$. Every table with \BOne{} on $K_{m,n}$ has at least $z(m)z(n)$ crossings. So in every drawing of $K_{m,n}$ at least
$z(m)z(n)$ pairs of disjoint edges cross an odd number of times, and $\crnum(K_{m,n})=z(m)z(n)$.
\end{corollary}
\begin{proof}
If $m$ or $n$ is even, the first assertion is Corollary~\ref{cor:bipeven}. If $m=1$ or $n=1$, it is trivial. If $m,n\ge3$ are odd, it
is Proposition~\ref{prop:model}. By Lemma~\ref{lem:table} every drawing gives a table with \BOne{} whose crossings are the pairs of
disjoint edges that cross an odd number of times. Each of these pairs gives at least one crossing. So $\crnum(K_{m,n})\ge z(m)z(n)$.

Zarankiewicz's drawing gives equality: put $\ceil{m/2}$ points on the positive and $\floor{m/2}$ points on the negative $x$ axis, $\ceil{n/2}$ points on the
positive and $\floor{n/2}$ points on the negative $y$ axis, and join them by segments. Choose the points one after the other, so that no three segments meet in one interior point; each time only finitely many positions are excluded. Two points on one half of the $x$ axis and two points on one half of the $y$ axis give exactly one crossing, and there are no other
crossings.
\end{proof}

The formula goes back to Zarankiewicz \cite{Zar55}, whose proof had a gap. It was proved for all sizes in 2026 \cite[Theorem 1.1]{OAI26}. The statement on the pairs that cross an odd number of times is a theorem of Schaefer and \v Stefankovi\v c \cite[Theorem 2]{SS26}. We make no claim of priority for them.

\section{The count: from three parts to one grid}\label{sec:count}

\noindent\textbf{Idea.} Of three integers two have the same parity. We choose the
names of the parts so that $|A|$ and $|B|$ have the same parity. The edges between $A$
and $B$ form a complete bipartite graph, the \emph{grid}. The other edges join
$T=A\sqcup B$ to $C$. So there are three kinds of crossings: two grid edges, two
$TC$ edges, and one edge of each kind (mixed crossings). The mixed crossings are bounded
below by a rank argument. Each mixed crossing is one coordinate, and two linear maps have
images that are orthogonal for a pairing that uses these coordinates. If the maps were
injective, the bound would be at least the target. Their kernels are the spaces
$\mathcal A(0,\cdot)$ and $\mathcal B(0,\cdot)$ below. The rest of the section makes the
kernels smaller in steps and pays for each step. A step of the first type lowers the degree
in the variable of $C$. It is paid by a space that belongs to the grid with \emph{one}
vertex of $C$. A step of the second type lowers the degrees in the two grid variables. It
is paid by the surplus of the $TC$ crossings (Lemma~\ref{lem:lists}).

\subsection{Setting}

\begin{definition}[Setting of Section \ref{sec:count}]\label{def:setting}% uses def:table def:H def:gridnot def:TC
$A,B,C$ are the parts of $K_{A,B,C}$, all nonempty, with $|A|\equiv|B|\pmod2$ and
$|A|+|B|\ge4$. $\ro$ is a table with \BOne{} on $K_{A,B,C}$. For the grid $K_{A,B}$ we use the notation of
Definition~\ref{def:gridnot}, with $a,\ah,b,\bh,\ep,k$ as in \eqref{eq:halves} and \eqref{eq:epk}. Put $T=A\sqcup B$ and $n=|C|\ge1$. So
$|T|=2k\ge4$, and for the edges between $T$ and $C$, the \emph{$TC$ edges}, we use the notation of Definition~\ref{def:TC}: the fixed vertex
$0\in C$, the labels $r,r'\in T$, $c,c'\in C$, and the surplus $X_C$ of \eqref{eq:XC}. $w$ is the number of all crossings of the table
and $\mix$ the number of the crossings of a grid edge with a $TC$ edge. Put
\begin{equation}\label{eq:XF}
\begin{aligned}
X&=\#\{\text{crossings of two grid edges}\}-z(|A|)z(|B|),\\
\Theta&=z(|A|)\floor{|B|n/2}+z(|B|)\floor{|A|n/2}.
\end{aligned}
\end{equation}
\end{definition}

So $X_C$ is the number of the crossings of two $TC$ edges minus $k(k-1)z(n)$, and $z(2k)=k(k-1)$.

\begin{lemma}[The target]\label{lem:target}% uses def:setting def:H
$w-H(|A|,|B|,n)=X+X_C+(\mix-\Theta)$.
\end{lemma}
\begin{proof}
The terms of $H$ with the factor $z(n)$ have the sum
$z(|A|)+z(|B|)+\floor{|A||B|/2}$ times $z(n)$. For $\ep=0$ this sum is
$a(a-1)+b(b-1)+2ab=k(k-1)$ with $k=a+b$. For $\ep=1$ it is
$a^2+b^2+2ab+a+b=(a+b+1)(a+b)=k(k-1)$. So
$H=z(|A|)z(|B|)+k(k-1)z(n)+\Theta$.
\end{proof}

\begin{definition}[Nodes]\label{def:nodes}% uses def:setting def:gridnot def:TC
The nodes are independent elements over $\F_2$: the grid nodes $x_p$ $(p\in A)$ and $y_q$ $(q\in B)$ with the weights $\alpha_p$,
$\beta_q$ (Definition~\ref{def:gridnot}); the nodes $\lambda_r$ $(r\in T)$, one list of $2k$ nodes with the weights $\gamma_r$; and the
nodes $u_c$ $(c\in C)$ with the weights $\delta_c$. $\LL$ is the field generated by all of them. So this is the field of
Definition~\ref{def:TC} with the grid nodes as further elements, and Lemma~\ref{lem:lists} holds for it. For
$r\in T$ let $\chi_r$ be the grid node of $r$, so $\chi_p=x_p$, $\chi_q=y_q$.
\end{definition}

\begin{definition}[Path sums]\label{def:Xi}% uses def:nodes
For $0\le\omega\le n$ let $\mathcal P_\omega$ be the space of the polynomials in
$(\lambda,u)$ of widths $(k,\omega)$ over $\LL$, and $\mathcal P_\omega^*$ its dual space. For
$r\in T$, $f\in\mathcal P_\omega$, $\varphi\in\mathcal P_{n-\omega}$ put
\[
\Xi_r(f,\varphi)=\sum_{r'\in T,\,c\in C}\gamma_{r'}\delta_c\,\ro(r0,r'c)\,
f(\lambda_{r'},u_c)\varphi(\lambda_{r'},u_c).
\]
The edge $r0$ is the path from $r$ to the fixed vertex $0$. In the next lemma an edge $pq$ is replaced by the path $p0+q0$
with the same ends. This is the reason for the name.
\end{definition}

\begin{lemma}[Two cycles]\label{lem:cycles}% uses def:Xi def:table lem:moments
Let $0\le\omega\le n$, $f\in\mathcal P_\omega$, $\varphi\in\mathcal P_{n-\omega}$,
$f(\lambda_p,u)=0$ and $\varphi(\lambda_q,u)=0$. Then
\[
\Xi_p(f,\varphi)+\Xi_q(f,\varphi)=\sum_{r\in T\setminus\{p,q\}}\sum_{c\in C}
\gamma_r\delta_c\,\ro(pq,rc)\,f(\lambda_r,u_c)\varphi(\lambda_r,u_c).
\]
\end{lemma}
\begin{proof}
If $\omega\in\{0,n\}$, one of the two polynomials is zero. Otherwise the chain
$\sum_{r,c}\gamma_r\delta_c(f\varphi)(\lambda_r,u_c)\,rc$ is a cycle, because $f\varphi$ has a
degree at most $2k-2$ in $\lambda$ and $n-2$ in $u$ (Lemma~\ref{lem:moments}). The chain
$pq+p0+q0$ is a cycle. By \BOne{} the sum of
$\gamma_r\delta_c(f\varphi)(\lambda_r,u_c)\,\ro(pq+p0+q0,rc)$ over all $r,c$ is zero. In the part
with $\ro(pq,rc)$ the terms $r=p$ and $r=q$ vanish. The argument is symmetric in $p$ and $q$. So the formula also
holds if $f(\lambda_q,u)=0$ and $\varphi(\lambda_p,u)=0$.
\end{proof}

\begin{definition}[The kernels]\label{def:kernels}% uses def:nodes
For $\ell\ge0$ and $0\le\omega\le n$ let $\mathcal A(\ell,\omega)$ be the space of the
polynomials $f(x,y,\lambda,u)$ over $\LL$ of widths $(\ah-\ell,\,b-\ell,\,k,\,\omega)$ with
\begin{align}
f(x_p,y,\lambda_p,u)&=0\qquad(p\in A),\label{eq:zeroA}\\
f(x_p,y_q,\lambda_r,u_c)&=0\qquad\text{if }r\in T\setminus\{p,q\}\text{ and }
\ro(pq,rc)=1.\label{eq:zeroX}
\end{align}
Let $\mathcal B(\ell,\omega)$ be the space of the polynomials $f(x,y,\lambda,u)$ of widths
$(a-\ell,\,\bh-\ell,\,k,\,\omega)$ with \eqref{eq:zeroX} and
\begin{equation}\label{eq:zeroB}
f(x,y_q,\lambda_q,u)=0\qquad(q\in B).
\end{equation}
Put $\mathsf d(\ell,\omega)=\dim\mathcal A(\ell,\omega)+\dim\mathcal B(\ell,\omega)$, and let
\[
\mathcal D(\ell,\omega)=\{(f_A,f_B)\in\mathcal A(\ell,\omega)\oplus\mathcal B(\ell,\omega):
f_A(x,x,\lambda,u)=f_B(x,x,\lambda,u)\}
\]
be the space of the \emph{pairs with equal diagonals}.
\end{definition}

These spaces are zero if $\omega=0$ or $\ell>\min(a,b)$. Indeed let $a\le b$ and $\ell>a$.
Then $a-\ell<0$ and $\ah-\ell\le0$. The \emph{level} $\ell$ counts how often a factor $x+y$ was
removed.

\emph{Exchange of $A$ and $B$.} The definitions are symmetric under the exchange of $A,B$, of
$a,b$, of $\ah,\bh$ and of $x,y$. This exchange maps $\mathcal A$ to $\mathcal B$.

\subsection{The rank count}

\begin{lemma}[Count]\label{lem:count}% uses def:kernels lem:cycles lem:moments
In the setting of Definition~\ref{def:setting}
\[
\mix\ \ge\ \Theta+[\,n\text{ odd}\,]\,\ep\,b^2-\dim\mathcal A(0,\ceil{n/2})
-\dim\mathcal B(0,\floor{n/2}).
\]
\end{lemma}
\begin{proof}
Put $\omega_A=\ceil{n/2}$, $\omega_B=\floor{n/2}$, so $\omega_A+\omega_B=n$. Let $\mathcal F_A$ be the space of the polynomials
$f(x,y,\lambda,u)$ of widths $(\ah,b,k,\omega_A)$ with \eqref{eq:zeroA}, and $\mathcal F_B$ the space of the polynomials
$\varphi(x,y,\lambda,u)$ of widths $(a,\bh,k,\omega_B)$ with \eqref{eq:zeroB}. These are the spaces of Definition~\ref{def:kernels}
for $\ell=0$ without the condition \eqref{eq:zeroX}. Let $\mathcal N$ be the coordinate space with one coordinate for each mixed
crossing, that is, for each $(pq,rc)$ with $r\ne p,q$ and $\ro(pq,rc)=1$. So $\dim\mathcal N=\mix$. The evaluation
$f\mapsto\big(f(x_p,y_q,\lambda_r,u_c)\big)$ at the mixed crossings maps $\mathcal F_A$ to $\mathcal N$ with the kernel
$\mathcal A(0,\omega_A)$, and it maps $\mathcal F_B$ to $\mathcal N$ with the kernel $\mathcal B(0,\omega_B)$.

\emph{The two images are orthogonal} for the diagonal form on $\mathcal N$ with the entries $\alpha_p\beta_q\gamma_r\delta_c\ne0$.
Indeed let $f\in\mathcal F_A$, $\varphi\in\mathcal F_B$, and write $f_{pq}=f(x_p,y_q,\cdot,\cdot)\in\mathcal P_{\omega_A}$ and
$\varphi_{pq}=\varphi(x_p,y_q,\cdot,\cdot)\in\mathcal P_{\omega_B}$. Then $f_{pq}(\lambda_p,u)=0$ and $\varphi_{pq}(\lambda_q,u)=0$. By
Lemma~\ref{lem:cycles} the form of the two images is
\[
\sum_{p,q}\alpha_p\beta_q\sum_{r\in T\setminus\{p,q\}}\sum_c\gamma_r\delta_c\,\ro(pq,rc)\,(f_{pq}\varphi_{pq})(\lambda_r,u_c)
=\sum_{p,q}\alpha_p\beta_q\big[\Xi_p(f_{pq},\varphi_{pq})+\Xi_q(f_{pq},\varphi_{pq})\big].
\]
In $\Xi_p(f_{pq},\varphi_{pq})$ the label $q$ occurs only in $y_q$, with a degree at most $(b-1)+(\bh-1)=|B|-2$. So the sum over $q$ is
free. In $\Xi_q(f_{pq},\varphi_{pq})$ the sum over $p$ is free, since the degree in $x_p$ is at most $(\ah-1)+(a-1)=|A|-2$. The ranks of
two orthogonal images have a sum at most $\dim\mathcal N$. So
\[
\mix\ \ge\ \dim\mathcal F_A+\dim\mathcal F_B-\dim\mathcal A(0,\omega_A)-\dim\mathcal B(0,\omega_B).
\]

\emph{The constant.} The condition \eqref{eq:zeroA} is, for each $p$, one linear condition for each of the $b\,\omega_A$ coefficients in
$(y,u)$. So $\dim\mathcal F_A\ge b\,\omega_A(\ah k-|A|)$, and in the same way $\dim\mathcal F_B\ge a\,\omega_B(\bh k-|B|)$. Put
$L=b\,z(|A|)+a\,z(|B|)=ab(\ah+\bh-2)$. Since $k=\ah+b$, we have $b(\ah k-|A|)=b\big(\ah(\ah-1)+\ah b-a\big)$. For $\ep=0$ this is
$ab(a+b-2)=L$, and for $\ep=1$ it is $b(a^2+ab+b)=L+b^2$. By exchange $a(\bh k-|B|)=L+\ep a^2$. On the other side
$\floor{|B|n/2}=bn+\ep\,\omega_B$ and $\floor{|A|n/2}=an+\ep\,\omega_B$, and for $\ep=1$ we have $z(|A|)=a^2$, $z(|B|)=b^2$. So
$\Theta=nL+\ep(a^2+b^2)\omega_B$, and
\[
(L+\ep b^2)\omega_A+(L+\ep a^2)\omega_B=\Theta+\ep b^2(\omega_A-\omega_B)=\Theta+[n\text{ odd}]\,\ep\,b^2 .\qedhere
\]
\end{proof}

\subsection{The lift to the dual component}

\begin{definition}[Graph subspaces]\label{def:graphs}% uses def:Xi
For $1\le\omega\le n-1$ and $r\in T$ let, in $\mathcal P_\omega\oplus\mathcal P^*_{n-\omega}$,
\begin{align*}
\mathsf G_r&=\{(f,\Xi_r(f,\cdot)):f(\lambda_r,u)=0\},\\
\mathsf G_r^+&=\{(f,\mu):\mu(\varphi)=\Xi_r(f,\varphi)\text{ for all }\varphi\text{ with }
\varphi(\lambda_r,u)=0\}.
\end{align*}
So $\mathsf G_r\subseteq\mathsf G_r^+$.
\end{definition}

\begin{lemma}[Root count]\label{lem:roots}% uses lem:special def:nodes
Let $\mu_0(y),\dots,\mu_{k-1}(y)$ be polynomials of width $b$ over $\LL$ with
$\mu_h(y_q)=\lambda_q^h\mu_0(y_q)$ for all $q\in B$, $0\le h<k$. Then all $\mu_h=0$. The same
holds with $A,a,x$ in place of $B,b,y$.
\end{lemma}
\begin{proof}
If $b=0$, there is nothing to prove. Let $b\ge1$. This is a homogeneous linear system for the
coefficients of the $\mu_h$, with coefficients in $\F_2(y_q,\lambda_q)$. By
Lemma~\ref{lem:special} it is enough that it has only the zero solution for $\lambda_q=y_q$. Note
that $b\le k-1$, since $k=\ah+b$ and $\ah\ge1$. The polynomial $\mu_b(y)+y^b\mu_0(y)$ has a degree
at most $2b-1$ and at least $2b$ zeros. So it is zero. Since $\mu_b$ has a degree below $b$,
$\mu_0=0$. So each $\mu_h$ has at least $2b$ zeros and is zero. For $A$ use
$a\le k-1$, since $k=a+\bh$.
\end{proof}

\begin{lemma}[Lift]\label{lem:lift}% uses def:kernels def:graphs lem:cycles lem:interp lem:roots
Let $1\le\omega\le n-1$ and $f\in\mathcal A(\ell,\omega)$. There is a unique polynomial $F(x,y)$
of widths $(\ah-\ell,b-\ell)$ with values in $\mathcal P_\omega\oplus\mathcal P_{n-\omega}^*$ and
with the first component $f$, such that all coefficients of $F(x_p,y)$ are in $\mathsf G_p$ for
$p\in A$. All coefficients of $F(x,y_q)$ are in $\mathsf G_q^+$ for $q\in B$. The same holds for
$\mathcal B(\ell,\omega)$ after the exchange of $A$ and $B$.
\end{lemma}
\begin{proof}
If $\ah-\ell\le0$ or $b-\ell\le0$, then $f=0$ and $F=0$. So let $1\le\ah-\ell\le|A|$ and $b-\ell\ge1$.
At $x=x_p$ the second component must be $\mu_p(y)=\Xi_p(f(x_p,y),\cdot)$, a polynomial in $y$ of
width $b-\ell$. By Lemma~\ref{lem:interp} we must show that $\mu(y)=\sum_p\alpha_px_p^g\mu_p(y)$ is
zero for $0\le g<a+\ell$.

Let $q\in B$ and $\varphi(\lambda_q,u)=0$. By Lemma~\ref{lem:cycles}, \eqref{eq:zeroA} and
\eqref{eq:zeroX}, $\Xi_p(f(x_p,y_q),\varphi)=\Xi_q(f(x_p,y_q),\varphi)$. So
$\mu(y_q)(\varphi)=\Xi_q\big(\sum_p\alpha_px_p^gf(x_p,y_q),\varphi\big)=0$, because the degree in
$x_p$ is at most $(a+\ell-1)+(\ah-\ell-1)=|A|-2$. Fix a power $u^{h'}$ and let $\mu_h(y)$,
$0\le h<k$, be the value of $\mu(y)$ on $\lambda^hu^{h'}$. Since $(\lambda^h+\lambda_q^h)u^{h'}$
vanishes at $\lambda=\lambda_q$, the hypothesis of Lemma~\ref{lem:roots} holds. So $\mu=0$.

For the second claim let $\varphi(\lambda_q,u)=0$. The second component of $F(x,y_q)$ at $\varphi$
and $\Xi_q(f(x,y_q),\varphi)$ are polynomials in $x$ of width $\ah-\ell$. They agree at the $a+\ah$
nodes $x_p$.
\end{proof}

\subsection{The two diagonals}

The steps of the second type are paid by the two lists of Section~\ref{sec:listsec}. Recall the spaces $\mathcal Q,\mathcal Q'$, the forms $\Upsilon_c$, the spaces $\mathcal G(\omega)$,
$\mathcal G^\circ(\omega)$ and their dimensions $\mathsf g(\omega)$, $\mathsf g^\circ(\omega)$ from Definition~\ref{def:lists}. By Lemma~\ref{lem:lists} and Lemma~\ref{lem:cost} below the sum of these
dimensions over the steps is at most the surplus $X_C$.

\begin{lemma}[Diagonals]\label{lem:diag}% uses def:lists lem:lift lem:special lem:interp lem:moments
For $1\le\omega\le n-1$ and $\ell\ge0$
\begin{equation}\label{eq:diag}
\mathsf d(\ell,\omega)\le\mathsf g^\circ(\omega)+\dim\mathcal D(\ell,\omega),\qquad
\dim\mathcal D(\ell,\omega)\le\mathsf g(\omega)+\mathsf d(\ell+1,\omega).
\end{equation}
\end{lemma}
\begin{proof}
\emph{First diagonal.} Take $(f_A,f_B)\in\mathcal A(\ell,\omega)\oplus\mathcal B(\ell,\omega)$ with
the lifts $F_A,F_B$. Let $S(x)=F_A(x,x)+F_B(x,x)$. Its degree is at most
$(\ah-\ell-1)+(b-\ell-1)\le k-2$. By Lemma~\ref{lem:lift} $S(\chi_r)\in\mathsf G_r^+$ for every
$r\in T$. (For $r=p\in A$ we have $F_A(x_p,x_p)\in\mathsf G_p$ and $F_B(x_p,x_p)\in\mathsf G_p^+$. For
$r\in B$ exchange the roles.) Let $\mathcal S$ be the space of all $S$ of width $k-1$ with
$S(\chi_r)\in\mathsf G_r^+$ for all $r$, and $\mathcal S_0$ its subspace of the $S$ with first
component zero. The spaces $\mathsf G_r^+$ do not depend on the $\chi_r$. By
Lemma~\ref{lem:special} the dimensions of $\mathcal S$ and $\mathcal S_0$ do not fall when we put
$\chi_r=\lambda_r$. Do this, and let $S=(f(x;\lambda,u),\mu(x))$.

Let $f=0$. Then $\mu(\lambda_r)$ vanishes on all $\varphi$ with $\varphi(\lambda_r,u)=0$. So, for a
fixed power of $u$, the values $\mu_h(x)$ of $\mu(x)$ on $\lambda^h$ satisfy
$\mu_h(\lambda_r)=\lambda_r^h\mu_0(\lambda_r)$ for all $r\in T$, $h<k$. Both sides have a degree at most
$(k-2)+(k-1)=2k-3$ in the evaluation variable, and there are $2k$ nodes. So $\mu_h(x)=x^h\mu_0(x)$. For
$h=k-1$ the left side has a degree at most $k-2$. So $\mu_0=0$ and $\mu=0$. Hence $\mathcal S_0=0$ for
$\chi_r=\lambda_r$, and so also for the original nodes. For $\chi_r=\lambda_r$ the element $S$ is
determined by $f$, a polynomial of widths $(k-1,k,\omega)$ in $(x,\lambda,u)$. So $f$ is a polynomial
in $u$ of width $\omega$ with coefficients in $\mathcal Q'$.

Let $\varphi\in\mathcal Q$ and $h<n-\omega$. The polynomial
$(\lambda_r+\lambda)\varphi(\lambda_r,\lambda)u^h$ in $(\lambda,u)$ is in $\mathcal P_{n-\omega}$ and
vanishes at $\lambda=\lambda_r$. So the value of $\mu(\lambda_r)$ on it is that of
$\Xi_r(f(\lambda_r;\cdot),\cdot)$. Multiply by $\gamma_r$ and sum over $r$. The sum of the values of
$\mu(\lambda_r)$ is free, since the degree in $\lambda_r$ is at most $(k-2)+1+(k-1)=2k-2$. We get
\[
0=\sum_{r,r'\in T,\,c}\gamma_r\gamma_{r'}\delta_c\,\ro(r0,r'c)(\lambda_r+\lambda_{r'})
f(\lambda_r,\lambda_{r'},u_c)\varphi(\lambda_r,\lambda_{r'})u_c^h
=\sum_c\delta_cu_c^h\,\Upsilon_c(f(u_c),\varphi).
\]
So the vectors $\Upsilon_c(f(u_c),\cdot)\in\mathcal Q^*$ have zero moments of order below
$n-\omega$. By Lemma~\ref{lem:interp} they are the values of a polynomial of width $\omega$. So $f$
gives a member of $\mathcal G^\circ(\omega)$, and $\dim\mathcal S\le\mathsf g^\circ(\omega)$. At the
original nodes $S=0$ if and only if its first component is zero, because $\mathcal S_0=0$. That is the
case if and only if $(f_A,f_B)\in\mathcal D(\ell,\omega)$. This proves the first inequality.

\emph{Second diagonal.} Let $(f_A,f_B)\in\mathcal D(\ell,\omega)$, so $S=0$. Then
$S_1(x)=F_A(x,x)=F_B(x,x)$ satisfies $S_1(\chi_r)\in\mathsf G_r$ for all $r$, by $F_A$ for $r\in A$ and
by $F_B$ for $r\in B$. Its width is at most $k-1$. As before, the dimension of the space of all $S_1$ of
width $k-1$ with these conditions is at most its dimension at $\chi_r=\lambda_r$. There let
$S_1=(f,\mu)$. We have $f(\lambda_r;\lambda_r,u)=0$ for $2k$ nodes, and the degree is at most $2k-3$. So
$f=(x+\lambda)\varphi$, where $\varphi$ has the widths $(k-2,k-1,\omega)$ in $(x,\lambda,u)$, so it is a
polynomial in $u$ with coefficients in $\mathcal Q$. The values
$\mu(\lambda_r)=\Xi_r(f(\lambda_r;\cdot),\cdot)$ determine $\mu$. Since $\mu$ has a degree at most $k-2$,
its moments $\sum_r\gamma_r\lambda_r^g\mu(\lambda_r)$ vanish for $g\le k$. Evaluate them for $g\le k-2$ on
$\lambda^{g'}u^{h}$, $g'\le k-1$, $h<n-\omega$. The result is
$\sum_c\delta_cu_c^{h}\Upsilon_c(f',\varphi(u_c))=0$ for all $f'\in\mathcal Q'$. As before $\varphi$ gives a
member of $\mathcal G(\omega)$. So the dimension of the space of the $S_1$ is at most
$\mathsf g(\omega)$.

\emph{Rest.} Let also $S_1=0$. Then $f_A(x,x,\lambda,u)=0$, so $f_A=(x+y)f_A'$, and
$f_B=(x+y)f'_B$. The factor is not zero at $x=x_p$ (as a polynomial in $y$), at $y=y_q$, and at
$(x_p,y_q)$. So $f_A'\in\mathcal A(\ell+1,\omega)$ and $f'_B\in\mathcal B(\ell+1,\omega)$.
\end{proof}

\subsection{Evaluation in the variable of \texorpdfstring{$C$}{C}}

We now define the spaces that pay for the steps of the first type. They depend only on the table on the grid
with the one vertex $0$.

\begin{definition}[Spaces of the first kind]\label{def:first}% uses def:nodes
For polynomials $f,\varphi$ in $(x,y,\lambda)$ put
\begin{equation}\label{eq:form}
\mathfrak b(f,\varphi)=\sum_{p\in A,\,q\in B,\,r\in T}\alpha_p\beta_q\gamma_r\,\ro(pq,r0)\,
(f\varphi)(x_p,y_q,\lambda_r).
\end{equation}
For $\ell\ge0$ let $\SA_\ell$ be the space of the polynomials $f(x,y,\lambda)$ of widths
$(\ah-\ell,\,b-\ell,\,k)$ with
\begin{enumerate}
\item $f(x_p,y,\lambda_p)=0$ for $p\in A$, and
\item $\mathfrak b(f,\varphi)=0$ for all \emph{tests} $\varphi(x,y,\lambda)$ of widths
$(a+\ell,\,\bh+\ell,\,k)$ with $\varphi(x,y_q,\lambda_q)=0$ for $q\in B$.
\end{enumerate}
$\SB_\ell$ is defined with $A$ and $B$ exchanged: $f$ has the widths $(a-\ell,\bh-\ell,k)$ and the zeros
$f(x,y_q,\lambda_q)=0$, and the tests have the widths $(\ah+\ell,b+\ell,k)$ and the zeros
$\varphi(x_p,y,\lambda_p)=0$. Put
\begin{equation}\label{eq:sigma}
\sigma^A_\ell=\dim\SA_\ell,\quad\sigma^B_\ell=\dim\SB_\ell,\quad
\sigma_\ell=\sigma^A_\ell+\sigma^B_\ell,\qquad\sigma_*=\sigma^A_0-\ep b^2 .
\end{equation}
So $\sigma_\ell=0$ for $\ell>\min(a,b)$.
\end{definition}

\begin{lemma}[Evaluation, first kind]\label{lem:eval}% uses def:first def:kernels lem:interp def:table
For $1\le\omega\le n$ and $\ell\ge0$ we have
$\dim\mathcal A(\ell,\omega)\le\sigma^A_\ell+\dim\mathcal A(\ell,\omega-1)$ and
$\dim\mathcal B(\ell,\omega)\le\sigma^B_\ell+\dim\mathcal B(\ell,\omega-1)$.
\end{lemma}
\begin{proof}
If $\ah-\ell\le0$ or $b-\ell\le0$, then $\mathcal A(\ell,\omega)=0$ and there is nothing to prove. So let $\ah-\ell\ge1$ and
$b-\ell\ge1$. Let $f\in\mathcal A(\ell,\omega)$, $c\in C$, and $f^c=f(x,y,\lambda,u_c)$. Let $\varphi$ be a test for
$\SA_\ell$. First take the sum \eqref{eq:form} for $f^c$ and $\varphi$ with $\ro(pq,rc)$ in place of
$\ro(pq,r0)$. The terms with $r\ne p,q$ vanish by \eqref{eq:zeroX}, those with $r=p$ by \eqref{eq:zeroA}, and
those with $r=q$ because $\varphi(x,y_q,\lambda_q)=0$. So the sum is zero.

Now change the mask. Fix $r_1\in T$. The chains $pq+p0+q0$ and $rc+r0+r_1c+r_10$ are cycles. So
\[
\ro(pq,rc)+\ro(pq,r0)=\ro(pq,r_1c+r_10)+\ro(p0,rc+r0+r_1c+r_10)+\ro(q0,rc+r0+r_1c+r_10).
\]
The three terms do not depend on $r$, on $q$, on $p$ respectively. In the sum the degree in $\lambda_r$ is at
most $2k-2$, in $y_q$ at most $(b-\ell-1)+(\bh+\ell-1)=|B|-2$, in $x_p$ at most
$(\ah-\ell-1)+(a+\ell-1)=|A|-2$. So the sum over the missing index is free. Hence $f^c\in\SA_\ell$ for every
$c$.

Let $\zeta$ be a new independent element and extend the field by $\zeta$. Since $\omega\le n$,
$f(x,y,\lambda,\zeta)$ is a linear combination of the $f^c$ (Lagrange). So the map
$f\mapsto f(x,y,\lambda,\zeta)$ on $\mathcal A(\ell,\omega)$ has a rank at most $\sigma_\ell^A$. Its kernel
consists of the multiples $(u+\zeta)f'$. Since $u_c+\zeta\ne0$, $f'$ satisfies \eqref{eq:zeroA} and
\eqref{eq:zeroX}, so $f'\in\mathcal A(\ell,\omega-1)$ over the extended field. This proves the inequality for
$\mathcal A$. For $\mathcal B$ exchange $A$ and $B$.
\end{proof}

\begin{lemma}[Level zero]\label{lem:square}% uses def:first lem:special
For every grid $\sigma_0^A-\ep\,b^2=\sigma_0^B-\ep\,a^2$. So $\sigma_*$ does not change under the exchange of $A$ and
$B$, and $\sigma_*=\frac12\big(\sigma_0-\ep(a^2+b^2)\big)$. For an even grid $\sigma_*=\frac12\sigma_0$.
\end{lemma}
\begin{proof}
Let $\mathcal F$ be the space of all $f$ of widths $(\ah,b,k)$ with $f(x_p,y,\lambda_p)=0$ $(p\in A)$, and $\varPhi$ the
space of all $\varphi$ of widths $(a,\bh,k)$ with $\varphi(x,y_q,\lambda_q)=0$ $(q\in B)$. For $\ell=0$ the form
$\mathfrak b$ is one bilinear form on $\mathcal F\times\varPhi$. By Definition~\ref{def:first} $\SA_0$ is its left kernel
and $\SB_0$ is its right kernel. So $\sigma_0^A-\sigma_0^B=\dim\mathcal F-\dim\varPhi$.

For each power of $y$ the conditions on $f$ are $|A|=a+\ah$ evaluations at $(x_p,\lambda_p)$ on the widths $(\ah,k)$.
They are independent: at $\lambda_p=x_p^{\ah}$ the monomials $x^g\lambda^h$ become $x^{g+\ah h}$ with all exponents
$0,\dots,\ah k-1$, and $\ah k\ge2\ah\ge|A|$. So $\dim\mathcal F=b(\ah k-a-\ah)$. By exchange
$\dim\varPhi=a(\bh k-b-\bh)$. With $\ah=a+\ep$, $\bh=b+\ep$ the difference is
\[
k(\ah b-a\bh)-(\ah b-a\bh)=\ep\,(b-a)(k-1).
\]
For $\ep=1$ we have $k-1=a+b$, so the difference is $b^2-a^2$. For $\ep=0$ it is zero.
\end{proof}

\emph{Why pairs.} For two odd parts and an even third part the evaluation of $\mathcal A$ and $\mathcal B$ one after the other
costs too much. The mean of two orders of the steps, as in the proof of Proposition~\ref{prop:redfirst} below, has the cost
$\frac12\sigma_0$ at level zero. By Lemma~\ref{lem:square} this is $\sigma_*+\frac12(a^2+b^2)$ for an odd grid, and
Theorem~\ref{thm:first} bounds only $\sigma_*$ and the higher levels. So the bound would be too small by $\frac12(a^2+b^2)$. (For
an odd third part Lemma~\ref{lem:count} has the additional term $b^2$, which pays for $\sigma_0^A-\sigma_*$.) We evaluate the pairs with
equal diagonals instead.

\begin{definition}[Pairs at one vertex]\label{def:pairs}% uses def:kernels
For $\ell\ge0$ and $c\in C$ let $\mathcal D_\ell(c)$ be the space of the pairs $(f_A,f_B)$ of polynomials in
$(x,y,\lambda)$ of widths $(\ah-\ell,b-\ell,k)$ and $(a-\ell,\bh-\ell,k)$ with
\begin{enumerate}
\item $f_A(x_p,y,\lambda_p)=0$ for $p\in A$ and $f_B(x,y_q,\lambda_q)=0$ for $q\in B$;
\item $f_A(x_p,y_q,\lambda_r)=f_B(x_p,y_q,\lambda_r)=0$ if $r\in T\setminus\{p,q\}$ and $\ro(pq,rc)=1$;
\item $f_A(x,x,\lambda)=f_B(x,x,\lambda)$.
\end{enumerate}
Let $\pi_\ell=\dim\sum_{c\in C}\mathcal D_\ell(c)$.
\end{definition}

\begin{lemma}[Evaluation of pairs]\label{lem:evalpairs}% uses def:pairs def:kernels
$\dim\mathcal D(\ell,\omega)\le\pi_\ell+\dim\mathcal D(\ell,\omega-1)$ for $1\le\omega\le n$, $\ell\ge0$. If
$\ep=1$, then $\pi_\ell=0$ for $\ell\ge\min(a,b)$.
\end{lemma}
\begin{proof}
For $(f_A,f_B)\in\mathcal D(\ell,\omega)$ the pair of the values at $u=u_c$ is in $\mathcal D_\ell(c)$. Let
$\zeta$ be a new independent element and extend the field by $\zeta$. Since $\omega\le n$, the pair of the
values at $u=\zeta$ is a linear combination of the pairs at the $u_c$. So the evaluation at $u=\zeta$ on
$\mathcal D(\ell,\omega)$ has a rank at most $\pi_\ell$. Its kernel consists of the multiples
$(u+\zeta)(f_A',f_B')$. Since $u_c+\zeta\ne0$, the pair $(f'_A,f'_B)$ satisfies all conditions of
$\mathcal D(\ell,\omega-1)$ over the extended field.

Let $\ep=1$ and $\ell\ge\min(a,b)$, say $\ell\ge a$. Then $f_B=0$, because $a-\ell\le0$. So
$f_A(x,x,\lambda)=0$. If $f_A\ne0$, then $\ell=a$ and $f_A$ does not contain $x$. So $f_A(x,x,\lambda)=0$ gives
$f_A=0$. The case $\ell\ge b$ is the exchange.
\end{proof}

\subsection{The order of the steps}

\begin{lemma}[The cost of the diagonal steps]\label{lem:cost}% uses lem:lists
Put $n'=\floor{n/2}$. For $1\le\omega\le n'$
\begin{equation}\label{eq:cost}
\mathsf g(\omega)+\mathsf g^\circ(\omega)=\sum_\nu(|o_\nu|-h)_+\,,\qquad h=\tfrac n2-\omega\ge0 .
\end{equation}
If $n$ is odd, then $\sum_{\omega=1}^{n'}\big(\mathsf g(\omega)+\mathsf g^\circ(\omega)\big)=\mathcal V$. If $n$ is even, then
$\mathsf g(n')=\mathsf g^\circ(n')$ and
\[
\sum_{\omega=1}^{n'-1}\big(\mathsf g(\omega)+\mathsf g^\circ(\omega)\big)+\mathsf g^\circ(n')=\mathcal V .
\]
\end{lemma}
\begin{proof}
By \eqref{eq:lists} $\mathsf g(\omega)=\sum_\nu(-h-o_\nu)_+$ and $\mathsf g^\circ(\omega)=\sum_\nu(-h+o_\nu)_+$. Since $h\ge0$, at most one
of the two terms of $\nu$ is positive, and their sum is $(|o_\nu|-h)_+$. Note that $|o_\nu|\le\frac n2$, because $0\le n_\nu\le n$.

Let $n=2n'+1$. Then $h$ takes the values $\frac12,\frac32,\dots,n'-\frac12$, and $|o_\nu|$ is a half-integer. So the sum over
$\omega$ is $\sum_\nu\frac12\big(|o_\nu|-\frac12\big)\big(|o_\nu|+\frac12\big)=\mathcal V$.

Let $n=2n'$. Then the $o_\nu$ are integers. For $\omega=n'$ we have $h=0$, $\mathsf g(n')=\sum_\nu(-o_\nu)_+$ and
$\mathsf g^\circ(n')=\sum_\nu(o_\nu)_+$. They are equal, because $\sum_\nu o_\nu=0$ by \eqref{eq:lists}. So
$\mathsf g^\circ(n')=\frac12\sum_\nu|o_\nu|$. For $\omega\le n'-1$, $h$ takes the values $1,\dots,n'-1$. The sum is
$\sum_\nu\big(\frac12|o_\nu|+\sum_{h\ge1}(|o_\nu|-h)_+\big)=\sum_\nu\frac12o_\nu^2=\mathcal V$.
\end{proof}

\begin{proposition}[Reduction, first kind]\label{prop:redfirst}% uses lem:target lem:count lem:diag lem:eval lem:lists lem:square lem:cost
Let $\ep=0$ or let $n$ be odd. Then
\begin{equation}\label{eq:redfirst}
w-H\ \ge\ X-\Big(\sigma_*+\sum_{\ell\ge1}\sigma_\ell\Big)+(X_C-\mathcal V)\ \ge\
X-\Big(\sigma_*+\sum_{\ell\ge1}\sigma_\ell\Big).
\end{equation}
\end{proposition}
\begin{proof}
By Lemmas~\ref{lem:target} and~\ref{lem:count} it is enough to show
\begin{equation}\label{eq:topay}
\dim\mathcal A(0,\ceil{n/2})+\dim\mathcal B(0,\floor{n/2})\ \le\
[n\text{ odd}]\,\ep b^2+\sigma_*+\sum_{\ell\ge1}\sigma_\ell+\mathcal V .
\end{equation}
The last inequality in \eqref{eq:redfirst} is \eqref{eq:variance}. By \eqref{eq:diag}
a step $(\ell,\omega)\to(\ell+1,\omega)$, $1\le\omega\le n-1$, costs $\mathsf g(\omega)+\mathsf g^\circ(\omega)$,
and by Lemma~\ref{lem:eval} a step $(\ell,\omega)\to(\ell,\omega-1)$ costs $\sigma_\ell$. We stop at a state
with $\omega=0$ or $\ell>\min(a,b)$, where $\mathsf d(\ell,\omega)=0$. All costs are nonnegative, so costs that
are not needed may be added.

\emph{Odd $n=2n'+1$.} By Lemma~\ref{lem:eval} at $\omega=n'+1\le n$ the left side of \eqref{eq:topay} is at most
$\sigma_0^A+\mathsf d(0,n')=\ep b^2+\sigma_*+\mathsf d(0,n')$. If $n'=0$, then $\mathsf d(0,0)=0$ and we are done,
as $\mathcal V\ge0$. If $n'\ge1$, take the steps in the order
$(0,n')\to(1,n')\to(1,n'-1)\to(2,n'-1)\to\dots$. The steps of the second type are at $\omega=n',n'-1,\dots,1$, the
steps of the first type are at $\ell=1,2,\dots$. So by Lemma~\ref{lem:cost}
\[
\mathsf d(0,n')\le\sum_{\ell\ge1}\sigma_\ell+\sum_{\omega=1}^{n'}\big(\mathsf g(\omega)+\mathsf g^\circ(\omega)\big)
=\sum_{\ell\ge1}\sigma_\ell+\mathcal V .
\]
This is \eqref{eq:topay}.

\emph{Even $n=2n'$, $\ep=0$.} The left side of \eqref{eq:topay} is $\mathsf d(0,n')$, and
$\sigma_*=\frac12\sigma_0$ by Lemma~\ref{lem:square}. If the first step is of the first type and the types
alternate, the steps of the first type are at $\ell=0,1,2,\dots$ and those of the second type at
$\omega=n'-1,n'-2,\dots,1$. If the first step is of the second type, those steps are at $\omega=n',n'-1,\dots,1$
and the steps of the first type at $\ell=1,2,\dots$. So
\[
\mathsf d(0,n')\le\sum_{\ell\ge0}\sigma_\ell+\sum_{\omega=1}^{n'-1}(\mathsf g(\omega)+\mathsf g^\circ(\omega)),
\qquad
\mathsf d(0,n')\le\sum_{\ell\ge1}\sigma_\ell+\sum_{\omega=1}^{n'}(\mathsf g(\omega)+\mathsf g^\circ(\omega)).
\]
Take the mean. By Lemma~\ref{lem:cost} $\frac12\big(\mathsf g(n')+\mathsf g^\circ(n')\big)=\mathsf g^\circ(n')$, and the mean of the
two sums over $\omega$ is $\mathcal V$. So $\mathsf d(0,n')\le\frac12\sigma_0+\sum_{\ell\ge1}\sigma_\ell+\mathcal V$. This is
\eqref{eq:topay}.
\end{proof}

\begin{proposition}[Reduction, pairs]\label{prop:redpairs}% uses lem:target lem:count lem:diag lem:evalpairs lem:lists lem:cost
Let $\ep=1$ and let $n$ be even. Then
\begin{equation}\label{eq:redpairs}
w-H\ \ge\ X-\sum_{\ell=0}^{n/2-1}\pi_\ell+(X_C-\mathcal V)\ \ge\ X-\sum_{0\le\ell<\min(a,b)}\pi_\ell .
\end{equation}
In particular $w\ge H$ if $a=0$ or $b=0$.
\end{proposition}
\begin{proof}
Let $n=2n'$. By Lemmas~\ref{lem:target} and~\ref{lem:count} it is enough to show
$\mathsf d(0,n')\le\sum_{\ell<n'}\pi_\ell+\mathcal V$. For $\omega=n',n'-1,\dots,1$ and $\ell=n'-\omega$ use the first
inequality of \eqref{eq:diag} at $(\ell,\omega)$, then Lemma~\ref{lem:evalpairs} at $(\ell,\omega)$, and then,
if $\omega\ge2$, the second inequality of \eqref{eq:diag} at $(\ell,\omega-1)$. All these $\omega$ are at most
$n'\le n-1$. We get
\[
\mathsf d(\ell,\omega)\le\mathsf g^\circ(\omega)+\pi_\ell+\dim\mathcal D(\ell,\omega-1),\qquad
\dim\mathcal D(\ell,\omega-1)\le\mathsf g(\omega-1)+\mathsf d(\ell+1,\omega-1),
\]
and $\mathcal D(n'-1,0)=0$ at the end. So
\[
\mathsf d(0,n')\le\sum_{\ell=0}^{n'-1}\pi_\ell+\sum_{\omega=1}^{n'}\mathsf g^\circ(\omega)
+\sum_{\omega=1}^{n'-1}\mathsf g(\omega).
\]
By Lemma~\ref{lem:cost} the two sums over $\omega$ are together $\mathcal V$. The last inequality in \eqref{eq:redpairs} is \eqref{eq:variance},
$\pi_\ell\ge0$, and $\pi_\ell=0$ for $\ell\ge\min(a,b)$ (Lemma~\ref{lem:evalpairs}).

If $a=0$, then all grid edges have the common end in $A$, so $X=0$, and no $\pi_\ell$ occurs. The case $b=0$ is
the exchange.
\end{proof}

\subsection{Two odd parts: from pairs to spaces on one grid}\label{sec:pairs}

In this subsection $\ep=1$ and $a,b\ge1$, so $|A|=2a+1$, $|B|=2b+1$, $k=a+b+1$. The numbers $\pi_\ell$ in
Proposition~\ref{prop:redpairs} still contain all vertices $c$ and the condition of equal diagonals. We compare
them with two spaces that have the form of Definition~\ref{def:first} but other widths.

\begin{definition}[Spaces of the second kind]\label{def:second}% uses def:first
Let $\ep=1$, $a,b\ge1$ and $\ell\ge1$. Let $\TA_\ell$ be the space of the polynomials $f(x,y,\lambda)$ of widths
$(a+1-\ell,\,b+1-\ell,\,k)$ with $f(x_p,y,\lambda_p)=0$ for $p\in A$ and with $\mathfrak b(f,\varphi)=0$ for all
$\varphi(x,y,\lambda)$ of widths $(a+\ell,\,b+\ell,\,k)$ with $\varphi(x,y_q,\lambda_q)=0$ for $q\in B$. The space
$\TB_\ell$ has the same widths for $f$ and for $\varphi$, but $f(x,y_q,\lambda_q)=0$ for $q\in B$ and
$\varphi(x_p,y,\lambda_p)=0$ for $p\in A$. Put $\tilde\sigma^A_\ell=\dim\TA_\ell$ and
$\tilde\sigma^B_\ell=\dim\TB_\ell$. These numbers are zero for $\ell>\min(a,b)$.
\end{definition}

For an odd grid and $\ell\ge1$ we have $\SA_\ell\subseteq\TA_\ell$ and $\SB_\ell\subseteq\TB_\ell$: a member of $\SA_\ell$ has a smaller width in $y$ and is tested against more
polynomials. We do not use this.

\begin{lemma}[Comparison]\label{lem:compare}% uses def:pairs def:second lem:special lem:interp lem:roots
Let $\ep=1$, $a,b\ge1$ and $1\le\ell\le\min(a,b)$. Then
$\pi_{\ell-1}\le\tilde\sigma^A_\ell+\tilde\sigma^B_\ell$.
\end{lemma}

\noindent\emph{Idea.} The argument of Lemma~\ref{lem:eval} does not apply to the pairs directly: in $\mathcal D_{\ell-1}(c)$ the
polynomial $f_A$ has the width $a+2-\ell$ in $x$, so the sums in that argument are free only for tests of width $a+\ell-1$ in $x$. This is
one less than in Definition~\ref{def:second}. We write the conditions on a pair in $\sum_c\mathcal D_{\ell-1}(c)$ as a linear system without
$c$. The dimension of the solution space is the same for all independent nodes. We move the nodes $y_q$ to infinity
with a parameter $\tau^{-2}$. In the limit the equation of the diagonals separates into two conditions: $f_A$ loses its highest power of $x$, and $f_B$ is
divisible by $y$. The system falls apart into the two systems of Definition~\ref{def:second}.

\begin{proof}
Put $a_1=a+1-\ell\ge1$, $b_1=b+1-\ell\ge1$. In $\mathcal D_{\ell-1}(c)$ the widths are $(a_1+1,b_1,k)$ for $f_A$ and
$(a_1,b_1+1,k)$ for $f_B$. Let $\mathcal U$ be the dual space of the space of the polynomials in $\lambda$ of width
$k$, let $\ev_r\in\mathcal U$ be the evaluation at $\lambda_r$, and $\mathcal U_r=\mathcal U/\LL\ev_r$. We write
$\kappa_{pqr}=\ro(pq,r0)$ for all $r\in T$, also for $r=p,q$.

\step{(i) The line system.} Let $\mathcal Y$ be the space of all six-tuples
$(f_A,f_B,\mathsf r^A,\mathsf c^A,\mathsf r^B,\mathsf c^B)$, where $f_A,f_B$ have the widths above and satisfy
conditions 1 and 3 of Definition~\ref{def:pairs}, and where the other entries are families of polynomials
\[
\begin{aligned}
\mathsf r^A_p(y)&\in\mathcal U[y]\ \text{of width }b_1,&\qquad\mathsf c^A_q(x)&\in\mathcal U_q[x]\ \text{of width }a_1+1,\\
\mathsf r^B_p(y)&\in\mathcal U_p[y]\ \text{of width }b_1+1,&\mathsf c^B_q(x)&\in\mathcal U[x]\ \text{of width }a_1,
\end{aligned}
\]
for $p\in A$, $q\in B$, with
\begin{align}
\mathsf r^A_p(y_q)+\mathsf c^A_q(x_p)&=\sum_{r\in T}\gamma_r\kappa_{pqr}f_A(x_p,y_q,\lambda_r)\ev_r
\quad\text{in }\mathcal U_q,\label{eq:lineA}\\
\mathsf r^B_p(y_q)+\mathsf c^B_q(x_p)&=\sum_{r\in T}\gamma_r\kappa_{pqr}f_B(x_p,y_q,\lambda_r)\ev_r
\quad\text{in }\mathcal U_p,\label{eq:lineB}\\
\mathsf r^A_p(x_p)=\mathsf r^B_p(x_p)\ \text{in }\mathcal U_p,&\qquad
\mathsf c^A_q(y_q)=\mathsf c^B_q(y_q)\ \text{in }\mathcal U_q .\label{eq:lineD}
\end{align}

\emph{Each member of $\sum_c\mathcal D_{\ell-1}(c)$ occurs as $(f_A,f_B)$.} By linearity take one $c$. Fix
$r_1\in T$. The chains $pq+p0+q0$ and $rc+r0+r_1c+r_10$ are cycles. So
\[
\ro(pq,rc)+\ro(pq,r0)=\kappa_p(r)+\kappa_q(r)+\kappa_{pq},\qquad\kappa_{r'}(r)=\ro(r'0,rc+r0),
\]
where $\kappa_{pq}$ does not depend on $r$. Put
\[
\mathsf r^A_p(y)=\sum_r\gamma_r\kappa_p(r)f_A(x_p,y,\lambda_r)\ev_r,\qquad
\mathsf c^A_q(x)=\sum_r\gamma_r\kappa_q(r)f_A(x,y_q,\lambda_r)\ev_r\ \text{ in }\mathcal U_q,
\]
and define $\mathsf r^B_p$ (in $\mathcal U_p$) and $\mathsf c^B_q$ by the same formulas with $f_B$. The difference of
the two sides of \eqref{eq:lineA} is
$\sum_r\gamma_r[\ro(pq,rc)+\kappa_{pq}]f_A(x_p,y_q,\lambda_r)\ev_r$. The part with $\kappa_{pq}$ is zero, because on
each $\lambda^h$, $h<k$, it is a free moment of degree at most $2k-2$. In the other part the terms $r\ne p,q$ are zero
by condition 2, the term $r=p$ by condition 1, and the term $r=q$ is zero in $\mathcal U_q$. In the same way
\eqref{eq:lineB} holds. \eqref{eq:lineD} holds because $f_A(x_p,x_p,\lambda)=f_B(x_p,x_p,\lambda)$ and
$f_A(y_q,y_q,\lambda)=f_B(y_q,y_q,\lambda)$.

\emph{The part of $\mathcal Y$ with $f_A=f_B=0$ has a dimension at least $2a_1b_1k$.} Let $F_A(x,y)$, $F_B(x,y)$ be
polynomials with coefficients in $\mathcal U$, of widths $(a_1+1,b_1)$ and $(a_1,b_1+1)$, with $F_A(x,x)=F_B(x,x)$.
Then $f_A=f_B=0$ and the restrictions $F_A(x_p,y)$, $F_A(x,y_q)$, $F_B(x_p,y)$, $F_B(x,y_q)$, taken in $\mathcal U_q$
and $\mathcal U_p$ where it is necessary, give a member of $\mathcal Y$. The $F_A(x_p,y)$ determine $F_A$ and the
$F_B(x,y_q)$ determine $F_B$, because $|A|\ge a_1+1$ and $|B|\ge b_1+1$. The polynomial $F_A(x,x)+F_B(x,x)$ takes all
values of width $a_1+b_1$. So the dimension of the space of these pairs is
$k[(a_1+1)b_1+a_1(b_1+1)-(a_1+b_1)]=2a_1b_1k$. Hence
\begin{equation}\label{eq:lineLow}
\dim\mathcal Y\ \ge\ \pi_{\ell-1}+2a_1b_1k .
\end{equation}

\step{(ii) Other nodes.} The dimension of $\mathcal Y$ is the same for all independent nodes. Let $\tau$ be a new
variable, and use $\mathcal Y$ at the nodes $x_p$, $\tau^{-2}y_q$, $\lambda_r$. Change the unknowns: write
\[
f_A(x,\tau^2y,\lambda),\quad\mathsf r^A_p(\tau^2y),\quad\tau^{-1}f_B(x,\tau^2y,\lambda),\quad
\tau^{-1}\mathsf r^B_p(\tau^2y),\quad\tau^{-1}\mathsf c^B_q(x)
\]
in place of $f_A(x,y,\lambda)$, $\mathsf r^A_p(y)$, $f_B(x,y,\lambda)$, $\mathsf r^B_p(y)$, $\mathsf c^B_q(x)$. In
the new unknowns condition 1 and \eqref{eq:lineA}, \eqref{eq:lineB} are the same equations at the nodes
$x_p,y_q,\lambda_r$, because the grid weights do not occur and each of \eqref{eq:lineA}, \eqref{eq:lineB} is
homogeneous. The other equations become
\begin{align}
\tau f_A(x,\tau^2x,\lambda)&=f_B(x,\tau^2x,\lambda),\label{eq:limdiag}\\
\tau\,\mathsf r^A_p(\tau^2x_p)=\mathsf r^B_p(\tau^2x_p)\ \text{in }\mathcal U_p,&\qquad
\tau\,\mathsf c^A_q(\tau^{-2}y_q)=\mathsf c^B_q(\tau^{-2}y_q)\ \text{in }\mathcal U_q .\label{eq:limline}
\end{align}

\step{(iii) The limit.} Divide each scalar equation by the highest possible power of $\tau$ and put $\tau=0$. By
the argument of Lemma~\ref{lem:special} the rank does not rise. So the dimension of the solution space
$\mathcal Y_0$ of the limit equations is at least $\dim\mathcal Y$.
\begin{itemize}
\item \eqref{eq:limdiag} at $x^g$, $0\le g\le a_1+b_1-1$, is
\[
\sum_{h}\tau^{2h+1}[x^{g-h}y^h]f_A=\sum_h\tau^{2h}[x^{g-h}y^h]f_B .
\]
On the left $h\ge\max(0,g-a_1)$, on the right $h\ge\max(0,g-a_1+1)$. For $g\le a_1-1$ the lowest power is $\tau^0$
with the coefficient $[x^gy^0]f_B$. For $g\ge a_1$ it is $\tau^{2(g-a_1)+1}$ with the coefficient
$[x^{a_1}y^{g-a_1}]f_A$. So the limit equations say that $f_A$ has no monomial with $x^{a_1}$ and that $f_B$ has no
monomial with $y^0$.
\item The first equation in \eqref{eq:limline} becomes $\mathsf r^B_p(0)=0$ in $\mathcal U_p$.
\item Multiply the second one by $\tau^{2a_1-1}$. On the left we get $y_q^{a_1}[x^{a_1}]\mathsf c^A_q$ plus terms with
$\tau^2$ or higher powers. On the right the degree of $\mathsf c^B_q$ is at most $a_1-1$, so all terms have a power of
$\tau$ at least one. The limit equation is $[x^{a_1}]\mathsf c^A_q=0$ in $\mathcal U_q$.
\end{itemize}
So in $\mathcal Y_0$ the polynomial $f_A$ has the widths $(a_1,b_1,k)$, $\mathsf c_q^A$ has the width $a_1$, and we can
write $f_B=yf'_B$, $\mathsf r^B_p=y\,\mathsf r'_p$, where $f'_B$ has the widths $(a_1,b_1,k)$ and
$\mathsf r'_p\in\mathcal U_p[y]$ has the width $b_1$. Put $\mathsf c'_q=y_q^{-1}\mathsf c^B_q$. Since $y_q\ne0$,
\eqref{eq:lineB} is
\begin{equation}\label{eq:lineB2}
\mathsf r'_p(y_q)+\mathsf c'_q(x_p)=\sum_r\gamma_r\kappa_{pqr}f'_B(x_p,y_q,\lambda_r)\ev_r
\quad\text{in }\mathcal U_p ,
\end{equation}
and $f'_B(x,y_q,\lambda_q)=0$ for $q\in B$. No equation connects $(f_A,\mathsf r^A,\mathsf c^A)$ with
$(f'_B,\mathsf r',\mathsf c')$.

\step{(iv) $f_A\in\TA_\ell$ and $f'_B\in\TB_\ell$.} Let $\varphi$ have the widths $(a+\ell,b+\ell,k)$ and
$\varphi(x,y_q,\lambda_q)=0$ for $q\in B$. Apply \eqref{eq:lineA} to $\varphi(x_p,y_q,\cdot)$. This is possible,
because $\ev_q$ is zero on it. Multiply by $\alpha_p\beta_q$ and sum. The right side is $\mathfrak b(f_A,\varphi)$. In
the terms with $\mathsf r^A_p(y_q)$ the sum over $q$ is free: the degree in $y_q$ is at most
$(b_1-1)+(b+\ell-1)=2b-1$. In the terms with $\mathsf c_q^A(x_p)$ (take any representative in $\mathcal U[x]$ of width
$a_1$) the sum over $p$ is free: the degree in $x_p$ is at most $(a_1-1)+(a+\ell-1)=2a-1$. So
$\mathfrak b(f_A,\varphi)=0$. The same computation with \eqref{eq:lineB2} and tests with
$\varphi(x_p,y,\lambda_p)=0$ shows $f_B'\in\TB_\ell$.

\step{(v) The part of $\mathcal Y_0$ with $f_A=f_B=0$ has a dimension at most $2a_1b_1k$.} Let $f_A=0$, so
$\mathsf r^A_p(y_q)=\mathsf c^A_q(x_p)$ in $\mathcal U_q$. For $0\le g\le2a-a_1$ let
$\mu(y)=\sum_p\alpha_px_p^g\mathsf r^A_p(y)\in\mathcal U[y]$, of width $b_1\le b$. Its value at $y_q$ is
$\sum_p\alpha_px_p^g\mathsf c_q^A(x_p)=0$ in $\mathcal U_q$, since the degree is at most $2a-1$. So
$\mu(y_q)(\lambda^h)=\lambda_q^h\,\mu(y_q)(1)$, and $\mu=0$ by Lemma~\ref{lem:roots}. By
Lemma~\ref{lem:interp} there is a polynomial $F(x,y)$ with coefficients in $\mathcal U$, of widths $(a_1,b_1)$, with
$\mathsf r^A_p=F(x_p,y)$. Then $\mathsf c_q^A(x)$ and $F(x,y_q)$, taken in $\mathcal U_q$, agree at $2a+1$ nodes and
have the width $a_1$, so they are equal. So the triples $(0,\mathsf r^A,\mathsf c^A)$ form a space of dimension at most
$a_1b_1k$. For $(0,\mathsf r',\mathsf c')$ exchange $A$ and $B$. Here $\mathsf c'_q$ has values in $\mathcal U$ and the
width $a_1\le a$, and Lemma~\ref{lem:roots} is used for $A$.

By (iii), (iv), (v)
$\dim\mathcal Y\le\dim\mathcal Y_0\le\tilde\sigma^A_\ell+\tilde\sigma_\ell^B+2a_1b_1k$. With \eqref{eq:lineLow} this
proves the lemma.
\end{proof}
\section{One grid with one more vertex}\label{sec:grid}

\subsection{The two inequalities and the proof of Theorem \ref{thm:main}}\label{sec:grid1}

From here on to the end of Section~\ref{sec:odd} we fix a grid and use only the following data.

\begin{definition}[Setting of the grid]\label{def:grid}% uses def:gridnot def:setting def:table def:nodes
$A,B$ are disjoint sets with $|A|\equiv|B|\pmod2$ and $a,b\ge1$, in the notation of Definition~\ref{def:gridnot}. So
$|A|=a+\ah$, $|B|=b+\bh$, $\ep=\ah-a=\bh-b\in\{0,1\}$ and $k=a+\bh=\ah+b$. $\ro$ is a table with \BOne{} on the complete tripartite
graph $K_{A,B,\{0\}}$. The number of its crossings of two grid edges is $N_{AB}=z(|A|)z(|B|)+X$, where
$z(|A|)z(|B|)=a(\ah-1)b(\bh-1)$. The grid nodes $x_p,y_q$ with the weights $\alpha_p,\beta_q$ and the grid field $\K=\F_2(x_p,y_q)$ are
those of Definition~\ref{def:gridnot}. The nodes $\lambda_r$, $r\in T=A\sqcup B$, with the weights $\gamma_r$ are those of
Definition~\ref{def:nodes}, and the numbers $\sigma_*,\sigma_\ell$, $\tilde\sigma^A_\ell,\tilde\sigma^B_\ell$ are those
of Definitions~\ref{def:first} and~\ref{def:second}.
\end{definition}

\begin{theorem}[First inequality on one grid]\label{thm:first}% uses def:grid prop:W1 prop:inj thm:count
For every even or odd grid and every table as in Definition~\ref{def:grid},
\[
\sigma_*+\sum_{\ell=1}^{\min(a,b)}\sigma_\ell\ \le\ X .
\]
\end{theorem}

\begin{theorem}[Second inequality on one grid]\label{thm:second}% uses def:grid prop:W2 prop:inj thm:count
For every odd grid and every table as in Definition~\ref{def:grid},
\[
\sum_{\ell=1}^{\min(a,b)}\big(\tilde\sigma^A_\ell+\tilde\sigma^B_\ell\big)\ \le\ X .
\]
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorems~\ref{thm:first} and~\ref{thm:second}]
Let $l,m,n\ge1$ be given and let $\ro$ be a table with \BOne{} on $K_{l,m,n}$. $H$ is symmetric in its three
arguments. If at least two of the sizes are even, let $A$ and $B$ be two even parts. If exactly two sizes are odd, let $A$
and $B$ be the two odd parts. If all sizes are odd, let $A$ and $B$ be two parts such that the third part is not larger than
$A$ and not larger than $B$. In each case $C$ is the third part and $n=|C|$. So $|A|\equiv|B|\pmod2$.

If two of the three sizes are one, then $H=0$, because $z(1)=0$ and $\floor{\frac{1\cdot1}2}=0$, and the bound is trivial. In all other cases
$|A|+|B|\ge4$ by the choice of $A$ and $B$, and the setting of Section~\ref{sec:count} applies.
\begin{itemize}
\item \emph{$\ep=0$.} Then $a,b\ge1$, and Proposition~\ref{prop:redfirst} and Theorem~\ref{thm:first} give $w\ge H$.
\item \emph{$\ep=1$ and $n$ odd.} Then $|A|,|B|\ge3$, so $a,b\ge1$, and again Proposition~\ref{prop:redfirst} and
Theorem~\ref{thm:first} give $w\ge H$.
\item \emph{$\ep=1$ and $n$ even.} If $a=0$ or $b=0$, then $w\ge H$ by Proposition~\ref{prop:redpairs}. If
$a,b\ge1$, then Proposition~\ref{prop:redpairs}, Lemma~\ref{lem:compare} and Theorem~\ref{thm:second} give
\[
w-H\ \ge\ X-\sum_{0\le\ell<\min(a,b)}\pi_\ell\ \ge\ X-\sum_{\ell=1}^{\min(a,b)}
\big(\tilde\sigma^A_\ell+\tilde\sigma^B_\ell\big)\ \ge\ 0 .
\]
\end{itemize}
So each table with \BOne{} on $K_{l,m,n}$ has at least $H(l,m,n)$ crossings. By Lemma~\ref{lem:table} every drawing
of $K_{l,m,n}$, good or not, has at least $H$ pairs of disjoint edges that cross an odd number of times. Each of these pairs gives at
least one crossing. So $\crnum(K_{l,m,n})\ge H$, and by Proposition~\ref{prop:upper} equality holds.
\end{proof}

\emph{Equality.} For every size of the grid there is a table in which both sides are equal, namely zero. Take the drawing of Proposition~\ref{prop:upper} with parts of the sizes $|A|$, $|B|$
and $n=1$. It has $w=H$ crossings, and Proposition~\ref{prop:redfirst} and Theorem~\ref{thm:first} give
$0\ge X-(\sigma_*+\sum_{\ell\ge1}\sigma_\ell)\ge0$; here $X=0$. For Theorem~\ref{thm:second} take $n=2$ and the last display of the proof.

It remains to prove Theorems~\ref{thm:first} and~\ref{thm:second}.

\medskip
\noindent\textbf{Idea.} The proof follows the model case of Section~\ref{sec:model}. A polynomial
$D(x,y;s,t)$ has a value at each ordered pair of crossing grid edges. So the $N_{AB}$ crossings of the grid give $2N_{AB}$ values. In place
of the space $\cen$ of the model case we construct a larger space $W$ of such polynomials with the same two properties. First, the
vectors of values are pairwise orthogonal for the form of Lemma~\ref{lem:valform}. So they span a space of dimension at most
$N_{AB}$. Second, a polynomial in $W$ whose values are all zero is
zero. So $\dim W\le N_{AB}$. The space $W$ contains the $z(|A|)z(|B|)$ dimensions of the polynomials of small degree, and one dimension for
each unit on the left side of the inequality. The new tool of this section is the functional $\M$. It contains the bits of a grid edge
against an edge at the vertex $0$, and the mask rule (Lemma~\ref{lem:mask}) expresses the functional $\Xf$ of Section~\ref{sec:slots} by it.

\subsection{The functional \texorpdfstring{$\M$}{M} and the mask rule}

We use the slots, the exchanges and the functional $\Xf$ of Section~\ref{sec:slots}. As there, in sums over $p,p'\in A$, $q,q'\in B$ we
put $(x,y;s,t)=(x_p,y_q;x_{p'},y_{q'})$.

\begin{definition}[The functional $\M$ and the free target]\label{def:functionals}% uses def:grid def:slots def:O
For a polynomial $P(x,y;s,t)$ let
\[
\M(P)=\sum_{p,q,p',q'}\alpha_p\beta_q\alpha_{p'}\beta_{q'}\,[\ms+\mt]\,P,\qquad
\ms=\ro(pq,p'0),\quad\mt=\ro(pq,q'0),
\]
over all labels, also with $p=p'$ or $q=q'$. The two parts of $\M(P)$ are called the $\ms$ part and the $\mt$ part.

A polynomial $P$ \emph{has free target} if $s\le|A|-2$ and $t\le|B|-2$ in $P$. We also say that the target of $P$ is free. One of the two parts of $\M(P)$
\emph{is free} if it is zero because of the corresponding one of these two bounds: the $\ms$ part for $t\le|B|-2$ and the $\mt$ part for $s\le|A|-2$.
\end{definition}

The mask $\ms$ does not depend on $q'$, and $\mt$ does not depend on $p'$. So Lemma~\ref{lem:moments} gives the following
rule, which we use all the time.

\begin{lemma}[Free target]\label{lem:free}% uses def:functionals lem:moments
The $\ms$ part of $\M(P)$ is zero if $t\le|B|-2$ in $P$. The $\mt$ part of $\M(P)$ is zero if $s\le|A|-2$ in $P$. So
$\M(P)=0$ if $P$ has free target. If $t\le|B|-1$, then the $\ms$ part is
\[
\sum_{p,q,p'}\alpha_p\beta_q\alpha_{p'}\,\ro(pq,p'0)\,\big([t^{|B|-1}]P\big)(x_p,y_q,x_{p'}),
\]
and if $s\le|A|-1$, then the $\mt$ part is
$\sum_{p,q,q'}\alpha_p\beta_q\beta_{q'}\,\ro(pq,q'0)\,\big([s^{|A|-1}]P\big)(x_p,y_q,y_{q'})$.
\end{lemma}

The exchange of the axes maps $\M$ to $\M$, for the table with exchanged names.

\begin{lemma}[Mask rule]\label{lem:mask}% uses def:functionals lem:moments def:table
Let $\xi$ divide $P$ and let the four sums of $P$ satisfy
\begin{equation}\label{eq:maskbounds}
x+s\le2|A|-3,\qquad y+t\le2|B|-3,\qquad x+t\le2k-3,\qquad y+s\le2k-3 .
\end{equation}
Then $\Xf(P)=\M(P)+\M(P^*)$.
\end{lemma}
\begin{proof}
The chains $pq+p0+q0$ and $p'q'+p'0+q'0$ are cycles. So
\[
\ro(pq,p'q')=\ro(pq,p'0+q'0)+\ro(p0+q0,p'q')+\ro(p0+q0,p'0+q'0).
\]
The first term gives $\M(P)$. The last term is a sum of four bits. Each bit depends on one label of each slot, so two sums are
independent of it: for $\ro(p0,p'0)$ the sums over $q,q'$, for $\ro(q0,q'0)$ over $p,p'$, for $\ro(p0,q'0)$ over $q,p'$, and
for $\ro(q0,p'0)$ over $p,q'$. By the bounds for $y+t$, $x+s$, $y+s$, $x+t$ one of the two sums is free. (For the pair $q,p'$:
if both exponents are not free, then $y\ge|B|-1$ and $s\ge|A|-1$, so $y+s\ge2k-2$.) In the second term
$\ro(p0,p'q')+\ro(p'q',p0)=[p=p']$ and $\ro(q0,p'q')+\ro(p'q',q0)=[q=q']$. With the reversed bits $\ro(p'q',p0+q0)$ we get
$\M(P^*)$. The bit $[p=p']$ gives zero because $\xi$ divides $P$. The bit $[q=q']$ gives zero because then the sums over $p$ and
$p'$ have no other dependence and $x+s\le2|A|-3$, see \eqref{eq:twofree}.
\end{proof}

\subsection{Three lemmas on squares}

Recall $\Delta_{g,g'}=x^gs^{g'}+x^{g'}s^g$ from \eqref{eq:Delta}.

\begin{lemma}[Square roots]\label{lem:sqrt}% uses lem:root def:functionals def:crossings
Let $P_1,P_2$ be polynomials in $(x,y;s,t)$ with coefficients in the grid field $\K$, and let $0\le g\le a$,
$0\le g'\le\ah-1$, $0\le h\le b$, $0\le h'\le\bh-1$.
\begin{enumerate}
\item Let $K(x,s,y)$ be a polynomial over $\K$ with
$\sum_q\beta_q^2y_q\T_q\big(sK(x,s,y_q)^2\big)=\M(\xi y\,P_1^2)+\M(\xi t\,P_2^2)$. Then
\[
\ang K{x^{g'}s^{g}y^{h+h'}}=\M\big(\Delta_{g,g'}(y^ht^{h'}P_1+y^{h'}t^hP_2)\big).
\]
\item Let $\phi_{pq}\in\K$ with
$\sum_{p,q}\alpha_p^2\beta_q^2x_py_q\phi_{pq}^2=\M(\xi y\,P_1^2)+\M(\xi t\,P_2^2)$. Then
\[
\sum_{p,q}\alpha_p^2\beta_q^2x_p^{g+g'}y_q^{h+h'}\phi_{pq}=\M\big(\Delta_{g,g'}(y^ht^{h'}P_1+y^{h'}t^hP_2)\big).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Apply the operator $\mathfrak D$ of Lemma~\ref{lem:root} to both sides. Bits are constants, and all values of $P_1,P_2,K$ at the nodes
are in $\K$. By \eqref{eq:root} and its other cases the factor $\xi$ becomes the square of $\Delta_{g,g'}$, $y$ becomes
$(y^ht^{h'})^2$, and $t$ becomes $(y^{h'}t^h)^2$, also in the terms with $p=p'$ or $q=q'$. So the right side becomes the square of
$\M\big(\Delta_{g,g'}(y^ht^{h'}P_1+y^{h'}t^hP_2)\big)$. The left side of the first part is a sum of terms
$\alpha_p\alpha_{p'}\beta_q^2\,x_{p'}y_q\,K(x_p,x_{p'},y_q)^2$. This is the case $q=q'$, and the result is the square of
$\ang K{x^{g'}s^gy^{h+h'}}$. On the left side of the second part also $p=p'$. The square map is additive and injective.
\end{proof}

\begin{lemma}[Square of a symmetric zero]\label{lem:sympair}% uses lem:mask lem:compl def:crossings def:slots
Let $J=G+G^*$ be alternating and zero at all ordered crossings. Let $x+s\le|A|-2$ in $G$ and in $J$, and let the four sums of
$\xi yJG$ satisfy \eqref{eq:maskbounds}. Then
\begin{equation}\label{eq:sympair}
\sum_q\beta_q^2y_q\T_q\big(s\,\overline J(x,s,y_q)^2\big)=\M(\xi y\,JG)+\M(\xi t\,JG^*).
\end{equation}
\end{lemma}
\begin{proof}
On $t=y$ we have $J=G+G\fl$, so $sJ+\xi G=xG+sG\fl$, and $J(sJ+\xi G)=f+f\fl$ with $f=xJG$. Here $x+s\le2|A|-3$, and $f=0$ at
$x=s$, because $J$ is alternating. By \eqref{eq:compl} $\T_q(s\overline J^2)=\T_q(\xi\overline{JG})$ at $y=y_q$. By
\eqref{eq:column} the left side of \eqref{eq:sympair} is $\Xf(\xi yJG)$. Use Lemma~\ref{lem:mask}.
\end{proof}

\begin{lemma}[Diagonal of a symmetric zero]\label{lem:symdiag}% uses lem:mask lem:compl lem:sqrt def:crossings
Let $J=J^*$ have coefficients in $\K$ and be zero at all ordered crossings. Let $x+s\le|A|-2$ in $J$ and let the four sums of
$\xi yJ^2$ satisfy \eqref{eq:maskbounds}. Put $\phi_{pq}=J(x_p,y_q;x_p,y_q)$. Then
\begin{equation}\label{eq:symdiag}
\sum_{p,q}\alpha_p^2\beta_q^2x_py_q\,\phi_{pq}^2=\M(\xi yJ^2)+\M(\xi tJ^2)=\M(\xi\eta J^2),
\end{equation}
and for $0\le g\le a$, $0\le g'\le\ah-1$, $0\le h\le b$, $0\le h'\le\bh-1$
\begin{equation}\label{eq:symdiag2}
\sum_{p,q}\alpha_p^2\beta_q^2x_p^{g+g'}y_q^{h+h'}\phi_{pq}=\M\big(\Delta_{g,g'}(y^ht^{h'}+y^{h'}t^h)J\big).
\end{equation}
If the right side of \eqref{eq:symdiag2} is zero for all these exponents, and $x\le|A|-1$, $y\le|B|-1$ in $J(x,y;x,y)$, then $J$
is alternating.
\end{lemma}
\begin{proof}
On $t=y$ the polynomial $J^2$ is invariant under $\sharp$, so $\xi\overline J^2=f+f\fl$ with $f=x\overline J^2$ and
$x+s\le2|A|-3$. By \eqref{eq:column} and \eqref{eq:compl} the left side of \eqref{eq:symdiag} is $\Xf(\xi yJ^2)$. Use
Lemma~\ref{lem:mask} and $J=J^*$. \eqref{eq:symdiag2} is the second part of Lemma~\ref{lem:sqrt} with $P_1=P_2=J$. For the last
assertion note that $g+g'$ takes all values $0,\dots,|A|-1$ and $h+h'$ all values $0,\dots,|B|-1$. So all $\phi_{pq}=0$
(Vandermonde), and $J(x,y;x,y)=0$ by its degrees.
\end{proof}

\section{From solutions on one grid to polynomials on pairs of edges}\label{sec:lifts}

\noindent\textbf{Idea.} A member $f(x,y,\lambda)$ of $\SA_\ell$ has a variable $\lambda$ for the nodes of $A$ and of $B$
together. We need polynomials in $(x,y;s,t)$, where $s$ belongs to $A$ and $t$ to $B$. We choose special auxiliary nodes: $\lambda_p$
is a small multiple of $x_p$, and $\lambda_q$ is the inverse of $y_q$. Then $f(x,y,\tau s)$ and $f(x,y,1/t)$ see the two halves of the
coefficients of $f$. One polynomial $\mathsf N(x,y;s,t)$ combines both. In other words: let $(s,t)$ be the coordinates of the second slot, and take
the curve $\tau st=1$ with the parameter $\lambda$, so $s=\lambda/\tau$ and $t=1/\lambda$. The line $s=x_p$ meets it at
$\lambda=\tau x_p$ and the line $t=y_q$ at $\lambda=1/y_q$. These are the special nodes. The solution $f$ is a function on the
curve, and $\mathsf N$ is a polynomial in $(s,t)$ that extends $t^{\bh-1}f(x,y,1/t)$ from it. By partial fractions the equation $\mathfrak b(f,\varphi)=0$ becomes the equation
$\M\big(\mathsf NE/(1+\tau st)\big)=0$ for suitable $E$ (Lemma~\ref{lem:testid}). In the coordinates $1/s$ and $1/t$ the curve is $(1/s)(1/t)=\tau$. For $\tau\to0$ it becomes the two axes, and this gives the two halves. Its coefficients at the powers of $\tau$ give the tests that we need. All statements of this
section hold for even and odd grids and for both kinds of spaces.

\subsection{Special nodes and regular solutions}

\begin{definition}[Common description of the spaces]\label{def:common}% uses def:first def:second
Let $\Sigma$ be one of the spaces $\SA_\ell$ $(\ell\ge0)$ and $\TA_\ell$ $(\ell\ge1,\ \ep=1)$. Put
\[
\begin{array}{lll}
\Sigma=\SA_\ell:&b_f=b-\ell,&b_\varphi=\bh+\ell;\\
\Sigma=\TA_\ell:&b_f=b+1-\ell,&b_\varphi=b+\ell .
\end{array}
\]
So $b_f+b_\varphi=|B|$ and $b_\varphi\ge\bh$, and $\Sigma$ is the space of the
polynomials $f(x,y,\lambda)$ of widths $(\ah-\ell,\,b_f,\,k)$ with $f(x_p,y,\lambda_p)=0$ for $p\in A$ and $\mathfrak b(f,\varphi)=0$ for
all $\varphi$ of widths $(a+\ell,\,b_\varphi,\,k)$ with $\varphi(x,y_q,\lambda_q)=0$ for $q\in B$.
\end{definition}

\begin{definition}[Special nodes]\label{def:special}% uses def:common def:nodes
Let $\tau$ be a new variable. Put
\begin{equation}\label{eq:special}
\lambda_p=\tau x_p\quad(p\in A),\qquad\lambda_q=1/y_q\quad(q\in B).
\end{equation}
These are $2k$ distinct elements of $\K(\tau)$. Let $\Sigma(\tau)$ be the space over $\K(\tau)$ that is defined like $\Sigma$ with these nodes.
\end{definition}

\begin{lemma}[Weights at the special nodes]\label{lem:spweights}% uses def:special
With $Y=\prod_{q\in B}y_q$ the weights of the list \eqref{eq:special} are
\begin{equation}\label{eq:spweights}
\gamma_p=\frac{Y\tau^{1-|A|}\alpha_p}{\prod_q(1+\tau x_py_q)},\qquad
\gamma_q=\frac{Y\beta_q\,y_q^{2k-2}}{\prod_p(1+\tau x_py_q)} .
\end{equation}
\end{lemma}
\begin{proof}
$\tau x_p+1/y_q=(1+\tau x_py_q)/y_q$ and $1/y_q+1/y_{q'}=(y_q+y_{q'})/(y_qy_{q'})$. So
$\gamma_p^{-1}=\tau^{|A|-1}\alpha_p^{-1}\,Y^{-1}\prod_q(1+\tau x_py_q)$, and
$\gamma_q^{-1}=y_q^{-|A|}\prod_p(1+\tau x_py_q)\cdot\beta_q^{-1}y_q^{-(|B|-1)}\prod_{q'\ne q}y_{q'}^{-1}$. Use
$|A|+|B|-2=2k-2$.
\end{proof}

\begin{lemma}[Dimension at the special nodes]\label{lem:spdim}% uses def:special lem:special
$\dim\Sigma(\tau)\ge\dim\Sigma$.
\end{lemma}
\begin{proof}
The conditions on $f$ are a homogeneous linear system: the zeros of $f$, and one equation for each member $\varphi$ of a basis of the test
space. The conditions $\varphi(x,y_q,\lambda_q)=0$ on the tests are independent at the special nodes. Indeed for each power of $x$ the
monomials $y^{h}\lambda^{h'}$, $h<b_\varphi$, $h'<k$, take at $(y_q,1/y_q)$ the values $y_q^{h-h'}$, and $h-h'$ takes
$k+b_\varphi-1\ge k+\bh-1\ge|B|$ consecutive values, since $k=\ah+b$ and $\ah\ge1$. So a nonzero maximal minor of these conditions stays
nonzero, and the test space has a basis that is defined at the special nodes and is a basis there. Now use Lemma~\ref{lem:special}. A
dimension does not depend on the field in which it is computed, as long as the field contains the coefficients.
\end{proof}

\begin{definition}[Regular solutions]\label{def:regular}% uses def:special lem:regular
For $f=\sum_{h<k}f_h(x,y)\lambda^h$ in $\Sigma(\tau)$ take as coordinates the coefficients of
\[
\nm h:=\tau^{\min(h,a)}f_h\qquad(0\le h<k).
\]
By Lemma~\ref{lem:regular} there is a basis whose coordinates have no pole at $\tau=0$ and whose values at $\tau=0$ are independent over
$\K$. We fix one and call it the \emph{regular basis}. The combinations of its members with coefficients in $\K$ are the \emph{regular
solutions}. For a regular solution the $\nm h$ are power series in $\tau$ with coefficients that are polynomials over $\K$. (The $f_h$ can
have a pole.) If $f\ne0$, then not all $\nm h$ vanish at $\tau=0$. Put
\begin{equation}\label{eq:AB}
\begin{aligned}
\mathsf S(s)&=f(x,y,\tau s)=\sum_{h\le a}\nm hs^h+\sum_{h>a}\tau^{h-a}\nm hs^h,\\
\mathsf T(t)&=\tau^at^{k-1}f(x,y,1/t)=\sum_{h<a}\tau^{a-h}\nm ht^{k-1-h}+\sum_{h\ge a}\nm ht^{k-1-h}.
\end{aligned}
\end{equation}
\end{definition}

The factors $\tau^{\min(h,a)}$ are chosen for this reason: both series are regular at $\tau=0$, and their values there contain the $\nm h$ with $h\le a$ and those with $h\ge a$. Note
$k-1-a=\bh-1$. So at $\tau=0$ we have $s\le a$ in $\mathsf S$ and $t\le\bh-1$ in $\mathsf T$, and $\nm a$ is the coefficient of $s^a$ and
of $t^{\bh-1}$.

The first consequence of the equations is a set of moments of the value of $\mathsf S$ at $\tau=0$. It is used at the level zero
(Lemma~\ref{lem:zero}) and for the tests of the highest tails (Lemmas~\ref{lem:lifttests} and~\ref{lem:shifttests}).

\begin{lemma}[Primary moments]\label{lem:primary}% uses def:common def:regular lem:spweights
Let $f$ be a regular solution in $\Sigma(\tau)$, $\ell\ge0$, and let $\mathsf S_0$ be the value of $\mathsf S$ at $\tau=0$. Then for
$0\le g<a+\ell$, $0\le h<b_\varphi$, $0\le g'<\ah-1$
\begin{equation}\label{eq:primary}
\sum_{p,q,p'}\alpha_p\beta_q\alpha_{p'}\,\ro(pq,p'0)\,\mathsf S_0(x_p,y_q,x_{p'})\,x_p^gy_q^hx_{p'}^{g'}=0 .
\end{equation}
\end{lemma}
\begin{proof}
There are elements $w_{h'g''}\in\K$ ($h'<\bh$, $\ah-1\le g''\le k-1$) with
$\sum w_{h'g''}y_q^{h'-g''}=y_q^{h-g'}$ for all $q\in B$, because $h'-g''$ takes the $|B|$ consecutive values from $-(k-1)$ to $\bh-\ah$. So
$\varphi=x^g\big(y^h\lambda^{g'}+\sum w_{h'g''}y^{h'}\lambda^{g''}\big)$ is a test for $\Sigma(\tau)$: its widths are at most
$(a+\ell,b_\varphi,k)$, and $\varphi(x,y_q,1/y_q)=0$. Multiply the equation $\mathfrak b(f,\varphi)=0$ by $\tau^{|A|-1-g'}/Y$ and put
$\tau=0$. For $r=p'\in A$ the weight $\gamma_{p'}$ has the order $1-|A|$ by \eqref{eq:spweights}, $f(\cdot,\tau x_{p'})=\mathsf S(x_{p'})$
is regular, and $\lambda^{g'}=\tau^{g'}x_{p'}^{g'}$. So the term with $\lambda^{g'}$ has the order zero, and the terms with $g''>g'$ have
positive order. For $r=q'\in B$ the weight has the order zero and $f(\cdot,1/y_{q'})=\tau^{-a}y_{q'}^{1-k}\mathsf T(y_{q'})$. So the order is at
least $|A|-1-g'-a=\ah-1-g'\ge1$. What remains at $\tau=0$ is \eqref{eq:primary}.
\end{proof}

\subsection{The numerator}

In the rest of this section $f$ is a regular solution in $\Sigma(\tau)$ and $\ell\ge1$. We write $[\tau^g]$ for the coefficient of $\tau^g$, and
$\equiv$ for equality modulo $\tau^{\ell+1}$. A lower index $<h$ keeps only the powers of $s$ or of $t$ below $h$, and $\le h$ those up to $h$.

\begin{lemma}[Two divisions]\label{lem:UV}% uses def:regular
\begin{enumerate}
\item $\mathsf S(s)\equiv\xi\,\mathsf U$ with a polynomial $\mathsf U(x,y,s)$, of degree at most $\ell$ in $\tau$, and $x\le\ah-2-\ell$,
$y\le b_f-1$ in $\mathsf U$. At $\tau=0$ also $s\le a-1$ in $\mathsf U$.
\item $\mathsf T(t)=(1+\tau xt)\mathsf V$ with a power series $\mathsf V$ in $\tau$, and $x\le\ah-1-\ell+g$, $y\le b_f-1$ in $[\tau^g]\mathsf V$.
\item $[s^{a-1}]\mathsf U\equiv[t^{\bh-1}]\mathsf V$.
\end{enumerate}
\end{lemma}
\begin{proof}
1. In $[\tau^g]\mathsf S(s)$ we have $s\le a+g$. For $g\le\ell$ the polynomial $[\tau^g]\mathsf S(x)$ in $x$ has a degree at most
$(\ah-\ell-1)+(a+g)\le|A|-1$. It vanishes at $x=x_p$ for all $p$, because $f(x_p,y,\tau x_p)=0$. So it is zero, and $x+s$ divides
$[\tau^g]\mathsf S(s)$. 2. $\mathsf V=\sum_i(\tau xt)^i\mathsf T(t)$. 3. If $\sum_hw_hs^h$ is divisible by $s+x$, the coefficient of $s^{a-1}$ in
the quotient is $\sum_{h\ge a}x^{h-a}w_h$. So $[s^{a-1}]\mathsf U\equiv\sum_{h\ge a}x^{h-a}\tau^{h-a}\nm h$. In $\mathsf T(t)$ the coefficient
of $t^{\bh-1-i}$, $0\le i\le\bh-1$, is $\nm{a+i}$. So $[t^{\bh-1}]\mathsf V=\sum_{i\ge0}(\tau x)^i\nm{a+i}$.
\end{proof}

Put
\begin{equation}\label{eq:Z}
\mathsf Z=t^{\bh-1}\,\mathsf U_{<a}+s^{a-1}\,\mathsf V_{<\bh-1}\qquad(\text{modulo }\tau^{\ell+1}).
\end{equation}

\begin{lemma}[Numerator]\label{lem:numerator}% uses lem:UV lem:interp
There is a power series $\mathsf N(x,y;s,t)$ in $\tau$ with coefficients that are polynomials over $\K$ with $x\le\ah$, $y\le b_f-1$, $s\le a$,
$t\le\bh-1$, such that
\begin{enumerate}
\item $\mathsf N\equiv\xi\,\mathsf Z$. So $x\le\ah-\ell+g$ in $[\tau^g]\mathsf N$ for $g\le\ell$;
\item $\mathsf N(x_p,y;x_p,t)=0$ for all $p\in A$;
\item after each of the substitutions $t=1/(\tau s)$ and $s=1/(\tau t)$ we have $\mathsf N=t^{\bh-1}f(x,y,1/t)$, where $1/t=\tau s$. This is an identity
of Laurent series in $\tau$ whose coefficients are polynomials over $\K$ in $x,y$ and in $s,s^{-1}$ or $t,t^{-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
If $\bh=1$, then $\ep=0$ and $b=1$. So $\Sigma=\SA_\ell$ with $b_f=1-\ell\le0$, and $f=0$. Let $\bh\ge2$. Put
\[
\mathsf N_0=t^{\bh-1}\mathsf S_{\le a}(s)+s^a\,\mathsf T_{<\bh-1}(t)
=\sum_{h\le a}\nm hs^ht^{\bh-1}+\sum_{h>a}\nm hs^at^{k-1-h}.
\]
If $\tau st=1$, then $\nm hs^h=f_h(\tau s)^h=f_ht^{-h}$ for $h\le a$, and $\nm hs^a=f_h(\tau s)^a=f_ht^{-a}$ for $h>a$. Since
$k-1-a=\bh-1$, both kinds of terms give $f_ht^{\bh-1-h}$. So $\mathsf N_0$ satisfies 3, and so does
$\mathsf N=\mathsf N_0+(1+\tau st)\mathsf N_1$ for every power series $\mathsf N_1$ in $\tau$ whose coefficients are polynomials of bounded degree in
$s,t$, because then the substitutions are defined. The $\mathsf N_1$ below has $x\le\ah$, $y\le b_f-1$, $s\le a-1$, $t\le\bh-2$ at every order in
$\tau$. 

\emph{Orders up to $\ell$.} We show $\xi\mathsf Z\equiv\mathsf N_0+(1+\tau st)\,x\,s^{a-1}\mathsf V_{<\bh-1}$. From $\xi\mathsf U\equiv\mathsf S$ we get
$\xi\mathsf U_{<a}\equiv\mathsf S_{<a}+s^a[s^{a-1}]\mathsf U$. From Lemma~\ref{lem:UV}, 2, we get
$(1+\tau xt)\mathsf V_{<\bh-1}=\mathsf T_{<\bh-1}+\tau xt^{\bh-1}[t^{\bh-2}]\mathsf V$ and
$[t^{\bh-1}]\mathsf V=\nm a+\tau x[t^{\bh-2}]\mathsf V$. So
\begin{align*}
\xi\mathsf Z+\mathsf N_0&\equiv s^at^{\bh-1}\big([s^{a-1}]\mathsf U+\nm a\big)+xs^{a-1}\mathsf V_{<\bh-1}
+s^a\big(\mathsf V_{<\bh-1}+\mathsf T_{<\bh-1}\big)\\
&=s^at^{\bh-1}\big([s^{a-1}]\mathsf U+\nm a+\tau x[t^{\bh-2}]\mathsf V\big)+xs^{a-1}\mathsf V_{<\bh-1}
+\tau xs^at\,\mathsf V_{<\bh-1}.
\end{align*}
The bracket is $\equiv0$ by Lemma~\ref{lem:UV}, 3. So through order $\ell$ let $\mathsf N_1$ be $xs^{a-1}\mathsf V_{<\bh-1}$. It has
$x\le\ah$, $y\le b_f-1$, $s\le a-1$, $t\le\bh-2$. This gives 1, and 2 holds through order $\ell$, since $\xi$ is zero at $x=s$. The bound in 1
follows from Lemma~\ref{lem:UV}.

\emph{Higher orders.} By 3 the polynomial $\mathsf N_0(x_p,y;x_p,t)$ in $t$ vanishes at $t=1/(\tau x_p)$, because $f(x_p,y,\tau x_p)=0$. So it is
$(1+\tau x_pt)M_p(y,t)$ with $t\le\bh-2$ in $M_p$, and $M_p=\sum_i(\tau x_pt)^i\mathsf N_0(x_p,y;x_p,t)$ is a power series in $\tau$. Condition 2
says $\mathsf N_1(x_p,y;x_p,t)=M_p$ for all $p$. It holds through order $\ell$. For each order $g>\ell$ take a polynomial in one variable of degree
at most $|A|-1$ with the values $[\tau^g]M_p$ at $x_p$, and replace each power $x^{h}$ by $x^{h'}s^{h''}$ with $h'+h''=h$, $h'\le\ah$,
$h''\le a-1$. This is $[\tau^g]\mathsf N_1$.
\end{proof}

\begin{lemma}[Test identity]\label{lem:testid}% uses lem:numerator lem:partial lem:spweights def:functionals
Let $E(x,y;s,t)$ be a polynomial with
\begin{equation}\label{eq:testshape}
x\le a+\ell-1,\quad y\le b_\varphi-1,\quad s\le\ah-1,\quad t\le b,\qquad E(x,y_q;s,y_q)=0\ \text{ for all }q\in B .
\end{equation}
Its coefficients may be power series in further variables over $\K$. Then
\begin{equation}\label{eq:testid}
\M\Big(\frac{\mathsf N\,E}{1+\tau st}\Big)=0 ,
\end{equation}
where the fraction is expanded in powers of $\tau$.
\end{lemma}
\begin{proof}
Let $\varphi(x,y,\lambda)=\lambda^bE(x,y;\lambda/\tau,1/\lambda)$. The powers of $\lambda$ are between $0$ and $b+\ah-1=k-1$, the widths in $x,y$ are
$a+\ell$ and $b_\varphi$, and $\varphi(x,y_q,1/y_q)=0$. So $\varphi$ is a test, and $\mathfrak b(f,\varphi)=0$ at the special nodes. If
$\tau st=1$, then $E=t^b\varphi(x,y,1/t)$. If the coefficients of $E$ are power series in further variables, it is enough to treat each coefficient of these series. So let $E$ have coefficients in $\K$. Below
we put in the nodes for $x,y$ and for one of $s,t$. Then all elements are in the field $\K((\tau))$ of Laurent series, and $\mathsf NE$ is a polynomial over this field in the other one of $s,t$. We apply Lemma~\ref{lem:partial} over $\K((\tau))$.

In the $\ms$ part of \eqref{eq:testid} take the sum over $q'$ by \eqref{eq:partial} with $\zeta=\tau s$, $s=x_{p'}$. The degree of $\mathsf NE$ in
$t$ is at most $(\bh-1)+b=|B|-1$. At $t=1/\zeta$ we have $\mathsf NE=t^{|B|-1}(f\varphi)(x,y,\tau s)$. So the result is
$(f\varphi)(x,y,\lambda_{p'})/\prod_q(1+\tau x_{p'}y_q)$. By \eqref{eq:spweights} this times $\alpha_{p'}$ is
$\frac{\tau^{|A|-1}}Y\gamma_{p'}(f\varphi)(x,y,\lambda_{p'})$.

In the $\mt$ part take the sum over $p'$ with $\zeta=\tau t$, $t=y_{q'}$. The degree in $s$ is at most $a+\ah-1=|A|-1$. At $s=1/\zeta$ we have
$\mathsf NE=t^{|B|-1}(f\varphi)(x,y,1/t)$. So the result is
$\tau^{|A|-1}t^{|A|-1+|B|-1}(f\varphi)(x,y,1/t)/\prod_p(1+\tau x_pt)$. By \eqref{eq:spweights} this times $\beta_{q'}$ is
$\frac{\tau^{|A|-1}}Y\gamma_{q'}(f\varphi)(x,y,\lambda_{q'})$. So the left side of \eqref{eq:testid} is
$\frac{\tau^{|A|-1}}Y\,\mathfrak b(f,\varphi)=0$.
\end{proof}

\subsection{Raw tails}

\begin{definition}[Raw heads and tails]\label{def:raw}% uses lem:UV
For $0\le i\le\ell$ put $\mathsf U_i=[\tau^{\ell-i}]\mathsf U_{<a}$, $\mathsf V_i=[\tau^{\ell-i}]\mathsf V_{<\bh-1}$ and
\begin{equation}\label{eq:raw}
\eh_i=[\tau^{\ell-i}]\mathsf Z=t^{\bh-1}\mathsf U_i+s^{a-1}\mathsf V_i,\qquad
\Rh_i=[\tau^{\ell-i}]\frac{\mathsf Z}{1+\tau v}=\sum_{i'\ge i}v^{i'-i}\eh_{i'} .
\end{equation}
All of them are zero for $i>\ell$. So $\Rh_i=\eh_i+v\Rh_{i+1}$ for $i\ge0$. The $\eh_i$ are the \emph{raw heads} and the $\Rh_i$ the \emph{raw
tails} of $f$.
\end{definition}

By Lemma~\ref{lem:UV}
\begin{equation}\label{eq:UVi}
\begin{aligned}
\mathsf U_i(x,y,s)&:\quad x\le\ah-2-\ell,\quad y\le b_f-1,\quad s\le a-1,\\
\mathsf V_i(x,y,t)&:\quad x\le\ah-1-i,\quad y\le b_f-1,\quad t\le\bh-2 .
\end{aligned}
\end{equation}
At $\tau=0$ we have $\mathsf S=\xi\mathsf U$ and $s\le a-1$ in $\mathsf U$. So
\begin{equation}\label{eq:S0}
\xi\,\mathsf U_\ell=\mathsf S_0 ,
\end{equation}
the polynomial of Lemma~\ref{lem:primary}.

\begin{lemma}[Raw tests]\label{lem:rawtests}% uses lem:testid lem:numerator def:raw
$\M(\xi\Rh_iE)=0$ for $0\le i\le\ell$ and every polynomial $E$ over $\K$ with \eqref{eq:testshape}. If $\mathsf U_{<a}$ and $\mathsf V_{<\bh-1}$ are
zero at $\tau=0$, then $f=0$.
\end{lemma}
\begin{proof}
The coefficient of $\tau^{\ell-i}$ in \eqref{eq:testid} uses $\mathsf N$ only through order $\ell$. By Lemma~\ref{lem:numerator}, 1, it is
$\M(\xi\Rh_iE)$. For the second assertion let $\tau=0$. Then $\mathsf U=\mathsf U_{<a}=0$, so $\mathsf S=0$ and $\nm h=0$ for $h\le a$. Moreover
$\mathsf T=\mathsf V$, and $\mathsf T_{<\bh-1}=0$ gives $\nm h=0$ for $h>a$. So all $\nm h$ vanish at $\tau=0$, and $f=0$ by
Definition~\ref{def:regular}.
\end{proof}

\emph{Exchange of the axes.} For $\SB_\ell$ and $\TB_\ell$ we use the special nodes $\lambda_q=\tau y_q$, $\lambda_p=1/x_p$. A regular solution in
$\SB_\ell(\tau)$ is, after the exchange of the axes, a regular solution in the space $\SA_\ell(\tau)$ of the table with exchanged names. So all
statements of this section have an exchanged form. We write the exchanged objects again in the variables $(x,y;s,t)$ and mark them by a prime, so
for instance $\eh'_i=s^{\ah-1}\mathsf U'_i(x,y,t)+t^{b-1}\mathsf V'_i(x,y,s)$. The numerator $\mathsf N'$ has $y\le\bh$, $s\le\ah-1$, $t\le b$, and
$x\le a-1-\ell$ for $\SB_\ell$, $x\le a-\ell$ for $\TB_\ell$. It is zero for $y=t=y_q$.
\section{Systems of lift type and admissible spaces}\label{sec:systems}

\noindent\textbf{Idea.} The polynomials that we construct from $\SA_\ell$ and those from $\SB_\ell$ have different degree bounds. We call them
the $A$ part and the $B$ part. A member of the space $W$ is $D=D_A+D_B^*$. Each part is the tail with index zero of a sequence of polynomials
$e_i$. The tails $R_i$ satisfy tests in which the allowed degrees grow with $i$. This section collects the properties of such sequences in one
definition, and derives from it all that does not depend on the way in which $W$ was constructed.

\subsection{Systems}

\begin{definition}[System of lift type]\label{def:system}% uses def:grid def:functionals def:width
A \emph{system} consists of polynomials $e_i^A,e_i^B$ in $(x,y;s,t)$ with coefficients in the grid field $\K$, for $i\ge0$, zero for large $i$.
Its \emph{tails} are
\[
R_i^A=\sum_{i'\ge i}v^{i'-i}e^A_{i'},\qquad R_i^B=\sum_{i'\ge i}v^{i'-i}e^B_{i'},\qquad e_i=e_i^A+e_i^B,\qquad R_i=R_i^A+R_i^B .
\]
So $R_i=e_i+vR_{i+1}$, and the same holds with the upper index $A$ or $B$. The system is \emph{of lift type} if for all $i\ge0$ the following
conditions hold. The alternatives in the first two are meant for each monomial separately, and $E$ is always a monomial.
\begin{align}
e_i^A:\quad&x\le\min(\ah-1-i,\ah-2),\ y\le b-1-i,\ s\le a-1,\ t\le\bh-1,\notag\\
&\text{and }\ x\le\ah-2-i\ \text{ or }\ (s=a-1,\ t\le\bh-2);\label{eq:supA}\\
e_i^B:\quad&y\le\min(\bh-1-i,\bh-2),\ x\le a-1-i,\ t\le b-1,\ s\le\ah-1,\notag\\
&\text{and }\ y\le\bh-2-i\ \text{ or }\ (t=b-1,\ s\le\ah-2);\label{eq:supB}\\
\M(\xi\eta R_i^AE)&=0\quad\text{for }x\le a+i-1,\ y\le\bh+i-1,\ s\le\ah-2,\ t\le b-1;\label{eq:testA1}\\
\M(\xi\eta R_i^AE)&=0\quad\text{for }i\ge1,\ x\le a+i-1,\ y\le\bh+i-2,\ s=\ah-1,\ t\le b-1;\label{eq:testA2}\\
\M(\xi\eta R_i^BE)&=0\quad\text{for }x\le\ah+i-1,\ y\le b+i-1,\ s\le a-1,\ t\le\bh-2;\label{eq:testB1}\\
\M(\xi\eta R_i^BE)&=0\quad\text{for }i\ge1,\ x\le\ah+i-2,\ y\le b+i-1,\ s\le a-1,\ t=\bh-1;\label{eq:testB2}\\
\M(\xi\eta\,x^gy^hR_i^AR_0^B)&=0\quad\text{for }i\ge1,\ 0\le g\le i-1,\ 0\le h\le i;\label{eq:mixA}\\
\M(\xi\eta\,x^hy^gR_i^BR_0^A)&=0\quad\text{for }i\ge1,\ 0\le g\le i-1,\ 0\le h\le i.\label{eq:mixB}
\end{align}
\end{definition}

The conditions come in pairs that are exchanged by the exchange of the axes together with the exchange of the letters $A,B$ in the upper index. So
this exchange maps a system of lift type to a system of lift type for the table with exchanged names.

\emph{Grades.} The monomials of $v^de^A_{i+d}$ are the terms of \emph{grade} $d$ in $R_i^A$. By \eqref{eq:supA} each of them satisfies one of
\begin{equation}\label{eq:gradeA}
\begin{array}{@{}l@{\ }lllll@{}}
\textup{(Ai)}&x\le\ah-2-i-d,&y\le b-1-i-d,&s\le a-1+d,&t\le\bh-1+d;\\
\textup{(Aii)}&x\le\ah-1-i-d,\ i+d\ge1,&y\le b-1-i-d,&s=a-1+d,&t\le\bh-2+d,
\end{array}
\end{equation}
and each monomial of $v^de_{i+d}^B$ satisfies one of
\begin{equation}\label{eq:gradeB}
\begin{array}{@{}l@{\ }lllll@{}}
\textup{(Bi)}&y\le\bh-2-i-d,&x\le a-1-i-d,&t\le b-1+d,&s\le\ah-1+d;\\
\textup{(Bii)}&y\le\bh-1-i-d,\ i+d\ge1,&x\le a-1-i-d,&t=b-1+d,&s\le\ah-2+d.
\end{array}
\end{equation}
Since $\ah+\bh=k+\ep$ and $a+b=k-\ep$, the four sums ($x+s$, $y+t$, $x+t$, $y+s$) are at most
\begin{equation}\label{eq:foursums}
\begin{array}{lllll}
R_i^A:&|A|-2-i,&|B|-2-i,&k+\ep-3-i,&k-\ep-2-i,\\
R_i^B:&|A|-2-i,&|B|-2-i,&k-\ep-2-i,&k+\ep-3-i .
\end{array}
\end{equation}
In all monomials of $R_0^A$ we have $x\le\ah-2$, $y\le b-1$, and in $R_0^B$ $x\le a-1$, $y\le\bh-2$.

\begin{lemma}[Like products]\label{lem:like}% uses def:system lem:free
Let two systems of lift type with the tails $R$ and $\widetilde R$ be given. Let $i\ge0$ and $0\le g,h\le i$. Then
\[
\M(\xi\eta\,x^gy^hR_i^A\,\widetilde R_0^{A*})=0,\qquad\M(\xi\eta\,x^gy^hR_i^B\,\widetilde R_0^{B*})=0 .
\]
\end{lemma}
\begin{proof}
Fix a monomial $E_1$ of grade $d$ of $\widetilde R_0^{A*}$ or $\widetilde R_0^{B*}$, and write
$R_i=\sum_{d'<d}v^{d'}e_{i+d'}+v^dR_{i+d}$, with the upper index $A$ or $B$. We show that the terms with $d'<d$ have free target, and that
$E=x^gy^hv^dE_1$ is an allowed test for $R_{i+d}$.

\emph{$A$.} By \eqref{eq:gradeA} with exchanged slots, $E_1$ satisfies one of
\[
\begin{array}{llll}
x\le a-1+d,&y\le\bh-1+d,&s\le\ah-2-d,&t\le b-1-d;\\
x\le a-1+d,&y\le\bh-2+d,&s\le\ah-1-d,&t\le b-1-d,\quad d\ge1.
\end{array}
\]
For $d'\le d-1$ we have $s\le1+d'+(a-1)+(\ah-1-d)\le|A|-2$ and $t\le1+d'+(\bh-1)+(b-1-d)\le|B|-2$. In $E$ we have $t\le b-1$ and
$x\le g+a-1+d\le a+(i+d)-1$. In the first case $y\le\bh+(i+d)-1$ and $s\le\ah-2$. This is \eqref{eq:testA1}. In the second case
$y\le\bh+(i+d)-2$, $s\le\ah-1$ and $i+d\ge1$. This is \eqref{eq:testA1} or \eqref{eq:testA2}.

\emph{$B$.} By \eqref{eq:gradeB} with exchanged slots, $E_1$ satisfies one of
\[
\begin{array}{llll}
x\le\ah-1+d,&y\le b-1+d,&s\le a-1-d,&t\le\bh-2-d;\\
x\le\ah-2+d,&y\le b-1+d,&s\le a-1-d,&t\le\bh-1-d,\quad d\ge1.
\end{array}
\]
For $d'\le d-1$ we have $s\le1+d'+(\ah-1)+(a-1-d)\le|A|-2$ and $t\le1+d'+(b-1)+(\bh-1-d)\le|B|-2$. In $E$ we have $s\le a-1$ and
$y\le h+b-1+d\le b+(i+d)-1$. In the first case $x\le\ah+(i+d)-1$ and $t\le\bh-2$. This is \eqref{eq:testB1}. In the second case
$x\le\ah+(i+d)-2$, $t\le\bh-1$ and $i+d\ge1$. This is \eqref{eq:testB1} or \eqref{eq:testB2}.
\end{proof}

\subsection{Admissible spaces}

\begin{definition}[Admissible space]\label{def:admissible}% uses def:system
A linear space $W$ over $\K$ of polynomials in $(x,y;s,t)$ is \emph{admissible} if
\begin{description}
\item[(W1)] for each $D\in W$ there is a system of lift type with $D=R_0^A+R_0^{B*}$;
\item[(W2)] $\M(\xi\eta\,DD'^*)=0$ for all $D,D'\in W$.
\end{description}
\end{definition}

(W2) is a condition for each ordered pair $(D,D')$. The form in Theorem~\ref{thm:count} will be the sum of its left sides for $(D,D')$ and $(D',D)$.

By \eqref{eq:foursums}, and since the star exchanges the last two sums, (W1) implies that the four sums of each $D\in W$ are at most
\begin{equation}\label{eq:sumsW}
|A|-2,\qquad|B|-2,\qquad k+\ep-3,\qquad k-\ep-2 .
\end{equation}

\begin{lemma}[Zero diagonal]\label{lem:zerodiag}% uses def:admissible lem:mask lem:compl lem:squares def:crossings
If $D$ is in an admissible space and $\val(D)=0$, then $D(x,y;x,y)=0$.
\end{lemma}
\begin{proof}
Consider $\Xf(\xi y\,DD^*)$. By \eqref{eq:sumsW} for $D$, and with exchanged slots for $D^*$, the four sums of $DD^*$ are at most $2|A|-4$,
$2|B|-4$, $2k-5$, $2k-5$. The factor $\xi y$ adds at most $1,1,1,2$. So Lemma~\ref{lem:mask} applies:
\[
\Xf(\xi yDD^*)=\M(\xi yDD^*)+\M(\xi tDD^*)=\M(\xi\eta DD^*)=0
\]
by (W2). On the other hand use \eqref{eq:column}. At $y=t=y_q$ the exchange $*$ is $\sharp$, so $DD^*$ is invariant under $\sharp$, and
$\xi DD^*=f+f\fl$ with $f=xDD^*$, $x+s\le2|A|-3$. With $\phi_{pq}=D(x_p,y_q;x_p,y_q)\in\K$ and \eqref{eq:compl}
\[
0=\sum_q\beta_q^2y_q\sum_p\alpha_p^2x_p\,\phi_{pq}^2 .
\]
Apply $\partial/\partial y_q$ and then $\partial/\partial x_p$. So $\phi_{pq}=0$ for all $p,q$. In $D(x,y;x,y)$ we have $x\le|A|-2$, $y\le|B|-2$. So
it is zero.
\end{proof}

\begin{theorem}[Dimension of an admissible space]\label{thm:count}% uses def:admissible lem:mask lem:valform
Let $W$ be admissible, and let $D=0$ for each $D\in W$ with $\val(D)=0$. Then $\dim W\le z(|A|)z(|B|)+X$.
\end{theorem}
\begin{proof}
Let $D,D'\in W$. The four sums of $DD'^*$ are at
most $2|A|-4$, $2|B|-4$, $2k-5$, $2k-5$, and $\xi\eta$ adds at most $1,1,2,2$. By Lemma~\ref{lem:mask} and (W2)
\[
\Xf(\xi\eta DD'^*)=\M(\xi\eta DD'^*)+\M(\xi\eta D'D^*)=0 .
\]
So $\dim\val(W)\le N_{AB}$ by Lemma~\ref{lem:valform}. By the hypothesis $\dim W=\dim\val(W)$.
\end{proof}
\section{The first space}\label{sec:W1}

In this section the grid is even or odd. We construct an admissible space $W$ from the spaces $\SA_\ell$, $\SB_\ell$. Its dimension is at least
$z(|A|)z(|B|)+\sigma_*+\sum_{\ell\ge1}\sigma_\ell$. It has four constituents: polynomials of small degree, two families from the level zero, and
the lifts of the positive levels.

\subsection{Level zero}

\begin{definition}[Level-zero spaces]\label{def:zero}% uses def:functionals
Let $\Lz_A$ be the space of the polynomials $P(x,y,s)$ over $\K$ with $x\le\ah-2$, $y\le b-1$, $s\le a-1$ and
\begin{equation}\label{eq:LA}
\sum_{p,q,p'}\alpha_p\beta_q\alpha_{p'}\,\ro(pq,p'0)\,(\xi P)(x_p,y_q,x_{p'})\,x_p^gy_q^hx_{p'}^{g'}=0
\qquad(g<a,\ h<\bh,\ g'<\ah-1).
\end{equation}
Let $\Lz_B$ be the space of the polynomials $Q(x,y,t)$ over $\K$ with $x\le a-1$, $y\le\bh-2$, $t\le b-1$ and
\begin{equation}\label{eq:LB}
\sum_{p,q,q'}\alpha_p\beta_q\beta_{q'}\,\ro(pq,q'0)\,(\eta Q)(x_p,y_q,y_{q'})\,x_p^gy_q^hy_{q'}^{h'}=0
\qquad(g<\ah,\ h<b,\ h'<\bh-1).
\end{equation}
On $\Lz_A\times\Lz_B$ put
\begin{equation}\label{eq:cform}
\mathfrak c(P,Q)=\M\big(\xi\eta\;t^{\bh-1}P(x,y,s)\;s^{\ah-1}Q(x,y,t)\big),
\end{equation}
and let $\Lz_A^0=\{P\in\Lz_A:\mathfrak c(P,\Lz_B)=0\}$, of dimension $\dim\Lz_A-\rk\mathfrak c$.
\end{definition}

\begin{lemma}[Level zero]\label{lem:zero}% uses def:zero def:regular lem:primary lem:spdim lem:spweights lem:free def:first
$\sigma_*\le\dim\Lz_A^0+\dim\Lz_B$.
\end{lemma}
\begin{proof}
Take $\Sigma=\SA_0$ in Section~\ref{sec:lifts}, so $b_f=b$, $b_\varphi=\bh$, and a regular solution $f$. Let $\mathsf S_0(s)$, $\mathsf T_0(t)$ be the
values of \eqref{eq:AB} at $\tau=0$. We have $x\le\ah-1$, $y\le b-1$ in both, $s\le a$ in $\mathsf S_0$ and $t\le\bh-1$ in $\mathsf T_0$. From
$f(x_p,y,\tau x_p)=0$ we get $\mathsf S_0(x_p,y,x_p)=0$ for $a+\ah$ nodes, in degree at most $|A|-1$. So $\mathsf S_0=\xi P$ with $x\le\ah-2$,
$y\le b-1$, $s\le a-1$ in $P$. Let $P_\top=[s^{a-1}]P$. It is the coefficient of $s^a$ in $\mathsf S_0$, that is $\nm a$ at $\tau=0$. So
$\mathsf T_0=t^{\bh-1}P_\top+G$ with $x\le\ah-1$, $y\le b-1$, $t\le\bh-2$ in $G$. The pair $(P,G)$ determines all $\nm h$ at $\tau=0$, hence $f$.

\emph{Low tests.} Lemma~\ref{lem:primary} for $\mathsf S_0=\xi P$, with $\ell=0$ and $b_\varphi=\bh$, is \eqref{eq:LA}. So $P\in\Lz_A$.

\emph{High tests.} Let $M(x,y,t)$ be a polynomial over $\K$ with $x\le a-1$, $y\le\bh-2$, $t\le b-1$. Then
$\lambda^{k-1}(y+1/\lambda)M(x,y,1/\lambda)$ is a polynomial with powers of $\lambda$ from $k-1-b=\ah-1$ to $k-1$, and it is a test. Multiply the
equation by $\tau^a/Y$ and put $\tau=0$. For $r=p'\in A$ the order of the term with $\lambda^{g''}$ is $1-|A|+g''+a=g''-(\ah-1)$. So only the power
$\lambda^{\ah-1}$ counts, with the coefficient $M_\top=[t^{b-1}]M$. For $r=q'\in B$ the powers of $y_{q'}$ from the weight, from $f$ and from the
test have the exponent $(2k-2)-(k-1)-(k-1)=0$. So
\begin{equation}\label{eq:high}
\sum_{p,q,p'}\alpha_p\beta_q\alpha_{p'}\ro(pq,p'0)\,\xi P\,s^{\ah-1}M_\top
+\sum_{p,q,q'}\alpha_p\beta_q\beta_{q'}\ro(pq,q'0)\,\eta\,(t^{\bh-1}P_\top+G)M=0 .
\end{equation}

\emph{Count.} The form $\sum\alpha_p\beta_q\beta_{q'}\ro(pq,q'0)\,\eta GM$ pairs the space of all $G$ ($x\le\ah-1$, $y\le b-1$, $t\le\bh-2$), of
dimension $\ah b(\bh-1)$, with the space of all $M$, of dimension $ab(\bh-1)$. By \eqref{eq:LB} $\Lz_B$ is the space of the $M$ that are
orthogonal to all $G$. So the rank of the form is $ab(\bh-1)-\dim\Lz_B$, and the $G$ that are orthogonal to all $M$ form a space of dimension
$(\ah-a)b(\bh-1)+\dim\Lz_B=\ep b^2+\dim\Lz_B$. If $P=0$, then by \eqref{eq:high} $G$ is in this space. In general let $M=Q\in\Lz_B$. Then $G$
drops out of \eqref{eq:high}. By Lemma~\ref{lem:free} the rest of \eqref{eq:high} is $\mathfrak c(P,Q)$: in \eqref{eq:cform} we have $t\le|B|-1$,
and $t^{|B|-1}$ has the coefficient $\xi Ps^{\ah-1}Q_\top$; we have $s\le|A|-1$, and $s^{|A|-1}$ has the coefficient $\eta t^{\bh-1}P_\top Q$. So
$P\in\Lz^0_A$. Hence, with Lemma~\ref{lem:spdim},
$\sigma_0^A\le\dim\SA_0(\tau)\le\dim\Lz^0_A+\ep b^2+\dim\Lz_B$.
\end{proof}

\subsection{Lifts of the positive levels}

\begin{definition}[Lifts of the first kind]\label{def:lift}% uses def:raw def:regular
Let $\ell\ge1$ and let $f$ be a regular solution in $\SA_\ell(\tau)$, so $b_f=b-\ell$, $b_\varphi=\bh+\ell$. Its raw heads and tails are $\eh_i,\Rh_i$.
By \eqref{eq:UVi} each monomial of $\eh_i$, $0\le i\le\ell$, is of one of two kinds:
\begin{equation}\label{eq:kinds}
\begin{array}{lllll}
\textup{(I)}&x\le\ah-2-\ell,&y\le b-1-\ell,&s\le a-1,&t=\bh-1,\\
\textup{(II)}&x\le\ah-1-i,&y\le b-1-\ell,&s=a-1,&t\le\bh-2.
\end{array}
\end{equation}
The \emph{$A$-lift} of $f$ is $Z=\Rh_0=\sum_iv^i\eh_i$. The part of $Z$ with $x^{\ah-1}$ comes from kind (II) at $i=0$ only. It is
\begin{equation}\label{eq:corr}
Z^\bullet=x^{\ah-1}s^{a-1}\psi(y,t),\qquad y\le b-1-\ell,\ t\le\bh-2 .
\end{equation}
The \emph{corrected} lift is $Z^\circ=Z+Z^\bullet$. So $x\le\ah-2$ in $Z^\circ$. For a regular solution in $\SB_\ell(\tau)$ the exchanged construction gives a
\emph{$B$-lift} $Z'$ with the raw heads $\eh_i'$ and raw tails $\Rh_i'$. Each monomial of a head $\eh'_i$ is of one of the kinds
\begin{equation}\label{eq:kindsB}
\begin{array}{lllll}
\textup{(I$'$)}&y\le\bh-2-\ell,&x\le a-1-\ell,&t\le b-1,&s=\ah-1,\\
\textup{(II$'$)}&y\le\bh-1-i,&x\le a-1-\ell,&t=b-1,&s\le\ah-2,
\end{array}
\end{equation}
and the correction is $Z'^\bullet=y^{\bh-1}t^{b-1}\psi'(x,s)$, $x\le a-1-\ell$, $s\le\ah-2$. The kinds are bounds for the heads. In a tail the head
$\eh_{i+d}$ has the factor $v^d=(st)^d$, which raises the exponents of $s$ and $t$ by $d$.
\end{definition}

\begin{lemma}[Tests of the lifts]\label{lem:lifttests}% uses def:lift lem:rawtests lem:primary lem:free
Let $\Rh_i$ be the raw tails of an $A$-lift of level $\ell\ge1$ and $0\le i\le\ell$. Then $\M(\xi\eta\Rh_iE)=0$ for each monomial $E$ with $x\le a+\ell-1$,
$t\le b-1$ and
\begin{enumerate}
\item $s\le\ah-1$, $y\le\bh+\ell-2$, or
\item $i=\ell$, $s\le\ah-2$, $y=\bh+\ell-1$.
\end{enumerate}
For a $B$-lift of level $\ell$, $\M(\xi\eta\Rh_i'E)=0$ if $y\le b+\ell-1$, $s\le a-1$ and
\begin{enumerate}
\item[1$'$.] $t\le\bh-1$, $x\le\ah+\ell-2$, or
\item[2$'$.] $i=\ell$, $t\le\bh-2$, $x=\ah+\ell-1$.
\end{enumerate}
\end{lemma}
\begin{proof}
The second assertion is the exchanged first one. In case 1 use Lemma~\ref{lem:rawtests} with $\eta E$. It satisfies \eqref{eq:testshape}, since $b_\varphi-1=\bh+\ell-1$.

Case 2. In $\Rh_\ell=\eh_\ell$ we have $s\le a-1$, $t\le\bh-1$. So in $\M(\xi\eta\Rh_\ell E)$ the $\mt$ part is free: $s\le1+(a-1)+(\ah-2)=|A|-2$. In the $\ms$ part
the terms with $t\le|B|-2$ are free. So only the summand $t$ of $\eta$ counts, and only if $t=b-1$ in $E$. We must show
$\M(\xi\Rh_\ell\,x^gs^{g'}y^{\bh+\ell-1}t^b)=0$ for $g\le a+\ell-1$, $g'\le\ah-2$. Here $\Rh_\ell=t^{\bh-1}\mathsf U_\ell+s^{a-1}\mathsf V_\ell$
with $t\le\bh-2$ in $\mathsf V_\ell$. So the power $t^{|B|-1}$ has the coefficient $\xi\mathsf U_\ell\,x^gs^{g'}y^{\bh+\ell-1}$. By
Lemma~\ref{lem:free} and \eqref{eq:S0} the $\ms$ part is the left side of \eqref{eq:primary} with $h=\bh+\ell-1<b_\varphi$. It is zero by
Lemma~\ref{lem:primary}.
\end{proof}

\begin{lemma}[Two opposite lifts]\label{lem:opposite}% uses lem:testid lem:numerator def:lift
Let $\Rh_i$ be the raw tails of an $A$-lift of level $\ell\ge1$, and $Z'$ a $B$-lift of level $\ell'\ge1$. Let $0\le i\le\ell$, $0\le g\le i$ and
$0\le h\le\min(i,\ell-1)$. Then
\[
\M(\xi\eta\,x^gy^h\,\Rh_i\,Z')=0 .
\]
The exchanged statement holds too.
\end{lemma}
\begin{proof}
Let $\mathsf N$ (in $\tau$) and $\mathsf N'$ (in a second variable $\tau'$) be the numerators of the two regular solutions, and $\mm=x^gy^h$. In $\mm\mathsf N'$ we have
$x\le g+a-1-\ell'\le a+\ell-1$, $y\le h+\bh\le\bh+\ell-1$, $s\le\ah-1$, $t\le b$, and it is zero for $y=t=y_q$. So Lemma~\ref{lem:testid} gives
$\M\big(\mm\mathsf N\mathsf N'/(1+\tau v)\big)=0$. For $\nu\le\ell-i$ we have in $\mm[\tau^\nu]\mathsf N$ by Lemma~\ref{lem:numerator}
$x\le g+\ah-\ell+\nu\le g+\ah-i\le\ah$, $y\le h+b-1-\ell\le b-1$, $s\le a$, $t\le\bh-1$, and it is zero for $x=s=x_p$. This is the shape of a test in the exchanged
Lemma~\ref{lem:testid} for level $\ell'\ge1$ ($x\le\ah+\ell'-1$, $y\le b+\ell'-1$). So
$\M\big(\mm[\tau^\nu]\mathsf N\cdot\mathsf N'/(1+\tau'v)\big)=0$. Put
\[
\mathfrak M=\M\Big(\frac{\mm\mathsf N\mathsf N'}{(1+\tau v)(1+\tau'v)}\Big)=\sum_{\nu\ge0}\mathfrak M_\nu\tau^\nu,\qquad\mathfrak M_\nu\in\K[[\tau']].
\]
Since
\[
\frac{\tau+\tau'}{(1+\tau v)(1+\tau'v)}=\frac\tau{1+\tau v}+\frac{\tau'}{1+\tau'v},
\]
the coefficients of $\tau^\nu$, $\nu\le\ell-i$, in $(\tau+\tau')\mathfrak M$ are zero. This says $\tau'\mathfrak M_0=0$ and
$\tau'\mathfrak M_\nu=\mathfrak M_{\nu-1}$ for $1\le\nu\le\ell-i$. So $\mathfrak M_\nu=0$ for $\nu\le\ell-i$. By Lemma~\ref{lem:numerator}, 1, the coefficient of
$\tau'^{\ell'}$ in $\mathfrak M_{\ell-i}$ is $\M(\mm\,\xi\Rh_i\,\eta Z')$.
\end{proof}

\subsection{The space \texorpdfstring{$W$}{W}}

\begin{definition}[The first space]\label{def:W1}% uses def:zero def:lift
Let $\cen$ be the space of the polynomials over $\K$ with $x\le\ah-2$, $y\le b-1$, $s\le a-1$, $t\le\bh-2$. Let $\mathcal Z^A_\ell$ and $\mathcal Z^B_\ell$ be the
spaces of the corrected lifts of all regular solutions in $\SA_\ell(\tau)$ and $\SB_\ell(\tau)$, for $1\le\ell\le\min(a,b)$. Put
\begin{equation}\label{eq:W1}
W=\cen+\{t^{\bh-1}P(x,y,s):P\in\Lz_A^0\}+\{x^{\ah-1}Q(s,t,y):Q\in\Lz_B\}+\sum_{\ell\ge1}\big(\mathcal Z_\ell^A+(\mathcal Z_\ell^B)^*\big).
\end{equation}
\end{definition}

The polynomial $x^{\ah-1}Q(s,t,y)$ is $(s^{\ah-1}Q(x,y,t))^*$. So each $D\in W$ is
\begin{equation}\label{eq:DW1}
D=D_A+D_B^*,\qquad D_A=I_0+t^{\bh-1}P+\sum_\ell Z_\ell^\circ,\qquad D_B=s^{\ah-1}Q+\sum_\ell Z_\ell'^\circ,
\end{equation}
with $I_0\in\cen$, $P\in\Lz_A^0$, $Q\in\Lz_B$, corrected $A$-lifts $Z_\ell^\circ$ and corrected $B$-lifts $Z_\ell'^\circ$.

\begin{proposition}[Properties of the first space]\label{prop:W1}% uses def:W1 def:system def:admissible lem:lifttests lem:opposite lem:like lem:zero lem:rawtests lem:spdim lem:free
The space $W$ is admissible, and
\[
\dim W\ \ge\ z(|A|)z(|B|)+\sigma_*+\sum_{\ell=1}^{\min(a,b)}\sigma_\ell .
\]
\end{proposition}
\begin{proof}
\step{1. The system.} For $D$ as in \eqref{eq:DW1} let $e_i^A$ be the sum of the raw heads $\eh_i$ of the lifts $Z_\ell$, and for $i=0$ also of $I_0$,
$t^{\bh-1}P$ and the corrections $Z_\ell^\bullet$. Let $e_i^B$ be the sum of the $\eh_i'$ of the lifts $Z_\ell'$, and for $i=0$ also of $s^{\ah-1}Q$ and the
corrections. Then $R_0^A=D_A$, $R_0^B=D_B$, and for $i\ge1$ the tails are the sums of the raw tails. We check the conditions of Definition~\ref{def:system} for the index
$A$. Those for $B$ follow by exchange, except for the terms with $I_0$, which are treated separately.

\emph{\eqref{eq:supA}} follows from \eqref{eq:kinds} with $\ell\ge\max(i,1)$ and \eqref{eq:corr}, and is clear for $I_0$ and $t^{\bh-1}P$.

\emph{\eqref{eq:testA1}, \eqref{eq:testA2}.} For a lift of level $\ell\ge\max(i,1)$ this is Lemma~\ref{lem:lifttests}. Indeed $x\le a+i-1\le a+\ell-1$. If $s=\ah-1$, then
$y\le\bh+i-2\le\bh+\ell-2$, case 1. If $s\le\ah-2$, then $y\le\bh+i-1$, which is case 1 for $i<\ell$ and case 1 or 2 for $i=\ell$. For $i=0$ the other terms are tested with
$x\le a-1$, $y\le\bh-1$, $s\le\ah-2$, $t\le b-1$. For $I_0$ and $Z^\bullet$ the target is free: $s\le1+(a-1)+(\ah-2)$, $t\le1+(\bh-2)+(b-1)$. For $t^{\bh-1}P$ the $\mt$
part is free, and by Lemma~\ref{lem:free} the $\ms$ part is zero or \eqref{eq:LA}.

\emph{\eqref{eq:mixA}.} Let $\Rh_i$ be the raw tail of an $A$-lift of level $\ell\ge i\ge1$ and $\mm=x^gy^h$, $g\le i-1$, $h\le i$. We go through the parts of $R_0^B=D_B$. For
$s^{\ah-1}Q$ the polynomial $\mm s^{\ah-1}Q$ has $x\le a+i-2$, $y\le\bh+i-2$, $s=\ah-1$, $t\le b-1$. For $Z'^\bullet=y^{\bh-1}t^{b-1}\psi'(x,s)$ the polynomial $\mm Z'^\bullet$ has
$x\le a+i-2$, $y\le\bh+i-1$, $s\le\ah-2$, $t\le b-1$. Both are allowed in \eqref{eq:testA1}, \eqref{eq:testA2}. Let $Z'$ be a $B$-lift of level $\ell'$. If $i<\ell$ use
Lemma~\ref{lem:opposite}. If $i=\ell$, then $\Rh_\ell=\eh_\ell$, and $\mm\eh_\ell$ has by \eqref{eq:kinds} $x\le g+\ah-1-\ell\le\ah-2$, $y\le h+b-1-\ell\le b-1$, $s\le a-1$,
$t\le\bh-1$. This is allowed for $Z'=\Rh'_0$ by Lemma~\ref{lem:lifttests}, case 1$'$.

\emph{\eqref{eq:mixB}.} The exchanged argument covers all parts of $R_0^A$ except $I_0$. The polynomial $x^hy^gI_0$, $g\le i-1$, $h\le i$, has $x\le\ah+i-2$, $y\le b+i-2$, $s\le a-1$,
$t\le\bh-2$. This is allowed in \eqref{eq:testB1}.

\step{2. (W2).} Let $D=D_A+D_B^*$ and $D'=D_A'+D_B'^*$ be as in \eqref{eq:DW1}. Then
\[
DD'^*=D_AD_A'^*+D_AD_B'+D_B^*D_A'^*+D_B^*D_B' .
\]
By Lemma~\ref{lem:like} with $i=0$, $\M(\xi\eta D_AD_A'^*)=0$ and $\M(\xi\eta D_B'D_B^*)=0$. In $D_B^*$ we have $s\le a-1$, $t\le\bh-2$, and in $D_A'^*$ $s\le\ah-2$, $t\le b-1$. So
$\xi\eta D_B^*D_A'^*$ has free target. It remains to show $\M(\xi\eta D_AD_B')=0$ for the parts of $D_A$ and $D_B'$.
\begin{itemize}
\item $I_0$ against $D_B'$: \eqref{eq:testB1} with $i=0$.
\item $t^{\bh-1}P$ against $s^{\ah-1}Q$: this is $\mathfrak c(P,Q)=0$, as $P\in\Lz_A^0$. Against a lift $Z'$: Lemma~\ref{lem:lifttests}, case 1$'$ ($x\le\ah-2$, $y\le b-1$, $s\le a-1$,
$t=\bh-1$). Against $Z'^\bullet=y^{\bh-1}t^{b-1}\psi'(x,s)$: the $\mt$ part is free, since $s\le1+(a-1)+(\ah-2)$, and by Lemma~\ref{lem:free} the $\ms$ part is \eqref{eq:LA} with the tests
$y^{\bh-1}\psi'(x,s)$.
\item A lift $Z$ against $s^{\ah-1}Q$: Lemma~\ref{lem:lifttests}, case 1 ($x\le a-1$, $y\le\bh-2$, $s=\ah-1$, $t\le b-1$). $Z$ against $Z'^\bullet$: case 1 ($y=\bh-1\le\bh+\ell-2$,
$s\le\ah-2$). $Z$ against $Z'$: Lemma~\ref{lem:opposite} with $i=g=h=0$.
\item $Z^\bullet=x^{\ah-1}s^{a-1}\psi(y,t)$ against $s^{\ah-1}Q$: the $\ms$ part is free, since $t\le1+(\bh-2)+(b-1)$, and the $\mt$ part is \eqref{eq:LB} with the tests
$x^{\ah-1}\psi(y,t)$. $Z^\bullet$ against $Z'$: case 1$'$ ($x=\ah-1\le\ah+\ell'-2$, $s=a-1$, $y\le b-1$, $t\le\bh-2$). $Z^\bullet$ against $Z'^\bullet$: free target.
\end{itemize}

\step{3. The dimension.} We show that the sum \eqref{eq:W1} is direct and that the map from the regular solutions to the corrected lifts is injective. For a monomial let the
\emph{target grade} be $\max(s-a+1,\,t-\bh+1)$ and the \emph{source grade} $\max(x-\ah+1,\,y-b+1)$. By \eqref{eq:kinds} every monomial of $v^i\eh_i$ in an $A$-lift has the target
grade $i$. The first three summands of \eqref{eq:W1} and the reversed $B$-lifts have target grade at most $0$, because $s\le a-1$ and $t\le\bh-1$ there. In the same way every
monomial of $(v^i\eh_i')^*$ in a reversed $B$-lift has the source grade $i$, and the first three summands and the corrected $A$-lifts have source grade at most $0$.

Let a sum of members be zero, not all terms zero, and suppose that lifts of nonzero regular solutions occur. Suppose that one of them is an $A$-lift, let $\ell\ge1$ be the highest
level of such a lift, and $f\ne0$ its regular solution. Lifts of lower levels have only target grades below $\ell$, and the corrections have target grade at most $0$. So the part of
target grade $\ell$ of the sum is $v^\ell\eh_\ell=v^\ell(t^{\bh-1}\mathsf U_\ell+s^{a-1}\mathsf V_\ell)$ for this $f$, and it is zero. In the second term $t\le\bh-2$. So
$\mathsf U_\ell=\mathsf V_\ell=0$, and Lemma~\ref{lem:rawtests} gives $f=0$, a contradiction. For $B$-lifts use the source grade. So no lift occurs. The first three summands have
disjoint supports: $x\le\ah-2$, $t\le\bh-2$ in $\cen$; $x\le\ah-2$, $t=\bh-1$ in the second one; $x=\ah-1$ in the third one.

So $\dim W$ is the sum of $\dim\cen=(\ah-1)\,b\,a\,(\bh-1)=z(|A|)z(|B|)$, of $\dim\Lz_A^0+\dim\Lz_B\ge\sigma_*$ (Lemma~\ref{lem:zero}), and of the dimensions of $\SA_\ell(\tau)$ and
$\SB_\ell(\tau)$, which are at least $\sigma^A_\ell$ and $\sigma^B_\ell$ by Lemma~\ref{lem:spdim}.
\end{proof}
\section{The second space}\label{sec:W2}

In this section $\ep=1$, so $|A|=2a+1$, $|B|=2b+1$, $\ah=a+1$, $\bh=b+1$, $k=a+b+1$. We construct an admissible space $\widetilde W$ from the spaces $\TA_\ell$ and
$\TB_\ell$. There is no level zero. The lifts are different: we multiply the raw tail $\Rh_1$ by $s$. This moves the powers of the second slot by one, and it
exchanges the two parts: solutions in $\TA_\ell$ give the $B$ part. We call the result a \emph{transposed} lift. The reason for the exchange is this. The two pieces of a raw head are $t^b\mathsf U_i$ and $s^{a-1}\mathsf V_i$. After the multiplication by $s$ the
first piece is $st^b\mathsf U_i=v\,t^{b-1}\mathsf U_i$, with the highest power of $t$ that a $B$ part can have and one more factor $v$, and the second piece is
$s^a\mathsf V_i$, with the highest power of $s$ that a $B$ part can have.

\begin{definition}[Transposed lifts]\label{def:shifted}% uses def:raw def:regular
Let $1\le\ell\le\min(a,b)$ and let $f$ be a regular solution in $\TA_\ell(\tau)$, so $b_f=b+1-\ell$ and $b_\varphi=b+\ell$. By \eqref{eq:UVi} the polynomials of
Definition~\ref{def:raw} satisfy
\begin{equation}\label{eq:UVshift}
\begin{array}{lllll}
\mathsf U_i(x,y,s):&x\le a-1-\ell,&y\le b-\ell,&s\le a-1,\\
\mathsf V_i(x,y,t):&x\le a-i,&y\le b-\ell,&t\le b-1.
\end{array}
\end{equation}
For $i\ge0$ put
\begin{equation}\label{eq:shift}
e^B_i=s^a\mathsf V_{i+1}+[i\ge1]\,t^{b-1}\mathsf U_i,\qquad R^B_i=\sum_{i'\ge i}v^{i'-i}e^B_{i'} .
\end{equation}
The \emph{transposed lift} of $f$ is $R_0^B$. For a regular solution $f'$ in $\TB_\ell(\tau)$ the exchanged construction gives polynomials $e_i^A,R_i^A$ and the transposed
lift $R_0^A$.
\end{definition}

Since $st^b=v\,t^{b-1}$,
\begin{equation}\label{eq:shift2}
\begin{gathered}
R^B_i=s\,\Rh_{i+1}+[i\ge1]\,t^{b-1}\mathsf U_i\quad(i\ge0),\qquad R_0^B=s\,\Rh_1,\\
t\,R_i^B=v\Rh_{i+1}+t^b\mathsf U_i=\Rh_i+s^{a-1}\mathsf V_i\quad(i\ge1).
\end{gathered}
\end{equation}
Since $\Rh_0=\eh_0+v\Rh_1$, the transposed lift is $R_0^B=(\Rh_0+\eh_0)/t$: the tail $\Rh_0$ without its head, divided by $t$. These polynomials are zero for $i>\ell$, and $R_\ell^B=t^{b-1}\mathsf U_\ell$. By \eqref{eq:UVshift} each monomial of $e_i^B$ is of one of two kinds:
\begin{equation}\label{eq:kindsS}
\begin{array}{llllll}
0\le i\le\ell-1:&x\le a-1-i,&y\le b-1-i,&s=a,&t\le b-1,\\
1\le i\le\ell:&x\le a-1-i,&y\le b-i,&s\le a-1,&t=b-1.
\end{array}
\end{equation}
In the exchanged case
\begin{equation}\label{eq:shiftA}
R_i^A=t\,\Rh'_{i+1}+[i\ge1]\,s^{a-1}\mathsf U'_i,\qquad\mathsf U'_i(x,y,t):\ x\le a-\ell,\ y\le b-1-\ell,\ t\le b-1 .
\end{equation}

\begin{lemma}[Tests of the tails of the transposed lifts]\label{lem:shifttests}% uses def:shifted lem:rawtests lem:primary lem:free
The $R_i^B$ of a regular solution in $\TA_\ell(\tau)$ satisfy \eqref{eq:testB1} and \eqref{eq:testB2}. The $R_i^A$ of a regular solution in $\TB_\ell(\tau)$ satisfy
\eqref{eq:testA1} and \eqref{eq:testA2}.
\end{lemma}
\begin{proof}
The second assertion is the exchanged first one. For $i>\ell$ the tail is zero. Let $i\le\ell$. In \eqref{eq:testB1} we have $x\le a+i$, $y\le b+i-1$, $s\le a-1$, $t\le b-1$ in $E$, in
\eqref{eq:testB2} $i\ge1$, $x\le a+i-1$, $y\le b+i-1$, $s\le a-1$, $t=b$. A test for the raw tails has by \eqref{eq:testshape} $x\le a+\ell-1$, $y\le b+\ell-1$, $s\le a$, $t\le b$, and
is zero for $y=t=y_q$.

\emph{\eqref{eq:testB1}, $i\le\ell-1$.} By \eqref{eq:shift2} $R_i^B=s\Rh_{i+1}+[i\ge1]t^{b-1}\mathsf U_i$. The polynomial $\eta sE$ has $x\le a+i\le a+\ell-1$, $y\le b+i\le b+\ell-1$,
$s\le a$, $t\le b$. So Lemma~\ref{lem:rawtests} gives zero for the first part. In $\xi\eta t^{b-1}\mathsf U_iE$ we have $s\le1+(a-1)+(a-1)$ and $t\le1+(b-1)+(b-1)$. The target is free.

\emph{\eqref{eq:testB1}, $i=\ell$.} $R_\ell^B=t^{b-1}\mathsf U_\ell$, and the target is free as before.

\emph{\eqref{eq:testB2}, $1\le i\le\ell-1$.} Let $E=tE'$. By \eqref{eq:shift2} $R_i^BE=\Rh_iE'+s^{a-1}\mathsf V_iE'$. The polynomial $\eta E'$ has $x\le a+i-1$, $y\le b+i\le b+\ell-1$,
$s\le a-1$, $t\le b$. So the first part gives zero. In $\xi\eta s^{a-1}\mathsf V_iE'$ we have $s\le1+(a-1)+(a-1)$, $t\le1+(b-1)+(b-1)$, free.

\emph{\eqref{eq:testB2}, $i=\ell$.} In $\xi\eta t^{b-1}\mathsf U_\ell E$ we have $s\le1+(a-1)+(a-1)$, so the $\mt$ part is free. In the $\ms$ part only $t^{2b}$ counts. It comes from the
summand $t$ of $\eta$ and has the coefficient $\xi\mathsf U_\ell\,E/t^b$ with $x\le a+\ell-1$, $y\le b+\ell-1$, $s\le a-1$ in $E$. This is zero by Lemma~\ref{lem:primary} and \eqref{eq:S0}, since $b_\varphi=b+\ell$ and $\ah-1=a$.
\end{proof}

\begin{lemma}[Mixed products of transposed lifts]\label{lem:shiftmix}% uses def:shifted lem:testid lem:numerator lem:shifttests lem:primary lem:UV
Let $f$ and $f'$ be regular solutions in $\TA_\ell(\tau)$ and $\TB_{\ell'}(\tau')$, $\ell,\ell'\ge1$, with the polynomials $R_i^B$ of $f$ and $R_i^A$ of $f'$. Then for $i\ge0$,
$0\le g\le\max(i-1,0)$, $0\le h\le i$
\begin{equation}\label{eq:shiftmix}
\M(\xi\eta\,x^gy^hR_i^AR_0^B)=0 ,
\end{equation}
and the exchanged statement $\M(\xi\eta\,x^hy^gR_i^BR_0^A)=0$ holds.
\end{lemma}
\begin{proof}
The exchanged statement is \eqref{eq:shiftmix} for the table with exchanged names. Let $i\le\ell'$, since $R_i^A=0$ otherwise. Put $\mm=x^gy^h$ and use \eqref{eq:shiftA} (with $\ell'$ in place
of $\ell$). If $i\ge1$, then in $\mm s^{a-1}\mathsf U'_i$ we have $x\le(i-1)+(a-\ell')\le a-1$, $y\le i+(b-1-\ell')\le b-1$, $s=a-1$, $t\le b-1$. This is an allowed test for $R_0^B$ in
\eqref{eq:testB1}. If $i=\ell'$, then $\Rh'_{i+1}=0$ and we are done. So let $i\le\ell'-1$. We must show
\begin{equation}\label{eq:shiftgoal}
\M\big(v\mm\cdot\xi\Rh_1\cdot\eta\Rh'_{i+1}\big)=0 .
\end{equation}

Let $\mathsf N$ (in $\tau$) and $\mathsf N'$ (in $\tau'$) be the numerators of $f$ and $f'$. By Lemma~\ref{lem:numerator} and its exchange: $x\le a+1$, $y\le b-\ell$, $s\le a$, $t\le b$ in
$\mathsf N$, and $\mathsf N=0$ for $x=s=x_p$. In $\mathsf N'$ we have $y\le b+1$, $x\le a-\ell'$, $s\le a$, $t\le b$; $y\le b+1-\ell'+\nu$ in $[\tau'^\nu]\mathsf N'$ for $\nu\le\ell'$; and
$\mathsf N'=0$ for $y=t=y_q$. Put
\[
\mathfrak M=\M\Big(\frac{v\mm\mathsf N\mathsf N'}{(1+\tau v)(1+\tau'v)}\Big)=\sum_{\nu\ge0}\mathfrak M_\nu\tau'^\nu,\qquad\mathfrak M_\nu\in\K[[\tau]].
\]
By Lemma~\ref{lem:numerator}, 1, the left side of \eqref{eq:shiftgoal} is the coefficient of $\tau^{\ell-1}$ in $\mathfrak M_{\nu^*}$, $\nu^*=\ell'-1-i\ge0$. Since
\[
\frac{(\tau+\tau')v}{(1+\tau v)(1+\tau'v)}=\frac1{1+\tau v}+\frac1{1+\tau'v},
\]
we have
\begin{equation}\label{eq:shiftsum}
(\tau+\tau')\,\mathfrak M=\M\Big(\mm\mathsf N'\,\frac{\mathsf N}{1+\tau v}\Big)+\M\Big(\mm\mathsf N\,\frac{\mathsf N'}{1+\tau'v}\Big).
\end{equation}

\emph{First case: $i\ge1$ or $\ell'\ge2$.} In $\mm\mathsf N$ we have $x\le g+a+1\le a+\ell'-1$ (if $i\ge1$, then $g\le i-1\le\ell'-2$; if $i=0$, then $g=0$ and $\ell'\ge2$),
$y\le h+b-\ell\le b+\ell'-1$, $s\le a$, $t\le b$, and $\mm\mathsf N=0$ for $x=s=x_p$. So the second term in \eqref{eq:shiftsum} is zero by the exchanged Lemma~\ref{lem:testid}. For
$\nu\le\nu^*$ we have in $\mm[\tau'^\nu]\mathsf N'$: $x\le g+a-\ell'\le a-1$, $y\le h+b+1-\ell'+\nu\le h+b-i\le b$, $s\le a$, $t\le b$, and it is zero for $y=t=y_q$. So by
Lemma~\ref{lem:testid} the coefficient of $\tau'^\nu$ in the first term is zero. Hence $\tau\mathfrak M_0=0$ and $\tau\mathfrak M_\nu=\mathfrak M_{\nu-1}$ for $1\le\nu\le\nu^*$. So
$\mathfrak M_\nu=0$ for $\nu\le\nu^*$, and \eqref{eq:shiftgoal} holds.

\emph{Second case: $i=0$, $\ell'=1$, $\ell\ge2$.} For $i=0$ the statement \eqref{eq:shiftmix} is $\M(\xi\eta R_0^AR_0^B)=0$. It does not change under the exchange of the axes together with
the exchange of $f$ and $f'$. So the first case applies.

\emph{Third case: $i=0$, $\ell=\ell'=1$.} Now $\mm=1$ and $\nu^*=0$. Let $\mathfrak M_{00}$ be the value of $\mathfrak M$ at $\tau=\tau'=0$. We must show $\mathfrak M_{00}=0$. In
\eqref{eq:shiftsum} take the coefficient of $\tau^0\tau'^1$. On the left it is $\mathfrak M_{00}$. Put $\mathsf N^0=[\tau^0]\mathsf N$ and $\mathsf N'^1=[\tau'^1]\mathsf N'$. So
\[
\mathfrak M_{00}=\M\big(\mathsf N'^1\mathsf N^0\big)+[\tau'^1]\,\M\Big(\mathsf N^0\frac{\mathsf N'}{1+\tau'v}\Big).
\]
In $\mathsf N^0$ we have $x\le a+1-\ell=a$, $y\le b-1$, $s\le a$, $t\le b$, and it is zero for $x=s=x_p$. So the last term is zero by the exchanged Lemma~\ref{lem:testid} with $\ell'=1$ (there
$x\le a$, $y\le b$). In $\mathsf N'^1$ the exponent of $y$ can be $b+1$. By Lemma~\ref{lem:numerator}, 1, \eqref{eq:Z} and Lemma~\ref{lem:UV}, all exchanged,
$\mathsf N'^1=[\tau'^1]\,\eta\,(s^a\mathsf U'_{<b}+t^{b-1}\mathsf V'_{<a})$ with $y\le b-2$ in $\mathsf U'$, and $y\le b$, $x\le a-1$, $s\le a-1$ in $[\tau'^1]\mathsf V'_{<a}(x,y,s)$. So the
part of $\mathsf N'^1$ with $y^{b+1}$ is $y^{b+1}t^{b-1}\phi(x,s)$ with $x,s\le a-1$ in $\phi$. Put
\[
E=\mathsf N'^1+\big(y^{b+1}t^{b-1}+y^bt^b\big)\phi .
\]
Then $x\le a-1$, $y\le b$, $s\le a$, $t\le b$ in $E$, and $E=0$ for $y=t=y_q$. So Lemma~\ref{lem:testid} with $\ell=1$ at $\tau=0$ gives $\M(E\,\mathsf N^0)=0$. It remains to show
$\M\big(\mathsf N^0y^{b+1}t^{b-1}\phi\big)=0$ and $\M\big(\mathsf N^0y^bt^b\phi\big)=0$. We have $\mathsf N^0=\xi(t^b\mathsf U_1+s^{a-1}\mathsf V_1)$, because $\ell=1$. In both products
$s\le1+(a-1)+(a-1)$, so the $\mt$ part is free. In the first one $t\le b+(b-1)$, so it is zero. In the second one the $\ms$ part contains only the term with $t^{2b}$, whose coefficient is
$\xi\mathsf U_1\,y^b\phi(x,s)$. It is zero by Lemma~\ref{lem:primary} and \eqref{eq:S0} with $\ell=1$, $g\le a-1$, $h=b<b_\varphi$, $g'\le a-1$.
\end{proof}

\begin{definition}[The second space]\label{def:W2}% uses def:shifted
For $1\le\ell\le\min(a,b)$ let $\widetilde{\mathcal Z}^B_\ell$ be the space of the transposed lifts $R_0^B$ of the regular solutions in $\TA_\ell(\tau)$, and $\widetilde{\mathcal Z}^A_\ell$ the space
of the transposed lifts $R_0^A$ of the regular solutions in $\TB_\ell(\tau)$. Let $\cen$ be the space of the polynomials over $\K$ with $x,s\le a-1$ and $y,t\le b-1$, as in
Definition~\ref{def:W1} for $\ep=1$. Put
\begin{equation}\label{eq:W2}
\widetilde W=\cen+\sum_{\ell=1}^{\min(a,b)}\big(\widetilde{\mathcal Z}_\ell^A+(\widetilde{\mathcal Z}_\ell^B)^*\big).
\end{equation}
\end{definition}

\begin{proposition}[Properties of the second space]\label{prop:W2}% uses def:W2 def:system def:admissible lem:shifttests lem:shiftmix lem:like lem:rawtests lem:spdim lem:free
The space $\widetilde W$ is admissible, and
\[
\dim\widetilde W\ \ge\ z(|A|)z(|B|)+\sum_{\ell=1}^{\min(a,b)}\big(\tilde\sigma^A_\ell+\tilde\sigma_\ell^B\big).
\]
\end{proposition}
\begin{proof}
Each $D\in\widetilde W$ is
\begin{equation}\label{eq:DW2}
D=D_A+D_B^*,\qquad D_A=I_0+\sum_\ell R_0^{A,\ell},\qquad D_B=\sum_\ell R_0^{B,\ell},
\end{equation}
with $I_0\in\cen$ and transposed lifts $R_0^{A,\ell}\in\widetilde{\mathcal Z}^A_\ell$, $R_0^{B,\ell}\in\widetilde{\mathcal Z}^B_\ell$.

\step{1. The system.} Let $e_i^A$ be the sum of the $e_i^A$ of the lifts in $D_A$, for $i=0$ also of $I_0$, and let $e_i^B$ be the sum of the $e_i^B$ of the lifts in $D_B$. Then
$R_0^A=D_A$ and $R_0^B=D_B$. \emph{Bounds.} \eqref{eq:supB} follows from \eqref{eq:kindsS}: the first kind has $y\le b-1-i$ and $s=a$, the second kind has $i\ge1$, so
$y\le b-i=\min(b-i,b-1)$, and $t=b-1$, $s\le a-1$. \eqref{eq:supA} for the lifts is the exchanged statement, and it is clear for $I_0$. \emph{Tests.} For lifts,
\eqref{eq:testA1} to \eqref{eq:testB2} are Lemma~\ref{lem:shifttests}. For $I_0$ and $i=0$ the target in \eqref{eq:testA1} is free: $s\le1+(a-1)+(a-1)$, $t\le1+(b-1)+(b-1)$.
\emph{Mixed products.} For two lifts \eqref{eq:mixA} and \eqref{eq:mixB} are Lemma~\ref{lem:shiftmix}. The remaining products are $R_i^BI_0$, $i\ge1$. In $x^hy^gI_0$, $g\le i-1$, $h\le i$, we
have $x\le a+i-1$, $y\le b+i-2$, $s\le a-1$, $t\le b-1$. This is allowed in \eqref{eq:testB1}.

\step{2. (W2).} Let $D=D_A+D_B^*$ and $D'=D_A'+D_B'^*$ be as in \eqref{eq:DW2}. Then
$DD'^*=D_AD_A'^*+D_AD_B'+D_B^*D_A'^*+D_B^*D_B'$. By Lemma~\ref{lem:like} with $i=0$, $\M(\xi\eta D_AD_A'^*)=0$ and $\M(\xi\eta D_B'D_B^*)=0$. In $D_B^*$ and in $D_A'^*$ we have
$s\le a-1$, $t\le b-1$, so $\xi\eta D_B^*D_A'^*$ has free target. In $D_AD_B'$ the products of two lifts give zero by Lemma~\ref{lem:shiftmix} with $i=0$, and $I_0$ is an allowed test for
$D_B'$ in \eqref{eq:testB1} with $i=0$.

\step{3. The dimension.} We show that the sum \eqref{eq:W2} is direct and that the map from the regular solutions to the transposed lifts is injective. For a monomial let the \emph{target grade}
be $\max(s-a,t-b)$ and the \emph{source grade} $\max(x-a,y-b)$. By \eqref{eq:shift2} and \eqref{eq:raw}
\[
R_0^{B,\ell}=s\Rh_1=\sum_{i=1}^{\ell}v^{i-1}\big(s\,t^b\mathsf U_i+s^a\mathsf V_i\big).
\]
All monomials of $s\,t^b\mathsf U_i$ and of $s^a\mathsf V_i$ have the target grade zero. So each monomial of the $i$-th summand has the target grade $i-1$. In the same way $R_0^{A,\ell}$ is the sum
of the parts $v^{i-1}(t\,s^a\mathsf U'_i+t^b\mathsf V'_i)$ of the target grades $i-1$, $1\le i\le\ell$. The polynomials in $\cen$ and the reversed transposed lifts $(R_0^{B,\ell})^*$ have only
negative target grades, because $s\le a-1$ and $t\le b-1$ there. In the same way the polynomials in $\cen$ and the $R_0^{A,\ell}$ have only negative source grades.

Let a sum of members be zero, not all terms zero, and suppose that lifts of nonzero regular solutions occur. Suppose that one of them is in some $\widetilde{\mathcal Z}^A_\ell$. Let $\ell$ be the highest
such level and $f'\ne0$ its regular solution. The part of the target grade $\ell-1$ of the sum is $v^{\ell-1}(t\,s^a\mathsf U'_\ell+t^b\mathsf V'_\ell)$, and it is zero. In the first term $s=a$, in the
second one $s\le a-1$. So $\mathsf U'_\ell=\mathsf V'_\ell=0$, and the exchanged Lemma~\ref{lem:rawtests} gives $f'=0$, a contradiction. For the other lifts use the source grade in the same way.
So no lift occurs, and the sum is direct. The dimensions follow with $\dim\cen=a^2b^2$ and Lemma~\ref{lem:spdim}.
\end{proof}

\section{Common tools for the injectivity}\label{sec:common}

\noindent\textbf{Plan.} Let $D$ be in an admissible space and let $\val(D)=0$. As in the model case (Section~\ref{sec:model}) we first treat the symmetric polynomial $J=D+D^*$. It has the form
$J=R_0+R_0^*$, in some cases plus a central polynomial, and the $R_i$ are the tails of a sequence with tests. We show that $\xi\eta$ divides $J$ and that the quotient has the same form with
better bounds. Then the argument repeats, so $J$ is divisible by every power of $\xi\eta$ and is zero. After this $D=D^*$, and the same argument applies to $J=D$. One round has four parts.
\begin{enumerate}
\item \emph{Start.} An equation between the moments of $\overline J=J|_{t=y}$ and values of $\M$. It comes from Lemma~\ref{lem:sympair}.
\item \emph{First division.} $\overline J$ is divisible by every power of $\xi$. So $\eta\mid J$. On the way we get new tests with Taylor tails. In each step the square of a quotient is computed
twice, and all other terms cancel.
\item \emph{More tests.} From $\eta\mid J$ and the new tests we get $\M(\xi R_iE)=0$ for a large range of $E$, now without the factor $\eta$. The same holds with exchanged axes.
\item \emph{Division.} With these tests $J/(\xi\eta)$ has the same form, and the equation of the start holds for it.
\end{enumerate}
Parts 2 and 3 depend on the parity of the grid. For an even grid (Section~\ref{sec:even}) the two parts $A,B$ can be added, and the central polynomial is kept separate. For an odd grid
(Section~\ref{sec:odd}) the two parts must be kept separate and additional corner terms occur. Part 4 and the start of all rounds after the first one do not depend on the parity. They are in this
section, together with the Taylor tails. Figure~\ref{fig:order} shows the order of the inductions. The result is the following.

\begin{proposition}[Injectivity]\label{prop:inj}% uses sec:even sec:odd
Let the grid be even or odd, and let $D$ be in an admissible space. If $\val(D)=0$, then $D=0$.
\end{proposition}

The proof for an even grid is at the end of Section~\ref{sec:even}, and the proof for an odd grid is at the end of Section~\ref{sec:odd}.

\begin{proof}[Proof of Theorems~\ref{thm:first} and~\ref{thm:second} from Proposition~\ref{prop:inj}]
By Theorem~\ref{thm:count} each of the admissible spaces $W$ and $\widetilde W$ has a dimension at most $z(|A|)z(|B|)+X$. Compare this with the lower bounds in Propositions~\ref{prop:W1}
and~\ref{prop:W2}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\footnotesize},
  bx/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=48mm},
  sm/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=35mm},>={Stealth[length=2mm]}]
 \node[bx] (D) at (0,0) {$D$ in an admissible space, $\val(D)=0$.\\ Zero diagonal: Lemma \ref{lem:zerodiag}};
 \node[bx] (S) at (0,-2.0) {Start identity for $J$, both axes:\\ Lemmas \ref{lem:evstart1}, \ref{lem:evstart2}, \ref{lem:oddstart1}, \ref{lem:oneorient}};
 \node[bx] (F) at (0,-4.0) {First division: $\eta\mid J$, new tests.\\ Propositions \ref{prop:evfirst}, \ref{prop:oddfirst}};
 \node[bx] (T) at (0,-6.4) {More tests: $\M(\xi R_iE)=0$.\\ Lemmas \ref{lem:evall}, \ref{lem:oddall}};
 \node[bx] (Q) at (0,-8.4) {Division by $\xi\eta$:\\ Proposition \ref{prop:div}};
 \node[sm] (I) at (5.6,-4.0) {Inner induction on $j$ for $K_j=\overline J/\xi^j$, statements (i)$_j$ and (ii)$_j$. Step $j$ uses the steps before $j$};
 \node[sm] (W) at (5.6,-6.6) {Order of the values: larger weight, then larger $i$, then $s\le a-2$. After this the smaller totals};
 \node[sm] (N) at (-5.4,-5.2) {Next round with $J/(\xi\eta)$: Lemma \ref{lem:redstart}};
 \node[sm] (Two) at (-5.4,0) {First $J=D+D^*$, which gives $D=D^*$. Then $J=D$};
 \draw[->] (D)--(S); \draw[->] (S)--(F); \draw[->] (F)--(T); \draw[->] (T)--(Q);
 \draw[->] (Q)-|(N); \draw[->] (N)|-(S); \draw[->] (Two)--(D); \draw[<->] (F)--(I); \draw[<->] (T)--(W);
\end{tikzpicture}
\caption{The order of the inductions in Sections~\ref{sec:common} to~\ref{sec:odd}. The first division, the new tests and the division are done in each round for both axes, that is, also after the exchange of the axes
(not of the slots). Every arrow uses only statements about the same $J$ or an
earlier one. Each round lowers the degree of a nonzero $J$, so the loop can only end with $J=0$.}
\label{fig:order}
\end{figure}

\subsection{Taylor heads and tails}

Let $e_i$, $i\ge0$, be polynomials in $(x,y;s,t)$, zero for large $i$, and $R_i=\sum_{i'\ge i}v^{i'-i}e_{i'}$.

\begin{definition}[Taylor heads and tails]\label{def:shiftop}% uses def:slots
Let $\zeta$ be a new variable and $e(\zeta)=\sum_{i\ge0}e_i\zeta^i$. So $R_0=e(v)$, and the $R_i$ are the tails of $e$ at $\zeta=v$. Put
$\vartheta=\theta/y$, so that $v=xy+\theta=y(x+\vartheta)$. Expand $e$ at $\zeta=xy$ in powers of $\vartheta$:
\begin{equation}\label{eq:shiftop}
e\big(y(x+\vartheta)\big)=\sum_{j\ge0}e\sj j\,\vartheta^j,\qquad e\sj j=\sum_{i\ge j}\binom ijx^{i-j}y^ie_i ,
\qquad R\sj j=\sum_{j'\ge j}\vartheta^{j'-j}e\sj{j'} .
\end{equation}
The binomial coefficients are taken in $\F_2$. The $e\sj j$ are the \emph{Taylor heads} and the $R\sj j$ the \emph{Taylor tails} of the sequence. An upper index $A$ or $B$ is kept:
$R^A\sj j$ is made from the $e_i^A$, and so on.
\end{definition}

Since $y^{j'}$ divides $e\sj{j'}$, each $R\sj j$ is a polynomial, and $y^j$ divides it. By the definition
\begin{equation}\label{eq:recursion}
R\sj0=R_0,\qquad R\sj j=e\sj j+\frac\theta yR\sj{j+1}\quad(j\ge0),\qquad\frac\theta y=\xi+\frac{s\eta}y .
\end{equation}
On $t=y$ we have $\vartheta=\xi$. So on a common column the Taylor heads are the coefficients of the expansion of
$R_0$ in powers of $\xi$: $\overline{R_0}=\sum_j\xi^j\,\overline{e\sj j}$. This is the reason why they occur when
$\overline J$ is divided by the powers of $\xi$.

\begin{lemma}[Taylor tails and tails]\label{lem:recursion}% uses def:shiftop
For $j\ge1$
\begin{equation}\label{eq:taylortail}
R\sj j=\sum_{i\ge j}\binom{i-1}{j-1}x^{i-j}y^iR_i .
\end{equation}
\end{lemma}
\begin{proof}
For a polynomial $g(\zeta)=\sum_ig_i\zeta^i$ and two elements $c,w$
\begin{equation}\label{eq:divdiff}
\sum_{i\ge1}w^{i-1}\sum_{i'\ge i}c^{\,i'-i}g_{i'}=\sum_{i'}g_{i'}\frac{c^{\,i'}+w^{i'}}{c+w}=\frac{g(c)+g(w)}{c+w}.
\end{equation}
Let $z$ be a new variable. Use \eqref{eq:divdiff} for $g=e$, $c=v$, $w=y(x+z)$. Here $c+w=\theta+yz=y(\vartheta+z)$. So
\[
\sum_{i\ge1}y^i(x+z)^{i-1}R_i=\frac{e\big(y(x+\vartheta)\big)+e\big(y(x+z)\big)}{\vartheta+z}.
\]
Use \eqref{eq:divdiff} again for $g(\zeta)=e(y(x+\zeta))=\sum_je\sj j\zeta^j$, $c=\vartheta$, $w=z$. The right
side is $\sum_{j\ge1}z^{j-1}R\sj j$. Compare the coefficients of $z^{j-1}$.
\end{proof}

\subsection{Splitting maps}

\begin{definition}[Splitting maps]\label{def:split}% uses def:slots
Let $\Pi_1$ be the linear map on polynomials in $(x,y;s,t)$ that replaces $x^gs^{g'}$ by $x^{h-h'}s^{h'}$ with $h=g+g'$, $h'=\min(h,a-1)$, and leaves $y,t$. Let $\Pi_2$ be the map that replaces
$y^gt^{g'}$ by $y^{h-h'}t^{h'}$ with $h=g+g'$, $h'=\min(h,b-1)$, and leaves $x,s$.
\end{definition}

\begin{lemma}[Splitting]\label{lem:split}% uses def:split
$\Pi_1P$ depends only on $P|_{s=x}$ and has the same restriction to $s=x$. $\Pi_2P$ depends only on $P|_{t=y}$ and has the same restriction to $t=y$. $\Pi_1\Pi_2=\Pi_2\Pi_1$. The polynomial
$(1+\Pi_1)(1+\Pi_2)P$ is divisible by $\xi\eta$.
\end{lemma}
\begin{proof}
$\Pi_1$ replaces a monomial by one that has the same restriction to $s=x$, and the new monomial depends only on this restriction. The same holds for
$\Pi_2$ and $t=y$. The maps act on different pairs of variables, so they commute. So $(1+\Pi_1)P'$ vanishes at $s=x$ and $(1+\Pi_2)P'$ at $t=y$ for each $P'$. Use that the maps commute.
\end{proof}

\subsection{Reduced systems and the division}

The quotient $J/(\xi\eta)$ of each round belongs to a system of the following kind, for both parities of the grid.

\begin{definition}[Reduced system]\label{def:redsys}% uses def:grid def:functionals
A \emph{reduced system} consists of polynomials $e_i$, $i\ge0$, zero for large $i$, and a symmetric polynomial $I$, all in $(x,y;s,t)$ over $\K$, with
\begin{align}
e_i:\quad&x\le\ah-2-i,\quad y\le\bh-2-i,\quad s\le a-1,\quad t\le b-1;\label{eq:redb}\\
I:\quad&x,s\le\ah-2,\quad y,t\le\bh-2;\label{eq:redI}\\
\M(\xi\eta R_iE)&=0\quad\text{for }i\ge0,\ x\le a+i-1,\ y\le b+i-1,\ s\le a-1,\ t\le b-1 .\label{eq:redt}
\end{align}
Here $R_i=\sum_{i'\ge i}v^{i'-i}e_{i'}$, and $E$ is a monomial. The polynomial of the system is $J=R_0+R_0^*+I$.
\end{definition}

These conditions are invariant under the exchange of the axes. The monomials of $v^de_{i+d}$, the terms of \emph{grade} $d$ in $R_i$, have
\begin{equation}\label{eq:redgrade}
x\le\ah-2-i-d,\quad y\le\bh-2-i-d,\quad s\le a-1+d,\quad t\le b-1+d .
\end{equation}
So the four sums of $R_i$ are at most $|A|-3-i$, $|B|-3-i$, $k-3-i$, $k-3-i$, and the four sums of $J$ are at most $|A|-3$, $|B|-3$, $k-3$, $k-3$.

\begin{proposition}[Division]\label{prop:div}% uses def:redsys lem:split lem:free
Let the grid be even or odd. Let $e_i$, $i\ge0$, be polynomials over $\K$, zero for large $i$, with the tails $R_i$, and let $I$ be a symmetric polynomial over $\K$ with $x,s\le a-1$ and
$y,t\le b-1$. Put $J=R_0+R_0^*+I$. Let the following hold.
\begin{description}
\item[(D1)] In $e_i$ we have $x\le\ah-1-i$, $y\le\bh-1-i$, $s\le\ah-1$, $t\le\bh-1$. In $R_i$ we have $x+s\le|A|-2-i$ and $y+t\le|B|-2-i$. In $R_0$ we have $x\le a-1$ and $y\le b-1$.
\item[(D2)] $J$ is zero at all ordered crossings, and $\xi\eta$ divides $J$.
\item[(D3)] For every $i\ge1$ we have $\M(\xi R_iE)=0$ for each monomial $E$ with
\[
x\le a+i-2,\quad s\le a-1,\quad y\le b+i-2,\quad t\le b,\quad1\le\deg_yE+\deg_tE\le2b+i-2,
\]
and $\M(\eta R_iE)=0$ for each monomial $E$ with
\[
y\le b+i-2,\quad t\le b-1,\quad x\le a+i-1,\quad s\le a-1,\quad1\le\deg_xE+\deg_sE\le2a+i-2 .
\]
\end{description}
Then $J/(\xi\eta)$ is the polynomial of a reduced system. It is symmetric and zero at all ordered crossings.
\end{proposition}
\begin{proof}
By (D1) $e_i=0$ and $R_i=0$ for $i\ge\min(\ah,\bh)$.

\step{Step 1.} We show for $i\ge0$
\begin{equation}\label{eq:nofactor}
\M(R_iE)=0\quad\text{for }x\le a+i-1,\ y\le b+i-1,\ s\le a-1,\ t\le b-1 .
\end{equation}
For large $i$ it is true. In $\M(R_iE)=\M(e_iE)+\M(R_{i+1}vE)$ the first term has free target: $s\le(\ah-1)+(a-1)=|A|-2$, $t\le(\bh-1)+(b-1)=|B|-2$. Since $v=xy+\xi t+\eta x$,
\[
\M(R_{i+1}vE)=\M(R_{i+1}xyE)+\M(\xi R_{i+1}\,tE)+\M(\eta R_{i+1}\,xE).
\]
The monomial $tE$ has $x\le a+(i+1)-2$, $s\le a-1$, $y\le b+(i+1)-2$, $t\le b$ and $1\le\deg_y+\deg_t\le2b+(i+1)-2$. The monomial $xE$ has
$y\le b+(i+1)-2$, $t\le b-1$, $x\le a+(i+1)-1$, $s\le a-1$ and $1\le\deg_x+\deg_s\le2a+(i+1)-2$. So the second and the third term are zero by (D3) for the index $i+1$. And $xyE$ is in the
range of \eqref{eq:nofactor} for $i+1$. By descending induction \eqref{eq:nofactor} holds.

\step{Step 2.} On $t=y$ we have $J=0$, so $\overline{R_0}=\overline{R_0^*+I}$. In $R_0^*$ and in $I$ we have $s\le a-1$, by (D1). So $s\le a-1$ in $\overline{R_0}$. From
$v^iR_i=R_0+\sum_{d<i}v^de_d$ and $s\le\ah-1\le a$ in $e_d$ we get $s\le a-1+i$ in $\overline{v^iR_i}$,
and $\overline{v^i}=s^iy^i$. So $s\le a-1$ in $R_i|_{t=y}$ for all $i\ge0$. In the same way $t\le b-1$ in $R_i|_{s=x}$.

\step{Step 3.} Let $\Pi_1,\Pi_2$ be the maps of Definition~\ref{def:split}, and put
\[
l_i=(\Pi_1+\Pi_2+\Pi_1\Pi_2)R_i .
\]
By Lemma~\ref{lem:split} there are polynomials $Q_i$ with $R_i=\xi\eta Q_i+l_i$. In $l_i$ we have $x\le\ah-1-i$, $y\le\bh-1-i$, $s\le a-1$, $t\le b-1$. We check this for $i\le\min(\ah,\bh)-1$, since
$R_i=0$ otherwise. In $\Pi_1R_i$: $s\le a-1$ by definition; $x\le(|A|-2-i)-(a-1)=\ah-1-i$ or $x=0$, by the first sum of $R_i$; $y\le\bh-1-i$ as in $R_i$; $t\le b-1$ since $\Pi_1R_i$ depends only on
$R_i|_{s=x}$ (Step 2). The case $\Pi_2R_i$ is the exchange. $\Pi_1$ applied to $\Pi_2R_i$ keeps $y\le\bh-1-i$ and $t\le b-1$ and gives $s\le a-1$. It gives $x\le\ah-1-i$ as before, because $\Pi_2$ does
not change $x,s$. So $x\le\ah-2-i$, $y\le\bh-2-i$ in $Q_i$, because these bounds plus one hold in $\xi\eta Q_i=R_i+l_i$.

\step{Step 4.} Put $\tilde e_i=Q_i+vQ_{i+1}$. Then $\sum_{i'\ge i}v^{i'-i}\tilde e_{i'}=Q_i$, as $Q_i=0$ for large $i$. The bounds for $x,y$ in \eqref{eq:redb} hold for $\tilde e_i$. In
$\xi\eta\tilde e_i=e_i+l_i+vl_{i+1}$ we have $s\le a$, $t\le b$. So $s\le a-1$, $t\le b-1$ in $\tilde e_i$. For $E$ as in \eqref{eq:redt}, $\M(\xi\eta Q_iE)=\M(R_iE)+\M(l_iE)=0$ by
\eqref{eq:nofactor} and because $l_iE$ has free target. Finally $J=\xi\eta(Q_0+Q_0^*)+(l_0+l_0^*+I)$. So $\widetilde I=(l_0+l_0^*+I)/(\xi\eta)$ is a polynomial. The numerator is symmetric and has
$x,s\le\ah-1$, $y,t\le\bh-1$. So $\widetilde I$ is symmetric and satisfies \eqref{eq:redI}. The $\tilde e_i$ and $\widetilde I$ form a reduced system with the polynomial $J/(\xi\eta)$. The factor $\xi\eta$ is symmetric and not zero at an
ordered crossing.
\end{proof}

\subsection{The start of the next round}

\begin{lemma}[Start for the next rounds]\label{lem:redstart}% uses def:redsys lem:symdiag lem:half lem:sympair lem:sqrt lem:free
Let $J$ be the polynomial of a reduced system with the heads $\tilde e_i$ and the symmetric polynomial $\widetilde I$, and let $J$ be zero at all ordered crossings. Then $J$ is alternating,
and $\widetilde I$ has a half $\widetilde I^+$. The polynomials $e_0=\tilde e_0+\widetilde I^+$ and $e_i=\tilde e_i$, $i\ge1$, with $I=0$ form a reduced system with the polynomial $J=R_0+R_0^*$, and
\begin{equation}\label{eq:redstart}
\ang{\overline J}{x^{g'}s^gy^{h+h'}}=\M\big(\Delta_{g,g'}\,y^{h'}t^h\,R_0\big)\qquad(0\le g,g'\le\ah-1,\ 0\le h\le b,\ 0\le h'\le\bh-1).
\end{equation}
The exchanged formula holds too.
\end{lemma}
\begin{proof}
\emph{$J$ is alternating.} The four sums of $\xi yJ^2$ are at most $2|A|-5$, $2|B|-5$, $2k-5$, $2k-4$. So Lemma~\ref{lem:symdiag} applies. The right side of \eqref{eq:symdiag2} is zero. Indeed
$\frac{\Delta_{g,g'}}\xi\cdot\frac{y^ht^{h'}+y^{h'}t^h}\eta$ has $x,s\le a-1$ and $y,t\le b-1$ for the exponents there. So the part with the tail of index zero is zero by \eqref{eq:redt} with $i=0$. In its star and in
$\widetilde I$ we have $s\le\ah-2$, $t\le\bh-2$, so their parts have free target: $s\le(\ah-2)+a$, $t\le(\bh-2)+b$. In
$J(x,y;x,y)$ we have $x\le|A|-3$, $y\le|B|-3$. So $J$ is alternating. Then the left side of \eqref{eq:symdiag} is zero, so
\begin{equation}\label{eq:redJJ}
\M(\xi\eta J^2)=0 .
\end{equation}

\emph{Change of the centre.} $\widetilde I$ is $J$ plus a polynomial of the form $Q+Q^*$. So it is symmetric and zero for $s=x$, $t=y$, and $\widetilde I=\widetilde I^++(\widetilde I^+)^*$ with a
half that satisfies \eqref{eq:redI} (Lemma~\ref{lem:half}). The polynomials $e_i$ of the lemma satisfy \eqref{eq:redb}, since $\ah-2\le a-1$ and $\bh-2\le b-1$, and \eqref{eq:redt}
for $i=0$, because $\xi\eta\widetilde I^+E$ has free target: $s\le1+(\ah-2)+(a-1)$, $t\le1+(\bh-2)+(b-1)$. The tails with $i\ge1$ do not change. Now $J=G+G^*$ with $G=R_0$.

\emph{$\M(\xi\eta JG)=0$.} We have $J^2=G^2+(G^*)^2$, and $\xi\eta(G^*)^2$ has free target: $s\le1+2(\ah-2)\le|A|-2$, $t\le1+2(\bh-2)\le|B|-2$. So $\M(\xi\eta G^2)=0$ by \eqref{eq:redJJ}. For
$\M(\xi\eta GG^*)$ fix a monomial $E_1$ of $G^*$ of grade $d$. By \eqref{eq:redgrade} with exchanged slots
$x\le a-1+d$, $y\le b-1+d$, $s\le\ah-2-d$, $t\le\bh-2-d$. Write $G=\sum_{d'<d}v^{d'}e_{d'}+v^dR_d$. The terms with $d'<d$ have free target: $s\le1+d'+(a-1)+(\ah-2-d)\le|A|-3$, and in the same way
$t\le|B|-3$. The rest is $\M(\xi\eta R_dv^dE_1)$ with $x\le a+d-1$,
$y\le b+d-1$, $s\le\ah-2\le a-1$, $t\le\bh-2\le b-1$. This is zero by \eqref{eq:redt}.

\emph{Conclusion.} The four sums of $\xi yJG$ are at most $2|A|-5$, $2|B|-5$, $2k-5$, $2k-4$, so Lemma~\ref{lem:sympair} applies. Since $\xi yJG+\xi tJG^*=\xi\eta JG+\xi tJ^2$, it gives
$\sum_q\beta_q^2y_q\T_q(s\overline J^2)=\M(\xi tJ^2)$. By Lemma~\ref{lem:sqrt}, 1, with $P_1=0$, $P_2=J$ we get
$\ang{\overline J}{x^{g'}s^gy^{h+h'}}=\M(\Delta_{g,g'}y^{h'}t^hJ)$ for the exponents in \eqref{eq:redstart}. Here $R_0^*$ has free target: $s\le(\ah-2)+(\ah-1)\le|A|-2$, $t\le(\bh-2)+b=|B|-2$. This is
\eqref{eq:redstart}. All hypotheses are invariant under the exchange of the axes.
\end{proof}

\section{Injectivity for an even grid}\label{sec:even}

In this section $\ep=0$: $|A|=2a$, $|B|=2b$, $\ah=a$, $\bh=b$, $k=a+b$. The target of $P$ is free if $s\le2a-2$ and $t\le2b-2$. We prove
Proposition~\ref{prop:inj} for an even grid. \emph{Central} means $x,s\le a-1$ and $y,t\le b-1$.

\subsection{Even systems}

\begin{definition}[Even system]\label{def:evensys}% uses def:grid def:functionals
An \emph{even system} consists of polynomials $e_i(x,y;s,t)$, $i\ge0$, zero for large $i$, and a symmetric central polynomial $I$, all over $\K$. Put
$R_i=\sum_{i'\ge i}v^{i'-i}e_{i'}$. The bounds are
\begin{equation}\label{eq:evbounds}
e_i:\quad x\le a-1-i,\quad y\le b-1-i,\quad s\le a-1,\quad t\le b-1 ,
\end{equation}
and $\M(\xi\eta R_iE)=0$ holds for each $i\ge1$ and each monomial $E$ with $s\le a-1$, $t\le b-1$ and one of
\begin{equation}\label{eq:evtests}
\begin{array}{@{}l@{\quad}l@{}}
\textup{(E1)}&x\le a+i-2,\ y\le b+i-2;\\
\textup{(E2)}&x\le a+i-2,\ y=b+i-1,\ s\le a-2;\\
\textup{(E3)}&x=a+i-1,\ y\le b+i-2,\ t\le b-2 .
\end{array}
\end{equation}
There is no test for the tail $R_0$.
The polynomial of the system is
\begin{equation}\label{eq:evJ}
J=R_0+R_0^*+I .
\end{equation}
\end{definition}

These conditions are invariant under the exchange of the axes. A reduced system (Definition~\ref{def:redsys}) on an even grid is an even system. The monomials of $v^de_{i+d}$, the terms of grade $d$ in $R_i$, satisfy
\begin{equation}\label{eq:evgrade}
x\le a-1-i-d,\quad y\le b-1-i-d,\quad s\le a-1+d,\quad t\le b-1+d .
\end{equation}
So the four sums of $R_i$ are at most $2a-2-i$, $2b-2-i$, $k-2-i$, $k-2-i$, and those of $J$ are at most $2a-2,2b-2,k-2,k-2$. By \eqref{eq:taylortail} the Taylor tail $R\sj j$, $j\ge1$, is a sum of terms with, for some $d\ge0$,
\begin{equation}\label{eq:evshift}
x\le a-1-j-d,\quad y\le b-1-d,\quad s\le a-1+d,\quad t\le b-1+d ,
\end{equation}
and $e\sj j$ satisfies \eqref{eq:evshift} with $d=0$. The four sums of $R\sj j$ are at most $2a-2-j$, $2b-2$, $k-2-j$, $k-2$.

\begin{definition}[The functionals $\Psi_j$]\label{def:evPsi}% uses def:evensys def:shiftop
Let $E(x,s,y)$ be a polynomial with $x,s\le a-1$ and $y\le2b-1$. Replace in each monomial the power $y^h$ by $y^{h'}t^{h''}$ with $h'+h''=h$, $h'\le b-1$, $h''\le b$ (a \emph{split}), to get
$\widetilde E(x,y;s,t)$. Put $\Psi_j(E)=\M(\xi R\sj j\widetilde E)$ for $j\ge1$.
\end{definition}

\begin{lemma}[Splits and index steps, even grid]\label{lem:evshift}% uses def:evPsi lem:recursion lem:free
Let an even system be given, and let $j,j'\ge1$.
\begin{enumerate}
\item $\Psi_j(E)$ does not depend on the split. If $s\le a-2$ in $E$, the split $y^bt^{b-1}$ of $y^{2b-1}$ is allowed too.
\item If $x,s\le a-2$ in $E$, then $\Psi_j(E)=\Psi_{j+1}(\xi E)$.
\item $\M(\xi\eta R\sj jR\sj{j'}^*)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
1. Two adjacent splits of $y^h$ differ by $\eta y^{h'}t^{h''}$ with $h'\le b-2$, $h''\le b-1$. The summand $x^{i-j}y^iR_i$ of $R\sj j$, $i\ge j$, gives a test of $R_i$ with
$x\le(a-1)+i-j\le a+i-2$, $y\le b+i-2$, $s\le a-1$, $t\le b-1$. This is (E1). The additional split $y^bt^{b-1}$ differs from $y^{b-1}t^b$ by $\eta y^{b-1}t^{b-1}$. This gives
$y=b+i-1$ and $s\le a-2$, that is (E2).

2. Let $E=x^gs^{g'}y^h$, $g,g'\le a-2$, with the split $E'=x^gs^{g'}y^{h'}t^{h''}$. \emph{Case $h''\le b-1$.} By \eqref{eq:recursion}
\[
\M(\xi R\sj jE')=\M(\xi e\sj jE')+\M(\xi R\sj{j+1}\,\xi E')+\M\big(\xi\eta\tfrac{R\sj{j+1}}ysE'\big).
\]
In the first term the target is free: $s\le1+(a-1)+(a-2)$, $t\le(b-1)+(b-1)$. The second term is $\Psi_{j+1}(\xi E)$. In the third term the summand with $x^{i-j-1}y^{i-1}R_i$, $i\ge j+1$, is a test of
$R_i$ with $x\le a-2+i-j-1\le a+i-3$, $y\le b-1+i-1$, $s\le a-1$, $t\le b-1$. This is (E1). So it is zero.

\emph{Case $h''=b$.} Then $h'\le b-1$. Put $E''=yE'/t=x^gs^{g'}y^{h'+1}t^{b-1}$. We have $\M(\xi R\sj jE')=\M(\xi R\sj jE'')$ by 1, because $s\le a-2$. Now
$R\sj j=e\sj j+\big(x+\frac{st}y\big)R\sj{j+1}$. The term with $e\sj j$ is free, since $t\le b-1$ in $E''$. Next $\frac{st}yE''=sE'$. And $xE''$ may be replaced by $xE'$ in $\M(\xi R\sj{j+1}\,\cdot)$ by
1, since $s\le a-2$ and $x\le a-1$. The sum is $\M(\xi R\sj{j+1}\,\xi E')=\Psi_{j+1}(\xi E)$.

3. Fix a summand $x^{i-j}y^iR_i$ of $R\sj j$ and a monomial $E_1$ of grade $d$ in $R\sj{j'}^*$. By \eqref{eq:evshift} with exchanged slots $x\le a-1+d$, $y\le b-1+d$, $s\le a-1-j'-d$, $t\le b-1-d$ in
$E_1$. Write $R_i=\sum_{d'<d}v^{d'}e_{i+d'}+v^dR_{i+d}$. The terms with $d'<d$ have free target: $s\le1+d'+(a-1)+(a-1-j'-d)\le2a-2$, $t\le1+d'+(b-1)+(b-1-d)\le2b-2$. The rest is a test of $R_{i+d}$
with $x\le i-j+a-1+d\le a+(i+d)-2$, $y\le b+(i+d)-1$, $s\le a-1-j'\le a-2$, $t\le b-1$. This is (E1) or (E2).
\end{proof}

\begin{definition}[Start identity, even grid]\label{def:evstart}% uses def:evPsi def:crossings
Let the polynomial $J$ of an even system be alternating and zero at all ordered crossings, and put $K_0(x,s,y)=\overline J$. The system satisfies the \emph{start identity} if
\begin{equation}\label{eq:evstart}
\ang{K_0}{x^{g'}s^{g}y^h}=\Psi_1\big(y^h\Delta_{g,g'}\big)\qquad(0\le g,g'\le a-1,\ 0\le h\le2b-1).
\end{equation}
\end{definition}

\subsection{The first division}

\begin{proposition}[First division, even grid]\label{prop:evfirst}% uses def:evstart lem:evshift lem:recursion lem:compl lem:squares lem:half lem:mask lem:sqrt
Let an even system with the polynomial $J$ be given, let $J$ be alternating and zero at all ordered crossings, and let the start identity hold. Then $\eta\mid J$, and for every $j\ge1$
\begin{equation}\label{eq:evnew}
\M\big(\Delta_{g,g'}\,y^{h'}t^h\,R\sj j\big)=0\qquad(0\le g\le a,\ 0\le g'\le a-1,\ 0\le h\le b,\ 0\le h'\le b-1).
\end{equation}
\end{proposition}
\begin{proof}
In $K_0=\overline J$ we have $x+s\le2a-2$ and $y\le2b-2$. We show by induction on $j\ge0$:
\begin{description}
\item[$(\mathrm i)_j$] $K_j=K_0/\xi^j$ is a polynomial with $K_j\fl=K_j$ and $K_j(x,x,y)=0$;
\item[$(\mathrm{ii})_j$] $\ang{K_j}{x^{g'}s^gy^h}=\Psi_j(y^h\Delta_{g,g'}/\xi)$ for $0\le g,g'\le a-1$, $0\le h\le2b-1$, if $j\ge1$. For $j=0$ the right side is $\Psi_1(y^h\Delta_{g,g'})$.
\end{description}
Then $K_0$ is divisible by every power of $\xi$, so $K_0=0$ and all $K_j=0$. For $j\ge1$ we obtain on the way
\begin{equation}\label{eq:evmom}
\ang{K_j}{x^{g'}s^gy^{h+h'}}=\M(\Delta_{g,g'}\,y^{h'}t^h\,R\sj j)
\end{equation}
for the exponents in \eqref{eq:evnew}, and with $K_j=0$ this is \eqref{eq:evnew}.

For $j=0$, $(\mathrm i)_0$ holds because $J$ is alternating, and $(\mathrm{ii})_0$ is \eqref{eq:evstart}. Let $j\ge1$ and let the assertions hold for smaller indices.

\step{Step 1: $K_j(x,x,y)=0$.} By $(\mathrm i)_{j-1}$ $K_j$ is a polynomial with $K_j\fl=K_j$ and $x+s\le2a-2-j$. First,
\begin{equation}\label{eq:evsym}
\T_q(K_{j-1}(x,s,y_q)f)=0\quad\text{for each }q\in B\text{ and each }f(x,s)=f\fl\text{ with }x+s\le2a-2 .
\end{equation}
For $f=(xs)^g$, $g\le a-1$, use $(\mathrm{ii})_{j-1}$ with $g=g'$. Since $\Delta_{g,g}=0$, all $2b$ moments $\sum_q\beta_q^2y_q^h\T_q(\cdot)$, $h\le2b-1$, vanish, and each term vanishes
(Vandermonde). For $f=x^gs^{g'}+x^{g'}s^g$, $g\ne g'$, use \eqref{eq:compl} with $K_{j-1}x^gs^{g'}$, where $x+s\le4a-4$. The right side is zero because $K_{j-1}$ is zero at $x=s$. Now take $f=K_j$. Then
\[
0=\T_q(K_{j-1}K_j)=\T_q(\xi K_j^2)=\sum_p\alpha_p^2x_pK_j(x_p,x_p,y_q)^2
\]
by \eqref{eq:compl} with $xK_j^2$, $x+s\le4a-3$. By Lemma~\ref{lem:squares} $K_j(x_p,x_p,y_q)=0$. The degrees of $K_j(x,x,y)$ are at most $2a-2$ in $x$ and $2b-2$ in $y$. So $K_j(x,x,y)=0$.

\step{Step 2: a completion.} Put $\Lambda_0=y\overline I$ and $\Lambda_\nu=y(K_\nu+\overline{R\sj\nu}+\overline{R\sj\nu}\fl)$ for $1\le\nu\le j$. Since
$K_0=\overline{R_0}+\overline{R_0}\fl+\overline I$, this formula holds for $\nu=0$ too. By \eqref{eq:recursion} on $t=y$, $\overline{R\sj{\nu-1}}=\overline{e\sj{\nu-1}}+\xi\overline{R\sj\nu}$. So
\begin{equation}\label{eq:evcomp}
\xi\Lambda_\nu=\Lambda_{\nu-1}+y\big(\overline{e\sj{\nu-1}}+\overline{e\sj{\nu-1}}\fl\big)\qquad(1\le\nu\le j).
\end{equation}
Each $\Lambda_\nu$, $\nu\le j$, is a polynomial with $\Lambda_\nu\fl=\Lambda_\nu$ and $\Lambda_\nu(x,x,y)=0$, and $y\le2b-1$ in it. (For $\nu=0$ note that $\overline I(x,x,y)=0$, because $J$ is alternating.)
In $\Lambda_0$ and in $\overline{e\sj{\nu-1}}$ we have $x,s\le a-1$. By \eqref{eq:evcomp} $x,s\le a-2$ in $\Lambda_\nu$ for $\nu\ge1$. Let $\Lambda_j=\Lambda_j^++(\Lambda_j^+)\fl$ with a half
$\Lambda_j^+$ (Lemma~\ref{lem:half}). Put
\[
\mathfrak s_j=\ang{K_j}{y\,s\,K_j}=\sum_q\beta_q^2y_q\T_q\big(sK_j(x,s,y_q)^2\big).
\]
Since $K_j=K_{j-1}/\xi$ and $K_j/\xi$ is a polynomial, $\mathfrak s_j=\ang{K_{j-1}}{ysK_j/\xi}$. The polynomial $G=ysK_j/\xi$ satisfies $G+G\fl=yK_j$. Also
$G_2=y\overline{R\sj j}+\Lambda_j^+$ satisfies $G_2+G_2\fl=yK_j$. So $G+G_2$ is invariant under $\sharp$. In $G$ and in $G_2$ we have $x+s\le2a-2$. By \eqref{eq:evsym}, applied for each $q$,
\begin{equation}\label{eq:evs1}
\mathfrak s_j=\ang{K_{j-1}}{y\overline{R\sj j}}+\ang{K_{j-1}}{\Lambda_j^+}.
\end{equation}

\step{Step 3: expansion.} Let $0\le\nu\le j-1$ and let $f(x,s,y)$ have $x,s\le a-1$, $y\le2b-1$. Then
\begin{equation}\label{eq:evmove}
\ang{K_\nu}f=\Psi_{\nu+1}(f+f\fl).
\end{equation}
For $\nu=0$ this is $(\mathrm{ii})_0$. For $\nu\ge1$ it follows from $(\mathrm{ii})_\nu$ and Lemma~\ref{lem:evshift}, 2, because $x,s\le a-2$ in $(f+f\fl)/\xi$.
Also $\ang{K_\nu}{\xi f}=\ang{K_{\nu-1}}f$ for $\nu\ge1$ and every $f$. By \eqref{eq:recursion} on $t=y$, used $j$ times,
\[
y\overline{R\sj j}=\sum_{\nu=j}^{2j-1}\xi^{\nu-j}y\,\overline{e\sj\nu}+\xi^jy\,\overline{R\sj{2j}} .
\]
For $j\le\nu\le2j-1$ we have $0\le\nu-j\le j-1$ and
$\ang{K_{j-1}}{\xi^{\nu-j}y\overline{e\sj\nu}}=\ang{K_{2j-1-\nu}}{y\overline{e\sj\nu}}=\Psi_{2j-\nu}\big(y(\overline{e\sj\nu}+\overline{e\sj\nu}\fl)\big)$ by \eqref{eq:evmove}. The last term is
$\ang{K_0}{\xi y\overline{R\sj{2j}}}=\Xf(\xi tJR\sj{2j})$ by \eqref{eq:column}, because $J$ is zero at the ordered crossings.

For the half: $\ang{K_{j-1}}{\Lambda_j^+}=\Psi_j(\Lambda_j)$ by \eqref{eq:evmove}. By Lemma~\ref{lem:evshift}, 2, and \eqref{eq:evcomp}, for $1\le\nu\le j$,
\[
\Psi_{2j-\nu}(\Lambda_\nu)=\Psi_{2j-\nu+1}(\xi\Lambda_\nu)
=\Psi_{2j-(\nu-1)}(\Lambda_{\nu-1})+\Psi_{2j-(\nu-1)}\big(y(\overline{e\sj{\nu-1}}+\overline{e\sj{\nu-1}}\fl)\big).
\]
Start at $\nu=j$ and descend to $\nu=1$. Together
\begin{equation}\label{eq:evs2}
\mathfrak s_j=\Xf(\xi tJR\sj{2j})+\Psi_{2j}(y\overline I)
+\sum_{\nu=0}^{2j-1}\Psi_{2j-\nu}\big(y(\overline{e\sj\nu}+\overline{e\sj\nu}\fl)\big).
\end{equation}

\step{Step 4: the mask rule.} The four sums of $JR\sj{2j}$ are at most $4a-4-2j$, $4b-4$, $2k-4-2j$, $2k-4$. The factor $\xi t$ adds at most $1,1,2,1$. So Lemma~\ref{lem:mask} applies, and
\[
\Xf(\xi tJR\sj{2j})=\M(\xi tJR\sj{2j})+\M(\xi yJR\sj{2j}^*).
\]
In $R\sj{2j}^*$ we have $s\le a-1-2j$, $t\le b-1$ by \eqref{eq:evshift}. In $R_0^*$ and $I$ we have $s\le a-1$, $t\le b-1$. So in the second term $R_0^*+I$ has free target, and only
$\M(\xi yR\sj0R\sj{2j}^*)$ remains. For each central polynomial $E$ the polynomial $tE$ arises from $y\overline E$ by a split of each monomial of $E$, so $\M(\xi R\sj{2j}tE)=\Psi_{2j}(y\overline E)$. For
$E=I$ this cancels the second term of \eqref{eq:evs2}. For $E=e\sj\nu$ and $E=e\sj\nu^*$ the same holds with the index $2j-\nu$. So, with $\nu'=2j-\nu$,
\begin{equation}\label{eq:evs3}
\mathfrak s_j=\M(\xi tR\sj0R\sj{2j})+\M\big(\xi tR\sj{2j}R\sj0^*+\xi yR\sj0R\sj{2j}^*\big)
+\sum_{\substack{\nu+\nu'=2j\\0\le\nu\le2j-1}}\big[\M(\xi tR\sj{\nu'}e\sj\nu)+\M(\xi tR\sj{\nu'}e\sj\nu^*)\big].
\end{equation}

\step{Step 5: cancellation.} \emph{Direct terms.} Insert $e\sj\nu=R\sj\nu+\frac\theta yR\sj{\nu+1}$. In $\sum_{\nu=0}^{2j-1}R\sj{2j-\nu}R\sj\nu$ the products with $\nu\ne0,j$ occur twice, and
$R\sj{2j}R\sj0$ and $R\sj j^2$ remain. In $\sum_{\nu=0}^{2j-1}\frac\theta yR\sj{2j-\nu}R\sj{\nu+1}$ the index sum is the odd number $2j+1$ and both indices run through $1,\dots,2j$, so all products
occur twice. Hence $\sum\M(\xi tR\sj{\nu'}e\sj\nu)=\M(\xi tR\sj0R\sj{2j})+\M(\xi tR\sj j^2)$.

\emph{Reflected terms.} By \eqref{eq:recursion} and its form with exchanged slots, $R\sj\nu^*=e\sj\nu^*+\frac\theta tR\sj{\nu+1}^*$ (note $\theta^*=\theta$), we have for $\nu'\ge1$, $\nu\ge0$
\[
tR\sj{\nu'}R\sj\nu^*+yR\sj{\nu'-1}R\sj{\nu+1}^*=tR\sj{\nu'}e\sj\nu^*+y\,e\sj{\nu'-1}R\sj{\nu+1}^*,
\]
because the two terms $\theta R\sj{\nu'}R\sj{\nu+1}^*$ cancel. Multiply by $\xi$, apply $\M$, and sum over $\nu+\nu'=2j$, $1\le\nu'\le2j$. On the left the first products are
$tR\sj{\nu'}R\sj{2j-\nu'}^*$ for $1\le\nu'\le2j$, the second ones are $yR\sj{\nu'}R\sj{2j-\nu'}^*$ for $0\le\nu'\le2j-1$. For $1\le\nu'\le2j-1$ they give
$\M(\xi\eta R\sj{\nu'}R\sj{2j-\nu'}^*)=0$ by Lemma~\ref{lem:evshift}, 3. So the left side is the second term of \eqref{eq:evs3}. On the right $\M(\xi ye\sj{\nu'-1}R\sj{\nu+1}^*)$ has free target:
$s\le1+(a-1)+(a-2)$, $t\le(b-1)+(b-1)$. So the second term of \eqref{eq:evs3} is $\sum\M(\xi tR\sj{\nu'}e\sj\nu^*)$. Everything cancels except
\begin{equation}\label{eq:evs4}
\mathfrak s_j=\M(\xi tR\sj j^2).
\end{equation}

\step{Step 6: square roots.} Lemma~\ref{lem:sqrt}, 1, with $K=K_j$, $P_1=0$, $P_2=R\sj j$ gives \eqref{eq:evmom}. For $g\le a-1$ the right side is
$\Psi_j(y^{h+h'}\Delta_{g,g'}/\xi)$, and $h+h'$ takes all values $0,\dots,2b-1$. This is $(\mathrm{ii})_j$.
\end{proof}

\emph{Exchanged form.} If the start identity holds with exchanged axes, then $\xi\mid J$, and \eqref{eq:evnew} holds with exchanged axes, that is, with the polynomials
$\sum_{i\ge j}\binom{i-1}{j-1}y^{i-j}x^iR_i$ in place of $R\sj j$.

\subsection{More tests}

In this subsection an even system is given, and $J$ is symmetric and zero at all ordered crossings.

\begin{definition}[Boxes, even grid]\label{def:evbox}% uses def:evensys
For $i\ge1$ and a polynomial $E$ in $(x,y;s,t)$ put $\Phi_i(E)=\M(\xi R_iE)$. For a monomial $E$ put
\[
\tot(E)=\deg_yE+\deg_tE,\qquad\dfc_i(E)=2a-2+i-\deg_xE-\deg_sE .
\]
The \emph{box} $\mathfrak B_i$ is the set of the monomials $E$ with
\begin{equation}\label{eq:evbox}
x\le a+i-2,\quad s\le a-1,\quad y\le b+i-1,\quad t\le b,\quad\tot(E)\le2b+i-2 .
\end{equation}
So the \emph{deficit} $\dfc_i(E)$ is at least one in $\mathfrak B_i$.
\end{definition}

\begin{lemma}[Moves in a box]\label{lem:evmove}% uses def:evbox lem:free
For $E\in\mathfrak B_i$ with fixed exponents of $x$ and $s$ the value $\Phi_i(E)$ depends on the exponents of $y,t$ only through $\tot(E)$. If $E\in\mathfrak B_i$ and $s\le a-2$, then
$\Phi_i(E)=\Phi_{i+1}(E_1)$ for a monomial $E_1\in\mathfrak B_{i+1}$ with $\tot(E_1)=\tot(E)+1$ and $\dfc_{i+1}(E_1)=\dfc_i(E)$.
\end{lemma}
\begin{proof}
Two neighbouring monomials with the same $\tot$ and the same exponents of $x,s$ differ by $\eta E'$, where $y\le b+i-2$, $t\le b-1$ in $E'$. This is (E1). A representative with $t\le b-1$ exists, because
$\tot(E)\le(b+i-1)+(b-1)$. Take it. Then $\Phi_i(E)=\M(\xi e_iE)+\Phi_{i+1}(stE)$, and $\xi e_iE$ has free target: $s\le1+(a-1)+(a-2)$, $t\le(b-1)+(b-1)$. Put $E_1=stE$.
\end{proof}

\begin{lemma}[One weighted square, even grid]\label{lem:evsquare}% uses def:evbox lem:mask lem:sqrt lem:free
Let $\eta\mid J$. Let $i\ge1$, $0\le\mu,\nu\le i-1$ and $\mm=x^{2\mu}y^{2\nu}$. Then $\M(\xi t\mm R_i^2)$ is a sum of values $\Phi_{i'}(E)$, $i'\ge1$, with coefficients in $\K$, where $E\in\mathfrak B_{i'}$,
$\dfc_{i'}(E)\ge2i-2\mu$, and
\begin{equation}\label{eq:evtot}
\tot(E)\ge i'+1\qquad\text{or}\qquad\tot(E)\ge2\nu+1+\max(0,i'-2i).
\end{equation}
If all these values are zero, then
\begin{equation}\label{eq:evroot}
\Phi_i\big(x^\mu\,\tfrac{\Delta_{g,g'}}\xi\,y^{\nu+h'}t^h\big)=0\qquad(0\le g\le a,\ 0\le g'\le a-1,\ 0\le h\le b,\ 0\le h'\le b-1).
\end{equation}
\end{lemma}
\begin{proof}
Consider $\Xf(\xi tJ\mm R_{2i})$. It is zero, since $J$ is zero at the ordered crossings and $\xi\eta$ divides the argument. The four sums of $J\mm R_{2i}$ are at most $4a-4-2i+2\mu$, $4b-4-2i+2\nu$,
$2k-4-2i+2\mu$, $2k-4-2i+2\nu$, and $\xi t$ adds at most $1,1,2,1$. Since $2\mu,2\nu\le2i-2$, Lemma~\ref{lem:mask} applies:
\[
\M(\xi t\mm JR_{2i})+\M(\xi y\mm^*JR_{2i}^*)=0 .
\]
In $R_{2i}^*$ we have $s\le a-1-2i$, $t\le b-1-2i$. So $\M(\xi y\mm^*(R_0^*+I)R_{2i}^*)$ has free target: $s\le1+2\mu+(a-1)+(a-1-2i)$, $t\le2\nu+(b-1)+(b-1-2i)$. Hence
\begin{equation}\label{eq:evthree}
\M(\xi t\mm R_0R_{2i})=\M\big(\xi t\mm R_{2i}(R_0^*+I)\big)+\M(\xi y\mm^*R_0R_{2i}^*).
\end{equation}

\emph{First product.} Insert $e_{2i-i'}=R_{2i-i'}+vR_{2i-i'+1}$ in $\sum_{i'=1}^{2i}R_{i'}e_{2i-i'}$. The products $R_{i'}R_{2i+1-i'}$ occur twice, and of the products $R_{i'}R_{2i-i'}$ only $i'=2i$ and
$i'=i$ remain. So
\[
\M(\xi t\mm R_0R_{2i})=\M(\xi t\mm R_i^2)+\sum_{i'=1}^{2i}\Phi_{i'}(t\mm e_{2i-i'}).
\]
By \eqref{eq:evbounds} the monomials of $t\mm e_{2i-i'}$ have $x\le2\mu+a-1-2i+i'\le a+i'-3$, $s\le a-1$, $y\le2\nu+b-1-2i+i'\le b+i'-3$, $t\le b$ and $\tot\ge2\nu+1$. So the deficit is at least $2i-2\mu$.

\emph{Second product.} Fix a monomial $E_1$ of $R_0^*+I$. For some $d\ge0$ it has $x\le a-1+d$, $y\le b-1+d$, $s\le a-1-d$, $t\le b-1-d$, and it is divisible by $(xy)^d$: it comes from $(v^de_d)^*$, or $d=0$
for $I$. Write $R_{2i}=\sum_{d'<d}v^{d'}e_{2i+d'}+v^dR_{2i+d}$. The terms with $d'<d$ have free target: $s\le1+d'+(a-1)+(a-1-d)\le2a-2$, $t\le1+d'+(b-1)+(b-1-d)\le2b-2$. The rest is
$\Phi_{i'}(t\mm v^dE_1)$ with $i'=2i+d$. Here $x\le2\mu+a-1+d=a-1+i'-(2i-2\mu)$, $s\le a-1$, $y\le2\nu+b-1+d\le b+i'-3$, $t\le b$, $\tot\ge2\nu+1+2d$. So the deficit is at least $2i-2\mu$ and
$\tot\ge2\nu+1+(i'-2i)$.

\emph{Third product.} Fix a monomial $E_1$ of $R_{2i}^*$, from $(v^de_{2i+d})^*$. It has $x\le a-1+d$, $y\le b-1+d$, $s\le a-1-2i-d$, $t\le b-1-2i-d$, and it is divisible by $(xy)^d$. Write
$R_0=\sum_{d'\le d}v^{d'}e_{d'}+v^{d+1}R_{d+1}$. The terms with $d'\le d$ have free target: $s\le1+(a-1+d')+2\mu+(a-1-2i-d)\le2a-3$, $t\le(b-1+d')+2\nu+(b-1-2i-d)\le2b-4$. The rest is
$\Phi_{i'}(y\mm^*v^{d+1}E_1)$ with $i'=d+1$. Here $x\le a-1+d=a+i'-2$, $s\le(d+1)+2\mu+a-1-2i-d=a-(2i-2\mu)$, $y\le b+d=b+i'-1$, $t\le(d+1)+2\nu+b-1-2i-d\le b-2$, and
$\tot\ge1+(d+1)+d\ge i'+1$. (For $d=0$ this is $\tot\ge2=i'+1$.) So the deficit is at least $2i-2\mu$.

In all three products $\tot$ is at most the sum of the bounds of $y$ and $t$, and this is at most $2b+i'-3$. So all monomials are in the boxes. If all these values are zero, then
$\M(\xi t\mm R_i^2)=0$, and $\mm R_i^2=(x^\mu y^\nu R_i)^2$. Lemma~\ref{lem:sqrt}, 1, with $K=0$, $P_1=0$, $P_2=x^\mu y^\nu R_i$ gives $\M(\Delta_{g,g'}y^{h'}t^hx^\mu y^\nu R_i)=0$. This is
\eqref{eq:evroot}.
\end{proof}

We use two cases of \eqref{eq:evroot}:
\begin{equation}\label{eq:DeltaCases}
\frac{\Delta_{a,a-1}}\xi=x^{a-1}s^{a-1},\qquad\frac{\Delta_{a,g}}\xi=\sum_{g''=0}^{a-g-1}x^{g+g''}s^{a-1-g''}\quad(0\le g\le a-1).
\end{equation}
All monomials of the second polynomial have the same degree, the term $g''=0$ is $x^gs^{a-1}$, and the others have $s\le a-2$.

\begin{lemma}[All positive totals, even grid]\label{lem:evall}% uses lem:evmove lem:evsquare prop:evfirst
Let $\eta\mid J$ and let \eqref{eq:evnew} hold for all $j\ge1$. Then $\Phi_i(E)=0$ for all $i\ge1$ and all $E\in\mathfrak B_i$ with $\tot(E)\ge1$.
\end{lemma}
\begin{proof}
\step{First part: $\tot(E)\ge i-1$.} We prove $\Phi_i(E)=0$ for all $i\ge1$ and $E\in\mathfrak B_i$ with $\tot(E)\ge i-1$. We write $\dfc$ for $\dfc_i(E)$ and $\tot$ for $\tot(E)$, and give the pair $(i,E)$ the
\emph{weight}
\[
\wt(i,E)=\dfc \ \text{ if }\tot \ge i,\qquad\wt(i,E)=\min(\dfc ,i)\ \text{ if }\tot =i-1 .
\]
For large $i$ we have $R_i=0$. So only finitely many pairs are to be treated, and we may use induction in this order: first by decreasing weight; for equal weight by decreasing $i$; for equal weight and
$i$ the monomials with $s\le a-2$ before those with $s=a-1$.

\emph{$s\le a-2$.} By Lemma~\ref{lem:evmove} the value is $\Phi_{i+1}(E_1)$ with the same deficit and $\tot(E_1)={\tot}+1$. If $\tot \ge i$, the weight is the same. If $\tot =i-1$, then $\tot(E_1)=(i+1)-1$ and the
weight is $\min(\dfc ,i+1)\ge\min(\dfc ,i)$. The index is larger. So the value is zero.

\emph{$s=a-1$.} Then $\deg_xE=a-1+i-{\dfc} =:g\ge0$.
\begin{itemize}
\item \emph{$\dfc \le i$.} Use Lemma~\ref{lem:evsquare} with $\mu=i-{\dfc} $ and $\nu=i-1$. Here $0\le\mu\le i-1$ since $\dfc \ge1$, and $2i-2\mu=2{\dfc} $. We check that each pair $(i',E')$ there has $\tot(E')\ge i'-1$ and
a weight at least $2{\dfc} >\dfc $. If $\tot(E')\ge i'+1$, this is clear. In the other case $\tot(E')\ge2i-1+\max(0,i'-2i)$. For $i'<2i$ this is at least $i'$, and the weight is the deficit. For $i'\ge2i$ it is at
least $i'-1$, and the weight is at least $\min(2{\dfc} ,i')\ge2{\dfc} $, since $i'\ge2i\ge2{\dfc} $. So these values are zero, and \eqref{eq:evroot} holds. Take the pair $(a,a-1)$ there. The monomial is
$x^{\mu+a-1}s^{a-1}y^{i-1+h'}t^h$, where $\mu+a-1=g$, and $i-1+h+h'$ takes all values from $i-1$ to $2b+i-2$. So $\Phi_i(E)=0$ by Lemma~\ref{lem:evmove}.
\item \emph{$\dfc >i$, $\tot =i-1$.} The weight is $i$. Here $g\le a-2$. Use Lemma~\ref{lem:evsquare} with $\mu=0$, $\nu=i-1$, so $2i-2\mu=2i$. As before all $(i',E')$ have weight at least $2i>i$. Use
\eqref{eq:evroot} with the pair $(a,g)$, $h=h'=0$, and \eqref{eq:DeltaCases}. The terms with $s\le a-2$ have the same $i$, total, deficit and weight, and are in $\mathfrak B_i$, since $x\le a-1$. They are
zero by the first case. So the term $x^gs^{a-1}y^{i-1}$ gives zero.
\item \emph{$\dfc >i$, $\tot \ge i$.} The weight is $\dfc $, and $g\le a-2$. Use \eqref{eq:evnew} with $j=i$, the pair $(a,g)$, and $h+h'={\tot}-i$, $h,h'\le b-1$. This is possible since ${\tot}-i\le2b-2$. By
\eqref{eq:taylortail} it is
\[
\sum_{i'\ge i}\binom{i'-1}{i-1}\Phi_{i'}\Big(x^{i'-i}y^{i'+h'}t^h\frac{\Delta_{a,g}}\xi\Big)=0 .
\]
The monomials for $i'$ have $x\le i'-i+a-1\le a+i'-2$ for $i'\ge i$, $i\ge1$, $s\le a-1$, $y\le b+i'-1$, $t\le b-1$, the total ${\tot}+i'-i$, which is between $i'$ and $2b+i'-2$, and the deficit
$2a-2+i'-(i'-i)-(a-1+g)=\dfc $. So for $i'>i$ they have the same weight $\dfc $ and a larger index, and their values are zero. For $i'=i$ the coefficient is one, and the terms with $s\le a-2$ are zero by the first
case. So $\Phi_i(x^gs^{a-1}y^{i+h'}t^h)=0$.
\end{itemize}

\step{Second part: smaller totals.} Let $(\mathrm P_m)$, $m\ge1$, be the statement: $\Phi_i(E)=0$ for all $i\ge1$ and $E\in\mathfrak B_i$ with $\tot(E)\ge\min(i-1,m)$. By the first part $(\mathrm P_m)$
holds for large $m$, since $R_i=0$ for large $i$. Let $m\ge2$ and let $(\mathrm P_m)$ hold. We prove $(\mathrm P_{m-1})$. Only $\tot(E)=m-1$ and $i\ge m+1$ are new. Lemma~\ref{lem:evsquare} applies with
$\nu=m-1$ and any $\mu\le i-1$. Its pairs $(i',E')$ have $\tot(E')\ge i'+1$ or $\tot(E')\ge2m-1\ge m$, so their values are zero by $(\mathrm P_m)$. So \eqref{eq:evroot} holds.

If $s\le a-2$ in $E$, use Lemma~\ref{lem:evmove}: the total of $E_1$ is $m$, so the value is zero by $(\mathrm P_m)$. Let $s=a-1$ and $\deg_xE=g$. If $g\ge a-1$, take $\mu=g-(a-1)\le i-1$ and the pair
$(a,a-1)$, $h=h'=0$ in \eqref{eq:evroot}. If $g\le a-2$, take $\mu=0$, the pair $(a,g)$, $h=h'=0$, and \eqref{eq:DeltaCases}. The terms with $s\le a-2$ are already zero. So $\Phi_i(E)=0$.

By descent $(\mathrm P_1)$ holds. For $i\ge2$ this is the assertion, and for $i=1$ it is more.
\end{proof}

\emph{Exchanged form.} If $\xi\mid J$ and \eqref{eq:evnew} holds with exchanged axes, then for $i\ge1$ and all monomials $E$ with $y\le b+i-2$, $t\le b-1$, $x\le a+i-1$, $s\le a$ and
$1\le\deg_xE+\deg_sE\le2a+i-2$
\begin{equation}\label{eq:evalls}
\M(\eta R_iE)=0 .
\end{equation}

\subsection{The start identity}

The start identity contains the Taylor tail $R\sj1$. The equations that we get from Lemma~\ref{lem:sympair} contain $R_0$. The next lemma connects them.

\begin{lemma}[From the index zero to the first Taylor tail]\label{lem:evshift0}% uses def:evPsi lem:evshift def:system lem:free
Let $e_i$, $i\ge0$, be polynomials with \eqref{eq:evbounds} whose tails $R_i$ satisfy \textup{(E1)} and \textup{(E2)} for $i\ge1$. Let $E(x,s,y)$ have $x,s\le a-2$ and $y\le2b-1$.
\begin{enumerate}
\item Let $\M(\xi\eta R_0E')=0$ for each monomial $E'$ with $x\le a-1$, $y\le b-1$, $s\le a-2$, $t\le b-1$. (This is \eqref{eq:testA1} for $i=0$.) Then
$\M(\xi R_0\widetilde E)=\Psi_1(\xi E)$ for each split $\widetilde E$ of $E$ with $y\le b-1$, $t\le b$.
\item Let $\M(\xi\eta R_iE')=0$ for $i\ge1$ and each monomial $E'$ with
$x\le a+i-2$, $y\le b+i-1$, $s\le a-1$, $t\le b-1$. (This range is in \eqref{eq:testB1} if $t\le b-2$ and in \eqref{eq:testB2} if $t=b-1$.) Then
$\M(\xi R_0\widetilde E)=\Psi_1(\xi E)$ for each polynomial $\widetilde E(x,y;s,t)$ with $y\le b$, $t\le b-1$ and the powers of $x,s$ of $E$, such that $\widetilde E|_{t=y}=E$.
\end{enumerate}
Here $\Psi_1$ is the functional of Definition~\ref{def:evPsi}. By Lemma~\ref{lem:evshift}, 1, whose proof uses only \textup{(E1)} and \textup{(E2)}, it does not depend on the split.
\end{lemma}
\begin{proof}
By \eqref{eq:recursion} $R_0=e\sj0+\frac\theta yR\sj1$, and $e\sj0=\sum_i(xy)^ie_i$ has $x\le a-1$, $y\le b-1$, $s\le a-1$, $t\le b-1$.

1. Let $E'=x^gs^{g'}y^{h'}t^{h''}$ be a monomial of $\widetilde E$, so $g,g'\le a-2$, $h'\le b-1$, $h''\le b$. \emph{Case $h''\le b-1$.} We have
\[
\M(\xi R_0E')=\M(\xi e\sj0E')+\M(\xi R\sj1\,\xi E')+\M\big(\xi\eta\tfrac{R\sj1}ysE'\big).
\]
The first term has free target: $s\le1+(a-1)+(a-2)$, $t\le(b-1)+(b-1)$. The second term is the value of $\Psi_1$ at $\xi\,\overline{E'}$, because $\xi E'$ is a split. In the third term the summand $x^{i-1}y^{i-1}R_i$, $i\ge1$, is a test of $R_i$
with $x\le a+i-3$, $y\le b+i-2$, $s\le a-1$, $t\le b-1$. This is (E1). \emph{Case $h''=b$.} Put $E''=yE'/t=x^gs^{g'}y^{h'+1}t^{b-1}$. Then $E'+E''=\eta\,x^gs^{g'}y^{h'}t^{b-1}$, so
$\M(\xi R_0E')=\M(\xi R_0E'')$ by the hypothesis. Now $R_0=e\sj0+\big(x+\frac{st}y\big)R\sj1$. The term with $e\sj0$ is free, since $t\le b-1$ in $E''$. Next $\frac{st}yE''=sE'$. And $xE''$ may be
replaced by $xE'$ in $\M(\xi R\sj1\,\cdot)$ by Lemma~\ref{lem:evshift}, 1, since $s\le a-2$ and $x\le a-1$. The sum is $\M(\xi R\sj1\,\xi E')$, the value of $\Psi_1$ at $\xi\,\overline{E'}$. The sum over the monomials of $\widetilde E$ is $\Psi_1(\xi E)$.

2. Let $E'=x^gs^{g'}y^{h'}t^{h''}$ be a monomial of $\widetilde E$, so $g,g'\le a-2$, $h'\le b$, $h''\le b-1$. As in the first case of 1 the term $\xi e\sj0E'$ has free target. In
$\M\big(\xi\eta\frac{R\sj1}ysE'\big)$ the summand $x^{i-1}y^{i-1}R_i$, $i\ge1$, is tested with $x\le a+i-3$, $y\le b+i-1$, $s\le a-1$, $t\le b-1$. This is zero by the hypothesis. So
$\M(\xi R_0E')=\M(\xi R\sj1\,\xi E')$. If $h'\le b-1$, then $\xi E'$ is a split, and this is the value of $\Psi_1$ at $\xi\,\overline{E'}$. If $h'=b$, then $\xi E'$ differs from the split $\xi E't/y$ by $\eta$ times a
polynomial with $x,s\le a-1$, $y=b-1$, $t\le b-1$. For it the summand $x^{i-1}y^iR_i$ of $R\sj1$ is tested with $x\le a+i-2$, $y\le b+i-1$, $s\le a-1$, $t\le b-1$. This is zero by the hypothesis.
\end{proof}

\begin{lemma}[Systems of lift type on an even grid]\label{lem:evraw}% uses def:evensys def:system
Let a system of lift type on an even grid be given. Each of the three sequences $(e_i^A)$, $(e_i^B)$ and $(e_i^A+e_i^B)$ satisfies \eqref{eq:evbounds}, and its tails satisfy
\textup{(E1)}, \textup{(E2)} and \textup{(E3)} for $i\ge1$.
\end{lemma}
\begin{proof}
For $\ep=0$ the bounds \eqref{eq:supA} and \eqref{eq:supB} imply \eqref{eq:evbounds}. Let $i\ge1$. For $R_i^A$ the ranges (E1) and (E3) are in \eqref{eq:testA1} if $s\le a-2$ and in
\eqref{eq:testA2} if $s=a-1$, and (E2) is in \eqref{eq:testA1}. For $R_i^B$ the ranges (E1) and (E2) are in \eqref{eq:testB1} if $t\le b-2$ and in \eqref{eq:testB2} if $t=b-1$, and (E3) is in
\eqref{eq:testB1}.
\end{proof}

\begin{lemma}[Start for $D+D^*$, even grid]\label{lem:evstart1}% uses def:admissible lem:zerodiag lem:evraw lem:evshift0 lem:compl lem:mask def:evstart
Let $D$ be in an admissible space, $\val(D)=0$ and $J=D+D^*$. Take a system of lift type with $D=R_0^A+R_0^{B*}$ as in (W1). The polynomials $e_i=e_i^A+e_i^B$ and $I=0$
form an even system with the polynomial $J$. $J$ is alternating and zero at all ordered crossings. The start identity holds, and it holds with exchanged axes.
\end{lemma}
\begin{proof}
We have $R_0+R_0^*=D+D^*=J$. With Lemma~\ref{lem:evraw} we have an even system. The set of the ordered crossings is invariant under the exchange of the slots, so $\val(D^*)=0$ and
$\val(J)=0$. By Lemma~\ref{lem:zerodiag} $D(x,y;x,y)=0$. So $J$ is alternating.

\emph{Start identity.} Let $g,g'\le a-1$ and let $h\le b$, $h'\le b-1$ be given. On $t=y$ we have $J=D+D\fl$, and $\overline D$ is zero for $s=x$. By \eqref{eq:compl} with $f=x^gs^{g'}\overline D$,
$x+s\le4a-4$, $\T_q(x^{g'}s^g\overline D\fl)=\T_q(x^gs^{g'}\overline D)$ at $y=y_q$. So
\[
\ang{\overline J}{x^{g'}s^gy^{h+h'}}=\sum_q\beta_q^2y_q^{h+h'}\T_q\big(\Delta_{g,g'}\overline D|_{y=y_q}\big)=\Xf(\Delta_{g,g'}y^{h'}t^hD)
\]
by \eqref{eq:column}. The four sums of $\Delta_{g,g'}y^{h'}t^h$ are at most $2a-2$, $2b-1$, $k-1$, $k-2$. With \eqref{eq:sumsW}, which is $2a-2$, $2b-2$, $k-3$, $k-2$, Lemma~\ref{lem:mask} applies:
\[
\Xf(\Delta_{g,g'}y^{h'}t^hD)=\M(\Delta_{g,g'}y^{h'}t^hD)+\M(\Delta_{g,g'}y^ht^{h'}D^*).
\]
In $R_0^{B*}$ we have $s\le a-1$, $t\le b-2$, so $\Delta_{g,g'}y^{h'}t^hR_0^{B*}$ has free target. In $R_0^{A*}$ we have $s\le a-2$, $t\le b-1$, so $\Delta_{g,g'}y^ht^{h'}R_0^{A*}$ has free
target. What remains is
\[
\M\big(\Delta_{g,g'}y^{h'}t^hR_0^A\big)+\M\big(\Delta_{g,g'}y^ht^{h'}R_0^B\big).
\]
The polynomial $\Delta_{g,g'}/\xi$ has $x,s\le a-2$. By Lemma~\ref{lem:evraw}, by \eqref{eq:testA1} for $i=0$ and by \eqref{eq:testB1}, \eqref{eq:testB2} for $i\ge1$, Lemma~\ref{lem:evshift0}
applies: part 1 to the sequence $(e_i^A)$ and part 2 to the sequence $(e_i^B)$. So the two terms are the values of $\Psi_1$ of these two sequences at $y^{h+h'}\Delta_{g,g'}$, and their sum is
$\Psi_1(y^{h+h'}\Delta_{g,g'})$. This is \eqref{eq:evstart}.

\emph{Exchanged axes.} The polynomial $D^*=R_0^B+R_0^{A*}$ is, after the exchange of the axes, of the form (W1) for the table with exchanged names, because the definition of a system of lift
type is invariant under the exchange of the axes together with the letters $A,B$. It is zero at the ordered crossings and has zero diagonal. The proof above used only these properties of $D$. So it applies to
$D^*$. $J$ and the $e_i$ are the same.
\end{proof}

\begin{lemma}[Start for a symmetric $D$, even grid]\label{lem:evstart2}% uses def:admissible lem:zerodiag lem:evraw lem:evshift0 lem:like lem:sympair lem:sqrt lem:mask lem:half
Let $D$ be in an admissible space, $\val(D)=0$, $D=D^*$ and $J=D$. Take a system of lift type with $D=D_A+D_B^*$, $D_A=R_0^A$, $D_B=R_0^B$, and put $I=(D_A+D_B)^*$. Then $I$ is central and
alternating, $J$ is alternating, and the following holds.
\begin{enumerate}
\item The polynomials $e_i=e_i^A$, $i\ge0$, and $I$ form an even system with the polynomial $J$ that satisfies the start identity. Its tail of index zero is $D_A$.
\item The polynomials $e_0^A+I$ and $e_i^A$, $i\ge1$, and $I$ form an even system with the polynomial $J$ that satisfies the start identity with exchanged axes. Its tail of index zero is $D_B$.
\end{enumerate}
\end{lemma}
\begin{proof}
In $D_A$ we have $x\le a-2$, $y\le b-1$, and in $D_B$ we have $x\le a-1$, $y\le b-2$. So in $D_A^*$ and $D_B^*$ we have $s\le a-1$, $t\le b-1$. From $D_A+D_B^*=D=D^*=D_A^*+D_B$ we get
$D_A+D_B=D_A^*+D_B^*$. So $I=D_A^*+D_B^*$ is central, and
\[
D=D_A+D_A^*+I=D_B+D_B^*+I .
\]
So $I$ is symmetric. By Lemma~\ref{lem:zerodiag} $D(x,y;x,y)=0$. So $J$ and $I$ are alternating. Let $I^+$ be a half of $I$ (Lemma~\ref{lem:half}). Put $G=D_A+I^+$ and $G'=D_B+I^+$. Then
$J=G+G^*=G'+G'^*$.

\emph{Bounds.} By \eqref{eq:sumsW} and $D=D^*$ the last two sums of $D$ are at most $k-3$. In $G$ and in $G'$ the four sums are at most $2a-2$, $2b-2$, $k-2$, $k-2$. So the four sums of $\xi yJG$ are at
most $4a-3$, $4b-3$, $2k-4$, $2k-3$, and Lemma~\ref{lem:sympair} applies. After the exchange of the axes it applies to $G'$.

\emph{Claim: $\M(\xi\eta DG)=\M(\xi\eta DG')=0$.} By (W2) for the pair $(D,D)$
\[
0=\M(\xi\eta DD^*)=\M(\xi\eta D_AD_A^*)+\M(\xi\eta D_AD_B)+\M(\xi\eta D_B^*D_A^*)+\M(\xi\eta D_B^*D_B).
\]
The first and the last term are zero by Lemma~\ref{lem:like} with $i=0$. The third term has free target: $s\le1+(a-1)+(a-2)$, $t\le1+(b-2)+(b-1)$. So $\M(\xi\eta D_AD_B)=0$. With
$D=D_B+D_A^*$ we get $\M(\xi\eta DD_A)=\M(\xi\eta D_BD_A)+\M(\xi\eta D_A^*D_A)=0$, and with $D=D_A+D_B^*$ in the same way $\M(\xi\eta DD_B)=0$.

It remains to show $\M(\xi\eta DE)=0$ for each monomial $E$ of $I^+$. It is central, and it is not fixed by $*$. So it is not $x^{a-1}y^{b-1}s^{a-1}t^{b-1}$, and one of its four exponents is not
maximal. The four sums of $\xi\eta DE$ are at most $4a-3$, $4b-3$, $2k-3$, $2k-3$, and $\Xf(\xi\eta DE)=0$. So Lemma~\ref{lem:mask} gives $\M(\xi\eta DE)=\M(\xi\eta DE^*)$. Hence we may assume $s\le a-2$ or
$t\le b-2$ in $E$. Let $s\le a-2$. Then $\M(\xi\eta D_AE)=0$ by \eqref{eq:testA1} with $i=0$, and $\xi\eta D_B^*E$ has free target: $s\le1+(a-1)+(a-2)$, $t\le1+(b-2)+(b-1)$. Let $t\le b-2$. Then
$\M(\xi\eta D_BE)=0$ by \eqref{eq:testB1} with $i=0$, and $\xi\eta D_A^*E$ has free target. With $D=D_A+D_B^*=D_B+D_A^*$ this proves the claim.

\emph{The first system.} By Lemma~\ref{lem:evraw} the $e_i^A$ and $I$ form an even system. Its polynomial is $D_A+D_A^*+I=J$. Since $\xi yJG+\xi tJG^*=\xi\eta JG+\xi tJ^2$, Lemma~\ref{lem:sympair} and the claim give
$\sum_q\beta_q^2y_q\T_q(s\overline J^2)=\M(\xi tJ^2)$. By Lemma~\ref{lem:sqrt}, 1, with $P_1=0$, $P_2=J$, for $g,g'\le a-1$, $h\le b$, $h'\le b-1$
\[
\ang{\overline J}{x^{g'}s^gy^{h+h'}}=\M(\Delta_{g,g'}y^{h'}t^hD)=\M(\Delta_{g,g'}y^{h'}t^hD_A)=\Psi_1(y^{h+h'}\Delta_{g,g'}).
\]
Here $D_B^*$ has free target, since $s\le a-1$, $t\le b-2$ in it, and the last step is Lemma~\ref{lem:evshift0}, 1. This is the start identity.

\emph{The second system.} The polynomial $e_0^A+I$ is central, so \eqref{eq:evbounds} holds. The tails with $i\ge1$ are the $R_i^A$. The tail of index zero is $D_A+I=D_B$, and the polynomial of the
system is $D_B+D_B^*+I=J$. Exchange the axes. The exchanged Lemmas~\ref{lem:sympair} and~\ref{lem:sqrt} with $G'$ and the claim give the exchanged equation for the moments, with the polynomial
$D=D_B+D_A^*$. Here $D_A^*$ has free target, since $s\le a-2$, $t\le b-1$ in it. The tail $D_B$ satisfies \eqref{eq:testB1} for $i=0$, which is the exchanged hypothesis of
Lemma~\ref{lem:evshift0}, 1, and the $R_i^A$, $i\ge1$, satisfy (E1) and (E3), which are the exchanged (E1) and (E2). So the exchanged Lemma~\ref{lem:evshift0}, 1, gives the start identity with exchanged axes.
\end{proof}

\begin{lemma}[Reduced systems on an even grid]\label{lem:evnext}% uses def:redsys lem:evshift0 def:evstart
Let a reduced system with $I=0$ on an even grid be given. Let its polynomial $J=R_0+R_0^*$ be alternating and zero at all ordered crossings, and let \eqref{eq:redstart} and the exchanged formula hold. Then
it is an even system that satisfies the start identity and the start identity with exchanged axes.
\end{lemma}
\begin{proof}
For $\ep=0$ the bounds \eqref{eq:redb} imply \eqref{eq:evbounds}, and the ranges (E1), (E2), (E3) and the range in the hypothesis of Lemma~\ref{lem:evshift0}, 1, are in \eqref{eq:redt}. For $g,g'\le a-1$, $h\le b$,
$h'\le b-1$ the right side of \eqref{eq:redstart} is $\M\big(\xi R_0\cdot\frac{\Delta_{g,g'}}\xi y^{h'}t^h\big)=\Psi_1(y^{h+h'}\Delta_{g,g'})$ by that lemma. All hypotheses are invariant under the exchange of the axes.
\end{proof}

\subsection{Proof of Proposition \ref{prop:inj} for an even grid}

\begin{definition}[Prepared polynomial, even grid]\label{def:evprep}% uses def:evstart
$J$ is \emph{prepared} if it is alternating and zero at all ordered crossings, and if it is the polynomial of two even systems with the same $e_i$ for $i\ge1$, such that the first one satisfies the start
identity and the second one satisfies the start identity with exchanged axes. (The two systems may be equal.)
\end{definition}

\begin{proof}[Proof of Proposition~\ref{prop:inj} for an even grid]
\emph{Claim: a prepared $J$ is zero.} Apply Proposition~\ref{prop:evfirst} to the first system. So $\eta\mid J$, and \eqref{eq:evnew} holds. It contains only the $R_i$ with $i\ge1$. The exchanged form for the
second system gives $\xi\mid J$ and the exchanged \eqref{eq:evnew}. Since $\xi$ and $\eta$ are coprime, $\xi\eta\mid J$. Lemma~\ref{lem:evall} for the first system and its exchanged form \eqref{eq:evalls} for
the second system are statements on the common $R_i$, $i\ge1$. They contain (D3) of Proposition~\ref{prop:div}. (D1) holds for the first system by \eqref{eq:evbounds} and \eqref{eq:evgrade}, and (D2) holds. So
$J/(\xi\eta)$ is the polynomial of a reduced system, and it is zero at all ordered crossings. By Lemmas~\ref{lem:redstart} and~\ref{lem:evnext} it is prepared. Repeat. So $J$ is divisible
by $(\xi\eta)^h$ for every $h$, and $J=0$.

Let $D$ be in an admissible space and $\val(D)=0$. By Lemma~\ref{lem:evstart1} $D+D^*$ is prepared. So $D=D^*$. By Lemma~\ref{lem:evstart2} $D$ is prepared. So $D=0$.
\end{proof}
\section{Injectivity for an odd grid}\label{sec:odd}

In this section $\ep=1$: $|A|=2a+1$, $|B|=2b+1$, $\ah=a+1$, $\bh=b+1$, $k=a+b+1$. We prove Proposition~\ref{prop:inj} for an odd grid. The target of $P$ is free if $s\le2a-1$ and $t\le2b-1$. \emph{Central} means
$x,s\le a-1$ and $y,t\le b-1$.

\subsection{Two types of systems}

For an odd grid the conditions of Definition~\ref{def:system} are the following, for all $i\ge0$. In $e_i^A$ we have $x\le\min(a-i,a-1)$, $y\le b-1-i$, $s\le a-1$, $t\le b$, and [$x\le a-1-i$ or ($s=a-1$ and
$t\le b-1$)]. In $e_i^B$ we have $y\le\min(b-i,b-1)$, $x\le a-1-i$, $t\le b-1$, $s\le a$, and [$y\le b-1-i$ or ($t=b-1$ and $s\le a-1$)]. The tests are
\begin{equation}\label{eq:oddtests}
\begin{array}{@{}l@{\ }l@{}}
\eqref{eq:testA1}\ R_i^A:&x\le a+i-1,\ y\le b+i,\ s\le a-1,\ t\le b-1;\\
\eqref{eq:testA2}\ R_i^A,\ i\ge1:&x\le a+i-1,\ y\le b+i-1,\ s=a,\ t\le b-1;\\
\eqref{eq:testB1}\ R_i^B:&x\le a+i,\ y\le b+i-1,\ s\le a-1,\ t\le b-1;\\
\eqref{eq:testB2}\ R_i^B,\ i\ge1:&x\le a+i-1,\ y\le b+i-1,\ s\le a-1,\ t=b .
\end{array}
\end{equation}

\begin{definition}[Central system]\label{def:central}% uses def:system
A system is \emph{central} if $e_i^B=0$ for all $i$ and
\begin{align}
e_i^A:\quad&x\le a-1-i,\quad y\le b-1-i,\quad s\le a-1,\quad t\le b-1,\label{eq:cenb}\\
\M(\xi\eta R_i^AE)&=0\quad\text{for }x\le a+i-1,\ y\le b+i-1,\ s\le a-1,\ t\le b-1 .\label{eq:cent}
\end{align}
\end{definition}

So the polynomials $e_i=e_i^A$ of a central system form a reduced system with $I=0$ (Definition~\ref{def:redsys} for $\ep=1$), and each reduced system with $I=0$ on an odd grid is a central system. These conditions are invariant under the exchange of the axes (after the exchange we call the polynomials $e_i^A$ again). The bounds \eqref{eq:cenb} imply \eqref{eq:supA}. For both types of systems
\begin{equation*}\tag{T}\label{eq:T}
\begin{gathered}
\M(\xi\eta R^A_iE)=\M(\xi\eta R^B_iE)=\M(\xi\eta R_iE)=0\\
\text{for }i\ge0,\ x\le a+i-1,\ y\le b+i-1,\ s\le a-1,\ t\le b-1 .
\end{gathered}
\end{equation*}
For a system of lift type the terms of grade $d$ satisfy \eqref{eq:gradeA}, \eqref{eq:gradeB} with $\ah=a+1$, $\bh=b+1$, and the four sums \eqref{eq:foursums} are
\[
R_i^A:\ 2a-1-i,\ 2b-1-i,\ k-2-i,\ k-3-i,\qquad R_i^B:\ 2a-1-i,\ 2b-1-i,\ k-3-i,\ k-2-i .
\]
For a central system the terms of grade $d$ have $x\le a-1-i-d$, $y\le b-1-i-d$, $s\le a-1+d$, $t\le b-1+d$.

\begin{lemma}[Like products, both types]\label{lem:oddlike}% uses lem:like def:central
The conclusion of Lemma~\ref{lem:like} holds for two systems of lift type and for two central systems.
\end{lemma}
\begin{proof}
The first case is Lemma~\ref{lem:like}. For central systems a monomial $E_1$ of grade $d$ of $\widetilde R_0^{A*}$ has $x\le a-1+d$, $y\le b-1+d$, $s\le a-1-d$, $t\le b-1-d$. As in the proof of
Lemma~\ref{lem:like} the terms with $d'<d$ have free target, and $x^gy^hv^dE_1$ is a test in \eqref{eq:cent} for the index $i+d$, because $g,h\le i$.
\end{proof}

In the rest of this section a system is given, of lift type or central, and
\begin{equation}\label{eq:oddJ}
J=R_0+R_0^* .
\end{equation}
So $J$ is symmetric. The four sums of $J$ are at most $2a-1$, $2b-1$, $k-2$, $k-2$. For a central system they are at most $2a-2$, $2b-2$, $k-3$, $k-3$.

\begin{lemma}[Bounds of the Taylor tails]\label{lem:oddbounds}% uses def:shiftop def:system
$R^A\sj j$ is a sum of terms of grades $d\ge0$, each with
\begin{equation}\label{eq:shA}
\begin{array}{@{}lllll@{}}
\textup{(A$'$i)}&x\le a-1-j-d,&y\le b-1-d,&s\le a-1+d,&t\le b+d\quad\text{or}\\
\textup{(A$'$ii)}&x\le a-j-d,&y\le b-1-d,&s=a-1+d,&t\le b-1+d,
\end{array}
\end{equation}
and $R^B\sj j$ is a sum of terms with
\begin{equation}\label{eq:shB}
\begin{array}{@{}lllll@{}}
\textup{(B$'$i)}&y\le b-1-d,&x\le a-1-j-d,&t\le b-1+d,&s\le a+d\quad\text{or}\\
\textup{(B$'$ii)}&y\le b-d,&x\le a-1-j-d,&t=b-1+d,&s\le a-1+d .
\end{array}
\end{equation}
$e^A\sj j$, $e^B\sj j$ satisfy these bounds with $d=0$. In $R_0^A$ and $R_0^B$ always $x\le a-1$, $y\le b-1$. For $j\ge1$ the four sums of $R^A\sj j$ are at most $2a-1-j$, $2b-1$, $k-2-j$, $k-3$, and those of
$R^B\sj j$ at most $2a-1-j$, $2b-1$, $k-3-j$, $k-2$. For a central system the terms of $R\sj j$ have $x\le a-1-j-d$, $y\le b-1-d$, $s\le a-1+d$, $t\le b-1+d$.
\end{lemma}
\begin{proof}
For $j\ge1$ use \eqref{eq:taylortail} and multiply the bounds \eqref{eq:gradeA}, \eqref{eq:gradeB} of $v^de_{i+d}$ by $x^{i-j}y^i$. The Taylor heads are given by \eqref{eq:shiftop}.
\end{proof}

\begin{definition}[The functionals $\Psi_j$, odd grid]\label{def:oddPsi}% uses def:shiftop def:central
Let $E(x,s,y)$ be a polynomial with $x,s\le a-1$ and $y\le2b$. Take a polynomial $\widetilde E(x,y;s,t)$ with $y,t\le b$ and $x,s\le a-1$ such that $\widetilde E|_{t=y}=E$. Put
$\Psi_j(E)=\M(\xi R\sj j\widetilde E)$ for $j\ge0$.
\end{definition}

\begin{lemma}[Splits]\label{lem:oddsplit}% uses def:oddPsi
$\Psi_j(E)$ does not depend on the choice of $\widetilde E$, and the same holds with $R^A\sj j$ or $R^B\sj j$ in place of $R\sj j$. If $\widetilde E'(x,y;s,t)$ has $x,s\le a$, $y,t\le b$ and is divisible by
$\xi$, then $\M(R\sj j\widetilde E')=\Psi_j\big(\widetilde E'|_{t=y}/\xi\big)$.
\end{lemma}
\begin{proof}
Two choices differ by $\eta$ times a polynomial with $x,s\le a-1$, $y,t\le b-1$. The summand $x^{i-j}y^iR_i$ of $R\sj j$ is then tested with $x\le a-1+i-j$, $y\le b-1+i$, $s\le a-1$, $t\le b-1$, which is
\eqref{eq:T}. For the second assertion take $\widetilde E=\widetilde E'/\xi$.
\end{proof}

Let $h_{\max}=2b$ for a system of lift type and $h_{\max}=2b-1$ for a central system.

\begin{lemma}[Index step, odd grid]\label{lem:oddshift}% uses lem:oddsplit lem:recursion lem:free lem:oddbounds
Let $x,s\le a-2$ and $y\le h_{\max}$ in $E$. Then $\Psi_j(E)=\Psi_{j+1}(\xi E)$ for $j\ge0$.
\end{lemma}
\begin{proof}
We treat $R^A\sj j$ and $R^B\sj j$ separately, for a system of lift type. By Lemma~\ref{lem:oddsplit} we may choose the split $\widetilde E$ for each monomial of $E$ without a change of the powers of $x,s$.

\emph{$B$.} By \eqref{eq:recursion}
$\M(\xi R^B\sj j\widetilde E)=\M(\xi e^B\sj j\widetilde E)+\M(\xi R^B\sj{j+1}\,\xi\widetilde E)+\M\big(\xi\eta\frac{R^B\sj{j+1}}ys\widetilde E\big)$. The first term has free target: $s\le1+a+(a-2)$,
$t\le(b-1)+b$. In the third term the summand $x^{i-j-1}y^{i-1}R_i^B$, $i\ge j+1$, is tested with $x\le a-2+i-j-1$, $y\le b+i-1$, $s\le a-1$, $t\le b$. This is \eqref{eq:testB1} or \eqref{eq:testB2}.

\emph{$A$.} Let $\widetilde E'$ arise from $\widetilde E$ by the replacement of each monomial with $t=b$ by the same monomial times $y/t$. So $t\le b-1$ in $\widetilde E'$, and $y\le b+1$, where $y=b+1$ comes
only from $y^bt^b$. The difference $\widetilde E+\widetilde E'$ is $\eta$ times a polynomial with $y\le b$, $t\le b-1$, $x,s\le a-2$. We have
\[
\M(\xi R^A\sj j\widetilde E)=\M(\xi R^A\sj j\widetilde E'),\qquad\M(\xi R^A\sj{j+1}\,\xi\widetilde E)=\M(\xi R^A\sj{j+1}\,\xi\widetilde E'),
\]
because the tests of $R_i^A$ that occur have $x\le a-1+i-j$, $y\le b+i$, $s\le a-1$, $t\le b-1$, which is \eqref{eq:testA1}. (In the second equation $x\le a-1+i-j-1$.) Now insert \eqref{eq:recursion} with
$\widetilde E'$. The term $\xi e^A\sj j\widetilde E'$ has free target: $s\le1+(a-1)+(a-2)$, $t\le b+(b-1)$. In $\M\big(\xi\eta\frac{R^A\sj{j+1}}ys\widetilde E'\big)$ the tests of $R_i^A$, $i\ge j+1$, have
$x\le a-2+i-j-1$, $y\le b+i$, $s\le a-1$, $t\le b-1$. This is \eqref{eq:testA1}.

\emph{Central.} We may choose $\widetilde E$ with $y\le b$, $t\le b-1$, since $y\le2b-1$ in $E$. Then $\xi e\sj j\widetilde E$ has free target, and the tests in the third term have $y\le b+i-1$, $s\le a-1$,
$t\le b-1$. This is \eqref{eq:cent}.
\end{proof}

\begin{definition}[Start identity, odd grid]\label{def:oddstart}% uses def:crossings def:central
Let $J$ be alternating and zero at all ordered crossings, and put $K_0(x,s,y)=\overline J$. The system satisfies the \emph{start identity} if
\begin{equation*}\tag{S}\label{eq:S}
\ang{K_0}{x^{g'}s^gy^{h+h'}}=\M\big(\Delta_{g,g'}\,y^{h'}t^h\,R_0\big)\qquad(0\le g,g'\le a,\ 0\le h,h'\le b).
\end{equation*}
\end{definition}

\subsection{The first division}\label{sec:oddfirst}

\noindent\textbf{What is new.} The proof follows the six steps of Section~\ref{sec:even}. There are three differences. The square that remains at the end is $\xi y(R^A\sj j)^2+\xi t(R^B\sj j)^2$, because the two
parts need different factors. So we attach the factor $y$ to all $A$ parts and $t$ to all $B$ parts (bold letters). Second, the highest powers $s^a$ in the $B$ part and $x^a$ in the $A$ part are not free in all
products. They give \emph{corner terms}, that is, values of the functional $\col{\cdot}$ below. Third, there are products of an $A$ part with a $B$ part. In Step 6 a test lets us change the factor $y$ to $t$ in one
of them. Then the mixed products cancel in pairs, and the one that remains, with the tail $R_0^B$, vanishes by \eqref{eq:mixA}.
The following proof has nine steps. Steps 1, 2, 3 and 9 are Steps 1, 2, 3 and 6 of Section~\ref{sec:even} with other ranges. Step 4 is Step 4 there, with the like products in addition. Steps 5, 6 and 7 are new and take the
place of Step 5 there. Step 8 is the sum.

\begin{proposition}[First division, odd grid]\label{prop:oddfirst}% uses def:oddstart lem:oddshift lem:oddsplit lem:oddbounds lem:recursion lem:oddlike lem:compl lem:squares lem:half lem:mask lem:sqrt lem:free def:system
Let a system of lift type or a central system be given, let $J$ be alternating and zero at all ordered crossings, and let the start identity hold. Then $\eta\mid J$, and for every $j\ge0$
\begin{equation}\label{eq:oddnew}
\M(\Delta_{g,g'}\,y^{h'}t^h\,R\sj j)=0\qquad(0\le g,g'\le a,\ 0\le h,h'\le b).
\end{equation}
\end{proposition}
\begin{proof}
In $K_0=\overline J$ we have $x+s\le2a-1$ and $y\le2b-1$. We show by induction on $j\ge0$:
\begin{description}
\item[$(\mathrm i)_j$] $K_j=K_0/\xi^j$ is a polynomial with $K_j\fl=K_j$ and $K_j(x,x,y)=0$;
\item[$(\mathrm{ii})_j$] $\ang{K_j}{x^{g'}s^gy^{h+h'}}=\M(\Delta_{g,g'}y^{h'}t^hR\sj j)$ for $0\le g,g'\le a$, $0\le h,h'\le b$.
\end{description}
Then $K_0$ is divisible by every power of $\xi$, so $K_0=0$, all $K_j=0$, and $(\mathrm{ii})_j$ is \eqref{eq:oddnew}.

For $j=0$, $(\mathrm i)_0$ holds because $J$ is alternating, and $(\mathrm{ii})_0$ is \eqref{eq:S}. Let $j\ge1$ and let the assertions hold for smaller indices. By $(\mathrm{ii})_\nu$ and
Lemma~\ref{lem:oddsplit}, for $0\le\nu\le j-1$ and $f(x,s,y)$ with $x,s\le a$, $y\le2b$,
\begin{equation}\label{eq:oddmove}
\ang{K_\nu}f=\Psi_\nu\big((f+f\fl)/\xi\big).
\end{equation}

\step{Step 1: $K_j(x,x,y)=0$.} By $(\mathrm i)_{j-1}$ $K_j$ is a polynomial with $K_j\fl=K_j$ and $x+s\le2a-1-j$. First,
\begin{equation}\label{eq:oddsym}
\T_q(K_{j-1}(x,s,y_q)f)=0\quad\text{for each }q\in B\text{ and each }f(x,s)=f\fl\text{ with }x+s\le2a .
\end{equation}
For $f=(xs)^g$, $g\le a$, use $(\mathrm{ii})_{j-1}$ with $g=g'$. Since $\Delta_{g,g}=0$, all $2b+1$ moments $\sum_q\beta_q^2y_q^h\T_q(\cdot)$, $0\le h\le2b$, vanish, and each term vanishes (Vandermonde). For
$f=x^gs^{g'}+x^{g'}s^g$, $g\ne g'$, use \eqref{eq:compl} with $K_{j-1}x^gs^{g'}$, where $x+s\le4a-1$. The right side is zero because $K_{j-1}$ is zero at $x=s$. Now take $f=K_j$. Then
\[
0=\T_q(K_{j-1}K_j)=\T_q(\xi K_j^2)=\sum_p\alpha_p^2x_pK_j(x_p,x_p,y_q)^2
\]
by \eqref{eq:compl} with $xK_j^2$, $x+s\le4a-3$. By Lemma~\ref{lem:squares} $K_j(x_p,x_p,y_q)=0$. The degrees of $K_j(x,x,y)$ are at most $2a-1$ in $x$ and $2b-1$ in $y$. So $K_j(x,x,y)=0$.

\step{Step 2: a completion.} Put $\Lambda_0=0$ and $\Lambda_\nu=y(K_\nu+\overline{R\sj\nu}+\overline{R\sj\nu}\fl)$ for $1\le\nu\le j$. Since $K_0=\overline{R_0}+\overline{R_0}\fl$, this formula holds for $\nu=0$ too.
By \eqref{eq:recursion} on $t=y$, $\overline{R\sj{\nu-1}}=\overline{e\sj{\nu-1}}+\xi\overline{R\sj\nu}$. So
\begin{equation}\label{eq:oddcomp}
\xi\Lambda_\nu=\Lambda_{\nu-1}+y\big(\overline{e\sj{\nu-1}}+\overline{e\sj{\nu-1}}\fl\big)\qquad(1\le\nu\le j).
\end{equation}
Each $\Lambda_\nu$, $\nu\le j$, is a polynomial with $\Lambda_\nu\fl=\Lambda_\nu$, $\Lambda_\nu(x,x,y)=0$, and $y\le h_{\max}$. In $\overline{e\sj{\nu-1}}$ we have $x,s\le a$. By \eqref{eq:oddcomp} $x,s\le a-1$ in
$\Lambda_\nu$. Let $\Lambda_j=\Lambda_j^++(\Lambda_j^+)\fl$ with a half $\Lambda_j^+$ (Lemma~\ref{lem:half}). Put
\[
\mathfrak s_j=\ang{K_j}{y\,s\,K_j}=\sum_q\beta_q^2y_q\T_q\big(sK_j(x,s,y_q)^2\big).
\]
Since $K_j=K_{j-1}/\xi$ and $K_j/\xi$ is a polynomial, $\mathfrak s_j=\ang{K_{j-1}}{ysK_j/\xi}$. The polynomial $G=ysK_j/\xi$ satisfies $G+G\fl=yK_j$. Also $G_2=y\overline{R\sj j}+\Lambda_j^+$ satisfies
$G_2+G_2\fl=yK_j$. So $G+G_2$ is invariant under $\sharp$. In $G$ and in $y\overline{R\sj j}$ we have $x+s\le2a-1-j$, and in $\Lambda_j^+$ $x+s\le2a-2$. By \eqref{eq:oddsym}, applied for each $q$,
\begin{equation}\label{eq:odds1}
\mathfrak s_j=\ang{K_{j-1}}{y\overline{R\sj j}}+\ang{K_{j-1}}{\Lambda_j^+}.
\end{equation}

\step{Step 3: expansion.} Put
\begin{equation}\label{eq:bold}
\be\sj\nu=y\,e^A\sj\nu+t\,e^B\sj\nu,\qquad\bR\sj\nu=y\,R^A\sj\nu+t\,R^B\sj\nu,\qquad\nabla_\nu=\frac{\be\sj\nu+\be\sj\nu\fl}\xi .
\end{equation}
By \eqref{eq:shA}, \eqref{eq:shB} with $d=0$, $\be\sj\nu$ has $x,s\le a$ and $y,t\le b$, so $\nabla_\nu$ has $x,s\le a-1$ and $y,t\le b$. Also $\overline{\be\sj\nu}=y\overline{e\sj\nu}$,
$\overline{\bR\sj\nu}=y\overline{R\sj\nu}$ and $\bR\sj\nu=\be\sj\nu+\frac\theta y\bR\sj{\nu+1}$. So
\[
y\overline{R\sj j}=\sum_{\nu=j}^{2j-1}\xi^{\nu-j}\,\overline{\be\sj\nu}+\xi^j\,\overline{\bR\sj{2j}} .
\]
Note $\ang{K_\nu}{\xi f}=\ang{K_{\nu-1}}f$ for $\nu\ge1$ and every $f$. For $j\le\nu\le2j-1$ we have $0\le\nu-j\le j-1$ and
$\ang{K_{j-1}}{\xi^{\nu-j}\overline{\be\sj\nu}}=\ang{K_{2j-1-\nu}}{\overline{\be\sj\nu}}=\M(\xi R\sj{2j-1-\nu}\nabla_\nu)$ by \eqref{eq:oddmove}. The last term is
$\ang{K_0}{\xi\overline{\bR\sj{2j}}}=\Xf(\xi J\bR\sj{2j})$ by \eqref{eq:column}, because $J$ is zero at the ordered crossings.

For the half: $\ang{K_{j-1}}{\Lambda_j^+}=\Psi_{j-1}(\Lambda_j/\xi)=\Psi_j(\Lambda_j)$ by \eqref{eq:oddmove} and Lemma~\ref{lem:oddshift}, since $x,s\le a-2$ and $y\le h_{\max}$ in $\Lambda_j/\xi$. For $1\le\nu\le j$, by
\eqref{eq:oddcomp}, $\Psi_{2j-\nu}(\Lambda_\nu)=\Psi_{2j-\nu}(\Lambda_{\nu-1}/\xi)+\Psi_{2j-\nu}(\overline{\nabla_{\nu-1}})$, and for $\nu\ge2$
$\Psi_{2j-\nu}(\Lambda_{\nu-1}/\xi)=\Psi_{2j-(\nu-1)}(\Lambda_{\nu-1})$ by Lemma~\ref{lem:oddshift}. Start at $\nu=j$ and descend to $\nu=1$, where $\Lambda_0=0$. We get
$\Psi_j(\Lambda_j)=\sum_{\nu=0}^{j-1}\M(\xi R\sj{2j-1-\nu}\nabla_\nu)$. Together
\begin{equation}\label{eq:odds2}
\mathfrak s_j=\Xf(\xi J\bR\sj{2j})+\sum_{\nu+\nu'=2j-1}\M(\xi R\sj{\nu'}\nabla_\nu).
\end{equation}
Here and below $\nu,\nu'\ge0$ in the sums.

\step{Step 4: the mask rule.} By Lemma~\ref{lem:oddbounds} the four sums of $\bR\sj{2j}$ are at most $2a-1-2j$, $2b$, $k-2-2j$, $k-2$. With the sums of $J$ and $\xi$ we get at most $4a-1-2j$, $4b-1$,
$2k-3-2j$, $2k-3$ for $\xi J\bR\sj{2j}$. So Lemma~\ref{lem:mask} applies:
\[
\Xf(\xi J\bR\sj{2j})=\M(\xi J\bR\sj{2j})+\M(\xi J\bR\sj{2j}^*).
\]
In $\bR\sj{2j}$ we have $x\le a-2j$, $y\le b$, and in $R_0$ $x\le a-1$, $y\le b-1$. So $\xi R_0^*\bR\sj{2j}^*$ has free target. Moreover
\[
R_0^*\bR\sj{2j}+R\sj{2j}\bR\sj0^*=\eta\big(R^A\sj{2j}R_0^{A*}+R^B\sj{2j}R_0^{B*}\big),
\]
because the products of an $A$ part with a $B$ part occur twice with the same factor. The summands $x^{i-2j}y^iR_i^A$ of $R^A\sj{2j}$ satisfy the hypothesis of Lemma~\ref{lem:oddlike}, since $i\ge2j\ge1$, and
the same holds for $B$. So $\M(\xi R_0^*\bR\sj{2j})=\M(\xi R\sj{2j}\bR\sj0^*)$, and
\begin{equation}\label{eq:odds3}
\mathfrak s_j=\M(\xi R\sj0\bR\sj{2j})+\M\big(\xi R\sj{2j}\bR\sj0^*+\xi R\sj0\bR\sj{2j}^*\big)+\sum_{\nu+\nu'=2j-1}\M(\xi R\sj{\nu'}\nabla_\nu).
\end{equation}

\step{Step 5: from $\nabla_\nu$ to $\be\sj\nu+\be\sj\nu^*$.} For a polynomial $G(x,y,t)$ put
\begin{equation}\label{eq:col}
\col G=\sum_{p,q,q'}\alpha_p\beta_q\beta_{q'}\,\ro(pq,q'0)\,G(x_p,y_q,y_{q'}).
\end{equation}
By Lemma~\ref{lem:free} $\col G$ is the $\mt$ part of $\M(s^{2a}G)$. For a system of lift type let
\begin{equation}\label{eq:corner}
\varkappa_\nu(x,y,t)=[s^a]\,e^B\sj\nu,\qquad\varpi(y,t)=[x^as^{a-1}]\,e^A\sj0 .
\end{equation}
By \eqref{eq:shA}, \eqref{eq:shB} with $d=0$: $x\le a-1$, $y,t\le b-1$ in $\varkappa_\nu$; $y,t\le b-1$ in $\varpi$; the power $x^a$ occurs in $e\sj\nu$ only for $\nu=0$, and its part is $x^as^{a-1}\varpi$; and $s^a$
occurs only in $e^B\sj\nu$. For a central system put $\varkappa_\nu=\varpi=0$. \emph{Claim: for $\nu,\nu'\ge0$}
\begin{equation}\label{eq:odds4}
\M(\xi R\sj{\nu'}\nabla_\nu)=\M\big(\xi R\sj{\nu'+1}(\be\sj\nu+\be\sj\nu^*)\big)+\col{y\varkappa_{\nu'}\varkappa_\nu}+[\nu=0]\,\col{y\,x^{a-1}\varkappa_{\nu'}\,\varpi\fr}.
\end{equation}

Put $\Omega_\nu=(\be\sj\nu\fl+\be\sj\nu^*)/\eta$. It is a polynomial, since $\be\sj\nu\fl$ and $\be\sj\nu^*$ agree on $t=y$, and $x,s\le a$, $y,t\le b-1$ in it. So
\begin{equation}\label{eq:nabla}
\xi\nabla_\nu=\be\sj\nu+\be\sj\nu^*+\eta\Omega_\nu .
\end{equation}

\emph{The part with $R^A\sj{\nu'}$.} As in Lemma~\ref{lem:oddshift} let $\nabla'_\nu$ arise from $\nabla_\nu$ when each monomial with $t=b$ is multiplied by $y/t$. The monomials of $\be\sj\nu$ with $y^bt^b$ come
from (A$'$i) and (B$'$ii) with $d=0$, and there $x,s\le a-1$. So the monomials of $\nabla_\nu$ with $y^bt^b$ have $x,s\le a-2$. So $\nabla_\nu+\nabla'_\nu=\eta G_1$, where $G_1$ has $t\le b-1$ and either $x,s\le a-1$,
$y\le b-1$, or $x,s\le a-2$, $y=b$. The tests of $R_i^A$ in $\M(\xi\eta R^A\sj{\nu'}G_1)$ are in \eqref{eq:testA1}. By \eqref{eq:recursion}
\[
\M(\xi R^A\sj{\nu'}\nabla_\nu)=\M(\xi R^A\sj{\nu'}\nabla'_\nu)=\M(\xi e^A\sj{\nu'}\nabla'_\nu)+\M(\xi R^A\sj{\nu'+1}\,\xi\nabla'_\nu)
+\M\big(\xi\eta\tfrac{R^A\sj{\nu'+1}}ys\nabla'_\nu\big).
\]
The first term has free target: $s\le1+(a-1)+(a-1)$, $t\le b+(b-1)$. In the last term $R_i^A$, $i\ge\nu'+1$, is tested with $x\le a-1+i-\nu'-1$, $t\le b-1$, and [$s\le a$, $y\le b+i-1$ or $s\le a-1$, $y\le b+i$].
This is \eqref{eq:testA1} or \eqref{eq:testA2}. And $\xi\nabla'_\nu=\be\sj\nu+\be\sj\nu^*+\eta(\Omega_\nu+\xi G_1)$. Here $\Omega_\nu+\xi G_1$ has $x\le a$, $t\le b-1$, and [$s\le a$, $y\le b-1$ or $s\le a-1$,
$y=b$]. In $\M(\xi\eta R^A\sj{\nu'+1}(\Omega_\nu+\xi G_1))$ the tests of $R_i^A$, $i\ge\nu'+1$, have $x\le a+i-\nu'-1\le a+i-1$, and they are in \eqref{eq:testA1} or \eqref{eq:testA2}. So
\[
\M(\xi R^A\sj{\nu'}\nabla_\nu)=\M\big(\xi R^A\sj{\nu'+1}(\be\sj\nu+\be\sj\nu^*)\big).
\]
For a central system $e\sj\nu=e^A\sj\nu$ has $x,s\le a-1$, $y,t\le b-1$, so $\be\sj\nu$ has $t\le b-1$, $\nabla_\nu$ has $x,s\le a-2$, $t\le b-1$, and $\Omega_\nu$ has $x,s\le a-1$, $y,t\le b-1$. The same
computation with $\nabla'_\nu=\nabla_\nu$ uses only \eqref{eq:cent}. This proves \eqref{eq:odds4} for central systems.

\emph{The part with $R^B\sj{\nu'}$.} By \eqref{eq:recursion} and \eqref{eq:nabla}
\begin{equation}\label{eq:partB}
\begin{aligned}
\M(\xi R^B\sj{\nu'}\nabla_\nu)={}&\M(\xi e^B\sj{\nu'}\nabla_\nu)+\M\big(\xi R^B\sj{\nu'+1}(\be\sj\nu+\be\sj\nu^*)\big)\\
&+\M\Big(\xi\eta\frac{R^B\sj{\nu'+1}}y\big(s\nabla_\nu+y\Omega_\nu\big)\Big).
\end{aligned}
\end{equation}
Let $\upsilon_\nu=[s^{a-1}]\nabla_\nu=[s^a](\be\sj\nu+\be\sj\nu\fl)=t\varkappa_\nu+[\nu=0]\,x^{a-1}y\,\varpi$. In the first term of \eqref{eq:partB} $t\le(b-1)+b$, so the $\ms$ part is free, and $s\le1+a+(a-1)$. So its
value is $\col{\varkappa_{\nu'}\upsilon_\nu}$.

In the last term of \eqref{eq:partB} the polynomial $s\nabla_\nu+y\Omega_\nu$ has $x,s\le a$ and $y,t\le b$. Its monomials with $s\le a-1$ give tests of $R^B_i$, $i\ge\nu'+1$, with $x\le a+i-\nu'-1$, $y\le b+i-1$,
$t\le b$, $s\le a-1$. This is \eqref{eq:testB1} or \eqref{eq:testB2}. The coefficient of $s^a$ in it is
\[
\upsilon_\nu+y[s^a]\Omega_\nu=t\varkappa_\nu+[\nu=0]\,x^{a-1}\Big(y\varpi+y\,\frac{y\varpi+t\varpi\fr}\eta\Big)=t\,\widehat\varkappa_\nu,\qquad
\widehat\varkappa_\nu=\varkappa_\nu+[\nu=0]\,x^{a-1}y\,\frac{\varpi+\varpi\fr}\eta ,
\]
because $[s^a]\be\sj\nu\fl=[\nu=0]x^{a-1}y\varpi$, $[s^a]\be\sj\nu^*=[\nu=0]x^{a-1}t\varpi\fr$ and $(y+t)\varpi+y\varpi+t\varpi\fr=t(\varpi+\varpi\fr)$. In $\widehat\varkappa_\nu$ we have $x\le a-1$, $y,t\le b-1$. So the last
term of \eqref{eq:partB} is $\M\big(\xi\eta s^{a-1}\widehat\varkappa_\nu\cdot\frac{v}yR^B\sj{\nu'+1}\big)$, and by \eqref{eq:recursion} $\frac{v}yR^B\sj{\nu'+1}=R^B\sj{\nu'}+e^B\sj{\nu'}+xR^B\sj{\nu'+1}$. For
$R^B\sj{\nu'}$ and $xR^B\sj{\nu'+1}$ the tests of $R_i^B$ have $x\le a-1+i-\nu'$, $y\le b-1+i$, $s=a-1$, $t\le b-1$. They vanish by \eqref{eq:T}. For $e^B\sj{\nu'}$ we have $t\le1+(b-1)+(b-1)$ and
$s\le1+(a-1)+a$. The value is $\col{\eta\varkappa_{\nu'}\widehat\varkappa_\nu}$. Altogether the corner terms are $\col{\varkappa_{\nu'}(\upsilon_\nu+\eta\widehat\varkappa_\nu)}$, and
\[
\upsilon_\nu+\eta\widehat\varkappa_\nu=t\varkappa_\nu+(y+t)\varkappa_\nu+[\nu=0]\,x^{a-1}\big(y\varpi+y\varpi+y\varpi\fr\big)=y\varkappa_\nu+[\nu=0]\,x^{a-1}y\varpi\fr .
\]
This proves \eqref{eq:odds4}.

We sum \eqref{eq:odds4} over $\nu+\nu'=2j-1$. The number $2j-1$ is odd, so the terms $\col{y\varkappa_{\nu'}\varkappa_\nu}$ cancel in pairs. Hence
\begin{equation}\label{eq:odds5}
\sum_{\nu+\nu'=2j-1}\M(\xi R\sj{\nu'}\nabla_\nu)=\sum_{\nu+\nu'=2j-1}\Big[\M(\xi R\sj{\nu'+1}\be\sj\nu)+\M(\xi R\sj{\nu'+1}\be\sj\nu^*)\Big]+\col{y\,x^{a-1}\varkappa_{2j-1}\varpi\fr}.
\end{equation}

\step{Step 6: the direct terms.} \emph{Claim:}
\begin{equation}\label{eq:odds6}
\sum_{\nu+\nu'=2j-1}\M(\xi R\sj{\nu'+1}\be\sj\nu)=\M(\xi R\sj0\bR\sj{2j})+\M\big(\xi\,y(R^A\sj j)^2+\xi\,t(R^B\sj j)^2\big).
\end{equation}
Put $\mu=\nu'+1$, so $\mu+\nu=2j$, $1\le\mu\le2j$. In
$R\sj\mu\be\sj\nu=yR^A\sj\mu e^A\sj\nu+tR^A\sj\mu e^B\sj\nu+yR^B\sj\mu e^A\sj\nu+tR^B\sj\mu e^B\sj\nu$ we may replace $yR^B\sj\mu e^A\sj\nu$ by $tR^B\sj\mu e^A\sj\nu$. Indeed in $\M(\xi\eta R^B\sj\mu e^A\sj\nu)$ the
tests of $R_i^B$, $i\ge\mu\ge1$, have $x\le a+i-\mu\le a+i-1$, $y\le b-1+i$, $s\le a-1$, $t\le b$. For $t\le b-1$ this is \eqref{eq:testB1}, for $t=b$ it is \eqref{eq:testB2}. Insert
$e\sj\nu=R\sj\nu+\frac\theta yR\sj{\nu+1}$ for both upper indices. The terms with $\frac\theta y$ have the products $R\sj\mu R\sj{\nu+1}$ with $1\le\mu,\nu+1\le2j$ and the odd index sum $2j+1$. So all like products
($A$ with $A$, $B$ with $B$) occur twice, and each product $R^A\sj\mu R^B\sj{\nu+1}$ occurs twice, from $R^Ae^B$ and from $R^Be^A$, both times with the factor $t$. In the products $R\sj\mu R\sj\nu$, $1\le\mu\le2j$,
$\nu=2j-\mu$, the like products with $\nu\ne0,j$ occur twice, so $R\sj{2j}R\sj0$ and $(R\sj j)^2$ remain, for $A$ with the factor $y$ and for $B$ with $t$. Of the mixed products
$R^A\sj{2j}R^B\sj0+R^B\sj{2j}R^A\sj0$ remains, with the factor $t$. So the sum is
\[
\M\big(\xi\big[yR^A\sj{2j}R_0^A+tR^B\sj{2j}R_0^B+tR^A\sj{2j}R_0^B+tR^B\sj{2j}R_0^A\big]\big)+\M\big(\xi\,y(R^A\sj j)^2+\xi\,t(R^B\sj j)^2\big).
\]
The first bracket is $\bR\sj{2j}R_0+\eta R^A\sj{2j}R_0^B$. The summands of $R^A\sj{2j}$ are $x^{i-2j}y^iR_i^A$ with $i\ge2j\ge1$, so $\M(\xi\eta R^A\sj{2j}R_0^B)=0$ by \eqref{eq:mixA}. For a central system all terms
with $B$ are absent.

\step{Step 7: the reflected terms.} From $\bR\sj\nu^*=\be\sj\nu^*+\frac\theta t\bR\sj{\nu+1}^*$ (note $\theta^*=\theta$) and $\theta R\sj{\nu'+1}=y(R\sj{\nu'}+e\sj{\nu'})$ we get
\begin{equation}\label{eq:odds7}
R\sj{\nu'+1}\be\sj\nu^*=R\sj{\nu'+1}\bR\sj\nu^*+R\sj{\nu'}\bR\sj{\nu+1}^*+\big(\eta R\sj{\nu'}+y\,e\sj{\nu'}\big)\frac{\bR\sj{\nu+1}^*}t .
\end{equation}
Here $\bR\sj{\nu+1}^*/t$ is a polynomial, since $y$ divides $R^A\sj{\nu+1}$ and $R^B\sj{\nu+1}$. Sum over $\nu+\nu'=2j-1$. Of the first two products only $R\sj{2j}\bR\sj0^*+R\sj0\bR\sj{2j}^*$ remains.
\emph{Claim:}
\begin{equation}\label{eq:odds8}
\begin{gathered}
\M\Big(\xi\eta R\sj{\nu'}\frac{\bR\sj{\nu+1}^*}t\Big)=0\quad(\nu,\nu'\ge0),\\
\sum_{\nu+\nu'=2j-1}\M\Big(\xi y\,e\sj{\nu'}\frac{\bR\sj{\nu+1}^*}t\Big)=\col{y\,x^{a-1}\varkappa_{2j-1}\varpi\fr}.
\end{gathered}
\end{equation}
We have $\bR\sj{\nu+1}^*/t=R^{A*}\sj{\nu+1}+\frac ytR^{B*}\sj{\nu+1}$. By \eqref{eq:shA}, \eqref{eq:shB} each monomial $E_1$ of it, of grade $d$, satisfies one of
\begin{equation}\label{eq:threeclasses}
\begin{array}{@{}lllll@{}}
(1)&x\le a-1+d,&y\le b-1+d,&s\le a-1-\nu-d,&t\le b-1-d;\\
(2)&x\le a-1+d,&y\le b+d,&s\le a-2-\nu-d,&t\le b-1-d;\\
(3)&x\le a+d,&y\le b+d,&s\le a-2-\nu-d,&t\le b-2-d.
\end{array}
\end{equation}
((A$'$ii) gives (1), (A$'$i) and (B$'$ii) give (2), (B$'$i) gives (3).) For a central system $x\le a-1+d$, $y\le b-1+d$, $s\le a-2-\nu-d$, $t\le b-1-d$.

\emph{First claim.} Fix a summand $x^{i-\nu'}y^iR_i$ of $R\sj{\nu'}$ (with an upper index $A$ or $B$; for $\nu'=0$ only $R_0$). Write $R_i=\sum_{d'<d_1}v^{d'}e_{i+d'}+v^{d_1}R_{i+d_1}$ with $d_1=d$ or $d_1=d+1$. We
check that the terms with $d'<d_1$ have free target and that the rest is an allowed test of $R_{i+d_1}$.
\begin{itemize}
\item $R_i^A$, (1) and (2), $d_1=d$: $s\le1+(d-1)+(a-1)+(a-1-d)$, $t\le1+(d-1)+b+(b-1-d)$, free. The test has $x\le a-1+d+i-\nu'$, $y\le b+d+i$, $s\le a-1$, $t\le b-1$: \eqref{eq:testA1}.
\item $R_i^A$, (3), $d_1=d+1$: $s\le1+d+(a-1)+(a-2-d)$, $t\le1+d+b+(b-2-d)=2b-1$, free. The test has $x\le a+d+i-\nu'$, $y\le b+d+i$, $s\le a-1$, $t\le b-1$, with the index $i+d+1$: \eqref{eq:testA1}.
\item $R_i^B$, (1), $d_1=d$: $s\le1+(d-1)+a+(a-1-d)$, $t\le1+(d-1)+(b-1)+(b-1-d)$, free. The test has $x\le a-1+d+i-\nu'$, $y\le b-1+d+i$, $s\le a-1$, $t\le b-1$: \eqref{eq:T}.
\item $R_i^B$, (2) and (3), $d_1=d+1$: $s\le1+d+a+(a-2-d)=2a-1$, $t\le1+d+(b-1)+(b-1-d)=2b-1$, free. The test has $x\le a+d+i-\nu'$, $y\le b+d+i$, $s\le a-1$, $t\le b$, with the index $i+d+1$:
\eqref{eq:testB1} or \eqref{eq:testB2}.
\item Central, $d_1=d$: free as before. The test has $x\le a-1+d+i-\nu'$, $y\le b-1+d+i$, $s\le a-2$, $t\le b-1$: \eqref{eq:cent}.
\end{itemize}

\emph{Second claim.} In $\xi ye\sj{\nu'}E_1$ we have $t\le b+(b-1-d)$, so the $\ms$ part is free, and $s\le1+a+(a-1-\nu-d)$. This is $2a$ only for $\nu=d=0$, with the part $s^a\varkappa_{\nu'}$ of $e\sj{\nu'}$ and a term with
$s^{a-1}$ in (1). For a central system it is always free. Such a term comes from (A$'$ii) in $R^A\sj1$ at $d=0$. Since $x^as^{a-1}\varpi=\sum_{i\ge1}x^iy^i\cdot x^{a-i}s^{a-1}[x^{a-i}s^{a-1}]e_i^A$, the part of
$R^A\sj1$ of grade zero with $x^{a-1}s^{a-1}$ is $\sum_{i\ge1}x^{i-1}y^i\cdot x^{a-i}s^{a-1}[x^{a-i}s^{a-1}]e_i^A=x^{a-1}s^{a-1}\varpi(y,t)$. With exchanged slots it is $x^{a-1}s^{a-1}\varpi\fr$. So the value is
$\col{y\,x^{a-1}\varkappa_{2j-1}\varpi\fr}$ for $\nu'=2j-1$, and zero for all other $\nu'$.

\step{Step 8: the sum.} By \eqref{eq:odds3}, \eqref{eq:odds5}, \eqref{eq:odds6}, \eqref{eq:odds7}, \eqref{eq:odds8} all terms cancel except
\begin{equation}\label{eq:odds9}
\mathfrak s_j=\M\big(\xi\,y(R^A\sj j)^2+\xi\,t(R^B\sj j)^2\big).
\end{equation}

\step{Step 9: square roots.} Lemma~\ref{lem:sqrt}, 1, with $K=K_j$, $P_1=R^A\sj j$, $P_2=R^B\sj j$ gives for $g,g'\le a$, $h,h'\le b$
\[
\ang{K_j}{x^{g'}s^gy^{h+h'}}=\M\big(\Delta_{g,g'}(y^ht^{h'}R^A\sj j+y^{h'}t^hR^B\sj j)\big).
\]
In the term with $R^A\sj j$ we may exchange $h$ and $h'$: the difference is
$\M\big(\xi\eta R^A\sj j\frac{\Delta_{g,g'}}\xi\frac{y^ht^{h'}+y^{h'}t^h}\eta\big)$, where the last two factors have $x,s\le a-1$, $y,t\le b-1$, and this is zero by \eqref{eq:T}. This is $(\mathrm{ii})_j$.
\end{proof}

\emph{Exchanged form.} If the start identity holds with exchanged axes, then $\xi\mid J$, and \eqref{eq:oddnew} holds with exchanged axes, that is, with the polynomials
$\sum_{i\ge j}\binom{i-1}{j-1}y^{i-j}x^iR_i$ in place of $R\sj j$ for $j\ge1$, and with $R_0$ for $j=0$.

\subsection{More tests}

In this subsection a system of lift type or a central system is given, $J=R_0+R_0^*$ is zero at all ordered crossings, $\eta\mid J$, and \eqref{eq:oddnew} holds for all $j\ge0$. These are the results of
Proposition~\ref{prop:oddfirst}.

\begin{definition}[Boxes, odd grid]\label{def:oddbox}% uses def:central
For $i\ge0$ and a polynomial $E$ in $(x,y;s,t)$ put $\Phi_i(E)=\M(\xi R_iE)$. For a monomial $E$ put
\[
\tot(E)=\deg_yE+\deg_tE,\qquad\dfc_i(E)=2a-2+i-\deg_xE-\deg_sE .
\]
The \emph{box} $\mathfrak B_i$ is the set of the monomials $E$ with
\begin{equation}\label{eq:oddbox}
x\le a+i-1,\quad s\le a-1,\quad\dfc_i(E)\ge1,\quad y\le b+i-1,\quad t\le b,\quad\tot(E)\le2b+i-2 .
\end{equation}
\end{definition}

\begin{lemma}[Moves in a box, odd grid]\label{lem:oddboxmove}% uses def:oddbox lem:free
For $E\in\mathfrak B_i$ with fixed exponents of $x$ and $s$ the value $\Phi_i(E)$ depends on the exponents of $y,t$ only through $\tot(E)$. If $E\in\mathfrak B_i$ and $s\le a-2$, then
$\Phi_i(E)=\Phi_{i+1}(E')$ for a monomial $E'\in\mathfrak B_{i+1}$ with $\tot(E')=\tot(E)+1$, $\dfc_{i+1}(E')=\dfc_i(E)$, the same exponent of $x$, and an exponent of $s$ larger by one.
\end{lemma}
\begin{proof}
Two neighbouring monomials with the same $\tot$ and the same exponents of $x,s$ differ by $\eta E_1$, where $x\le a+i-1$, $y\le b+i-2$, $s\le a-1$, $t\le b-1$ in $E_1$. This is \eqref{eq:T}. A representative with
$t\le b-1$ exists, because $\tot(E)\le(b+i-1)+(b-1)$. Take it. Then $\Phi_i(E)=\M(\xi e_iE)+\Phi_{i+1}(stE)$, and $\xi e_iE$ has free target: $s\le1+a+(a-2)$, $t\le b+(b-1)$. Put $E'=stE$.
\end{proof}

The next lemma computes a weighted square of $R_i^A,R_i^B$ as a sum of an explicit list of values. The later lemmas refer to this list.

\begin{lemma}[One weighted square, odd grid]\label{lem:oddsquare}% uses def:oddbox lem:mask lem:oddlike lem:sqrt lem:free def:system
Let $i\ge1$, $0\le\mu,\nu\le i-1$ and $\mm=x^{2\mu}y^{2\nu}$. Put $\be_g=y\,e_g^A+t\,e_g^B$, $\bR_g=y\,R_g^A+t\,R_g^B$, $\varkappa^\circ_g(x,y,t)=[s^a]e_g^B$, and
\[
\mathfrak S=\M\big(\xi \mm\,[y(R_i^A)^2+t(R_i^B)^2]\big).
\]
\begin{enumerate}
\item $\mathfrak S$ is the sum of the following list of values. In \textup{(L3)} and \textup{(L4)} the sum is over the pairs $(d,E_1)$, where $E_1$ runs through the monomials, with their
coefficients, of the polynomial that is named there for this $d$.
\begin{description}
\item[\textup{(L1)}] $\Phi_{i'}\big(\mm(\be_{2i-i'}+s^at\,\varkappa^\circ_{2i-i'})\big)$ for $1\le i'\le2i$. So the powers $s^a$ are removed from $\be_{2i-i'}$.
\item[\textup{(L2)}] $\Phi_{i'}\big(\mm\,s^{a-1}\varkappa^\circ_{2i-1-i'}\big)$ for $0\le i'\le2i-1$.
\item[\textup{(L3)}] $\Phi_{2i+d_1}(\mm v^{d_1}E_1)$ for each $d\ge0$ and each monomial $E_1$ of $(v^d\be_d)^*$. Here $d_1=d$ if $s\le a-1-d$ in $E_1$, and $d_1=d-1$ if $s=a-d$ in $E_1$ (then $d\ge1$).
\item[\textup{(L4)}] $\Phi_{d+1}(\mm^*v^{d+1}E_1)$ for each $d\ge0$ and each monomial $E_1$ of $(v^d\be_{2i+d})^*$.
\end{description}
\item Each value in the list is a combination of values $\Phi_{i'}(E)$ of monomials with $i'\ge0$, $E\in\mathfrak B_{i'}$, $\dfc_{i'}(E)\ge2i-2\mu-1$, $\tot(E)\ge2\nu$. If $\nu=i-1$, then $\tot(E)\ge i'$, or
[$\tot(E)=i'-1$ and $i'\ge2i-1$].
\item If $\mathfrak S=0$, then
\begin{equation}\label{eq:oddroot}
\Phi_i\big(x^\mu\,\tfrac{\Delta_{g,g'}}\xi\,y^{\nu+h'}t^h\big)=0\qquad(0\le g,g'\le a,\ 0\le h,h'\le b).
\end{equation}
\end{enumerate}
For a central system all terms with the index $B$ are absent.
\end{lemma}
\begin{proof}
For a central system use Lemma~\ref{lem:oddlike} for central systems and \eqref{eq:T}. Consider $\Xf(\xi J\mm\bR_{2i})$. It is zero, since $J$ is zero at the ordered crossings and $\xi\eta$ divides the argument. The
four sums of $\bR_{2i}$ are at most $2a-1-2i$, $2b-2i$, $k-2-2i$, $k-2-2i$. With $\xi$, $J$ and $\mm$ we get at most $4a-1-2i+2\mu$, $4b-1-2i+2\nu$, $2k-3-2i+2\mu$, $2k-3-2i+2\nu$. So Lemma~\ref{lem:mask} applies:
\[
\M(\xi J\mm\bR_{2i})+\M(\xi J\mm^*\bR_{2i}^*)=0 .
\]
In $\xi R_0^*\mm^*\bR_{2i}^*$ we have $s\le1+(a-1)+2\mu+(a-2i)\le2a-2$, $t\le(b-1)+2\nu+(b+1-2i)\le2b-2$, free. As in Step 4 of Section~\ref{sec:oddfirst},
$R_0^*\bR_{2i}+R_{2i}\bR_0^*=\eta(R_{2i}^AR_0^{A*}+R_{2i}^BR_0^{B*})$, and Lemma~\ref{lem:oddlike} with the index $2i$ applies to the factor $\mm$, since $2\mu,2\nu\le2i-2$. So
\begin{equation}\label{eq:oddthree}
\M(\xi \mm R_0\bR_{2i})=\M(\xi \mm R_{2i}\bR_0^*)+\M(\xi \mm^*R_0\bR_{2i}^*).
\end{equation}

\emph{First product.} \emph{Claim:}
\begin{equation}\label{eq:oddfirstprod}
\M(\xi \mm R_0\bR_{2i})=\mathfrak S+\sum_{i'=1}^{2i}\Phi_{i'}(\mm\be_{2i-i'}).
\end{equation}
In the terms with $R_{i'}^B\,ye^A_{2i-i'}$ of the sum we may replace $y$ by $t$: in $\M(\xi\eta \mm R_{i'}^Be_{2i-i'}^A)$, $i'\ge1$, the test has $x\le2\mu+a-(2i-i')\le a+i'-2$,
$y\le2\nu+b-1-(2i-i')\le b+i'-3$, $s\le a-1$, $t\le b$. (For $i'=2i$ even $x\le2\mu+a-1$.) This is \eqref{eq:testB1} or \eqref{eq:testB2}. Insert $e_{2i-i'}=R_{2i-i'}+vR_{2i-i'+1}$ for both upper indices. As in
Step 6 of Section~\ref{sec:oddfirst}, the products of $R_{i'}$ and $R_{2i-i'+1}$, $1\le i'\le2i$, with the odd index sum $2i+1$ cancel in pairs, and of the products of $R_{i'}$ and $R_{2i-i'}$ only
$yR_{2i}^AR_0^A$, $y(R_i^A)^2$, $tR_{2i}^BR_0^B$, $t(R_i^B)^2$, $tR_{2i}^AR_0^B$, $tR_{2i}^BR_0^A$ remain. So the sum in \eqref{eq:oddfirstprod} is
$\M(\xi \mm R_0\bR_{2i})+\M(\xi\eta \mm R_{2i}^AR_0^B)+\mathfrak S$, and the middle term is zero by \eqref{eq:mixA}, since $2\mu,2\nu\le2i-2$.

The powers $s^a$ in $\be_g$, $g=2i-i'$, are $s^at\varkappa^\circ_g$, with $x\le a-1-g$, $y\le b-1-g$, $t\le b-1$ in $\varkappa^\circ_g$. Since $s^at=vs^{a-1}$ and $vR_{i'}=R_{i'-1}+e_{i'-1}$,
\[
\Phi_{i'}(\mm s^at\varkappa^\circ_g)=\Phi_{i'-1}(\mm s^{a-1}\varkappa^\circ_g)+\M(\xi e_{i'-1}\mm s^{a-1}\varkappa^\circ_g).
\]
In the last term $t\le b+(b-1)$, and $s\le1+a+(a-1)$. So its value is $\col{\mm\varkappa^\circ_{i'-1}\varkappa^\circ_{2i-i'}}$ with \eqref{eq:col}. The sum of these values over $1\le i'\le2i$ is zero, because the terms for $i'$
and $2i+1-i'$ are equal and $2i+1$ is odd. So the sum in \eqref{eq:oddfirstprod} is the sum of the values (L1) and (L2), where in (L2) $i'-1$ is called $i'$.

\emph{Bounds for \textup{(L1)}.} Let $g=2i-i'$. By \eqref{eq:supA} the monomials of $ye_g^A$ have $x\le a-g$, $y\le b-g$, $s\le a-1$, $t\le b$, $x+s\le2a-1-g$. By \eqref{eq:supB} those of $te_g^B$ with $s\le a-1$
have $x\le a-1-g$, $y\le b-g$, $t\le b$. So for $E$ in (L1) we have $x\le2\mu+a-2i+i'\le a+i'-2$,
$\dfc_{i'}(E)\ge2a-2+i'-2\mu-(2a-1-g)=2i-2\mu-1$, $y\le2\nu+b-2i+i'\le b+i'-2$, $\tot(E)\le2b+i'-2$, and $\tot(E)\ge2\nu+1$. If $\nu=i-1$, then $\tot(E)\ge2i-1\ge i'-1$, with equality only for $i'=2i$.

\emph{Bounds for \textup{(L2)}.} Let $g=2i-1-i'$. Then $x\le2\mu+a-2i+i'\le a+i'-2$, $s=a-1$, $\dfc_{i'}\ge2a-2+i'-(2\mu+a-2i+i')-(a-1)=2i-2\mu-1$, $y\le2\nu+b-2i+i'\le b+i'-2$, $t\le b-1$, $\tot\ge2\nu$. If
$\nu=i-1$, then $\tot\ge2i-2\ge i'-1$, with equality only for $i'=2i-1$.

\emph{Second product, \textup{(L3)}.} Fix a monomial $E_1$ of $\bR_0^*=tR_0^{A*}+yR_0^{B*}$ that comes from $(v^d\be_d)^*$. By \eqref{eq:gradeA}, \eqref{eq:gradeB} it satisfies one of
\begin{equation}\label{eq:twoclasses}
\begin{array}{@{}lllll@{}}
(1)&x\le a+d,&y\le b+d,&s\le a-1-d,&t\le b-d;\\
(2)&x\le a-1+d,&y\le b-1+d,&s=a-d,\ d\ge1,&t\le b-d,
\end{array}
\end{equation}
where (2) comes from (Aii) in \eqref{eq:gradeA}. In both cases $x+s\le2a-1$, and $E_1$ is divisible by $x^dy^{d}$ and by one more factor $y$ or $t$. So $\tot(E_1)\ge d+1$. Write
$R_{2i}=\sum_{d'<d_1}v^{d'}e_{2i+d'}+v^{d_1}R_{2i+d_1}$ with $d_1$ as in (L3). The terms with $d'<d_1$ have free target: $s\le1+(d_1-1)+a+\deg_sE_1\le2a-1$, $t\le(d_1-1)+b+(b-d)\le2b-1$. The rest is
$\Phi_{i'}(E)$ with $i'=2i+d_1$, $E=\mm v^{d_1}E_1$. Here $x\le2\mu+a+d_1=a+i'-(2i-2\mu)\le a+i'-2$, $s\le a-1$, $x+s\le2\mu+2a-1+d_1$, so $\dfc_{i'}(E)\ge2i-2\mu-1$. Next $y\le2\nu+b+d_1\le b+i'-2$ in both
cases, and $t\le b$ in case (1), $t\le b-1$ in case (2). So $\tot(E)\le2b+i'-2$. And $\tot(E)\ge2\nu+d_1+d+1\ge2\nu+1+2d_1$. If $\nu=i-1$, then $\tot(E)\ge2i-1+2d_1\ge i'-1$, with equality only for $d_1=0$,
$i'=2i$.

\emph{Third product, \textup{(L4)}.} Fix a monomial $E_1$ of $\bR_{2i}^*$ that comes from $(v^d\be_{2i+d})^*$. It has $x\le a+d$, $y\le b+d$, $s\le a-2i-d$, $t\le b-2i-d$, $x+s\le2a-1-2i$, and
$\tot(E_1)\ge d+1$. Write $R_0=\sum_{d'\le d}v^{d'}e_{d'}+v^{d+1}R_{d+1}$. The terms with $d'\le d$ have free target: $s\le1+d+a+2\mu+(a-2i-d)\le2a-1$, $t\le d+b+2\nu+(b-2i-d)\le2b-2$. The rest is $\Phi_{i'}(E)$ with
$i'=d+1$, $E=\mm^*v^{d+1}E_1$. Here $x\le a+d=a+i'-1$, $s\le2\mu+d+1+a-2i-d\le a-1$, $x+s\le2\mu+d+1+2a-1-2i$, so $\dfc_{i'}(E)\ge2i-2\mu-1$. Next $y\le b+i'-1$, $t\le2\nu+d+1+b-2i-d\le b-1$,
$\tot(E)\le2b+i'-(2i-2\nu)\le2b+i'-2$, and $\tot(E)\ge2\nu+(d+1)+(d+1)\ge i'+1$.

By \eqref{eq:oddthree} and \eqref{eq:oddfirstprod} this proves 1 and 2. Let $\mathfrak S=0$. Since $\mm(R_i)^2=(x^\mu y^\nu R_i)^2$ for both upper indices, Lemma~\ref{lem:sqrt}, 1, with $K=0$, $P_1=x^\mu y^\nu R_i^A$,
$P_2=x^\mu y^\nu R_i^B$ gives $\M\big(\Delta_{g,g'}x^\mu y^\nu(y^ht^{h'}R_i^A+y^{h'}t^hR_i^B)\big)=0$. In the term with $R_i^A$ we may exchange $h$ and $h'$: the difference is a value $\M(\xi\eta R_i^AE)$ with
$x\le a-1+\mu$, $y\le b-1+\nu$, $s\le a-1$, $t\le b-1$, which is zero by \eqref{eq:T}. This is \eqref{eq:oddroot}.
\end{proof}

We use again the two formulas \eqref{eq:DeltaCases} for $\Delta_{a,a-1}/\xi$ and $\Delta_{a,g}/\xi$.

\begin{lemma}[The terms of deficit one]\label{lem:defone}% uses lem:oddsquare lem:oddboxmove prop:oddfirst
Let $\mu=i-1$ in Lemma~\ref{lem:oddsquare}. Then the sum of all terms $\Phi_{i'}(E)$, with their coefficients, in the list \textup{(L1)} to \textup{(L4)} with $\dfc_{i'}(E)=1$ is zero.
\end{lemma}
\begin{proof}
For a central system $x+s\le2a-2-g$ in $e_g$. So the bounds in the proof of Lemma~\ref{lem:oddsquare} give $\dfc_{i'}(E)\ge2i-2\mu=2$ in all terms. Let the system be of lift type.

\step{Top coefficients.} Since $\eta\mid J$, $\overline{R_0}=\overline{R_0}\fl$. In $R_0$ we have $x\le a-1$. So $s\le a-1$ in $\overline{R_0}$. From $v^iR_i=R_0+\sum_{d<i}v^de_d$ and $s\le a$ in $e_d$ we get
$s\le a-1+i$ in $\overline{v^iR_i}=s^iy^i\overline{R_i}$. So
\begin{equation}\label{eq:sbound}
s\le a-1\ \text{ in }\ \overline{R_i}\qquad(i\ge0).
\end{equation}
Put $\varsigma_i(y)=[x^{a-i}s^{a-1}]\overline{R_i}$. So $\varsigma_0=0$, $\varsigma_i=0$ for $i>a$ (no negative exponents) and $\varsigma_i=0$ for $i\ge b$, because then $R_i^A=0$ by \eqref{eq:supA}, and in $R_i^B$
$x\le a-1-i$. In $\overline{R_i}=\overline{e_i}+sy\overline{R_{i+1}}$ compare the coefficients of $x^{a-i}s^{a-1}$ and of $x^{a-1-i}s^a$. In $\overline{R_{i+1}}$ we have $x\le a-1-i$. So
\begin{equation}\label{eq:topcoef}
[x^{a-i}s^{a-1}]\overline{e_i}=\varsigma_i,\qquad[x^{a-1-i}s^a]\overline{e_i}=y\,\varsigma_{i+1}.
\end{equation}
By \eqref{eq:supA}, \eqref{eq:supB} the first coefficient belongs to $e_i^A$ and the second to $e_i^B$, so $[x^{a-1-i}]\overline{\varkappa^\circ_i}=y\varsigma_{i+1}$. These are the only monomials of $\overline{e_i}$ with
$x+s=2a-1-i$.

\step{Two functionals.} A monomial in $\mathfrak B_{i'}$ of deficit one is $x^{a+i'-2}s^{a-1}$ or $x^{a+i'-1}s^{a-2}$ times powers of $y,t$. By Lemma~\ref{lem:oddboxmove} its value depends only on its restriction to
$t=y$. For $i'\ge0$ and a polynomial $\phi(y)$ of degree at most $2b+i'-2$ put
\[
\mathsf a_{i'}[\phi]=\Phi_{i'}(x^{a+i'-2}s^{a-1}\phi),\qquad\mathsf b_{i'}[\phi]=\Phi_{i'}(x^{a+i'-1}s^{a-2}\phi),
\]
where in each monomial the power of $y$ is split so that the monomial is in $\mathfrak B_{i'}$. This is possible by the bound for the degree. By Lemma~\ref{lem:oddboxmove}
$\mathsf b_{i'}[\phi]=\mathsf a_{i'+1}[y\phi]$. If $a=1$, the monomials $x^{a-2}$ in $\mathsf a_0$ and $s^{a-2}$ in $\mathsf b_{i'}$ do not exist. Then $\varsigma_g=0$ for $g\ge2$, and these functionals occur below only
with $\phi=0$, because they occur only with a factor $\varsigma_g$, $g\ge2i\ge2$. We put $\mathsf a_0[0]=\mathsf b_{i'}[0]=0$ in this case.

We go through the list. The $x$ part of $\mm$ is $x^{2i-2}$.

\step{\textup{(L1)} and \textup{(L2)}.} In (L1) let $g=2i-i'$. The part of $ye_g^A$ with $x+s=2a-1-g$ is on $t=y$ the polynomial $x^{a-g}s^{a-1}y\,\varsigma_g$. This gives
$\mathsf a_{i'}[y^{2\nu+1}\varsigma_{2i-i'}]$, $1\le i'\le2i$. The part of $te_g^B$ with $s\le a-1$ has $x+s\le2a-2-g$ and gives no term of deficit one. In (L2) let $g=2i-1-i'$. The part with $x^{a-1-g}$ is on $t=y$
$x^{2i-2+a-1-g}s^{a-1}y^{2\nu}\cdot y\varsigma_{g+1}$. This gives $\mathsf a_{i'}[y^{2\nu+1}\varsigma_{2i-i'}]$, $0\le i'\le2i-1$. The sum of both is
$\mathsf a_{2i}[y^{2\nu+1}\varsigma_0]+\mathsf a_0[y^{2\nu+1}\varsigma_{2i}]=\mathsf a_0[y^{2\nu+1}\varsigma_{2i}]$.

\step{\textup{(L3)}.} Deficit one means $x+s=2a-1$ in $E_1$. In class (2) of \eqref{eq:twoclasses} the monomials come from $t\,(v^dx^{a-d}s^{a-1}\cdots)^*$, $d\ge1$. On $t=y$ they are
$x^{a-1+d}s^{a-d}y^{d+1}\varsigma_d$, and $\overline{\mm v^{d-1}E_1}$ is $x^{2i+a+d-3}s^{a-1}y^{2\nu+2d}\varsigma_d$ with $i'=2i+d-1$. The value is $\mathsf a_{2i+d-1}[y^{2\nu+2d}\varsigma_d]$, $d\ge1$. In class (1) they
come from $y\,(v^dx^{a-1-d}s^a\cdots)^*$, $d\ge0$. On $t=y$ they are $x^{a+d}s^{a-1-d}y^{d+1}\cdot y\varsigma_{d+1}$, and $\overline{\mm v^dE_1}$ is $x^{2i+a+d-2}s^{a-1}y^{2\nu+2d+2}\varsigma_{d+1}$ with $i'=2i+d$. The
value is $\mathsf a_{2i+d}[y^{2\nu+2d+2}\varsigma_{d+1}]$, $d\ge0$. The two sums are equal (put $d+1$ for $d$), and the total is zero.

\step{\textup{(L4)}.} From $t(v^dx^{a-2i-d}s^{a-1}\cdots)^*$, $d\ge0$, we get on $t=y$ $x^{a-1+d}s^{a-2i-d}y^{d+1}\varsigma_{2i+d}$, and $\overline{\mm^*v^{d+1}E_1}$ is
$x^{a+d-1}s^{a-1}y^{2\nu+2d+2}\varsigma_{2i+d}$ with $i'=d+1$, value $\mathsf a_{d+1}[y^{2\nu+2d+2}\varsigma_{2i+d}]$. From $y(v^dx^{a-1-2i-d}s^a\cdots)^*$ we get
$x^{a+d}s^{a-1-2i-d}y^{d+2}\varsigma_{2i+d+1}$, and $\overline{\mm^*v^{d+1}E_1}$ is $x^{a+d}s^{a-2}y^{2\nu+2d+3}\varsigma_{2i+d+1}$, value
$\mathsf b_{d+1}[y^{2\nu+2d+3}\varsigma_{2i+d+1}]=\mathsf a_{d+2}[y^{2\nu+2d+4}\varsigma_{2i+d+1}]$. The second sum is the first one without its term $d=0$. The total is
$\mathsf a_1[y^{2\nu+2}\varsigma_{2i}]=\mathsf b_0[y^{2\nu+1}\varsigma_{2i}]$.

\step{Table.} The following table collects the terms of deficit one.
\begin{center}\footnotesize
\begin{tabular}{@{}llll@{}}
\toprule
list & terms & range & what remains\\
\midrule
(L1) & $\mathsf a_{i'}[y^{2\nu+1}\varsigma_{2i-i'}]$ & $1\le i'\le2i$ & \\
(L2) & $\mathsf a_{i'}[y^{2\nu+1}\varsigma_{2i-i'}]$ & $0\le i'\le2i-1$ & with (L1): $\mathsf a_0[y^{2\nu+1}\varsigma_{2i}]$\\
\midrule
(L3), class (2) & $\mathsf a_{2i+d-1}[y^{2\nu+2d}\varsigma_d]$ & $d\ge1$ & \\
(L3), class (1) & $\mathsf a_{2i+d}[y^{2\nu+2d+2}\varsigma_{d+1}]$ & $d\ge0$ & with class (2): $0$\\
\midrule
(L4), first part & $\mathsf a_{d+1}[y^{2\nu+2d+2}\varsigma_{2i+d}]$ & $d\ge0$ & \\
(L4), second part & $\mathsf a_{d+2}[y^{2\nu+2d+4}\varsigma_{2i+d+1}]$ & $d\ge0$ & with the first part: $\mathsf a_1[y^{2\nu+2}\varsigma_{2i}]=\mathsf b_0[y^{2\nu+1}\varsigma_{2i}]$\\
\bottomrule
\end{tabular}
\end{center}

\step{Sum.} If $\varsigma_{2i}=0$, in particular if $a=1$, the total is zero. Let $\varsigma_{2i}\ne0$, so $a\ge2i\ge2$. The total is
$\mathsf a_0[\phi]+\mathsf b_0[\phi]=\Phi_0\big((x^{a-2}s^{a-1}+x^{a-1}s^{a-2})\phi\big)$ with $\phi=y^{2\nu+1}\varsigma_{2i}$. The bracket is $\Delta_{a,a-2}/\xi$. By \eqref{eq:supA} the degree of $\varsigma_{2i}$ is at
most $(b-1-2i)+(b-1)$, so the degree of $\phi$ is at most $2b-3$. So the value is zero by \eqref{eq:oddnew} with $j=0$, applied to each power of $y$ in $\phi$.
\end{proof}

\begin{lemma}[All positive totals, odd grid]\label{lem:oddall}% uses lem:oddboxmove lem:oddsquare lem:defone prop:oddfirst
$\Phi_i(E)=0$ for all $i\ge0$ and all $E\in\mathfrak B_i$ with $\tot(E)\ge1$.
\end{lemma}
\begin{proof}
\step{First part: $\tot(E)\ge i-1$.} We prove $\Phi_i(E)=0$ for all $i\ge0$ and $E\in\mathfrak B_i$ with $\tot(E)\ge\max(1,i-1)$. We write $\dfc$ for $\dfc_i(E)$ and $\tot$ for $\tot(E)$. So $\dfc\ge1$. We give the pair $(i,E)$ the
\emph{weight}
\[
\wt(i,E)=\dfc \ \text{ if }\tot \ge i,\qquad\wt(i,E)=\min(\dfc ,i)\ \text{ if }\tot =i-1 .
\]
For large $i$ we have $R_i=0$. So only finitely many pairs are to be treated, and we may use induction in this order: first by decreasing weight; for equal weight by decreasing $i$; for equal weight and $i$ the
monomials with $s\le a-2$ before those with $s=a-1$.

\emph{$s\le a-2$.} By Lemma~\ref{lem:oddboxmove} the value is $\Phi_{i+1}(E')$ with the same deficit and $\tot(E')={\tot}+1$. If $\tot \ge i$, the weight is the same. If $\tot =i-1$, then $\tot(E')=(i+1)-1$ and the weight is
$\min(\dfc ,i+1)\ge\min(\dfc ,i)$. The index is larger. So the value is zero.

\emph{$s=a-1$.} Then $\deg_xE=a-1+i-{\dfc} =:g\ge0$.

\emph{Case 1: $\dfc \ge i$ and $\tot \ge i$.} So $g\le a-1$. Use \eqref{eq:oddnew} with $j=i$, the pair $(a,g)$, and $h+h'={\tot}-i$, $h,h'\le b-1$. This is possible since ${\tot}-i\le2b-2$. By \eqref{eq:taylortail} it is, for
$i\ge1$,
\[
\sum_{i'\ge i}\binom{i'-1}{i-1}\Phi_{i'}\Big(x^{i'-i}y^{i'+h'}t^h\frac{\Delta_{a,g}}\xi\Big)=0 ,
\]
and for $i=0$ only the term $i'=0$ is present. The monomials for $i'$ have $x\le i'-i+a-1$, $s\le a-1$, $y\le b+i'-1$, $t\le b-1$, the total ${\tot}+i'-i$, which is between $i'$ and $2b+i'-2$, and the deficit
$2a-2+i'-(i'-i)-(a-1+g)=\dfc $. So they are in $\mathfrak B_{i'}$ with the weight $\dfc $, and for $i'>i$ their values are zero. For $i'=i$ the coefficient is one, and the terms with $s\le a-2$ in \eqref{eq:DeltaCases} are zero
by the order of the induction. So $\Phi_i(x^gs^{a-1}y^{i+h'}t^h)=0$.

\emph{Case 2: $\dfc <i$ or $\tot =i-1$.} Then $i\ge2$, because $\dfc \ge1$ and $\tot \ge1$. Put $m=\min(\dfc ,i)$. In this case $\wt(i,E)=m$. Use Lemma~\ref{lem:oddsquare} with $\nu=i-1$ and $\mu=i-m$. Then $2i-2\mu=2m$, and all its terms
$\Phi_{i'}(E')$ have $\dfc_{i'}(E')\ge2m-1$, $\tot(E')\ge2i-2\ge2$, and $\tot(E')\ge i'$ or [$\tot(E')=i'-1$, $i'\ge2i-1$]. So their weight is $\dfc_{i'}(E')$, or $\min(\dfc_{i'}(E'),i')$ with
$i'\ge2i-1\ge2m-1$ and $i'\ge3$. If $m\ge2$, the weight is at least $2m-1>m$, and all values are zero. If $m=1$, then $\mu=i-1$. The terms with $\dfc_{i'}(E')\ge2$ have a weight at least $2>m$, so their values are zero.
The terms with deficit one have the sum zero by Lemma~\ref{lem:defone}. In all cases $\mathfrak S=0$, and \eqref{eq:oddroot} holds.

If $\dfc \le i$, take the pair $(a,a-1)$ in \eqref{eq:oddroot}. The monomial is $x^{i-{\dfc}+a-1}s^{a-1}y^{i-1+h'}t^h$, where $i-{\dfc}+a-1=g$. Since $i-1\le \tot \le2b+i-2$, we can take $h+h'={\tot}-i+1$ with $h,h'\le b$, and $h'\le b$ gives
$y\le b+i-1$. So $\Phi_i(E)=0$ by Lemma~\ref{lem:oddboxmove}. If $\dfc >i$, then $\tot =i-1$, $\mu=0$ and $g\le a-2$. Take the pair $(a,g)$ and $h=h'=0$ in \eqref{eq:oddroot}, and \eqref{eq:DeltaCases}. The terms with
$s\le a-2$ have the same $i$, total, deficit and weight, and are in $\mathfrak B_i$. They are zero by the order of the induction. So the term with $x^gs^{a-1}$ is zero.

\step{Second part: smaller totals.} Let $(\mathrm P_m)$, $m\ge1$, be the statement: $\Phi_i(E)=0$ for all $i\ge0$ and $E\in\mathfrak B_i$ with $\tot(E)\ge\max(1,\min(i-1,m))$. By the first part $(\mathrm P_m)$ holds for
large $m$, since $R_i=0$ for large $i$. Let $m\ge2$ and let $(\mathrm P_m)$ hold. We prove $(\mathrm P_{m-1})$. Only $\tot(E)=m-1$ and $i\ge m+1$ are new. Lemma~\ref{lem:oddsquare} applies with $\nu=m-1$ and any
$\mu\le i-1$. Its terms have $\tot(E')\ge2m-2\ge m$, so their values are zero by $(\mathrm P_m)$. So \eqref{eq:oddroot} holds.

If $s\le a-2$ in $E$, use Lemma~\ref{lem:oddboxmove}: $\tot(E')=m$, so the value is zero by $(\mathrm P_m)$. Let $s=a-1$ and $\deg_xE=g$. If $g\ge a-1$, take $\mu=g-(a-1)$, which is at most $i-1$ because
$\dfc_i(E)\ge1$, and the pair $(a,a-1)$, $h=h'=0$ in \eqref{eq:oddroot}. If $g\le a-2$, take $\mu=0$, the pair $(a,g)$, $h=h'=0$, and \eqref{eq:DeltaCases}. The terms with $s\le a-2$ are already zero. So $\Phi_i(E)=0$.

By descent $(\mathrm P_1)$ holds, and this is the assertion.
\end{proof}

\emph{Exchanged form.} If $\xi\mid J$ and \eqref{eq:oddnew} holds with exchanged axes, then for $i\ge0$ $\M(\eta R_iE)=0$ for all monomials $E$ with
\begin{equation}\label{eq:oddalls}
\begin{gathered}
y\le b+i-1,\quad t\le b-1,\quad\deg_yE+\deg_tE\le2b-3+i,\\
x\le a+i-1,\quad s\le a,\quad1\le\deg_xE+\deg_sE\le2a+i-2 .
\end{gathered}
\end{equation}

\subsection{The start identity}

\begin{lemma}[Start for $D+D^*$, odd grid]\label{lem:oddstart1}% uses def:admissible lem:zerodiag lem:sympair lem:sqrt def:oddstart lem:free
Let $D$ be in an admissible space, $\val(D)=0$, and $J=D+D^*$. Take a system of lift type with $D=R_0^A+R_0^{B*}$ as in (W1). Then $J=R_0+R_0^*$, $J$ is alternating and zero at all ordered crossings, and the start
identity holds. It also holds with exchanged axes.
\end{lemma}
\begin{proof}
The set of the ordered crossings is invariant under the exchange of the slots, so $\val(D^*)=0$. We have $R_0+R_0^*=R_0^A+R_0^B+R_0^{A*}+R_0^{B*}=D+D^*=J$. By Lemma~\ref{lem:zerodiag} $D(x,y;x,y)=0$, so $J$ is
alternating. Apply Lemma~\ref{lem:sympair} with $G=D$. By \eqref{eq:sumsW} the four sums of $\xi yJD$ are at most $4a-1$, $4b-1$, $1+(k-2)+(k-2)=2k-3$, $2+(k-2)+(k-3)=2k-3$. The right side of \eqref{eq:sympair} is
\[
\M(\xi yJD)+\M(\xi tJD^*)=\M(\xi yD^2)+\M(\xi\eta DD^*)+\M(\xi tD^{*2}),
\]
and the middle term is zero by (W2). In $R_0^{B*}$ and in $R_0^{A*}$ we have $s\le a-1$, $t\le b-1$. So in $D^2=(R_0^A)^2+(R_0^{B*})^2$ and $D^{*2}=(R_0^{A*})^2+(R_0^B)^2$ the squares with a star have free target:
$s\le1+2(a-1)$, $t\le1+2(b-1)$. Hence
\begin{equation}\label{eq:oddstartsq}
\sum_q\beta_q^2y_q\T_q(s\overline J^2)=\M\big(\xi y(R_0^A)^2+\xi t(R_0^B)^2\big).
\end{equation}
This is \eqref{eq:odds9} for $j=0$. As in Step 9 of Section~\ref{sec:oddfirst}, Lemma~\ref{lem:sqrt} and \eqref{eq:T} give \eqref{eq:S}.

\emph{Exchanged axes.} The polynomial $D^*=R_0^B+R_0^{A*}$ is, after the exchange of the axes, of the form (W1) for the table with exchanged names, because the definition of a system of lift type is invariant under the
exchange of the axes together with the letters $A,B$. It is zero at the ordered crossings and has zero diagonal, and $\M(\xi\eta D^*(D^*)^*)=\M(\xi\eta DD^*)=0$. So the same proof applies to $D^*$. $J$ is the same, and
the tails are the same up to the names.
\end{proof}

\begin{lemma}[One orientation]\label{lem:oneorient}% uses lem:like lem:sympair lem:sqrt def:oddstart
Let a system of lift type have $e_i^B=0$ for all $i$. Let $J=R_0+R_0^*$ be alternating and zero at all ordered crossings. Then the start identity holds, and it holds with exchanged axes.
\end{lemma}
\begin{proof}
Put $G=R_0=R_0^A$, so $J=G+G^*$. By \eqref{eq:foursums} the last two sums of $G$ are at most $k-2$, $k-3$, and those of $J$ at most $k-2$. So the four sums of $\xi yJG$ are at most $4a-1$, $4b-1$, $2k-3$, $2k-3$, and
Lemma~\ref{lem:sympair} applies. Its right side is $\M(\xi yG^2)+\M(\xi\eta GG^*)+\M(\xi tG^{*2})$. The middle term is zero by Lemma~\ref{lem:like} with $i=0$. The last term has free target, since $s\le a-1$,
$t\le b-1$ in $G^*$. So we have \eqref{eq:oddstartsq} with $R_0^B=0$, and \eqref{eq:S} follows as before.

\emph{Exchanged axes.} The exchanged system has only the part $e_i^{B}$. We use the names of the exchanged table. So let $J=G'+G'^*$ with
$G'=R_0=R_0^B$. Apply Lemma~\ref{lem:sympair} with $G=G'^*$. The last two sums of $G'^*$ are at most $k-2$, $k-3$, so the lemma applies. Its right side is
$\M(\xi yG'^{*2})+\M(\xi\eta G'G'^*)+\M(\xi tG'^2)=\M(\xi tG'^2)$, where the first term is free and the second one is zero by Lemma~\ref{lem:like} for $B$. This is \eqref{eq:oddstartsq} with $R_0^A=0$, and
\eqref{eq:S} follows.
\end{proof}

\begin{lemma}[A symmetric $D$, odd grid]\label{lem:oddstart2}% uses def:admissible lem:zerodiag lem:half def:system lem:free
Let $D$ be in an admissible space, $\val(D)=0$ and $D=D^*$. Then $D=R_0+R_0^*$ for a system of lift type with $e_i^B=0$ for all $i$, and $D$ is alternating.
\end{lemma}
\begin{proof}
Let $D=D_A+D_B^*$ with $D_A=R_0^A$, $D_B=R_0^B$ for a system as in (W1). In $D_A^*$ and $D_B^*$ we have $s\le a-1$, $t\le b-1$. So the part of $D$ with $s\ge a$ or $t\ge b$ is that of $D_A$, and the part of
$D^*=D_A^*+D_B$ is that of $D_B$. So these parts of $D_A$ and $D_B$ agree, and in $D_A+D_B$ we have $s\le a-1$, $t\le b-1$. Since $x\le a-1$, $y\le b-1$ in $D_A$ and $D_B$, $I:=(D_A+D_B)^*$ is central. We have
$D=D_A+D_A^*+I$. So $I$ is symmetric, and $I(x,y;x,y)=0$ because $D(x,y;x,y)=0$ by Lemma~\ref{lem:zerodiag}. So $I$ is alternating and has a half $I^+$ (Lemma~\ref{lem:half}).

Keep the $e_i^A$, but add $I^+$ to $e_0^A$, and put $e_i^B=0$. This is a system of lift type. \eqref{eq:supA} holds since $I^+$ is central. In \eqref{eq:testA1} for $i=0$ the additional term $\xi\eta I^+E$ has free
target: $s\le1+2(a-1)$, $t\le1+2(b-1)$. All conditions that contain a polynomial with the index $B$ are empty. The new tail $R_0^A$ is $D_A+I^+$, and $D=R_0+R_0^*$.
\end{proof}

\subsection{Proof of Proposition \ref{prop:inj} for an odd grid}

\begin{definition}[Prepared polynomial, odd grid]\label{def:oddprep}% uses def:oddstart
$J$ is \emph{prepared} if it is alternating and zero at all ordered crossings, and if $J=R_0+R_0^*$ for a system of lift type or a central system that satisfies the start identity and the start identity with exchanged
axes.
\end{definition}

\begin{proof}[Proof of Proposition~\ref{prop:inj} for an odd grid]
\emph{Claim: a prepared $J$ is zero.} Apply Proposition~\ref{prop:oddfirst} to the system and to the exchanged system. So $\eta\mid J$, $\xi\mid J$, and \eqref{eq:oddnew} holds in both forms. Since $\xi$ and $\eta$ are
coprime, $\xi\eta\mid J$. Lemma~\ref{lem:oddall} for the system and its exchanged form \eqref{eq:oddalls} contain (D3) of Proposition~\ref{prop:div}. (D1) holds for the polynomials $e_i=e_i^A+e_i^B$ and
$I=0$: for a system of lift type by \eqref{eq:supA}, \eqref{eq:supB}, \eqref{eq:foursums} and Lemma~\ref{lem:oddbounds}, and for a central system by \eqref{eq:cenb}. (D2) holds. So $J/(\xi\eta)$ is the polynomial of
a reduced system, and it is zero at all ordered crossings. By Lemma~\ref{lem:redstart} it is alternating, and it is $R_0+R_0^*$ for a reduced system with $I=0$, that is, for a central system. For $\ep=1$ the
formula \eqref{eq:redstart} is the start identity \eqref{eq:S}, and the exchanged formula is the start identity with exchanged axes. So $J/(\xi\eta)$ is prepared. Repeat. So $J$ is divisible by $(\xi\eta)^h$ for
every $h$, and $J=0$.

Let $D$ be in an admissible space and $\val(D)=0$. By Lemma~\ref{lem:oddstart1} $D+D^*$ is prepared. So $D=D^*$. By Lemmas~\ref{lem:oddstart2} and~\ref{lem:oneorient} $D$ is prepared. So $D=0$.
\end{proof}

This completes the proof of Theorem~\ref{thm:main}.
\section{Consequences}\label{sec:end}

\subsection{Straight-line drawings}

Let $\rcrnum(G)$ be the least number of crossings of a drawing of $G$ with straight edges.

\begin{corollary}[Rectilinear crossing number]\label{cor:rect}% uses thm:main prop:upper
$\rcrnum(K_{l,m,n})=H(l,m,n)$ for all $l,m,n\ge1$.
\end{corollary}
\begin{proof}
$\rcrnum\ge\crnum=H$ by Theorem~\ref{thm:main}, and the drawing of Proposition~\ref{prop:upper} has straight edges and $H(l,m,n)$
crossings. Drawings with straight edges and at most $H(l,m,n)$ crossings are also in \cite[Theorem 1.1]{GHLPRY17}.
\end{proof}

\subsection{Pairs of edges that cross an odd number of times}\label{sec:iocr}

\begin{definition}[Independent odd crossing number]\label{def:iocr}% uses def:draw
For a drawing of $G$ as in Definition~\ref{def:draw} count the unordered pairs of disjoint edges that cross an odd number of times. The least number of such pairs over all drawings of $G$ is the \emph{independent odd crossing number}
$\operatorname{iocr}(G)$.
\end{definition}

In these drawings edges with a common end may cross, and two edges may cross several times. Crossings of edges with a common end are not counted, and for disjoint edges only the parity counts. So $\operatorname{iocr}(G)\le\crnum(G)$. The inequality is strict for some graphs, see \cite{SS26} and the references there.

\begin{corollary}[Odd crossings]\label{cor:iocr}% uses def:iocr lem:table thm:main cor:bip
Let $l,m,n\ge1$.
\begin{enumerate}
\item In every drawing of $K_{l,m,n}$ at least $H(l,m,n)$ pairs of disjoint edges cross an odd number of times. So $\operatorname{iocr}(K_{l,m,n})=\crnum(K_{l,m,n})=H(l,m,n)$.
\item In every drawing of $K_{m,n}$ at least $z(m)z(n)$ pairs of disjoint edges cross an odd number of times. So $\operatorname{iocr}(K_{m,n})=\crnum(K_{m,n})=z(m)z(n)$.
\end{enumerate}
\end{corollary}
\begin{proof}
Lemma~\ref{lem:table} holds for every drawing, good or not. It gives a table with \BOne{} whose crossings are the pairs of disjoint edges that cross an odd number of times. So the first assertion of 1 is the last assertion of Theorem~\ref{thm:main}. The second one follows from
$\operatorname{iocr}\le\crnum$ and $\crnum(K_{l,m,n})=H(l,m,n)$. Part 2 is Corollary~\ref{cor:bip} with $\operatorname{iocr}\le\crnum$. It is a theorem of Schaefer and \v Stefankovi\v c \cite[Theorem 2]{SS26}.
\end{proof}

\emph{Other ways to count.} Replace the number of crossings of a drawing by one of the following: the number of pairs of edges that cross; the number of pairs of edges that cross an odd number of times; the sum over the pairs of edges of the absolute value of the algebraic
number of their crossings; or the number of crossings or one of these three numbers, with disjoint edges only. For each drawing the result is at most the number of crossings and at least the number of Definition~\ref{def:iocr}, because an algebraic number of crossings has the same parity as the number of crossings. So for complete tripartite and
complete bipartite graphs the least values of all these numbers are equal.

\emph{Edges that cross themselves.} The lower bounds in Corollary~\ref{cor:iocr} also hold if an edge may cross itself transversely finitely often, with no third strand passing through a self-crossing. The reduction to polygonal arcs still works after subdividing any loops created by self-crossings. In the proof of Lemma~\ref{lem:table} each self-crossing of an edge $e$ gives two common points of $e$ and its second copy, so $\ro(e,e)$ does not change. The other
bits do not contain self-crossings, and cycles are still closed curves, possibly with self-crossings.

\subsection{Four parts, two of them of size one}\label{sec:four}

Yang, Lu, Chen and Yang \cite{YLCY22} proved three lower bounds for $\crnum(K_{1,1,m,n})$, one for each case of the parities of $m$ and
$n$, in terms of crossing numbers of complete bipartite graphs and of $K_{1,m+1,n+1}$ and $K_{2,m,n}$. They concluded that
Harborth's conjecture for $K_{1,1,m,n}$ follows from Zarankiewicz's formula and Harborth's conjecture for $K_{2,m,n}$
\cite[Corollary 5]{YLCY22}. Both are theorems now. So their work gives the following.

\begin{corollary}[The graphs $K_{1,1,m,n}$]\label{cor:four}% uses thm:main cor:bip prop:upper
Assume the three inequalities of \cite[Theorems 1, 2 and 3]{YLCY22}. Then for all $m,n\ge1$
\[
\crnum(K_{1,1,m,n})=H(2,m,n)+\floor{\tfrac m2}\floor{\tfrac n2}=z(m+2)z(n+2)-mn+\floor{\tfrac m2}\floor{\tfrac n2}.
\]
\end{corollary}
\begin{proof}
Put $Z(p,q)=z(p)z(q)$. For each choice of the parities of $m$ and $n$ a direct computation with \eqref{eq:H} gives
\begin{equation}\label{eq:H12}
H(1,m,n)=Z(m+1,n+1)-\floor{\tfrac m2}\floor{\tfrac n2},\qquad H(2,m,n)=Z(m+2,n+2)-mn .
\end{equation}
Let $h(m,n)$ be the number in the corollary.

\emph{Upper bound.} Take the drawing of $K_{2,m,n}$ in the proof of Proposition~\ref{prop:upper}, with the two vertices of the first
part at the points $A_1=4f_1$ and $A_2=-f_1$. Add the segment $A_1A_2$. It contains the origin and the point $\frac12f_1$, which is the
middle of the side $B_2C_2$ of the inner triangle. It meets no other edge of the octahedron outside its ends: the line $OA_1$ meets the
side $B_1C_1$ in the point $-2f_1$, and the segments $B_1C_2$ and $B_2C_1$ are in sectors that do not contain $f_1$ or $-f_1$. So for
small clusters the segment $A_1A_2$ crosses each of the $\floor{m/2}\floor{n/2}$ segments between the clusters of $B_2$ and $C_2$
once, and it meets no other segment outside its ends. In Step 4 of that proof the points can be chosen so that also no three
segments pass through one point of $A_1A_2$. The number of crossings is $H(2,m,n)+\floor{m/2}\floor{n/2}=h(m,n)$.

\emph{Lower bound.} By Corollary~\ref{cor:bip} and Theorem~\ref{thm:main} we have $\crnum(K_{p,q})=Z(p,q)$,
$\crnum(K_{1,p,q})=H(1,p,q)$ and $\crnum(K_{2,p,q})=H(2,p,q)$ for all $p,q\ge1$. With these values the three inequalities of
\cite{YLCY22} say the following.
\begin{itemize}
\item \emph{$m=2r$, $n=2s$} \cite[Theorem 1]{YLCY22}:
$\crnum(K_{1,1,m,n})\ge\frac12\big(Z(m+1,n+3)+Z(m+3,n+1)-mn-\frac14(m^2+n^2)\big)$. The right side is
$\frac12\big(r^2(s+1)^2+(r+1)^2s^2-4rs-r^2-s^2\big)=r^2s^2+r^2s+rs^2-2rs$, and $h(2r,2s)=r(r+1)s(s+1)-3rs$ is the same number.
\item \emph{$m=2r+1$, $n=2s+1$} \cite[Theorem 2]{YLCY22}:
$\crnum(K_{1,1,m,n})\ge\frac12\big(\crnum(K_{1,m+1,n+1})+\crnum(K_{2,m,n})-\frac14(m+1)(n+1)+1\big)$. Let $Z_0=Z(2r+3,2s+3)$. By
\eqref{eq:H12} the right side is
$Z_0-\frac12\big(2(r+1)(s+1)+(2r+1)(2s+1)-1\big)=Z_0-(3rs+2r+2s+1)$, and $h(m,n)=Z_0-(2r+1)(2s+1)+rs$ is the same number.
\item \emph{$m=2r$, $n=2s+1$} \cite[Theorem 3]{YLCY22}:
$\crnum(K_{1,1,m,n})\ge\frac14\big(Z(m+1,n+2)+Z(m+3,n+2)+2\crnum(K_{2,m,n})-m(n+1)-\frac14(n+1)^2\big)$. By \eqref{eq:H12}
$\crnum(K_{2,m,n})=r(r+1)(s+1)^2-2r(2s+1)$. So the right side is
\begin{multline*}
\tfrac14\big(r^2(s+1)^2+(r+1)^2(s+1)^2+2r(r+1)(s+1)^2-4r(2s+1)-4r(s+1)-(s+1)^2\big)\\
=r(r+1)(s+1)^2-r(3s+2),
\end{multline*}
and $h(m,n)=r(r+1)(s+1)^2-2r(2s+1)+rs$ is the same number.
\end{itemize}
The case of an odd $m$ and an even $n$ follows by the exchange of $m$ and $n$.
\end{proof}

The reduction in this proof is the work of \cite{YLCY22}; see their Corollaries 1 and 3, where the same computation is made. Our part is
only that their hypotheses are now theorems. With these hypotheses the corollary was stated in \cite[Corollary 1.4]{small2}. The value is
Harborth's number for four parts of the sizes $1,1,m,n$. The survey \cite[Theorem 2.9]{CHN20} reports the same value from another
source, which it marks as a paper without adequate peer review. The text \cite{YLCY22} is a preprint, and its proofs change a drawing
near a vertex by hand. So Corollary~\ref{cor:four} depends on these proofs. It is a statement on the crossing number, not on
tables or on the independent odd crossing number, and it is not part of the formal verification.

\subsection{Small sizes and empty ranges}\label{sec:small}

No size needs a separate proof except those with two parts of size one. There $H=0$, see the proof of Theorem~\ref{thm:main}. In all other
cases $|A|+|B|\ge4$, and Section~\ref{sec:count} applies. Some ranges are then empty.
\begin{itemize}
\item \emph{Third part of size one ($n=1$).} In Lemma~\ref{lem:count} $\ceil{n/2}=1$, $\floor{n/2}=0$ and $\mathcal B(0,0)=0$. All edges at $C$ have the common end $0$, so $X_C=\mathcal V=0$. One evaluation at $\omega=1$
gives $w-H\ge X-\sigma_*$. Lemmas~\ref{lem:lift} and~\ref{lem:diag} are not used.
\item \emph{The order of the steps.} The steps of Section~\ref{sec:count} may stop as soon as the remaining space is zero, in particular when $\omega=0$ or $\ell>\min(a,b)$. In the proofs of Propositions~\ref{prop:redfirst}
and~\ref{prop:redpairs} each order of the steps is continued formally to the end, with costs that are not negative. For an even $n=2n'$ the list terms of the two orders in Proposition~\ref{prop:redfirst} are
$\mathcal V-\mathsf g^\circ(n')$ and $\mathcal V+\mathsf g^\circ(n')$ by Lemma~\ref{lem:cost}. So only their mean is $\mathcal V$.
\item \emph{One odd part of size one and an even third part.} Then $a=0$ or $b=0$, $X=0$, and Proposition~\ref{prop:redpairs} is enough. Theorem~\ref{thm:second} is not needed.
\item \emph{Even grid with $a=1$.} Then $\cen=0$, $\Lz_A=0$, and there are no positive levels, since all spaces have the width $a-\ell\le0$ in $x$. So
$W=\{Q(s,t,y):Q\in\Lz_B\}$. For $b=1$ exchange the axes. For $a=b=1$ we have $W=0$, and Theorem~\ref{thm:first} says $X\ge0$.
\item \emph{Odd grid with $a=1$.} The $x$ list has three nodes, and Lemma~\ref{lem:deriv} is used with $g,g'\le1$. Positive levels are possible only for $\ell=1$. The conditions $s\le a-2$ are empty. In Lemma~\ref{lem:defone} all terms with $\varsigma_{2i}$ are absent.
\item \emph{No lifts.} Then $e_i=0$ for $i\ge1$, and all tails with a positive index are zero. The first division then says that all moments of $K_j$, $j\ge1$, are zero. The induction in
Propositions~\ref{prop:evfirst} and~\ref{prop:oddfirst} has no last stage. It runs over all $j$.
\end{itemize}

\section{An example: a \texorpdfstring{$3\times3$}{3x3} grid}\label{sec:example}

Take $A=\{a_1,a_2,a_3\}$, $B=\{b_1,b_2,b_3\}$ and the vertex $0$ at the points of Figure~\ref{fig:example}, joined by segments. So $a=b=1$, $\ah=\bh=2$, $k=3$, $\ep=1$. In this section $x_p,y_q$, $p,q\in\{1,2,3\}$, are
the nodes of $a_p,b_q$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.85,every node/.style={font=\small}]
 \coordinate (a1) at (6,5); \coordinate (a2) at (7,3); \coordinate (a3) at (0,0);
 \coordinate (b1) at (5,0); \coordinate (b2) at (5,1); \coordinate (b3) at (2,6); \coordinate (o) at (4,4);
 \foreach \p in {a1,a2,a3} \foreach \q in {b1,b2,b3} \draw (\p)--(\q);
 \foreach \p in {a1,a2,a3,b1,b2,b3} \draw[gray,dashed] (o)--(\p);
 \foreach \p/\n/\w in {a1/a_1/above right,a2/a_2/right,a3/a_3/below left} {\fill (\p) circle (2.4pt); \node[\w] at (\p) {$\n$};}
 \foreach \p/\n/\w in {b1/b_1/below,b2/b_2/above left,b3/b_3/above} {\filldraw[fill=white] (\p) circle (2.4pt); \node[\w] at (\p) {$\n$};}
 \fill[gray] (o) circle (2.4pt); \node[left=2pt] at (o) {$0$};
\end{tikzpicture}
\caption{A drawing of $K_{3,3,1}$ with vertices $a_1=(6,5)$, $a_2=(7,3)$, $a_3=(0,0)$, $b_1=(5,0)$, $b_2=(5,1)$, $b_3=(2,6)$, $0=(4,4)$. Three pairs of grid edges (solid) cross, and there are four mixed crossings.}
\label{fig:example}
\end{figure}

\emph{The numbers.} The crossings of two grid edges are $\{a_1b_1,a_2b_2\}$, $\{a_1b_1,a_2b_3\}$, $\{a_1b_2,a_2b_3\}$. So their number is $N_{AB}=3=a^2b^2+X$ with $X=2$. The mixed crossings are $\{a_1b_1,a_20\}$, $\{a_1b_2,a_20\}$,
$\{a_2b_3,a_10\}$, $\{a_3b_2,b_10\}$. So $w=7$, while $H(3,3,1)=1+2=3$.

\emph{What the grid has to pay.} We compute $\sigma_*$ from Definition~\ref{def:first}. At level zero the two arguments of $\mathfrak b$ are polynomials $f(x,\lambda)$ of widths $(2,3)$ with
$f(x_p,\lambda_{a_p})=0$ and $\varphi(y,\lambda)$ of widths $(2,3)$ with $\varphi(y_q,\lambda_{b_q})=0$. Each of the two spaces has the dimension three. Only the four mixed crossings contribute to
$\mathfrak b(f,\varphi)$, because the terms with $r=a_p$ or $r=b_q$ vanish by these zeros. Write $F_r=f(x_3,\lambda_r)$ and $G_r=\varphi(y_3,\lambda_r)$. The free moments $\sum_p\alpha_pf(x_p,\lambda)=0$ and $\sum_q\beta_q\varphi(y_q,\lambda)=0$ and the zeros of $f$ and
$\varphi$ move each of the four terms to the edge $a_3b_3$: for $r=a_2$ first $q=1,2$ to $q=3$ and then $p=1$ to $p=3$, for $r=a_1$ from $p=2$ to $p=3$, and for $r=b_1$ from $q=2$ to $q=3$. So
\[
\mathfrak b(f,\varphi)=\alpha_3\beta_3\sum_{r\in\{a_1,a_2,b_1\}}\gamma_rF_rG_r=\alpha_3\beta_3\gamma_{b_2}F_{b_2}G_{b_2} .
\]
For the second equation note that the sum of $\gamma_rF_rG_r$ over all six $r$ is a free moment of degree four, and that $F_{a_3}=G_{b_3}=0$. The linear forms $f\mapsto F_{b_2}$ and $\varphi\mapsto G_{b_2}$
are not zero: take $f=(x+x_1)(\lambda+\lambda_{a_2})(\lambda+\lambda_{a_3})$ and $\varphi=(y+y_2)(\lambda+\lambda_{b_1})(\lambda+\lambda_{b_3})$. So the form has the rank one, $\sigma_0^A=3-1=2$ and $\sigma_*=\sigma_0^A-b^2=1$. There are no positive levels. So Theorem~\ref{thm:first} says $1\le X$ for this table.

\emph{Level zero.} The members of $\Lz_A$ have $x\le0$, $y\le0$, $s\le0$, so they are constants. The constant $P=1$ is in $\Lz_A$ if and only if
\[
\sum_{p,q,p'}\alpha_p\beta_q\alpha_{p'}\,\ro(a_pb_q,a_{p'}0)\,(x_p+x_{p'})\,y_q^h=0\qquad(h=0,1).
\]
Terms with $p=p'$ vanish. For $p\ne p'$ the bit is one exactly for the three mixed crossings with an edge $a_{p'}0$. So the sum is
$\alpha_1\alpha_2(x_1+x_2)\big(\beta_1y_1^h+\beta_2y_2^h+\beta_3y_3^h\big)$. This is zero for $h=0,1$, because it is a free moment on three nodes. So $1\in\Lz_A$. In \eqref{eq:LB} for $Q=1$ only the mixed crossing
$\{a_3b_2,b_10\}$ counts, and the sum is $\alpha_3\beta_1\beta_2(y_1+y_2)x_3^g\ne0$. So $\Lz_B=0$, $\mathfrak c=0$, $\Lz_A^0=\Lz_A$.

\emph{The space.} $\cen$ consists of the constants, there are no positive levels, and $W$ is spanned by $1$ and $t^{\bh-1}P=t$. The dimension is two. So the polynomial $t$ is the one additional dimension that belongs to $\sigma_*=1$ (Proposition~\ref{prop:W1}), and $1\le X=2$ as in Theorem~\ref{thm:first}. The values
at the six ordered crossings are as follows.
\[
\begin{array}{c|cc|cc|cc}
&(a_1b_1,a_2b_2)&(a_2b_2,a_1b_1)&(a_1b_1,a_2b_3)&(a_2b_3,a_1b_1)&(a_1b_2,a_2b_3)&(a_2b_3,a_1b_2)\\\hline
1&1&1&1&1&1&1\\
t&y_2&y_1&y_3&y_1&y_3&y_2
\end{array}
\]
\emph{Orthogonality.} The form of Theorem~\ref{thm:count} pairs the two columns of each block with the coefficient $\alpha_1\alpha_2(x_1+x_2)\,\beta_q\beta_{q'}(y_q+y_{q'})$. So $[\val(1),\val(1)]=0$, since each block gives the
same number twice. For $1$ and $t$ Lemma~\ref{lem:mask} gives, since $t^*=y$,
\[
[\val(1),\val(t)]=\M(\xi\eta y)+\M(\xi\eta t).
\]
(W2) says that each of the two terms is zero, the first one for $(D,D')=(1,t)$ and the second one for $(t,1)$. In $\xi\eta y$ we have $s\le1=|A|-2$ and $t\le1=|B|-2$, so the target is free. In $\xi\eta t$ the $\mt$ part is free, and by Lemma~\ref{lem:free} the $\ms$
part is \eqref{eq:LA} for $P=1$ and $h=0$. The sum of the two terms can also be seen directly. It is
\[
\alpha_1\alpha_2(x_1+x_2)\sum_{q<q'}\beta_q\beta_{q'}(y_q+y_{q'})^2 ,
\]
and the sum over $q<q'$ is $\sum_{q\ne q'}\beta_q\beta_{q'}y_q^2=\big(\sum_q\beta_qy_q^2\big)\big(\sum_q\beta_q\big)+\big(\sum_q\beta_qy_q\big)^2=0$ by Lemma~\ref{lem:moments}. The two rows are independent, because $y_1\ne y_2$. This is the injectivity. So
$\dim W=2\le N_{AB}=3$.

\emph{What would happen with two crossings less.} Suppose that a table with \BOne{} on this grid with the vertex $0$ has only one crossing of two grid edges, so $N_{AB}=1$. By Theorem~\ref{thm:count} and Proposition~\ref{prop:inj} $\dim W\le1$, and $W$ contains the constants. So neither $x$ nor $t$ is in $W$. The first
fact says $\Lz_B=0$. Then $\mathfrak c=0$ and $\Lz_A=\Lz_A^0$, and the second fact says $\Lz_A=0$. So the crossing equations \eqref{eq:LA} for $P=1$ fail.

\clearpage
\appendix

\section{Notation}\label{sec:notation}

The table lists the letters that keep their meaning. The letters $g,g',g'',h,h',h''$ are exponents or summation indices everywhere, $\zeta$ is a new independent element or variable inside a definition or a proof, and $E,E_1,E'$ are
test polynomials or monomials in $(x,y;s,t)$, or in $(x,s,y)$ where this is said. The letters $l,m,n$ are the sizes of the parts in the theorems, and $n=|C|$ in Sections~\ref{sec:bip} and~\ref{sec:count}. The Greek letters $\mu,\nu$
are local. A star exchanges the two slots. A sharp exchanges $x$ and $s$. A flat exchanges $y$ and $t$. On a common column a star acts as a sharp. The exchange of the axes exchanges $x,y$ and $s,t$, together with the parts
and their sizes.

{\small\renewcommand*{\theHtable}{notation.\arabic{table}}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}>{\raggedright\arraybackslash}p{.50\linewidth}>{\raggedright\arraybackslash}p{.17\linewidth}@{}}
\toprule
Symbol & Meaning & Defined in\\
\midrule
\endhead
\bottomrule
\endfoot
$z(h)$, $H(l,m,n)$ & $\floor{h/2}\floor{(h-1)/2}$, Harborth's number & Definition \ref{def:H}\\
$\ro$, \BOne & table of bits, its four conditions & Definition \ref{def:table}\\
$N_{AB}$ & number of crossings of two grid edges, $z(|A|)z(|B|)+X$ & Definitions \ref{def:crossings}, \ref{def:grid}\\
$A,B,C,T$; $0$ & parts, $T=A\sqcup B$; fixed vertex of $C$ & Definitions \ref{def:gridnot}, \ref{def:TC}, \ref{def:setting}\\
$p,q,r,c$ & labels in $A,B,T,C$ (with primes) & Definitions \ref{def:gridnot}, \ref{def:TC}\\
$a,\ah,b,\bh,\ep,k$ & halves of $|A|,|B|$ rounded down and up, $\ep=\ah-a$, $k=a+\bh$ & \eqref{eq:halves}, \eqref{eq:epk}\\
$X,X_C,\Theta,\mix,w$ & surplus of the grid crossings, of the $TC$ crossings, target of the mixed crossings, their number, all crossings & \eqref{eq:XF}, \eqref{eq:XC}\\
$x_p,y_q,\lambda_r,u_c$; $\alpha,\beta,\gamma,\delta$ & nodes and their weights & Definitions \ref{def:gridnot}, \ref{def:TC}, \ref{def:nodes}\\
$\LL$, $\K$ & field of all nodes, grid field & Definitions \ref{def:TC}, \ref{def:gridnot}\\
$\partial_h,\partial_h'$ & derivations of the field of a list; $\partial'_h=\partial_h$ except $\partial'_N=\partial_N+1$, which is not a derivation & Lemma \ref{lem:deriv}\\
$\mathfrak D$ & operator that takes square roots for the two lists of grid nodes & Lemma \ref{lem:root}\\
$\mathcal P_\omega,\Xi_r$; $\omega$ & polynomials in $(\lambda,u)$, path sum; width in $u$ & Definition \ref{def:Xi}\\
$\mathcal A,\mathcal B,\mathcal D(\ell,\omega)$; $\ell$ & kernels, pairs with equal diagonals; level & Definition \ref{def:kernels}\\
$\mathcal Q,\mathcal Q',\Upsilon,\Gamma_c,\mathcal G,\mathsf g,\mathsf g^\circ$ & lists for the $TC$ crossings & Definition \ref{def:lists}\\
$n_\nu,o_\nu,\mathcal V$ & degree list, $o_\nu=n_\nu-n/2$, its variance & Lemma \ref{lem:lists}\\
$\mathfrak b$; $\SA_\ell,\SB_\ell$; $\sigma_\ell,\sigma_*$ & form on one grid, spaces of the first kind, dimensions & Definition \ref{def:first}\\
$\mathcal D_\ell(c),\pi_\ell$ & pairs at one vertex, dimension of their span & Definition \ref{def:pairs}\\
$\TA_\ell,\TB_\ell$; $\tilde\sigma^A_\ell,\tilde\sigma^B_\ell$ & spaces of the second kind, dimensions & Definition \ref{def:second}\\
$\xi,\eta,v,\theta$ & $x+s$, $y+t$, $st$, $xy+st$ & \eqref{eq:theta}\\
$\sharp,\flat,*$, bar & exchange of $x,s$, of $y,t$, of the slots; restriction to $t=y$ & Definition \ref{def:slots}\\
$P^+$ & half of an alternating polynomial & Lemma \ref{lem:half}\\
$\Xf$; $\M,\ms,\mt$ & functionals, masks; free target & Definitions \ref{def:O}, \ref{def:functionals}\\
$\mm$ & a monomial $x^gy^h$ that multiplies a tail & Lemmas \ref{lem:opposite}, \ref{lem:shiftmix}, \ref{lem:evsquare}, \ref{lem:oddsquare}\\
$\T_q$, $\ang KE$ & form on a common column, its weighted sum & Definition \ref{def:crossings}\\
$\Delta_{g,g'}$ & $x^gs^{g'}+x^{g'}s^g$ & \eqref{eq:Delta}\\
$\tau$ & degeneration variable & Lemma \ref{lem:compare}, Def. \ref{def:special}\\
$\nm h,\mathsf S,\mathsf T,\mathsf U,\mathsf V,\mathsf Z,\mathsf N$ & coefficients and series of a regular solution & Section \ref{sec:lifts}\\
$\eh_i,\Rh_i$ & raw heads and tails & Definition \ref{def:raw}\\
$e_i,R_i$ (with $A$, $B$) & heads and tails of a system; $i$ is the tail index & Definition \ref{def:system}\\
$d$ & grade & \eqref{eq:gradeA}\\
$W,\widetilde W$; $D$; $\val$ & first and second space, their members, vector of values & Sections \ref{sec:W1}, \ref{sec:W2}; Def. \ref{def:crossings}\\
$\Lz_A,\Lz_B,\Lz_A^0,\mathfrak c$ & level-zero spaces, radical, form & Definition \ref{def:zero}\\
$Z,Z^\bullet,Z^\circ$ & lift, correction, corrected lift & Definition \ref{def:lift}\\
$\cen$; $I$ & polynomials of small degree; central polynomial & Sec. \ref{sec:model}, Def. \ref{def:W1}, \ref{def:redsys}, \ref{def:evensys}\\
$\Pi_1,\Pi_2$; $Q_i,l_i$ & splitting maps; quotients and remainders of the tails & Def. \ref{def:split}, Prop. \ref{prop:div}\\
$e\sj j,R\sj j$; $\vartheta$ & Taylor heads and tails with the index $j$; $\theta/y$ & Definition \ref{def:shiftop}\\
$J$, $K_j$, $\Lambda_j$, $\mathfrak s_j$ & symmetric zero, $\overline J/\xi^j$, completion, weighted square & Sections \ref{sec:even}, \ref{sec:odd}\\
$\Psi_j,\Phi_i$ & $\M(\xi R\sj j\,\cdot)$, $\M(\xi R_i\,\cdot)$ & Def. \ref{def:evPsi}, \ref{def:oddPsi}, \ref{def:evbox}, \ref{def:oddbox}\\
$\be,\bR,\nabla_\nu,\Omega_\nu,\col{\cdot},\varkappa_\nu,\varkappa^\circ_g,\varpi$ & weighted parts and corner terms (odd grid) & \eqref{eq:bold}--\eqref{eq:nabla}, Lemma \ref{lem:oddsquare}\\
$\mathfrak B_i$, $\tot$, $\dfc_i$, $\wt$ & box, total, deficit, weight; $\tot,\dfc$ without argument in two proofs & Def. \ref{def:evbox}, \ref{def:oddbox}\\
$\varsigma_i,\mathsf a_i,\mathsf b_i$ & top coefficients, functionals of deficit one & Lemma \ref{lem:defone}\\
\end{longtable}}
\addtocounter{table}{-1}

\section{The test ranges}\label{sec:ranges}

Each row of the first table says: the functional $\M$ is zero on the product in the second column for each $E$ in the given range. In the first row $E$ is a polynomial that is zero for $y=t=y_q$, $q\in B$. In all other rows $E$ is a monomial. The hypotheses
are in the statements. The ranges of the exchanged statements are obtained by the exchange of the axes, that is, of $x,y$, of $s,t$, of $a,b$, of $\ah,\bh$ and of the letters $A,B$.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}lllllll@{}}
\toprule
Statement & product & $x\le$ & $y\le$ & $s\le$ & $t\le$ & index\\
\midrule
\eqref{eq:testshape} & $\xi\Rh_iE$, $E|_{y=t=y_q}=0$ & $a+\ell-1$ & $b_\varphi-1$ & $\ah-1$ & $b$ & $0\le i\le\ell$\\
Lemma \ref{lem:lifttests}, 1 & $\xi\eta\Rh_iE$ & $a+\ell-1$ & $\bh+\ell-2$ & $\ah-1$ & $b-1$ & $0\le i\le\ell$\\
Lemma \ref{lem:lifttests}, 2 & $\xi\eta\Rh_\ell E$ & $a+\ell-1$ & $=\bh+\ell-1$ & $\ah-2$ & $b-1$ & $i=\ell$\\
\eqref{eq:testA1} & $\xi\eta R_i^AE$ & $a+i-1$ & $\bh+i-1$ & $\ah-2$ & $b-1$ & $i\ge0$\\
\eqref{eq:testA2} & $\xi\eta R_i^AE$ & $a+i-1$ & $\bh+i-2$ & $=\ah-1$ & $b-1$ & $i\ge1$\\
\eqref{eq:redt} & $\xi\eta R_iE$ & $a+i-1$ & $b+i-1$ & $a-1$ & $b-1$ & $i\ge0$\\
(D3), 1 & $\xi R_iE$, $1\le\tot\le2b+i-2$ & $a+i-2$ & $b+i-2$ & $a-1$ & $b$ & $i\ge1$\\
\eqref{eq:nofactor} & $R_iE$ & $a+i-1$ & $b+i-1$ & $a-1$ & $b-1$ & $i\ge0$\\
\midrule
(E1) & $\xi\eta R_iE$ & $a+i-2$ & $b+i-2$ & $a-1$ & $b-1$ & $i\ge1$\\
(E2) & $\xi\eta R_iE$ & $a+i-2$ & $=b+i-1$ & $a-2$ & $b-1$ & $i\ge1$\\
(E3) & $\xi\eta R_iE$ & $=a+i-1$ & $b+i-2$ & $a-1$ & $b-2$ & $i\ge1$\\
Lemma \ref{lem:evall} & $\xi R_iE$, $\dfc_i\ge1$, $1\le\tot\le2b+i-2$ & $a+i-2$ & $b+i-1$ & $a-1$ & $b$ & $i\ge1$\\
\midrule
\eqref{eq:T} & $\xi\eta R_iE$ & $a+i-1$ & $b+i-1$ & $a-1$ & $b-1$ & $i\ge0$\\
Lemma \ref{lem:oddall} & $\xi R_iE$, $\dfc_i\ge1$, $1\le\tot\le2b+i-2$ & $a+i-1$ & $b+i-1$ & $a-1$ & $b$ & $i\ge0$\\
\bottomrule
\end{tabular}
\caption{Test ranges. The first block holds for both parities of the grid, the second one for an even grid, the third one for an odd grid. \eqref{eq:redt} is the test of a reduced system, and (D3), 1, is the first half of the hypothesis (D3) of Proposition~\ref{prop:div}.}
\label{tab:ranges}
\end{table}

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}llllll@{}}
\toprule
Polynomial & grid & $x+s\le$ & $y+t\le$ & $x+t\le$ & $y+s\le$\\
\midrule
limit in Lemma \ref{lem:mask} & both & $2|A|-3$ & $2|B|-3$ & $2k-3$ & $2k-3$\\
$R_i^A$ & both & $|A|-2-i$ & $|B|-2-i$ & $k+\ep-3-i$ & $k-\ep-2-i$\\
$R_i^B$ & both & $|A|-2-i$ & $|B|-2-i$ & $k-\ep-2-i$ & $k+\ep-3-i$\\
$D$ in an admissible space & both & $|A|-2$ & $|B|-2$ & $k+\ep-3$ & $k-\ep-2$\\
$J=D+D^*$ & both & $|A|-2$ & $|B|-2$ & $k-2$ & $k-2$\\
$R\sj j$, $j\ge1$ & even & $2a-2-j$ & $2b-2$ & $k-2-j$ & $k-2$\\
$R^A\sj j$, $j\ge1$ & odd & $2a-1-j$ & $2b-1$ & $k-2-j$ & $k-3$\\
$R^B\sj j$, $j\ge1$ & odd & $2a-1-j$ & $2b-1$ & $k-3-j$ & $k-2$\\
$J$ of a reduced system & both & $|A|-3$ & $|B|-3$ & $k-3$ & $k-3$\\
\bottomrule
\end{tabular}
\caption{The four sums of the polynomials to which the mask rule is applied.}
\label{tab:sums}
\end{table}

\section{Finite checks}\label{sec:checks}

A short program, \texttt{checks.py}, accompanies the paper. It is not used in any proof. It names the statements by the labels of the source of this text. It tests the following on small cases.
\begin{enumerate}
\item \emph{Arithmetic.} The count of the crossings in Proposition~\ref{prop:upper}, the identity of Lemma~\ref{lem:target}, the constants in Lemmas~\ref{lem:count} and~\ref{lem:square}, the sums of
Lemma~\ref{lem:cost} and the computations in the proof of Corollary~\ref{cor:four}, for sizes up to $24$ and $n\le29$.
\item \emph{Drawings.} The drawing of Proposition~\ref{prop:upper} has exactly $H(l,m,n)$ crossings for $1\le l\le m\le n\le6$, counted with exact integers, and with the additional segment of
Corollary~\ref{cor:four} it has the number stated there. For random drawings with bent edges, in which edges with a common end cross and edges cross several times, the table of
Lemma~\ref{lem:table} satisfies \BOne{} and has at least $H(l,m,n)$ crossings. For random drawings of a grid with one more vertex with straight edges it satisfies \BOne{}.
\item \emph{Tables.} For random tables with \BOne{} on grids up to $5\times5$ the free rule of Lemma~\ref{lem:gridfree} holds at random nodes. For random tables with \BOne{} on grids with one more vertex,
up to $6\times6$ and $5\times7$, the numbers $\sigma_*,\sigma_\ell,\tilde\sigma^A_\ell,\tilde\sigma^B_\ell$ are computed from their definitions at random nodes in the field with $2^{16}$ elements, and
Theorems~\ref{thm:first} and~\ref{thm:second} hold in all cases. The sampled nodes $x_p$, $y_q$, $\lambda_r$ are $2(|A|+|B|)$ different elements. A dimension at such nodes can only be larger than the
dimension for independent nodes. This follows as in Lemma~\ref{lem:spdim}, because the zeros of the tests at $|B|$ points $(y_q,\lambda_q)$ with different $y_q$ and different $\lambda_q$ are independent conditions: for each $q$ a product of at most
$b_\varphi-1$ factors $y+y_{q'}$ and at most $k-1$ factors $\lambda+\lambda_{q'}$ vanishes at all other points and not at this one, since $b_\varphi+k-2\ge|B|-1$.
\item \emph{The example.} For the drawing of Section~\ref{sec:example} the program lists the crossings of two grid edges and the mixed crossings, and it reports the dimensions, the two tests for the constants
in $\Lz_A$ and $\Lz_B$, and the rank of the evaluation at three choices of the nodes.
\item \emph{Ranges.} The degree ranges in Sections~\ref{sec:count}, \ref{sec:lifts}, \ref{sec:systems}, \ref{sec:W1} and in Proposition~\ref{prop:div} and Lemma~\ref{lem:redstart}, for half-sizes from one to nine
and both parities of the grid. The program compares the largest exponents that occur with the bounds.
\item \emph{Cancellations.} The functional $\M$ is replaced by a formal functional: the parts of each monomial that are not free are independent symbols. For random polynomials $e_i$ over $\F_2$ with the
prescribed supports, and modulo the span of the tests of the definitions, the program confirms the identities of the two first divisions, the expansions of the two weighted squares with their bounds
(Lemmas~\ref{lem:evsquare} and~\ref{lem:oddsquare}), and Lemmas~\ref{lem:recursion}, \ref{lem:evshift}, \ref{lem:evshift0} and~\ref{lem:evraw} (the split of an exponent in part 2 of Lemma~\ref{lem:evshift} for one choice only). The half-sizes are at most four. The square roots are not part of these tests.
\end{enumerate}
These are consistency tests of formulas and of definitions. They do not test the steps of Sections~\ref{sec:common} to~\ref{sec:odd} that use a polynomial that is zero at all crossings, because by
Proposition~\ref{prop:inj} the spaces that we use contain no such polynomial except zero.

{\small
\section*{Formal verification}
The following statements have been verified in Lean~4 with Mathlib, for all sizes: the lower bound of Theorem~\ref{thm:main} for every table with \BOne{}, the formula $\crnum(K_{l,m,n})=H(l,m,n)$, the value of the rectilinear crossing number, the
value of the independent odd crossing number, and the corresponding formulas for complete bipartite graphs. In the statement on odd crossings the edges are arbitrary continuous simple arcs that cross, and do not touch, at their common points outside the vertices. The minima are proved for the drawings of Definition~\ref{def:draw}, and also for the larger class in which edges may touch and each touching point is counted. The formal proof uses only the standard axioms of Lean. It is in the folder \texttt{lean} of
\href{https://github.com/schulzee/harborth-klmn}{github.com/schulzee/harborth-klmn}. It uses the method of this paper, but it does not follow the text line by line. Corollary~\ref{cor:four} is not part of it.

\section*{Use of AI systems}
The proofs in this paper and the formal proof were developed, written and checked with substantial use of AI systems: models of OpenAI (GPT Astra), Anthropic (Claude) and Google (Gemini Neon and Gemini Carbon). Independent AI reviews of the full text were made. No human expert has refereed the paper yet. The author takes responsibility for its content.

}

\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{3pt}
\bibitem{Asa86}
K.~Asano, \emph{The crossing number of $K_{1,3,n}$ and $K_{2,3,n}$}, J.~Graph Theory \textbf{10} (1986), 1--8. \href{https://doi.org/10.1002/jgt.3190100102}{doi:10.1002/jgt.3190100102}.

\bibitem{CHN20}
K.~Clancy, M.~Haythorpe and A.~Newcombe, \emph{A survey of graphs with known or bounded crossing numbers}, Australas. J.~Combin. \textbf{78} (2020), 209--296. \href{https://arxiv.org/abs/1901.05155}{arXiv:1901.05155} (version 2.0 of December 2021).

\bibitem{GHLPRY17}
E.~Gethner, L.~Hogben, B.~Lidick\'y, F.~Pfender, A.~Ruiz and M.~Young, \emph{On crossing numbers of complete tripartite and balanced complete multipartite graphs}, J.~Graph Theory \textbf{84} (2017), 552--565.
\href{https://doi.org/10.1002/jgt.22041}{doi:10.1002/jgt.22041}, \href{https://arxiv.org/abs/1410.0720}{arXiv:1410.0720}.

\bibitem{GM14}
M.~Ginn and F.~Miller, \emph{The crossing number of $K_{3,3,n}$}, Congr. Numer. \textbf{221} (2014), 49--54.

\bibitem{Har71}
H.~Harborth, \emph{\"Uber die Kreuzungszahl vollst\"andiger, $n$-geteilter Graphen}, Math.~Nachr. \textbf{48} (1971), 179--188. \href{https://doi.org/10.1002/mana.19710480113}{doi:10.1002/mana.19710480113}.

\bibitem{Ho08}
P.~T.~Ho, \emph{The crossing number of $K_{1,m,n}$}, Discrete Math. \textbf{308} (2008), 5996--6002. \href{https://doi.org/10.1016/j.disc.2007.11.023}{doi:10.1016/j.disc.2007.11.023}.

\bibitem{Ho13}
P.~T.~Ho, \emph{The crossing number of $K_{2,4,n}$}, Ars Combin. \textbf{109} (2013), 527--537.

\bibitem{HZ08}
Y.~Huang and T.~Zhao, \emph{The crossing number of $K_{1,4,n}$}, Discrete Math. \textbf{308} (2008), 1634--1638.

\bibitem{Kle70}
D.~J.~Kleitman, \emph{The crossing number of $K_{5,n}$}, J.~Combin.~Theory \textbf{9} (1970), 315--323. \href{https://doi.org/10.1016/S0021-9800(70)80087-4}{doi:10.1016/S0021-9800(70)80087-4}.

\bibitem{KS11}
M.~Kle\v{s}\v{c} and \v{S}.~Schr\"otter, \emph{The crossing numbers of join products of paths with graphs of order four}, Discuss. Math. Graph Theory \textbf{31} (2011), 321--331.

\bibitem{MH07}
H.~Mei and Y.~Huang, \emph{The crossing number of $K_{1,5,n}$}, Int. J.~Math. Combin. \textbf{1} (2007), no.~1, 33--44.

\bibitem{OAIK26}
OpenAI, \emph{The crossing number of complete graphs}, OpenAI Math Release, preprint, September 23, 2026.
\href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/The-crossing-number-of-complete-graphs-September-23-2026/paper.pdf}{github.com/openai/math (version adc7f12)}.

\bibitem{OAI26}
OpenAI, \emph{The crossing number of complete bipartite graphs}, OpenAI Math Release, preprint, September 23, 2026.
\href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/The-crossing-number-of-complete-bipartite-graphs-September-23-2026/paper.pdf}{github.com/openai/math (version adc7f12)}.

\bibitem{SS26}
M.~Schaefer and D.~\v{S}tefankovi\v{c}, \emph{Crossing numbers of complete graphs: the independent odd crossing number}, preprint, 2026. \href{https://arxiv.org/abs/2611.21516}{arXiv:2611.21516}.

\bibitem{small2}
T.~Schulze, \emph{Harborth's conjecture for $K_{2,m,n}$ via characteristic-$2$ polynomial isotropy}, preprint, 2026. \href{https://doi.org/10.5281/zenodo.24972788}{doi:10.5281/zenodo.24972788}.

\bibitem{small34}
T.~Schulze, \emph{Harborth's conjecture for $K_{3,m,n}$, $K_{4,m,n}$, all-odd $K_{5,2a+1,2b+1}$, and five-row infinite families via characteristic-$2$ exterior squares}, preprint, 2026.
\href{https://doi.org/10.5281/zenodo.25142836}{doi:10.5281/zenodo.25142836}.

\bibitem{small57}
T.~Schulze, \emph{Exact crossing numbers of complete tripartite graphs with a part of size five, six or seven, and further families with larger parts}, preprint, 2026.
\href{https://doi.org/10.5281/zenodo.25621296}{doi:10.5281/zenodo.25621296}.

\bibitem{Woo93}
D.~R.~Woodall, \emph{Cyclic-order graphs and Zarankiewicz's crossing-number conjecture}, J.~Graph Theory \textbf{17} (1993), 657--671. \href{https://doi.org/10.1002/jgt.3190170602}{doi:10.1002/jgt.3190170602}.

\bibitem{YLCY22}
X.~Yang, N.~Lu, X.~Chen and Y.~Yang, \emph{The crossing number of the complete 4-partite graph $K_{1,1,m,n}$}, preprint, 2022. \href{https://arxiv.org/abs/2201.09465}{arXiv:2201.09465}.

\bibitem{YW21}
X.~Yang and Y.~Wang, \emph{The conjecture on the crossing number of $K_{1,m,n}$ is true if Zarankiewicz's conjecture holds}, Graphs Combin. \textbf{37} (2021), 1083--1088. \href{https://doi.org/10.1007/s00373-021-02303-y}{doi:10.1007/s00373-021-02303-y}.

\bibitem{Zar55}
K.~Zarankiewicz, \emph{On a problem of P.~Tur\'an concerning graphs}, Fund. Math. \textbf{41} (1955), 137--145.
\end{thebibliography}
\end{document}